\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\DeclareFontEncoding{OT2}{}{}\DeclareFontSubstitution{OT2}{wncyr}{m}{n}\DeclareFontFamily{OT2}{wncyr}{}\DeclareFontShape{OT2}{wncyr}{m}{n}{<->wncyr10}{}
\newcommand{\Sha}{\text{\usefont{OT2}{wncyr}{m}{n}\char88}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Art}{\operatorname{Art}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cor}{\operatorname{cor}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\aug}{\operatorname{aug}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fP}{\mathfrak{P}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\begin{document}

\title[Tame theta elements of rank-two congruent number curves]{Tame theta elements and the Tate--Shafarevich group of congruent number curves of rank two}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 9, 2026}
\hypersetup{pdftitle={Tame theta elements and the Tate–Shafarevich group of congruent number curves of rank two},pdfauthor={Manvir Jaswal},pdfkeywords={Tate–Shafarevich group, congruent number curves, complex multiplication, rank two, theta elements, derived heights, Fitting ideals, Weil representation}}

\begin{abstract}
Let $E_n\colon y^2=x^3-n^2x$ be the congruent number curve of a squarefree $n>2$ with $E_n(\Q)$ of rank two, and $p\ge5$ a prime not dividing $2n$. We find one $C_{n,p}\in\F_p$ such that, at every auxiliary prime $q$ of a suitable kind, the quadratic coefficient of the tame theta element of conductor $q$ is $-C_{n,p}\,\#E_n(\F_q)$ times the square of the tame pairing at $q$ of $[i]P_1$ and $P_2$, for a basis $P_1,P_2$ of $E_n(\Q)$ modulo torsion. With no hypothesis on the Tate--Shafarevich group, $C_{n,p}=0$ if and only if $\Sha(E_n/\Q)[p]\ne0$; and $4C_{n,p}$ for odd $n$, $2C_{n,p}$ for even $n$, is a square. At $p\equiv3\bmod4$ one critical Hecke $L$-value bounds $\dim_{\F_p}\Sha(E_n/\Q)[p]$. Apart from the square class, these results hold for every curve $y^2=x^3-Dx$ of rank two with $D$ fourth-power-free, at the primes $p\ge5$ not dividing $D$ other than $p=5$ when $D\equiv2\bmod5$. The first two also hold for every rank-two elliptic curve $E$ over $\Q$ with complex multiplication by the maximal order of an imaginary quadratic field $K$ of class number one, at the good primes $p\ge5$ except those that split in $K$ and divide $\#E(\F_p)$. For $n=34$, $\Sha(E_n/\Q)[p^\infty]=0$ for every prime $p\le840{,}000$.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

For a squarefree integer $n>2$ let
\begin{equation}\label{eq:En}
E_n\colon\ y^2=x^3-n^2x
\end{equation}
be the congruent number curve of $n$. It has complex multiplication by $\Z[i]$ through $[i](x,y)=(-x,iy)$, and its root number is $+1$ exactly when $n\equiv1,2,3\bmod 8$ \cite{BirchStephens}. The conjecture of Birch and Swinnerton-Dyer predicts that the Tate--Shafarevich group $\Sha(E_n/\Q)$ is finite. For curves of analytic rank at most one this is known by the work of Gross and Zagier \cite{GrossZagier} and Kolyvagin \cite{Kolyvagin}, and for curves with complex multiplication much of the predicted formula is known in these ranks \cite{Rubin87,BF,WanXiangXu}. For a curve of rank two nothing of this kind is known. No curve of analytic rank at least two is known to have finite $\Sha$ \cite{CalongeFabregat}, and for none is $\Sha[p]$ known to vanish for infinitely many primes $p$ \cite{Banwait}. What is known are finite ranges of primes for particular curves, proved one prime at a time (see below).

Examples of rank two are $n=34$ (\cref{lem:E34two}) and $n=41$, $65$, the curves $53792\mathrm e1$ and $135200\mathrm w1$ of Cremona's tables \cite{CremonaData}. This paper attaches to each of them, and to each prime $p\ge5$ not dividing $2n$, one element of $\F_p$ that governs the quadratic coefficient of the tame theta element at every admissible prime at once and detects $\Sha(E_n/\Q)[p]$.

\subsection*{One number per prime}

Let $K=\Q(i)$, fix a squarefree $n>2$ with $\operatorname{rank}E_n(\Q)=2$, a basis $P_1,P_2$ of $E_n(\Q)$ modulo torsion, and a prime $p\ge5$ with $p\nmid 2n$. We call a prime $q$ \emph{admissible} (for $n$ and $p$) if
\begin{equation}\label{eq:admissible}
q\equiv 1 \bmod 4,\qquad q\nmid 2n,\qquad p\mid \tfrac{q-1}{2},\qquad p\nmid \#E_n(\F_q).
\end{equation}
For such $q$ let $L_q$ be the subfield of degree $p$ over $K$ of the ring class field of $K$ of conductor $q$, let $G_q=\Gal(L_q/K)$, a cyclic group of order $p$ with a generator $\sigma_q$ fixed in \cref{sec:setting}, and put $t=\sigma_q-1$. The \emph{tame theta element} of conductor $q$ is the element $A_q\in\C[G_q]$ with
\begin{equation}\label{eq:Aq-intro}
\chi(A_q)=\frac{L^{(q)}(\psi_n\Xi_\chi,1)}{\Omega_n}\qquad\text{for every character $\chi$ of $G_q$,}
\end{equation}
where $\psi_n$ is the Hecke character of $E_n$, $\Xi_\chi$ is $\chi$ viewed as a character of ideals of $K$ prime to $q$, $L^{(q)}$ omits the Euler factors at the two primes of $K$ above $q$, and $\Omega_n$ is the real period of $dx/2y$ on $E_n$. Its coefficients lie in $L_q$ and are integral at every prime $\fP$ of $L_q$ above $p$; we write $M_k(A_q)$ for the coefficient of $t^k$ in the reduction of $A_q$ modulo $\fP$. Finally $j_q\in\F_p$ denotes the tame pairing at $q$ of the points $[i]P_1$ and $P_2$ (\cref{def:jq}), defined through the $p$-division polynomial of $E_n$ and discrete logarithms in $\F_q^\times$; up to one sign that depends on no choice, it is the height pairing of Mazur and Tate \cite{MazurTate83} for $L_q/K$, in the form of the first derived height of Bertolini and Darmon \cite{BDDuke} (\cref{thm:tan}). Admissible primes are the opposite of the primes of Kolyvagin's method, at which $E_n$ has points of order $p$ over the residue field: as $p\nmid\#E_n(\F_q)$, every point of $E_n(\Q_q)$ is $p$ times a unique point of $E_n(\Q_q)$, so the local cohomology of $E_n[p]$ at $q$ vanishes and Kummer classes see nothing at $q$; $j_q$ is the next invariant, read from the values of the $p$-division polynomial at these $p$-th parts. Put $d_n=4$ if $n$ is odd and $d_n=2$ if $n$ is even.

\begin{theorem}\label{thm:main}
Let $n>2$ be squarefree with $\operatorname{rank}E_n(\Q)=2$, and let $p\ge5$ be a prime with $p\nmid 2n$, split or inert in $K$. There is $C_{n,p}\in\F_p$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For every admissible prime $q$ and every prime $\fP$ of $L_q$ above $p$,
\begin{equation}\label{eq:M2main}
M_2(A_q)=-C_{n,p}\,\#E_n(\F_q)\,j_q^2 .
\end{equation}
\item $C_{n,p}=0$ if and only if $\Sha(E_n/\Q)[p]\ne0$.
\item $d_n\,C_{n,p}$ is a square in $\F_p$.
\end{enumerate}
\end{theorem}

The number $C_{n,p}$ does not depend on the basis $P_1,P_2$, since a change of basis multiplies $j_q$ by $\pm1$, nor on the generator $\sigma_q$, since replacing $\sigma_q$ by $\sigma_q^u$ multiplies $M_2(A_q)$ by $u^{-2}$ and $j_q$ by $u^{-1}$. Admissible primes $q$ with $j_q\ne0$ exist for every $p$; among the admissible primes they have relative density $1-1/p$ (\cref{thm:cheb}). By (iii), \eqref{eq:M2main} can be written $M_2(A_q)=-c^2\,\#E_n(\F_q)\,j_q^2/d_n$ with $c\in\F_p$ determined up to sign. We prove (i) and (ii) in \cref{sec:onenumber}, and (iii) in \cref{sec:squareS1} when every odd prime factor of $n$ is $1\bmod4$ and in \cref{sec:constant} otherwise.

Parts (i) and (ii) are an analogue, for theta elements of a curve with complex multiplication over ring-class layers of its CM field, of the refined conjectures of Mazur--Tate type \cite[Conj.~4]{MazurTate}, \cite[Conj.~2.3]{DarmonRefined}, \cite[Conj.~4.6, 4.15 and 4.19]{BDDuke}: a leading coefficient equal to one constant, independent of the auxiliary conductor, times a derived regulator. Those conjectures also predict the value of the constant through the quantities of the Birch and Swinnerton-Dyer formula; we do not determine it. Part (iii) is a statement about its square class.

For $E_n$, in Tan's form \cite[Conj.~1]{Tan} of the conjecture of Mazur and Tate, this prediction is $C_{n,p}=\pm\#\Sha(E_n/\Q)\operatorname{Tam}(E_n/\Q)/32$, where $\operatorname{Tam}(E_n/\Q)$ is the product of the Tamagawa numbers of $E_n$ (\cref{sec:constvalue}). In every case computed $C_{n,p}$ is the value they predict, with the analytic order of $\Sha$ and the sign $+$, for curves with $\Sha$ of analytic order $1$, $4$ and $25$ (\cref{rem:constvalue} and the comparison after \cref{que:constant}).

At the primes that are inert in $K$, one critical value of a Hecke character bounds $\Sha(E_n/\Q)[p]$ without any auxiliary conductor. Let $V_j$ ($j\ge1$) be as in \eqref{eq:Vj}: $V_1$ is $p$ times a $p$-adic unit times $\pi f^{p-1}L_f(\bar\psi_n^{\,p+2},p+1)/\Omega_n^{p+2}$, where $f=8m$, with $m$ the odd part of $n$, and $L_f$ omits the Euler factors at the primes dividing $f$. It is a non-zero element of $K$ (\cref{sec:critical}, \cref{prop:edgerow}), and $v_p$ denotes its valuation at the prime $p\OK$, normalized by $v_p(p)=1$.

\begin{theorem}\label{thm:inert}
Let $n>2$ be squarefree with $\operatorname{rank}E_n(\Q)=2$, and let $p\ge7$ be a prime with $p\equiv3\bmod4$ and $p\nmid n$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For every $a\ge1$, $2a+\log_p\#\Sha(E_n/\Q)[p^a]\le v_p(V_{p^{a-1}})<\infty$. In particular $2+\dim_{\F_p}\Sha(E_n/\Q)[p]\le v_p(V_1)$.
\item If $n\equiv1,2,3\bmod8$ and $v_p(V_1)\le3$, then $\Sha(E_n/\Q)[p]=0$ and $C_{n,p}\ne0$.
\end{enumerate}
\end{theorem}

At split primes, Coates, Liang and Sujatha deduce the finiteness of the $\fp$-primary part of $\Sha(E/K)$ for a curve $E$ over $\Q$ with complex multiplication by $K$, and under further conditions its vanishing, from the $p$-adic valuation of one normalized critical value $L(\bar\psi^{\,p},p)$ \cite[Thm.~2.2]{CLS1}; \cref{thm:inert} is a counterpart at inert primes. It is not read off from the two-variable main conjecture of Rubin \cite[Thm.~4.1(ii)]{Rubin91}, which at inert $p$ is a statement about elliptic units: a bound for $\Sel_{p^a}(E_n/K)$ needs the image of Kato's class at the characters $\vartheta^{p^{a-1}}$ of \cref{sec:edgerow}, which are trivial modulo $p^a$ and at which it is $V_{p^{a-1}}$ times a unit (\cref{prop:edgerow}), while at the trivial character the value is $L(E_n,1)=0$. For $n=34$, $41$ and $65$ we computed numerically, without a proven error bound, $v_p(V_1)=2$ at every prime $p\equiv3\bmod4$ with $7\le p\le503$, except $v_p(V_1)=3$ at $(n,p)=(41,179)$ and $(65,19)$, and $v_p(V_1)=3$ for $n=34$ at $p=113{,}327$, the only exception for $n=34$ among the primes $p\equiv3\bmod4$ with $7\le p<200{,}000$; granting these values, (ii) gives $\Sha(E_n/\Q)[p]=0$ and $C_{n,p}\ne0$ at all these pairs. For $n=34$ this also follows from \cref{thm:E34}, whose proof does not use them.

Our third result is a range of primes for one curve. The curve $E_{34}\colon y^2=x^3-1156x$ has conductor $2^6\cdot17^2$, root number $+1$ and rank two (\cref{lem:E34two}); its rational $2$-torsion and the points $P_1=(-16,120)$, $P_2=(-2,48)$ span $E_{34}(\Q)/2E_{34}(\Q)$.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:E34}
For every prime $p\le 840{,}000$ the $p$-primary subgroup $\Sha(E_{34}/\Q)[p^\infty]$ is trivial.
\end{theorem}

The primes $2$, $3$ and $17$ are treated by separate arguments: a full $2$-descent, the main conjecture of Pollack and Rubin for supersingular primes \cite{PollackRubin}, and a descent at the additive prime $17$ through an unconditional class number computation. At every other prime $p\le 840{,}000$ we exhibit an admissible $q$ with $M_2(A_q)\ne0$, which gives $\Sha(E_{34}/\Q)[p]=0$ by \cref{thm:main}; the coefficient $M_2(A_q)$ is, up to the factor $\leg{34}{q}/2$, a weighted second logarithmic moment $S_q$ over the integral Hamilton quaternions of norm $q$ in a fixed normal form (\cref{thm:quaternion}).

Since $\Sha(E_n/\Q)$ is a torsion group, these results give the following.

\begin{corollary}\label{cor:sha}
Let $n>2$ be squarefree with $\operatorname{rank}E_n(\Q)=2$, and $p\ge5$ a prime with $p\nmid2n$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\Sha(E_n/\Q)[p]=0$ if and only if $M_2(A_q)\ne0$ for some admissible $q$, if and only if $M_2(A_q)\ne0$ for every admissible $q$ with $j_q\ne0$.
\item If $n\equiv5,6,7\bmod8$, so that the root number of $E_n$ is $-1$, then $C_{n,p}=0$ for every $p$. This case does not occur if $\Sha(E_n/\Q)$ is finite.
\item If $\Sha(E_n/\Q)$ is finite, then $C_{n,p}\ne0$ for all sufficiently large $p$.
\item $\Sha(E_{34}/\Q)=0$ if and only if $C_{34,p}\ne0$ for every prime $p>840{,}000$.
\end{enumerate}
\end{corollary}

Part (ii) is a consequence of the $p$-parity theorem of Dokchitser and Dokchitser \cite[Thm.~1.4]{DD}: for such $n$ the $p^\infty$-Selmer corank of $E_n$ over $\Q$ is odd, hence at least three, and \cref{thm:main}(ii) applies.

\subsection*{The curves \texorpdfstring{$y^2=x^3-Dx$}{y2=x3-Dx}}

The proofs of \cref{thm:main}(i), (ii), \cref{thm:inert} and \cref{cor:sha}(i)--(iii) use few properties of $E_n$, and we write them for the quartic twists of $E_1$. Let $D$ be a non-zero integer divisible by the fourth power of no prime, and let
\begin{equation}\label{eq:ED}
E^D\colon\ y^2=x^3-Dx ,
\end{equation}
so that $E^{n^2}=E_n$. The curve $E^D$ has complex multiplication by $\Z[i]$ through $[i](x,y)=(-x,iy)$. For a prime $p\ge5$ with $p\nmid D$ we call $q$ admissible if it satisfies \eqref{eq:admissible} with $q\nmid 2D$ and with $\#E^D(\F_q)$ in place of $\#E_n(\F_q)$, and we define $A_q$ by \eqref{eq:Aq-intro} with the Hecke character $\psi_D$ and the real period $\Omega_D$ of $E^D$ (\cref{sec:curves}); $M_k(A_q)$ is defined as before, and, when $\operatorname{rank}E^D(\Q)=2$, $j_q$ is the tame pairing of \cref{def:jq} for $E^D$ and a basis $P_1,P_2$ of $E^D(\Q)$ modulo torsion.

\begin{theorem}\label{thm:quarticA}
Let $D$ be a non-zero integer divisible by the fourth power of no prime, with $\operatorname{rank}E^D(\Q)=2$, and let $p\ge5$ be a prime with $p\nmid D$, and $p\ne5$ if $D\equiv2\bmod5$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item There is $C^D_p\in\F_p$ such that $M_2(A_q)=-C^D_p\,\#E^D(\F_q)\,j_q^2$ for every admissible prime $q$ and every prime $\fP$ of $L_q$ above $p$; and $C^D_p=0$ if and only if $\Sha(E^D/\Q)[p]\ne0$.
\item Let $p\equiv3\bmod4$, and let $V_j$ be the value \eqref{eq:Vj} for $E^D$, with $f=8m$ and $m$ the product of the odd primes dividing $D$. Then $2a+\log_p\#\Sha(E^D/\Q)[p^a]\le v_p(V_{p^{a-1}})<\infty$ for every $a\ge1$; in particular $2+\dim_{\F_p}\Sha(E^D/\Q)[p]\le v_p(V_1)$. If the root number of $E^D$ is $+1$ and $v_p(V_1)\le3$, then $\Sha(E^D/\Q)[p]=0$ and $C^D_p\ne0$.
\item $\Sha(E^D/\Q)[p]=0$ if and only if $M_2(A_q)\ne0$ for some admissible $q$, if and only if $M_2(A_q)\ne0$ for every admissible $q$ with $j_q\ne0$. If the root number of $E^D$ is $-1$, then $C^D_p=0$ for every such $p$; this does not occur if $\Sha(E^D/\Q)$ is finite. If $\Sha(E^D/\Q)$ is finite, then $C^D_p\ne0$ for all sufficiently large $p$.
\end{enumerate}
\end{theorem}

As for $E_n$, $C^D_p$ does not depend on the basis $P_1,P_2$ nor on the generator $\sigma_q$. For $D=n^2$ the theorem is \cref{thm:main}(i), (ii), \cref{thm:inert} and \cref{cor:sha}(i)--(iii), since $n^2\not\equiv2\bmod5$, and $C^{n^2}_p=C_{n,p}$. At $p=5$ with $D\equiv2\bmod5$ the proof at split primes fails, because it needs $p\nmid\#E^D(\F_p)$ (\cref{rem:fiveout}). Examples of rank two with $D$ not a square are $D=-14$, $17$, $-33$, $-34$ and $-39$, the curves $12544\mathrm b1$, $9248\mathrm g1$, $69696\mathrm{eb}1$, $73984\mathrm m1$ and $48672\mathrm i1$ of Cremona's tables \cite{CremonaData}; \cref{rem:constvalue} records the value of $C^D_p$ at some primes for each of them. We do not treat the square class of $C^D_p$ for $D\ne n^2$: its proof rests on the Hermitian-square formulas of \cref{thm:theta,thm:hermitian}, which we have only for $D=n^2$.

\subsection*{The other fields of class number one}

The proofs of \cref{thm:main}(i) and (ii) use the field $\Q(i)$ only through a few local facts, and they extend to every elliptic curve over $\Q$ of rank two with complex multiplication by the maximal order of an imaginary quadratic field of class number one. Let $K=\Q(\sqrt{-d})$ be such a field, $d\in\{1,2,3,7,11,19,43,67,163\}$, with ring of integers $\OK$, and let $E$ be an elliptic curve over $\Q$ with complex multiplication by $\OK$, of conductor $N_E$, with Hecke character $\psi_E$ and real period $\Omega_E$ (\cref{sec:otherCMsetting}). For a prime $p\ge5$ with $p\nmid N_E$ we call $q$ admissible if $q$ splits in $K$, $q\nmid N_E$, $p\mid q-1$ and $p\nmid\#E(\F_q)$; we define $L_q$, $A_q$ and $M_k(A_q)$ as in \cref{sec:ringclass}, with $\psi_E$ and $\Omega_E$; and, when $\operatorname{rank}E(\Q)=2$ and $P_1,P_2$ is a basis of $E(\Q)$ modulo torsion, $j_q\in\F_p$ is the tame pairing at $q$ of the points $[\sqrt{-d}]P_1$ and $P_2$ (\cref{sec:otherCML}). For $K=\Q(i)$ and $E=E^D$ the statement below is \cref{thm:quarticA}(i).

\begin{theorem}\label{thm:otherCM}
Let $K\ne\Q(i)$ be an imaginary quadratic field of class number one, let $E$ be an elliptic curve over $\Q$ with complex multiplication by $\OK$ and $\operatorname{rank}E(\Q)=2$, and let $p\ge5$ be a prime with $p\nmid N_E$, which is then split or inert in $K$, and with $p\nmid\#E(\F_p)$ if $p$ splits in $K$. There is $C_{E,p}\in\F_p$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $M_2(A_q)=-C_{E,p}\,\#E(\F_q)\,j_q^2$ for every admissible prime $q$ and every prime $\fP$ of $L_q$ above $p$.
\item $C_{E,p}=0$ if and only if $\Sha(E/\Q)[p]\ne0$.
\end{enumerate}
\end{theorem}

As for $E_n$, $C_{E,p}$ does not depend on the basis $P_1,P_2$ nor on the generator $\sigma_q$. The point paired with $P_2$ is $[\sqrt{-d}]P_1$, and not the image of $P_1$ under a generator of $\OK$ over $\Z$, because the proof uses that $[\sqrt{-d}]$ anticommutes with complex conjugation. The hypothesis $p\nmid\#E(\F_p)$ at split $p$ is the one the proof at split primes needs, as for $p=5$ and $D\equiv2\bmod5$ above; it excludes the anomalous split primes, those with $a_p(E)=1$, which satisfy $4p-1=db^2$ with $b$ odd and so occur only for $d\equiv3\bmod8$ (\cref{lem:localK}(d)). The field enters the proof only through the number $w$ of its roots of unity, the element $\sqrt{-d}$ and the integer $d$, so one section treats all eight fields (\cref{sec:otherCM}); \cref{tab:otherCM} gives a curve of rank two for each of them, with its excluded primes below $2000$. We do not extend \cref{thm:main}(iii) or \cref{thm:inert}: the proof of the first rests on the Hermitian-square formulas of \cref{thm:theta,thm:hermitian}, which we have only for $D=n^2$, and the proof of the second is written for the curves $y^2=x^3-Dx$, through the expansion of $\sigma$ on them (\cref{lem:gauss}) and the vanishing of the constant $e_2^*$ of Bannai and Kobayashi when $i\Gamma=\Gamma$ (\cref{sec:critical}).

\subsection*{How the proof goes}

Fix $p$ and an admissible $q$. The proof of \cref{thm:main}(i), (ii) has three steps: $A_q$ generates the Fitting ideal of a dual Selmer group over the tame layer $L_q/K$; the Selmer group over $K$, of dimension at least two, puts $A_q$ into the square of the augmentation ideal, and a derived height decides whether it lies in the cube; and a second conductor shows that the quadratic coefficients at all conductors share one constant. These steps work for every curve $E^D$ (for $p=5$, when $D\not\equiv2\bmod5$). \Cref{thm:inert} uses the Euler system of the first step without an auxiliary conductor, and \cref{thm:main}(iii) and the computation behind \cref{thm:E34} rest on a formula of another kind.

\emph{Fitting ideals over the tame layer.} At split $p$ we apply Kataoka's theorem \cite{Kataoka}, which computes the Fitting ideal of the dual of an imprimitive Selmer group over a finite abelian extension of $K$ from the two-variable $p$-adic $L$-function of Katz; what we add is that its correction factor is trivial at admissible conductors, and the passage to the Selmer group of $E[\fp]$ (\cref{prop:splitfitt}). At inert $p$ we use the theorem of Kataoka and Sano that the classes of an Euler system are images of elements of the determinant module of Galois cohomology \cite[Thm.~3.20]{KataokaSano}, in the explicit form given by Kataoka \cite[Props.~3.3 and 3.4]{KataokaOsaka}, for Kato's Euler system of elliptic units \cite{Kato}; evaluated by a linear map at $p$, the class becomes a determinant (\cref{lem:deepcore}). It places $A_q$ in the Fitting ideal, and $A_q$ generates it because, by Burungale and Flach \cite{BF}, Kato's class generates the determinant module after specialization to a cyclotomic character at which the $L$-value does not vanish; such a character exists by Rohrlich's theorem \cite{Rohrlich84} (\cref{prop:inertfitt}). For every prime $p>3$ and every finite abelian extension of $K$, Bullach and Burns construct a basis of the determinant module that is sent to the twisted elliptic units \cite[proof of Thm.~10.15 and Rem.~10.16(i)]{BullachBurns}; the case we use is proved here from the results of Kataoka and Sano and of Burungale and Flach (\cref{lem:basic}).

\emph{The order of vanishing and the derived height.} The Selmer group of $E$ over $K$ has dimension at least two, over $\OK/p$, or over $\F_p$ for its $\fp$-part when $p$ splits, so the Fitting ideal lies in the square of the augmentation ideal and $M_0(A_q)=M_1(A_q)=0$ (\cref{prop:order}). When $\Sha(E/\Q)[p]=0$, the structure of the Selmer group over $L_q$ as a module over $G_q$ shows that $M_2(A_q)\ne0$ exactly when the first derived height of Bertolini and Darmon \cite{BDDuke} for $L_q/K$ is non-degenerate. The new points are the formula $j_q$ for this height at the two primes above $q$ (\cref{thm:tan}), starting from its expression as a sum of local Tate pairings, which Bertolini and Darmon prove for the layers of a $\Z_p$-extension \cite{BDAJM} and we prove for $L_q/K$, and the fact that $j_q\ne0$ for a proportion $1-1/p$ of the admissible primes (\cref{thm:cheb}), which we prove by Chebotarev's density theorem in a Kummer extension generated by values of the $p$-division polynomial.

\emph{One constant for all conductors.} This step is new. Take admissible $q\ne\ell$ and the element $A_{q\ell}$ over $G_q\times G_\ell$. If $\Sha(E/\Q)[p]=0$, the derived height of $[i]P_1$ and $P_2$ vanishes on the cyclic quotient of $G_q\times G_\ell$ cut out by the character $\chi$ with $\chi(\sigma_q)=j_\ell$ and $\chi(\sigma_\ell)=-j_q$, so that over this quotient the Selmer group is a sum of two cyclic modules, each of length at least two. A lemma on the Fitting ideals of such modules (\cref{lem:twovar}) then makes the quadratic part of $A_{q\ell}$ a multiple of $(j_qt_q+j_\ell t_\ell)^2$ (\cref{prop:twocond}). Projecting to $G_q$ and to $G_\ell$, which multiplies by the Euler factors of the other conductor, gives $M_2(A_q)/(\#E(\F_q)\,j_q^2)=M_2(A_\ell)/(\#E(\F_\ell)\,j_\ell^2)$ whenever $j_qj_\ell\ne0$.

\emph{The bound at inert primes.} For \cref{thm:inert} there is no auxiliary conductor. Over the finite layers of the $\Z_p^2$-extension of $K$, the theorem of Kataoka and Sano writes the image of Kato's class under a local functional at $p$ as the determinant of a matrix whose cokernel has the length of $\Sel_{p^a}(E/K)$, provided the local functional vanishes exactly on the Kummer classes (\cref{lem:deepcore}). The new step is a local functional that does this and also interpolates critical values. We build it from the coefficients of the Kronecker theta function of Bannai and Kobayashi \cite{BK}, through the description of local Iwasawa cohomology by Coleman power series of Burungale, Kobayashi and Ota \cite{BKO}; at weight $j$ its value on Kato's class is $V_j$ times a unit (\cref{prop:edgerow}). The determinant then bounds the length of $\Sel_{p^a}(E/K)$ by $v_p(V_{p^{a-1}})$.

\emph{The square class.} Here $D=n^2$. We write $A_q$, up to an explicit factor, as a Hermitian square $\Theta_q\overline{\Theta_q}^{\,\iota}$ of an element $\Theta_q$ whose coefficients are values of unary theta series at one CM point (\cref{thm:theta,thm:hermitian}). Without the prime $q$ this is, when no prime factor of $n$ is $3\bmod4$, the formula of Guo, Ye and Yin for $L(E_n,1)$ \cite{GYY}, whose method goes back to Rodriguez Villegas \cite{RV93} and to Rodriguez Villegas and Zagier \cite{RVZ}; for the other $n$ with $n\not\equiv6\bmod8$ it is \cref{cor:hermitianL}. For the twists by the characters of the ring class group of conductor $q$, Yang's theta-lifting formula \cite[Thm.~2.15]{Yang97} (see also \cite[Prop.~2.4]{Finis06}) writes the central value as the absolute square of a theta integral; \cref{thm:theta,thm:hermitian} make it a single unary theta value at one CM point, with its constant. Modulo a prime above $p$, $-d_nM_2(A_q)/\#E_n(\F_q)$ becomes a norm $\mathfrak V\overline{\mathfrak V}$, and complex conjugation fixes the residue of $\mathfrak V$ up to sign, which makes it a square in $\F_p$ (\cref{prop:squareS1}). At the primes $r\equiv3\bmod4$ dividing $n$ the theta series carry vectors of the Weil representation \cite{Weil64} of $\SL_2(\F_r)$ fixed by a torus, whose norms we compute in \cref{sec:weil}. For $n=34$ the Hermitian square, written through theta functions on $(\C/\OK)^2$ at torsion points, turns $M_2(A_q)$ into the quaternion sum $S_q$ (\cref{thm:quaternion}).

\subsection*{Relation to other work}

The order of vanishing of theta elements was proved for Heegner-point elements at inert conductors by Darmon \cite[Thm.~2.4]{DarmonRefined}, deduced from the Birch and Swinnerton-Dyer conjecture for Mazur--Tate elements of cyclic layers of degree $p$ by Bertolini and Darmon \cite[Thm.~4.8]{BDDuke}, and proved for the Mazur--Tate elements at tame conductors of curves without complex multiplication by Ota \cite[Thm.~1.2]{Ota} and by Bullach and Honnor \cite[Cor.~1.9]{BullachHonnor}. For such curves Kurihara \cite[Thm.~2.4.1]{Kurihara} places the coefficients of Mazur--Tate elements at tame conductors in the higher Fitting ideals of the Selmer group, and reads the $3$-Selmer group of a curve of rank two off one quadratic coefficient \cite[\S5.3, Ex.~(4)]{Kurihara}; Ota \cite[Thm.~1.5]{Ota} shows that a leading coefficient that is non-zero modulo $p$ gives $\Sha(E/\Q)[p]=0$, as \cite[Thm.~2.5]{DarmonRefined} does for Heegner-point elements. Their hypotheses on the image of Galois exclude curves with complex multiplication, such as $E_n$. Tan \cite[Thms.~3.14 and 3.16]{Tan} shows, assuming the conjecture of Birch and Swinnerton-Dyer for $E$ over $K$ and over every intermediate field of the extension, that for each cyclic layer of prime degree $\ell$ not dividing $6\,\#\Sha(E/K)$, the Tamagawa numbers or the number of roots of unity, the leading term of the theta element is modulo $\ell$ a non-zero multiple of Mazur and Tate's corrected discriminant, the multiple depending on the layer. A single constant shared by all tame conductors has a precedent for the multiplicative group in the rigidity of Kolyvagin systems of Mazur and Rubin \cite[Thm.~3.9]{MazurRubin}.

Recent preprints are close to our results. Calonge Fabregat \cite[Thm.~3.5, Cor.~3.6 and Thm.~3.7]{CalongeFabregat} proves, for the curves $y^2=x^3-Dx$ of rank two at good primes $p\equiv1\bmod4$ and assuming $\Sha(E/\Q(i))[p^\infty]$ finite and the cyclotomic $p$-adic regulator non-zero ($p$ non-anomalous for the congruences), that a second moment of the two-variable Katz measure in the anticyclotomic direction is an explicit multiple of the $p$-adic Birch and Swinnerton-Dyer quotient $q_p$ times the square of the anticyclotomic $p$-adic height of $[i]P_1$ and $P_2$. Under hypotheses that include an auxiliary imaginary quadratic field and a non-zero quadratic coefficient of the cyclotomic $p$-adic $L$-function, he also shows that $q_p$ lies in $\prod_vc_v(E)\,(\Q_p^\times)^2$ \cite[Thm.~C and Cor.~6.5]{CalongeFabregat}; if $C_{n,p}$ is the reduction modulo $p$ of $c_\infty(E_n)\,q_p/4$, as \cref{que:constant} and his Conjecture~3.8 together predict, \cref{thm:main}(iii) is the reduction modulo $p$ of this square class for $E_n$. Wappler \cite[Thm.~3.1]{Wappler} identifies, for curves of rank two with complex multiplication by a maximal order of class number one and at good split primes $p\ge5$, the quadratic term of the two-variable Katz measure with one constant times a quadratic form in cyclotomic and anticyclotomic $p$-adic heights, and deduces that two independent rational points and a non-zero quadratic coefficient of the cyclotomic $p$-adic $L$-function give rank two and a finite $p$-primary part of $\Sha$ \cite[Cor.~3.3]{Wappler}. Both are counterparts of \cref{thm:main}(i), (ii) with $p$-adic heights in place of the tame pairing. Castella and Sano \cite[Thms.~2.6 and 8.10]{CastellaSano} prove the $p$-part of Darmon's leading-coefficient formula for Heegner points and, at the same primes, the derived conjecture of Bertolini and Darmon for the theta elements built from Heegner points for layers of degree $p$ with $\Sha(E/K)[p]=0$ and a one-dimensional space of universal norms (their Hypothesis~8.6 and Theorem~8.10(f)), up to a unit of $\F_p$; their curves have surjective $p$-adic Galois representation over $K$, which excludes complex multiplication by $K$. For curves without complex multiplication and with $p^\infty$-Selmer corank at least two, C.-H. Kim \cite[Thm.~1.1]{KimCH} characterizes the finiteness of $\Sha(E/\Q)[p^\infty]$ by the positions of derived Heegner points over ring class fields. Chang and Xiao \cite[Thms.~A and B]{ChangXiao} prove $\Sha(E/\Q)[p^\infty]=0$ for the rank-two curve $y^2=x^3+39x$ at every prime $p<30{,}000$: at the good inert primes from the plus main conjecture of Pollack and Rubin and an exact computation showing that the coefficient of $T^2$ of the plus $p$-adic $L$-function is a $p$-adic unit, at the good split primes through the results of Coates, Liang and Sujatha and of Banwait. Unlike in \cite{CalongeFabregat} and \cite{Wappler}, our conductors are tame, as they are in \cite{CastellaSano}; the constant is the same at every conductor, and the primes $p$ may be split or inert; on the other hand we do not identify the constant.

For other curves of rank two the known ranges are as follows: the curves $y^2=x^3-Dx$ with $D=17$ and $D=-14$ at the primes $p\equiv1\bmod4$ below $13{,}500$, except $p=17$ for $D=17$, by Coates, Liang and Sujatha \cite[Thm.~1.2]{CLS1}, and with $D=-14$, $17$, $-33$, $-34$, $-39$ at the primes $p\equiv1\bmod4$ of good reduction below $30{,}000$ \cite[Thm.~1.3]{CLS2}, completed by Banwait \cite[Props.~7.2 and 7.4, Lemma~7.3]{Banwait}; and the curve $389a$ without complex multiplication at its good ordinary primes below $48{,}859$ with one exception, by Stein and Wuthrich \cite[Thm.~12.3]{SteinWuthrich}.

\subsection*{Plan}

\Cref{sec:setting,sec:criterion,sec:heights,sec:onenumber} prove \cref{thm:main}(i), (ii) for the curves $E^D$, \cref{sec:inerttest} proves \cref{thm:inert}, and \cref{sec:squareS1} and \cref{sec:weil,sec:hermitian,sec:constant} prove \cref{thm:main}(iii). \Cref{sec:E34}, with \cref{app:quaternion}, proves \cref{thm:E34}, \cref{cor:sha} and \cref{thm:quarticA}, and \cref{sec:otherCM} proves \cref{thm:otherCM}.

\subsection*{Computations}

We used PARI/GP, SageMath and programs written in C, C++ and Python. The computations that the proofs use are exact, apart from the class number of the field of degree $32$ in \cref{lem:classnumber}, which is certified by ball arithmetic with a proven error bound; the values of the constant in \cref{rem:constvalue} and of $v_p(V_1)$ after \cref{thm:inert}, which no proof uses, were computed numerically, and the ranks in \cref{tab:otherCM} by a $2$-descent with certified class groups. The programs and data are deposited at Zenodo~\cite{Record}.

\section{The curves, the auxiliary primes and the theta elements}\label{sec:setting}

This section fixes the curves $E^D$ with their Hecke characters and periods, the admissible primes with their ring class extensions, and the theta elements $A_T$ for one or two conductors, with the integrality and projection properties (\cref{lem:AT}) that the later sections use.

\subsection{The curves}\label{sec:curves}
Throughout, $D$ is a non-zero integer divisible by the fourth power of no prime, $E=E^D$ is the curve \eqref{eq:ED}, $m$ is the product of the odd primes dividing $D$, $K=\Q(i)$ and $\OK=\Z[i]$. For $D=n^2$ with $n>2$ squarefree, $E$ is the curve $E_n$ of \eqref{eq:En} and $m$ is the odd part of $n$. The ring $\OK$ acts on $E$ through $[i](x,y)=(-x,iy)$, so that $[\alpha]^*\omega=\alpha\omega$ for $\omega=dx/2y$. Let $\delta\in\bar\Q$ with $\delta^4=D$. Then $\theta(x,y)=(x/\delta^2,y/\delta^3)$ is an isomorphism from $E$ to $E_1\colon y^2=x^3-x$ defined over $K(\delta)$; it commutes with the action of $\OK$, and $\theta^*\omega_1=\delta\,\omega$ for $\omega_1=dx/2y$ on $E_1$. The twist of $E$ by $K/\Q$ is $y^2=x^3-D(-1)^2x$, which is $E$ itself; the twisting isomorphisms, defined over $K$, are $[\pm i]$.

A Gaussian integer $\alpha$ prime to $2$ is \emph{primary} if $\alpha\equiv1\bmod(2+2i)$; every ideal of $\OK$ prime to $2$ has exactly one primary generator. For a squarefree integer $n$ put
\begin{equation}\label{eq:psi}
\psi_n((\alpha))=\leg{n}{N\alpha}\,\alpha\qquad(\alpha\text{ primary, prime to }2n).
\end{equation}
The character $\psi_1$ is the Hecke character of $E_1$: Frobenius at a prime $\mathfrak b$ of $K$ prime to $2$ acts on the torsion of $E_1$ prime to $\mathfrak b$ as $[\psi_1(\mathfrak b)]$. Let $\varpi=\Gamma(1/4)^2/(2\sqrt{2\pi})$; the period lattice of $\omega_1$ is $\varpi\OK$, and $\varpi$ is its positive real period.

For a prime $\pi$ of $\OK$ not dividing $2D$ let $\leg{D}{\pi}_4$ be the fourth root of unity congruent to $D^{(N\pi-1)/4}$ modulo $\pi$, and extend this symbol multiplicatively to the elements of $\OK$ prime to $2D$; it depends only on the ideal they generate. Put
\begin{equation}\label{eq:psiD}
\psi_D((\alpha))=\overline{\leg{D}{\alpha}_4}\,\alpha\qquad(\alpha\text{ primary, prime to }2D).
\end{equation}
Put $\Omega_D=\varpi/D^{1/4}$ and $\varepsilon_D=1$ if $D>0$, and $\Omega_D=\sqrt2\,\varpi/|D|^{1/4}$ and $\varepsilon_D=(1+i)/2$ if $D<0$, the fourth roots being positive.

\begin{lemma}\label{lem:localD}
Let $p\ge5$ be a prime with $p\nmid D$.
\begin{enumerate}
\item[\textup{($\psi$)}] The function $\psi_D$ is the Hecke character of $E$: $L(E/\Q,s)=L(\psi_D,s)$, and Frobenius at a prime $\mathfrak b$ of $K$ prime to $2D$ acts on the torsion of $E$ prime to $\mathfrak b$ as $[\psi_D(\mathfrak b)]$. Moreover $\psi_D(\bar{\mathfrak a})=\overline{\psi_D(\mathfrak a)}$ for ideals $\mathfrak a$ prime to $2D$. The conductor of $\psi_D$ is $\mathfrak f_D=m(1+i)^a$ with $a\in\{3,4,6\}$. Hence $\psi_D((\alpha))=\psi^\circ_D(\alpha)\,\alpha$ for $\alpha\in\OK$ prime to $2D$, where $\psi^\circ_D$ is a character of $(\OK/8m)^\times$ with values in $\{\pm1,\pm i\}$ and $\psi^\circ_D(u)=u^{-1}$ for the units $u$ of $\OK$; $\psi_D$ is ramified at every place of $K$ above $2D$; and $\OK^\times\to(\OK/\mathfrak f_D)^\times$ is injective.
\item $E(F)[p]=0$ for every finite extension $F$ of $K$ of $p$-power degree.
\item At every place $v$ of $K$ above $2D$, $E$ has additive, potentially good reduction with component group of order at most $4$, and an element of inertia acts on $T_pE$ by a scalar $\zeta_v\ne1$ with $\zeta_v^4=1$. At a place $v$ above an odd prime $r\mid D$ the model \eqref{eq:ED} is minimal, the reduction has type $\mathrm{III}$, $\mathrm I_0^*$ or $\mathrm{III}^*$ according as $v_r(D)=1$, $2$ or $3$, and the component group is killed by $2$. Consequently, for $V=E[p]$, or either of its two lines over $\OK/p$ when $p$ splits in $K$, and for every finite extension $F_w$ of $K_v$ that is unramified or of $p$-power degree,
\[
H^0(F_w,V)=H^0(F_w,V^\vee(1))=H^1(F_w,V)=H^2(F_w,V)=0 .
\]
\item The action on $E[p]$ identifies $\Gal(K(E[p])/K)$ with $(\OK/p)^\times$.
\item If $p$ splits in $K$, then $E$ has good ordinary reduction at both primes above $p$, and $p\nmid\#E(\F_p)$ unless $p=5$ and $D\equiv2\bmod5$. If $p$ is inert in $K$, so that $p\equiv3\bmod4$ and $p\ge7$, then $E$ has good supersingular reduction at $p$, $\psi_D((p))=-p$, $\#E(\F_{p^2})=(p+1)^2$ and $E(K_p)[p]=0$; moreover, for every non-zero integer $D'$ prime to $p$ there is $\delta'\in\Z_p[i]^\times$ with $\delta'^4=D/D'$, and $(x,y)\mapsto(x/\delta'^2,y/\delta'^3)$ is an isomorphism of Weierstrass models from $E^D$ to $E^{D'}$ over $\Z_p[i]$ that commutes with the action of $\OK$.
\item There are infinitely many primes $\beta\equiv3\bmod4$ with $\beta\nmid 6Dp$ and $\beta\not\equiv-1\bmod p$. For each of them $\psi_D((\beta))=-\beta$, so Frobenius at $(\beta)$ acts on $T_pE$ as $-\beta\not\equiv1\bmod p$, and $N\beta-\psi_D((\beta))=\beta(\beta+1)$ is prime to $p$.
\item[\textup{($\Omega$)}] The period lattice of $\omega$ is $\Gamma_D=\Omega_D\varepsilon_D\OK$; its intersection with $\R$ is $\Omega_D\Z$, and $\varepsilon_D$ is a unit at every odd prime.
\end{enumerate}
\end{lemma}

\begin{proof}
($\psi$) For $\tau\in\Gal(\bar\Q/K)$ put $\kappa(\tau)=\tau(\delta)/\delta$, a fourth root of unity. For a point $P=(x,y)$ of $E$, $\theta(\tau P)=\big(\kappa(\tau)^2\,\tau(x/\delta^2),\,\kappa(\tau)^3\,\tau(y/\delta^3)\big)$, and on $E_1$ the map $(x,y)\mapsto(\kappa^2x,\kappa^3y)$ is $[\kappa^{-1}]$, since $[i^k](x,y)=((-1)^kx,i^ky)$. So $\theta(\tau P)=[\kappa(\tau)^{-1}]\,\tau(\theta P)$: $\tau$ acts on the torsion of $E$ as $[\kappa(\tau)^{-1}]$ times the transport by $\theta$ of its action on the torsion of $E_1$. For $\tau$ a Frobenius element at a prime $\pi\nmid2D$ of $K$, $\kappa(\tau)\equiv\delta^{N\pi-1}=D^{(N\pi-1)/4}$ modulo a prime above $\pi$, so $\kappa(\tau)=\leg{D}{\pi}_4$; and Frobenius at $\pi$ acts on the torsion of $E_1$ prime to $\pi$ as $[\pi]$ for $\pi$ primary (\eqref{eq:psi} with $n=1$). This gives the action of Frobenius, and with it $L(E/\Q,s)=L(\psi_D,s)$. Complex conjugation carries the congruence $D^{(N\pi-1)/4}\equiv\leg{D}{\pi}_4$ modulo $\pi$ to one modulo $\bar\pi$, so $\leg{D}{\bar\pi}_4=\overline{\leg{D}{\pi}_4}$, as $D$ is rational; the conjugate of a primary element is primary, so $\psi_D(\bar{\mathfrak a})=\overline{\psi_D(\mathfrak a)}$.

\emph{The conductor.} Let $v$ be a place of $K$ above an odd prime $r\mid D$, and $e=v_r(D)\in\{1,2,3\}$, which is also $v(D)$ since $K/\Q$ is unramified at $r$. The curve $E_1$ has good reduction at $v$, so by the first paragraph inertia at $v$ acts on $T_pE$ through $\kappa^{-1}$. As $K_v$ contains the fourth roots of unity, $K_v(\delta)/K_v$ is a Kummer extension, tamely ramified with ramification index $4/\gcd(4,e)$; so $\kappa$ has order $4$ on inertia if $e$ is odd and order $2$ if $e=2$, and the exponent of the conductor of $\psi_D$ at $v$ is $1$. At $(1+i)$: since $L(E/\Q,s)=L(\psi_D,s)$, the conductor of $E$ over $\Q$ is $4\,N\mathfrak f_D$, $4$ being the absolute value of the discriminant of $K$, so $a$ is the exponent of $2$ in the conductor of $E$ minus $2$. For $u\in\Q_2^\times$ the map $(x,y)\mapsto(u^2x,u^3y)$ is an isomorphism from $E^D$ to $E^{Du^4}$ over $\Q_2$, so this exponent depends only on the class of $D$ in $\Q_2^\times/(\Q_2^\times)^4$. This group has $32$ elements, represented by the integers $u\,2^k$ with $u\in\{\pm1,\pm3,\pm5,\pm7\}$ and $0\le k\le3$, because $(\Z_2^\times)^4=1+16\Z_2$; Tate's algorithm \cite{Tate}, applied to the curve $E^{u2^k}$ for each of these representatives, gives the exponent of $2$ in the conductor of $E^D$, for $D=2^ku$ with $u$ odd, as
\[
\begin{array}{ll}
5&\text{if $k=0$ and $u\equiv1\bmod4$, or $k=2$ and $u\equiv3\bmod4$,}\\
6&\text{if $k=0$ and $u\equiv3\bmod4$, or $k=2$ and $u\equiv1\bmod4$,}\\
8&\text{if $k=1$ or $k=3$.}
\end{array}
\]
So $a\in\{3,4,6\}$.

Since $(1+i)^6=-8i$, $\mathfrak f_D$ divides $8m$. For $\alpha\in\OK$ prime to $2D$ put $\psi^\circ_D(\alpha)=\psi_D((\alpha))/\alpha$; by \eqref{eq:psiD} it is the product of $\overline{\leg{D}{\alpha}_4}$ and the unit $u$ with $u\alpha$ primary, so it lies in $\{\pm1,\pm i\}$, it is multiplicative, and $\psi^\circ_D(u)=\psi_D((1))/u=u^{-1}$ for units $u$. By the definition of the conductor it factors through $(\OK/\mathfrak f_D)^\times$, hence through $(\OK/8m)^\times$. The character $\psi_D$ is ramified at the places above odd primes dividing $D$, as shown, and at $(1+i)$, as $a>0$. The four units of $\OK$ are distinct modulo $(1+i)^3$, and $a\ge3$, so $\OK^\times\to(\OK/\mathfrak f_D)^\times$ is injective.

(a) By (c), $G_K$ acts on $E[p]$ through a group of order prime to $p$ that fixes no non-zero vector: when $p$ splits, each line over $\OK/p$ carries a surjection onto $\F_p^\times$, and when $p$ is inert, $\F_{p^2}^\times$ acts freely on non-zero vectors. The image of $G_F$ in this group has $p$-power index, so it is the whole group.

(b) The $j$-invariant of $E$ is $1728$, so the reduction of $E$ is potentially good everywhere. Let $v$ be a place above $2D$. By ($\psi$), $\psi_D$ is ramified at $v$, so $T_pE$ is ramified at $v$ and the reduction is bad there, by the criterion of N\'eron, Ogg and Shafarevich \cite[Thm.~VII.7.1]{SilvermanAEC}; bad and potentially good reduction is additive, and the component group of an additive fiber has order at most $4$ \cite{Tate}. An element of inertia at $v$ acts on $T_pE$ through the local component at $v$ of the finite character $\psi^\circ_D$, which takes values in the fourth roots of unity and is non-trivial on inertia because $\psi_D$ is ramified at $v$; this gives $\zeta_v$. Now let $v$ lie above an odd prime $r\mid D$ and $e=v_r(D)$. The discriminant of \eqref{eq:ED} is $64D^3$, of valuation $3e<12$ at $v$, so the model is minimal. In Tate's algorithm \cite{Tate} at $r$ for $y^2=x^3-Dx$ we have $a_1=a_2=a_3=a_6=0$ and $b_8=-D^2$: for $e=1$ it stops at type $\mathrm{III}$, as $r^3\nmid b_8$; for $e\ge2$ the cubic it considers is $T^3-(D/r^2)T$, which has three distinct roots when $e=2$, giving type $\mathrm I_0^*$, and the triple root $0$ when $e=3$, where the quadratic $Y^2$ has a double root and $r^4\nmid a_4$, giving type $\mathrm{III}^*$. The geometric component groups of these types are $\Z/2$, $(\Z/2)^2$ and $\Z/2$, so the component groups over $\Q_r$ and over $K_v$ have order at most $4$ and are killed by $2$. For the vanishing, an inertia element acting on $V$ by the scalar $\zeta_v$, of order prime to $p$ and $\not\equiv1\bmod p$ as $p\ge5$, kills $H^0(K_v,V)$; $V^\vee(1)$ is $V$ with the conjugate action of $\OK$ by the Weil pairing, so its $H^0$ vanishes too; $H^2$ is dual to it, and $H^1=0$ by the local Euler characteristic formula at $v\nmid p$. If $F_w/K_v$ is unramified, inertia is unchanged. If $F_w/K_v$ has $p$-power degree, the image of $G_{F_w}$ in the image of $G_{K_v}$ on $E[p]$, a group of order prime to $p$, has $p$-power index, hence is all of it, so $G_{F_w}$ contains an element acting by $\zeta_v$.

(c) Given a unit $u$ of $\OK/p$, choose $\alpha\in\OK$ with $\alpha\equiv1\bmod8m$ and $\alpha\equiv u\bmod p$. Then $\alpha$ is prime to $2Dp$ and $\psi_D((\alpha))=\psi^\circ_D(\alpha)\,\alpha=\alpha$, so the product of the Frobenius elements of the prime factors of $(\alpha)$ acts on $E[p]$ as $\alpha\equiv u$.

(d) Let $p$ split. The reduction is good at $p$ because $p\nmid64D^3$, and ordinary at both primes above $p$ because $E$ has complex multiplication by $K$. The point $(0,0)$ of $E(\Q)$ has order $2$, so $\#E(\F_p)$ and $a_p=p+1-\#E(\F_p)$ are even. If $p\mid\#E(\F_p)$ then $a_p\equiv1\bmod p$; for $p\ge7$, $|a_p|\le2\sqrt p<p-1$ forces $a_p=1$, which is odd, and for $p=5$ the only even candidate is $a_5=-4$, that is $\#E(\F_5)=10$, which happens only for $D\equiv2\bmod5$, as $\#E^D(\F_5)=8$, $10$, $2$, $4$ for $D\equiv1$, $2$, $3$, $4\bmod5$. Let $p$ be inert. The primary generator of $(p)$ is $-p$, and $\leg{D}{p}_4\equiv D^{(p^2-1)/4}=(D^{p-1})^{(p+1)/4}\equiv1\bmod p$, so $\psi_D((p))=-p$; this is the Frobenius of $\F_{p^2}$, so $\#E(\F_{p^2})=(1+p)^2$, prime to $p$. The formal group of $E$ over the unramified ring $\Z_p[i]$ has no $p$-torsion, since the absolute ramification index $1$ is less than $p-1$; hence $E(K_p)[p]=0$. For the second, $\Z_p[i]^\times$ is the product of the roots of unity of order dividing $p^2-1$ and the group $1+p\Z_p[i]$, in which every element has a unique fourth root; a root of unity of order dividing $p-1$ is a fourth power of a root of unity of order dividing $p^2-1$, because $p-1$ divides $(p^2-1)/4$, as $4\mid p+1$. So every element of $\Z_p^\times$, in particular $D/D'$, is a fourth power in $\Z_p[i]^\times$, and $(x,y)\mapsto(x/\delta'^2,y/\delta'^3)$ carries $y^2=x^3-Dx$ to $y^2=x^3-D'x$.

(e) Let $\beta\equiv3\bmod4$ be a prime with $\beta\nmid6Dp$. Then $-\beta$ is the primary generator of $(\beta)$ and $\leg{D}{\beta}_4\equiv(D^{\beta-1})^{(\beta+1)/4}\equiv1\bmod\beta$, so $\psi_D((\beta))=-\beta$, and $N\beta-\psi_D((\beta))=\beta^2+\beta$. If moreover $\beta\not\equiv-1\bmod p$, then $-\beta\not\equiv1\bmod p$ and $\beta(\beta+1)$ is prime to $p$. Dirichlet's theorem gives infinitely many such $\beta$, for instance those with $\beta\equiv1\bmod p$.

($\Omega$) The period lattice of $\omega_1$ is $\varpi\OK$. As $\theta^*\omega_1=\delta\omega$, the period lattice of $\omega$ is $\delta^{-1}\varpi\OK$ for every $\delta$ with $\delta^4=D$. For $D>0$ take $\delta=D^{1/4}>0$. For $D<0$ take $\delta=|D|^{1/4}e^{\pi i/4}$; then $\delta^{-1}\varpi\OK=\varpi|D|^{-1/4}\,\frac{1-i}{\sqrt2}\,\OK=\Omega_D\,\frac{1+i}2\,\OK$, as $(1-i)\OK=(1+i)\OK$. Finally $\frac{1+i}2(a+bi)=\frac{(a-b)+(a+b)i}2$ is real only if $b=-a$, and then it equals $a$; so $\frac{1+i}2\OK\cap\R=\Z$.
\end{proof}

Complex conjugation $c$ satisfies $c\circ[i]=[-i]\circ c$; so for $R\in E(K)$ the point $S=R-cR$ has $cS=-S$, the point $[i]S$ is rational, and $2R=(R+cR)+S$ lies in $E(\Q)+[i]E(\Q)$. Hence, when $\operatorname{rank}E(\Q)=2$ and $P_1,P_2$ is a basis of $E(\Q)$ modulo torsion, which we fix, $E(K)$ has rank four and, for every prime $p\ge5$ not dividing $D$, $E(K)\otimes\Z_p$ is free of rank two over $\OK\otimes\Z_p$ with basis $P_1,P_2$, since $E(K)[p]=0$ by \cref{lem:localD}(a).

For $D=n^2$ with $n$ squarefree, the symbol $\leg{n^2}{\pi}_4$ is $\leg{n}{N\pi}$, so $\psi_{n^2}$ is the character $\psi_n$ of \eqref{eq:psi}; $\Omega_{n^2}=\Omega_n=\varpi/\sqrt n$ and $\varepsilon_{n^2}=1$; $E_n(\Q)_{\mathrm{tors}}=E_n[2]\cong(\Z/2)^2$ \cite[Ch.~I, \S9, Prop.~17]{Koblitz}; and, as $2E_n(K)\subset E_n(\Q)+[i]E_n(\Q)$ and $E_n(\Q)$ has no point of odd order, $E_n(K)$ has none either, and $E_n(K)\otimes\Z_p$ is free of rank two over $\OK\otimes\Z_p$ with basis $P_1,P_2$ for every odd prime $p$, including those dividing $n$.

\subsection{Auxiliary primes and ring class fields}\label{sec:ringclass}
Fix a prime $p\ge5$ with $p\nmid 2D$. A prime $q$ is \emph{admissible} if it satisfies \eqref{eq:admissible} with $q\nmid2D$ and $\#E(\F_q)$ in place of $q\nmid2n$ and $\#E_n(\F_q)$; let $q$ be admissible. Choose $b\in\Z$ with $b^2\equiv-1\bmod q$ and let $\lambda=(q,i-b)$, so that $q\OK=\lambda\bar\lambda$. For $\alpha\in\OK$ prime to $q$, the map
\begin{equation}\label{eq:classmap}
(\alpha)\longmapsto\frac{\alpha\bmod\bar\lambda}{\alpha\bmod\lambda}\in\F_q^\times/\{\pm1\}
\end{equation}
identifies the ring class group of $K$ of conductor $q$ with $\F_q^\times/\{\pm1\}$, the units of $\OK$ going to $\pm1$. Let $L_q$ be its subfield of degree $p$ over $K$, $G_q=\Gal(L_q/K)$, and $\sigma_q\in G_q$ the image under \eqref{eq:classmap} and the Artin map of the least primitive root $g$ modulo $q$; it generates $G_q$. For a character $\chi$ of $G_q$, $\Xi_\chi=\chi\circ\Art$ is the corresponding character of ideals of $K$ prime to $q$. Both primes above $q$ are totally ramified in $L_q$, with residue field $\F_q$, and $L_q/K$ is unramified outside $q$. If $p$ is inert in $K$, the prime $p\OK$ splits completely in $L_q$, since its generator $p$ is rational and so has trivial image under \eqref{eq:classmap}. Since $L_q$ lies in a ring class field, $L_q/\Q$ is Galois and complex conjugation acts on $G_q$ by inversion.

For a set $T$ of one or two admissible primes let $L_T$ be the compositum of the fields $L_q$, $q\in T$, and $G_T=\Gal(L_T/K)=\prod_{q\in T}G_q$; the fields $L_q$ are linearly disjoint over $K$, because each is totally ramified at its own conductor only and $K$ has class number one. Put $t_q=\sigma_q-1$, and $t=t_q$ when $T=\{q\}$. The \emph{theta element} $A_T\in\C[G_T]$ is defined by
\begin{equation}\label{eq:AT}
\chi(A_T)=\frac{L^{(T)}(\psi_D\Xi_\chi,1)}{\Omega_D}\qquad\text{for every character $\chi$ of $G_T$},
\end{equation}
where $L^{(T)}$ omits the Euler factors at the primes of $K$ above the primes in $T$; $A_{\{q\}}=A_q$ is the element of \eqref{eq:Aq-intro}, and we write $A_{q\ell}$ for $A_{\{q,\ell\}}$. Let $\iota$ be the involution $g\mapsto g^{-1}$ of $\C[G_T]$, and let $\bar X$ denote the element obtained from $X\in\C[G_T]$ by conjugating its coefficients.

For a prime $\fP$ of $L_T$ above $p$, with residue field $\kappa$, the reduction of the group ring of $G_T$ over the localization of $\OO_{L_T}$ at $\fP$ is $\kappa[G_T]=\kappa[t_q:q\in T]/(t_q^p:q\in T)$. Its augmentation ideal $I$ is generated by the $t_q$, $I/I^2$ has basis $(t_q)_{q\in T}$, and, as $p\ge5$, $I^2/I^3$ is the space of quadratic forms in the $t_q$. The involution $\iota$ acts on $I^k/I^{k+1}$ as $(-1)^k$, since it sends $t_q$ to $-t_q(1+t_q)^{-1}$. For a single conductor and $X$ integral at $\fP$ we write $M_k(X)\in\kappa$ for the coefficient of $t^k$ in the reduction of $X$ modulo $\fP$, and $\ord_t(X)$ for the least $k$ with $M_k(X)\ne0$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:AT}
Let $T$ be a set of one or two admissible primes, $N=8m\prod_{q\in T}q$, and for each $q\in T$ let $\varphi_q,\bar\varphi_q$ be the Frobenius elements of $\lambda_q,\bar\lambda_q$ in the extension cut out by the other factors of $G_T$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item The coefficients of $A_T$ lie in $L_T$, $8N^3A_T\in\OO_{L_T}[G_T]$, and $h(A_T)=[h]A_T$ for $h\in G_T$ acting on the coefficients.
\item For $T'\subset T$ the projection of $A_T$ to $\C[G_{T'}]$ is
\[
A_{T'}\prod_{q\in T\smallsetminus T'}\big(1-\psi_D(\lambda_q)q^{-1}[\varphi_q]\big)\big(1-\psi_D(\bar\lambda_q)q^{-1}[\bar\varphi_q]\big),
\]
and the augmentation of the factor for $q$ is $\#E(\F_q)/q$.
\item $\bar A_T=A_T^{\iota}$.
\item Let $\tilde A_T$ be the image of $A_T$ in $(\OO_{L_T}/p)[G_T]$. If $\tilde A_T\in I^2$, then the coefficients of its class in $I^2/I^3$, a quadratic form in the $t_q$, lie in $\F_p$. In particular, if $M_0(A_q)$ and $M_1(A_q)$ vanish at every prime above $p$, then $M_2(A_q)$ is an element of $\F_p$, the same at every prime of $L_q$ above $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By \cref{lem:localD}($\psi$), $\psi_D((a))=a\,\psi^\circ_D(a)$ for $a\in\OK$ prime to $2D$, where the finite character $\psi^\circ_D$ takes values in $\{\pm1,\pm i\}$ and factors through $(\OK/8m)^\times$, hence through $(\OK/N)^\times$. For $c\in(\OK/N)^\times$ let $g_c\in G_T$ be the Artin symbol of $(c')$ for any $c'\equiv c$ prime to $N$, let $z_c=\Omega_D\varepsilon_Dc/N$, and let $E_1^*(z)$ be the value at $s=1$ of the continuation of $\sum_{w\in\Gamma_D}\overline{(z+w)}\,|z+w|^{-2s}$. Since conjugating ideals gives $L(\bar\psi_D\Xi_\chi^{-1},1)=L(\psi_D\Xi_\chi,1)$ with the same Euler factors removed, replacing each ideal prime to $N$ by its four generators and grouping them by their residue $c$ gives, after rescaling the lattice by $\Omega_D\varepsilon_D/N$, as $z_c+\Omega_D\varepsilon_D\beta'=(\Omega_D\varepsilon_D/N)(c+N\beta')$ for $\beta'\in\OK$,
\begin{equation}\label{eq:Eisenstein}
A_T=\frac{\varepsilon_D}{4N}\sum_{c\in(\OK/N)^\times}\overline{\psi^\circ_D(c)}\,E_1^*(z_c)\,[g_c^{-1}];
\end{equation}
the primes dividing $2D$ contribute nothing because $\psi_D$ is ramified there (\cref{lem:localD}($\psi$)). The function $E_1^*$ is the Weierstrass zeta function $\zeta$ of $\Gamma_D$ plus a real-linear function of $z$ \cite[\S1.1, Def.~2.1 and Thm.~2.5]{BKT}. For an odd integer $l$ let $\Psi_l$ be the $l$-division polynomial of $E$; since $\sigma(lz)/\sigma(z)^{l^2}$ and $\Psi_l$ have the same divisor, $l\,E_1^*(lz)-l^2E_1^*(z)=(d/dz)\log\Psi_l$. Let $P_c$ be the $N$-torsion point corresponding to $z_c$. Taking $l=N+1$ or $N-1$, so that $lz_c\equiv\pm z_c$ modulo the lattice, gives $E_1^*(z_c)=-(d\log\Psi_l/\omega)(P_c)/(lN)$. This is a rational function over $K$ of $P_c$. Frobenius at an ideal $\mathfrak b$ prime to $N$ acts on $E[N]$ as $[\psi_D(\mathfrak b)]$, and $\psi^\circ_D(\psi_D(\mathfrak b))=1$, so it permutes the weights $\overline{\psi^\circ_D(c)}$ and translates the group index by $\Art(\mathfrak b)$; with Artin reciprocity on the compositum of $L_T$ and $K(E[N])$ this shows that the coefficients lie in $L_T$ and that $h(A_T)=[h]A_T$. Finally $N^2E_1^*(z_c)$ is integral: at each finite place pass to a model with good reduction and choose $l=N\pm1$ prime to the residue characteristic; at a non-zero reduction of $P_c$ the division function is a unit, and if $P_c$ reduces to zero, then in the formal parameter $u$ the division function is $u^{1-l^2}$ times a unit and $v(u)\le v(N)$, since $[N]u=Nu+O(u^2)=0$. Hence $4N^3A_T/\varepsilon_D$ is integral, and so is $8N^3A_T=2\varepsilon_D\cdot4N^3A_T/\varepsilon_D$, as $2\varepsilon_D$ is $2$ or $1+i$.

(ii) The Euler factor of $L(\psi_D\Xi_\chi,s)$ at $\lambda_q$ is $(1-\psi_D(\lambda_q)\chi(\varphi_q)q^{-s})^{-1}$ for $\chi$ trivial on $G_q$, and similarly at $\bar\lambda_q$; evaluating at $s=1$ gives the formula. The augmentation is $(1-\psi_D(\lambda_q)/q)(1-\psi_D(\bar\lambda_q)/q)=(q+1-a_q)/q$, as $\psi_D(\lambda_q)\psi_D(\bar\lambda_q)=q$.

(iii) For an ideal $\mathfrak a$ prime to $N$, $\psi_D(\bar{\mathfrak a})=\overline{\psi_D(\mathfrak a)}$ (\cref{lem:localD}($\psi$)), and, because complex conjugation acts on $G_T$ by inversion, $\Xi_\chi(\bar{\mathfrak a})=\Xi_\chi(\mathfrak a)^{-1}=\overline{\Xi_\chi(\mathfrak a)}$. So the Dirichlet series of $\psi_D\Xi_\chi$, with a conjugation-stable set of Euler factors removed, has real coefficients, and, as $\Omega_D$ is real, $\chi(A_T)\in\R$. As $\overline{\chi(A_T)}=\chi(\bar A_T^{\,\iota})$ for every $\chi$, $\bar A_T^{\,\iota}=A_T$.

(iv) For $h\in G_T$, $h(\tilde A_T)=[h]\tilde A_T\equiv\tilde A_T\bmod I^3$, since multiplication by $[h]=1+([h]-1)$ is the identity on $I^2/I^3$; so the coefficients of the class are fixed by $G_T$. The prime $p$ is unramified in $L_T$, so $\OO_{L_T}/p$ is the product of the residue fields at the primes above $p$, $G_T$ permutes the primes above each prime $\fp$ of $K$ transitively, and the decomposition group maps onto the Galois group of the residue field extension; hence the $G_T$-invariants are $\OK/p$. By (iii) and since $\iota$ is the identity on $I^2/I^3$, the coefficients are also fixed by complex conjugation acting on $\OK/p$, whose fixed ring is $\F_p$.
\end{proof}

\section{The Fitting-ideal criterion}\label{sec:criterion}

This section shows that the theta elements lie in, and for one conductor generate, the Fitting ideals of dual Selmer groups over the fields $L_T$, and deduces that $\ord_t(A_q)$ is the dimension of the Selmer group over $L_q$ when that is less than $p$, hence at least the number $s$ of \cref{lem:tau}, half the dimension of $\Sel_p(E/K)$ over $\F_p$, and, when $\Sha(E/\Q)[p]=0$, that $M_2(A_q)\ne0$ exactly when the first derived height of Bertolini and Darmon is non-degenerate. Throughout, $D$ is fixed, $p\ge5$ is a prime with $p\nmid2D$ and, if $p$ splits in $K$, $p\nmid\#E(\F_p)$, which excludes only $p=5$ when $D\equiv2\bmod5$ (\cref{lem:localD}(d)) and is used only through \cref{prop:splitfitt,lem:control}; $T$ is a set of one or two admissible primes, and $L=L_T$, $G=G_T$. Fitting ideals are zeroth Fitting ideals. The dual $Y^\vee$ of a module $Y$ over a group ring of $G$ is its Pontryagin dual $\operatorname{Hom}(Y,\Q_p/\Z_p)$, or $\operatorname{Hom}_\kappa(Y,\kappa)$ when $Y$ is a vector space over a field $\kappa$, with $g\in G$ acting by composition with $g^{-1}$. Replacing this action by composition with $g$ replaces every Fitting ideal below by its image under $\iota$, and when $p$ splits in $K$ we state membership in Fitting ideals up to this replacement: there an element said to lie in, or to generate, a Fitting ideal does so for one of the two actions, and its image under $\iota$ does so for the other. Since $\iota$ preserves each power $I^k$ and acts as $(-1)^k$ on $I^k/I^{k+1}$ (\cref{sec:ringclass}), the orders $\ord_t$ and the classes in $I^2/I^3$ used later are the same for both.

\subsection{Split primes}\label{sec:splitfitt}
Let $p=\fp\bar\fp$ split in $K$, where $\fp$ is the prime determined by a fixed embedding $\bar\Q\to\bar\Q_p$. Let $W$ be the ring of integers of the completion of the maximal unramified extension of $\Q_p$, with residue field $\bar\F_p$, view $\psi_D(\bar\fp)$, the unit root of Frobenius at $p$, in $\Z_p^\times$ through this embedding, and let $\varphi_\fp\in G$ be the Artin symbol of $\fp$. The field $L$ is unramified at $p$, so by \cref{lem:AT}(i) and the embedding $L\to\operatorname{Frac}W$ extending $\fp$ we may regard $A_T$ as an element of $W[G]$; its reduction $\tilde A_T\in\bar\F_p[G]$ is the reduction modulo the prime $\fP$ of $L$ determined by the embedding, followed by an embedding of the residue field into $\bar\F_p$.

Let $\mathcal Y_T\subset H^1(L,E[\fp^\infty])$ be the group of classes that are locally trivial at every finite place of $L$ not above $\fp$; this is Kataoka's imprimitive Selmer group \cite[Def.~6.5]{Kataoka} for the set of places $\{\fp\}$. Let $\Sel_\fp(E/L)\subset H^1(L,E[\fp])$ be the Selmer group of $E[\fp]$ with the Kummer conditions at every place; it is an $\F_p[G]$-module. Since $\OK$ acts on $E$ through endomorphisms defined over $K$ and $E[p]=E[\fp]\oplus E[\bar\fp]$, with the Kummer maps compatible with this action, $\Sel_\fp(E/F)$ is the part of $\Sel_p(E/F)$ on which $\OK$ acts through $\OK/\fp$, for every field $F$ between $K$ and $L$; for $F=K$ this is the group of \cref{lem:tau}.

\begin{proposition}\label{prop:splitfitt}
Let $p\ge5$ split in $K$, and let $T$ be a set of one or two admissible primes.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item Let $\mathfrak f_D\in\OK$ be a generator of the conductor of $\psi_D$ and $\Omega_p\in W^\times$ the $p$-adic period of Bouganis and Venjakob attached to the lattice $\Gamma_D=(\Omega_D\varepsilon_D/\mathfrak f_D)\mathfrak f_D$ \cite[\S2, before Thm.~2.3]{BouganisVenjakob}. Then $u=i\,\mathfrak f_D\,\Omega_p\,\varepsilon_D^{-1}(1-\psi_D(\bar\fp)^{-1}[\varphi_\fp])^2$ is a unit of $W[G]$, and $u\,A_T$ generates $W[G]\otimes_{\Z_p[G]}\Fitt_{\Z_p[G]}(\mathcal Y_T^\vee)$.
\item $\mathcal Y_T[p]=\Sel_\fp(E/L)$, and $\bar\F_p\otimes_{\F_p}\Fitt_{\F_p[G]}(\Sel_\fp(E/L)^\vee)$ is generated by $\tilde A_T$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We apply Kataoka's theorem \cite[Thm.~1.4]{Kataoka} to the finite abelian extension $L/K$, with $\{\fp\}$ as the set of places at which no local condition is imposed, and with
\[
\Sigma=\{\fp,\bar\fp\}\cup\{\lambda_q,\bar\lambda_q:q\in T\}\cup\{v\mid 2D\},
\]
which contains $\fp$ and the primes ramified in $L(E[\fp^\infty])/K$. The theorem expresses $\Fitt_{\Z_p[G]}(\mathcal Y_T^\vee)$ as the image, under the twist by the character of $\Gal(L(E[\fp^\infty])/K)$ on $E[\fp^\infty]$ followed by the projection to $\Z_p[G]$, of the product of an analytic ideal \cite[Defs.~2.14 and 2.16]{Kataoka} and a correction factor built from the permutation modules $\Z_p[[\Gal(L(E[\fp^\infty])/K)/\mathcal D_v]]$, $v\in\Sigma\smallsetminus\{\fp\}$, where $\mathcal D_v$ is the decomposition group at $v$ \cite[\S2]{Kataoka}.

\emph{The correction factor is trivial.} The fields $L$ and $K(E[\fp^\infty])$ are linearly disjoint over $K$, because $L/K$ is unramified outside $T$, $K(E[\fp^\infty])/K$ is unramified outside the primes above $2D$ and $\fp$, and $K$ has no non-trivial unramified extension. So $\Gal(L(E[\fp^\infty])/K)=G\times\Gal(K(E[\fp^\infty])/K)$, the second factor is $\Delta\times\Z_p$ with $\Delta$ of order prime to $p$, and twisting followed by projection sends $h\in\Delta$ to $\chi_{E,\fp}(h)$, where $\chi_{E,\fp}$ is the character by which $\Gal(K(E[\fp^\infty])/K)$ acts on $E[\fp^\infty]$. For each $v\in\Sigma\smallsetminus\{\fp\}$ the group $\mathcal D_v$ contains an element acting on $E[\fp]$ by a scalar other than $1$: at $\lambda_q$ and $\bar\lambda_q$ a Frobenius element, acting by $\psi_D(\lambda_q)$ and $\psi_D(\bar\lambda_q)$, which are not $1$ modulo $\fp$ because $(1-\psi_D(\lambda_q))(1-\psi_D(\bar\lambda_q))=\#E(\F_q)$ is prime to $p$; at $\bar\fp$ a Frobenius element, acting by $\psi_D(\bar\fp)\not\equiv1\bmod\fp$, which is equivalent to $p\nmid\#E(\F_p)$, as $\#E(\F_p)=(1-\psi_D(\fp))(1-\psi_D(\bar\fp))$ and $\psi_D(\fp)\in\fp$; at $v\mid2D$ an inertia element (\cref{lem:localD}(b)). The prime-to-$p$ part $h_0$ of this element lies in $\mathcal D_v\cap\Delta$ and acts on $E[\fp]$ by a scalar of order prime to $p$ other than $1$, so $\chi_{E,\fp}(h_0)-1$ is a unit; as $h_0$ acts trivially on the permutation module at $v$ and on $\Z_p$, these modules are killed by the idempotent $e_\omega=|\Delta|^{-1}\sum_{h\in\Delta}\omega(h)^{-1}h$ of $\omega=\chi_{E,\fp}|_\Delta$, because $e_\omega h_0=\omega(h_0)e_\omega$; hence so is the kernel $Z'$ of the augmentation of their sum \cite[Def.~2.6]{Kataoka}, whose shifted Fitting ideal is the correction factor. The ring $\Z_p[[\Gal(L(E[\fp^\infty])/K)]]$ is the product of its components $e_\eta$ over the characters $\eta$ of $\Delta$, which take values in $\Z_p^\times$; twisting followed by projection factors through the component of $\omega$, and there the shifted Fitting ideal \cite[Thm.~2.1]{Kataoka}, computed from a resolution of $e_\omega Z'=0$, is the unit ideal. So the correction factor contributes nothing, although it need not be integral before projection \cite[Rem.~1.5]{Kataoka}.

\emph{Interpolation.} For a character $\chi$ of $G$ the twisted and projected analytic element takes the value
\[
i\,\mathfrak f_D\,\Omega_p\,\varepsilon_D^{-1}\big(1-\chi(\varphi_\fp)/\psi_D(\bar\fp)\big)^2\,\frac{L^{(T)}(\psi_D\Xi_\chi,1)}{\Omega_D}=\chi(u)\,\chi(A_T),
\]
by \cite[Def.~2.14]{Kataoka} and the interpolation property of the two-variable $p$-adic measure of Katz, Yager and de Shalit \cite{deShalit} in the normalization of Bouganis and Venjakob \cite[Thm.~2.3]{BouganisVenjakob}, in which the period attached to $\Gamma_D=(\Omega_D\varepsilon_D/\mathfrak f_D)\mathfrak f_D$ is $\Omega_D\varepsilon_D/\mathfrak f_D$, whence the factor $\varepsilon_D^{-1}$: the character $\psi_D\Xi_\chi$ is unramified at $\fp$ and $\bar\fp$, the two Euler factors at $p$ give $(1-\chi(\varphi_\fp)/\psi_D(\bar\fp))^2$, the Euler factors at the primes above $2D$ are $1$ because $\psi_D$ is ramified there, and the Euler factors at every prime above $T$ are omitted whether or not $\chi$ is ramified there, which is the definition of $A_T$. By Fourier inversion the twisted and projected analytic element is $u\,A_T$. Its augmentation $i\mathfrak f_D\Omega_p\varepsilon_D^{-1}(1-\psi_D(\bar\fp)^{-1})^2$ is a unit of $W$, since $\mathfrak f_D$ divides $8m$ (\cref{lem:localD}($\psi$)) and so is prime to $p$, $\varepsilon_D^{-1}$ is $1$ or $1-i$, and $\psi_D(\bar\fp)\not\equiv1\bmod\fp$; as $G$ is a $p$-group, $u$ is a unit of $W[G]$.

(ii) Since $E(L)[\fp]=0$ (\cref{lem:localD}(a)), $H^1(L,E[\fp])=H^1(L,E[\fp^\infty])[p]$. For a place $w$ of $L$ the kernel of $H^1(L_w,E[\fp])\to H^1(L_w,E[\fp^\infty])$ is $E[\fp^\infty](L_w)/\fp$. If $w\nmid p$, this is the $\fp$-part of the image of the Kummer map, since $E(L_w)\otimes\Z_p=E(L_w)[p^\infty]$. If $w\mid\bar\fp$, both groups are zero: Frobenius acts on $E[\fp]$ by a power of $\psi_D(\bar\fp)$ of order prime to $p$, so $E[\fp](L_w)=0$, and the $\fp$-part of $E(L_w)/p$ vanishes because a generator of $\fp$ acts invertibly on the formal group at $\bar\fp$ and the reduction has no $\fp$-torsion. If $w\mid\fp$, the group $\mathcal Y_T$ imposes no condition, and the $\fp$-part of the Kummer image is all of $H^1(L_w,E[\fp])$: both have dimension $[L_w:\Q_p]+\dim E[\fp](L_w)$, since $H^2(L_w,E[\fp])$ is dual to $E[\bar\fp](L_w)=0$. Hence $\mathcal Y_T[p]=\Sel_\fp(E/L)$ and $\mathcal Y_T^\vee/p=\Sel_\fp(E/L)^\vee$. Fitting ideals commute with base change, so the reduction of the ideal in (i) is $\bar\F_p\otimes\Fitt_{\F_p[G]}(\Sel_\fp(E/L)^\vee)$, generated by $\tilde u\tilde A_T$ with $\tilde u$, the reduction of $u$, a unit.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}\label{rem:fiveout}
The hypothesis $p\nmid\#E(\F_p)$ excludes $p=5$ when $D\equiv2\bmod5$, for instance $D=17$ and $D=-33$, which have rank two. Here $\#E(\F_5)=10$ (\cref{lem:localD}(d)), so $\psi_D(\bar\fp)\equiv1\bmod\fp$ for the primes $\fp$ above $5$, and the proof of \cref{prop:splitfitt} fails at three places: the factor $1-\psi_D(\bar\fp)^{-1}[\varphi_\fp]$ of $u$ has augmentation in $\fp$, so $u$ is not a unit; the argument showing that the correction factor at $\bar\fp$ in Kataoka's theorem is trivial does not apply; and in part (ii), $E[\bar\fp](L_w)\ne0$ at the places $w\mid\fp$, so $\mathcal Y_T[p]$ need not be $\Sel_\fp(E/L)$. The results of \cref{sec:heights} do not use $p\nmid\#E(\F_p)$. \Cref{rem:constvalue} records a computation at $(D,p)=(17,5)$.
\end{remark}

\subsection{Inert primes}\label{sec:inertfitt}
Let $p\ge7$ be a prime with $p\equiv3\bmod4$, so that $p$ is inert in $K$. Write $\OO=\Z_p[i]$, so that $\OO/p=\F_{p^2}$, $K_p=\Q_p(i)$ and $V=E[p]$, a line over $\F_{p^2}$; the Tate module $T_pE$ is free of rank one over $\OO$ through the action of \cref{sec:curves}. Fix a prime $\beta$ as in \cref{lem:localD}(e). For a set $T$ of at most two admissible primes let $\mathcal S_T$ be the set of places of $K$ formed by the complex place, the places above $2Dp$, the place $(\beta)$ and the primes above $T$. Let $K_\infty$ be the compositum of the $\Z_p$-extensions of $K$; since $K$ has class number one and its unit group has order prime to $p$, class field theory identifies $\Gal(K_\infty/K)$ with the group $1+p\OO\cong\Z_p^2$ of principal units of $K_p$, and $K_\infty/K$ is unramified outside $p$. Let $\mathcal K_T$ be the set of finite extensions of $K$ contained in the compositum of $K_\infty$, $L_T$ (if $T\ne\emptyset$) and the $p$-parts of the ray class fields of $K$ of prime conductor outside $\mathcal S_T$. We use two facts.
\begin{enumerate}
\item[(L1)] The group $G_K$ acts on $V$ through a character of order prime to $p$, and by the Weil pairing $V^\vee(1)=\operatorname{Hom}(V,\mu_p)$ is isomorphic to $V$, with the conjugate action of $\OK$. Neither has a non-zero vector fixed by the decomposition group at a finite place $v\in\mathcal S_T$. Consequently, for every finite abelian $p$-extension $F$ of $K$ and every place $w$ of $F$ above a finite place $v\ne(p)$ of $\mathcal S_T$, $H^0(F_w,V)=H^1(F_w,V)=H^2(F_w,V)=0$.
\item[(L2)] An inertia element at $v_0=(1+i)$ acts on $T_pE$ by a scalar $\zeta_0\ne1$ with $\zeta_0^4=1$, and every field in $\mathcal K_T$ is unramified at $v_0$.
\end{enumerate}
For (L1): at the places above $2D$ this is \cref{lem:localD}(b); at $(\beta)$ Frobenius acts by $-\beta\not\equiv1$ (\cref{lem:localD}(e)); at $\lambda_q$ and $\bar\lambda_q$ Frobenius acts by $\psi_D(\lambda_q)$ and its complex conjugate $\psi_D(\bar\lambda_q)$, and neither is $1$ modulo $p$ because the norm of $1-\psi_D(\lambda_q)$ is $\#E(\F_q)$, which is prime to $p$; at $p$ it is \cref{lem:localD}(d). If $G_{F_w}$ fixed a non-zero vector, the $p$-group $\Gal(F_w/K_v)$ would fix a non-zero vector of that subspace; this gives $H^0=0$, then $H^2=0$ by local duality, and $H^1=0$ by the local Euler characteristic formula. (L2) is \cref{lem:localD}(b) and the description of the fields: $K_\infty$ is unramified outside $p$, $L_T$ outside $T$, and the ray class fields are taken of conductor outside $\mathcal S_T$, which contains $v_0$.

For each such $T$, put $\mathfrak f=\mathfrak f_D\prod_{q\in T}q$ and fix a generator $\gamma$ of the integral Betti lattice of $E$ over $\OK$. For $F\in\mathcal K_T$, let $c_F\in H^1(\OO_{F,\mathcal S_T\cup\Sigma_F},T_pE)$, where $\Sigma_F$ is the set of primes ramified in $F$, be the image of the element $z_{p^\infty\mathfrak f}=(N\beta-[\Art(\beta)])^{-1}\,{}_{\beta}z_{p^\infty\mathfrak f}$ of Burungale and Flach \cite[\S3.2]{BF}, made from the elliptic units of modulus $\mathfrak f$ smoothed at $(\beta)$, under the twist from $\Z_p(1)$ to $T_pE$ given by $\gamma$ \cite[\S4.1 and proof of Prop.~4.1]{BF}, followed by projection to $F$. This is Kato's construction \cite[\S\S15.4--15.6 and Prop.~15.9]{Kato}, in the form of Johnson-Leung and Kings \cite[Prop.~3.3, Def.~3.5 and Lemma~3.7]{JLK}. The class is integral: the twist sends $N\beta-[\Art(\beta)]$ to the smoothing factor $N\beta-\psi_D((\beta))[\Art(\beta)]$, which is a unit in every group ring of a finite quotient of $\Gal(F/K)$ over $\OO$ because its augmentation $\beta(\beta+1)$ is prime to $p$ (\cref{lem:localD}(e)). The family $(c_F)_{F\in\mathcal K_T}$ is an Euler system for $T_pE$ and $\mathcal K_T$ of rank one, with coefficient ring $\OO$, in the sense of Burns, Sakamoto and Sano \cite[Def.~6.1]{BSS2} and of Kataoka and Sano \cite[Def.~2.2]{KataokaSano}: the norm relation for a new prime $v$ has the factor $\det_\OO(1-\mathrm{Fr}_v^{-1}[\mathrm{Fr}_v]^{-1}\mid\operatorname{Hom}_\OO(T_pE,\OO(1)))$ required there, the first $\mathrm{Fr}_v$ acting on the coefficients and $[\mathrm{Fr}_v]$ in the group ring. The eigenvalue $\psi_D(v)$ of Frobenius at a good prime $v$ has complex absolute value $(Nv)^{1/2}$, so none of its powers is $1$, and $\mathrm{Fr}_v^{p^k}-1$ is injective on $T_pE$ for every $k\ge0$; this is Hypothesis~3.16 of \cite{KataokaSano}.

In the next lemma, part (ii) is the theorem of Kataoka and Sano \cite[Thm.~3.20]{KataokaSano}, with their map made explicit by Kataoka \cite[Props.~3.3 and 3.4]{KataokaOsaka}, evaluated by an arbitrary linear map at $p$; parts (iii) and (iv) identify the cokernel of the resulting matrix with a Selmer group with the Kummer condition at $p$.

\begin{lemma}\label{lem:deepcore}
Let $F$ be either a finite extension of $K$ contained in $K_\infty$, with $T=\emptyset$, or the field $L_T$ for a set $T$ of one or two admissible primes; let $G_F=\Gal(F/K)$, let $e\ge1$, with $e=1$ if $F=L_T$ and $T$ has two elements, put $R=(\OO/p^e)[G_F]$, and let $c_F$ be the class of the Euler system attached to $T$. Let $U=T_pE\otimes_\OO R$, on which $G_K$ acts through $T_pE$ and through $G_F$ by $g\cdot r=g^{-1}r$, so that $H^i(\OO_{K,\mathcal S_T},U)=H^i(\OO_{F,\mathcal S_T},T_pE/p^e)$ and $H^i(K_p,U)=\bigoplus_{w\mid p}H^i(F_w,T_pE/p^e)$ by Shapiro's lemma.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item The $R$-module $H^1(K_p,U)$ is free of rank two, and $H^1(K_p,U)\otimes_RR'\to H^1(K_p,U\otimes_RR')$ is an isomorphism for every finite $R$-algebra $R'$.
\item There are a finite set $\mathcal W$ of primes of $K$ outside $\mathcal S_T$, an $R$-basis $\xi_0,\dots,\xi_{|\mathcal W|}$ of the free $R$-module $X=H^1(\OO_{K,\mathcal S_T\cup\mathcal W},U)$, $R$-linear maps $D_v\colon X\to R$ for $v\in\mathcal W$ whose common kernel is the subgroup of classes unramified at every $v\in\mathcal W$, and $\varkappa\in R$, with the following property. For every $R$-linear map $\varrho\colon H^1(K_p,U)\to R$, let $\mathcal M_\varrho$ be the square matrix of size $1+|\mathcal W|$ whose rows are $(D_v(\xi_j))_j$ for $v\in\mathcal W$ and $(\varrho(\loc_p\xi_j))_j$. Then
\begin{equation}\label{eq:deepdet}
\varrho(\loc_p c_F)=\varkappa\,\det \mathcal M_\varrho .
\end{equation}
\item Let $F\subset K_\infty$, $1\le a\le e$, and let $\aug_a\colon R\to\OO/p^a$ be the augmentation followed by reduction modulo $p^a$. If the kernel of the reduction $\aug_a(\varrho)\colon H^1(K_p,E[p^a])\to\OO/p^a$ is the image of the Kummer map $E(K_p)/p^a\to H^1(K_p,E[p^a])$, then the cokernel of $\aug_a(\mathcal M_\varrho)$ is an $\OO$-module of the same length as $\Sel_{p^a}(E/K)$.
\item Let $e=1$, and suppose that the kernel of $\varrho$ is the sum over $w\mid p$ of the images of the Kummer maps $E(F_w)/p\to H^1(F_w,V)$. Then $\ker \mathcal M_\varrho$ is identified with $\Sel_p(E/F)$, on which $R$ acts through $X$; for this action $\Fitt_R(\Sel_p(E/F)^\vee)=(\det \mathcal M_\varrho)^\iota$, and hence $\varrho(\loc_pc_F)^\iota\in\Fitt_R(\Sel_p(E/F)^\vee)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Filtrations.} Since $G_F$ is a $p$-group, $R$ is a local ring with residue field $\F_{p^2}$, whose maximal ideal $\mathfrak m$ is generated by $p$ and the elements $g-1$. The group $G_F$ acts trivially on each $\mathfrak m^j/\mathfrak m^{j+1}$, so $U$ has a filtration by $G_K$-stable $R$-submodules whose graded pieces are sums of copies of $V$, and its dual $U^\vee(1)=\operatorname{Hom}(U,\mu_{p^\infty})$ has one with graded pieces $V^\vee(1)$. By (L1), since $V$ and $V^\vee(1)$ are semisimple for every decomposition group (it acts through a group of order prime to $p$), and by induction along these filtrations, no subquotient of $U$ or of $U^\vee(1)$ has a non-zero vector fixed by the decomposition group at a finite place of $\mathcal S_T$; in particular $H^0(K,U')=0$ for every such subquotient $U'$.

\emph{Part (i).} The complex $\mathcal C_p$ of continuous cochains of $G_{K_p}$ with values in $U$ is a perfect complex of $R$-modules, and $\mathcal C_p\otimes^{\mathbf L}_RR'$ is the cochain complex with values in $U\otimes_RR'$ for every finite $R$-algebra $R'$ \cite[Prop.~1.6.5]{FukayaKato}. For $R'=\F_{p^2}$ this is the cochain complex of $V$. Its cohomology vanishes in degree zero by (L1), and in degree two by local duality and (L1) for $V^\vee(1)$; in degree one it has order $\#V^{[K_p:\Q_p]}=p^4$ by the local Euler characteristic formula, so dimension two over $\F_{p^2}$. A minimal free representative of $\mathcal C_p$, one whose differentials vanish modulo $\mathfrak m$, is therefore $R^2$ placed in degree one, and both assertions follow.

\emph{Large sets of primes.} We use the theory of Kataoka and Sano \cite[\S\S3.1, 3.3 and 3.4.2]{KataokaSano} with their $L$ equal to $F$, their $\Z_p^d$-extension equal to $K_\infty$, $S=\mathcal S_T$, $\Sigma=\emptyset$ and coefficient ring $\OO$, so that their module $T_{e,0}$ is $U$. Their Hypotheses 3.12 and 3.13 hold by (L1): for a place $w$ of $F$ above a finite place $v$ of $\mathcal S_T$, no non-zero vector of $V^\vee(1)$ is fixed by $G_{F_w}$, as otherwise the $p$-group $\Gal(F_w/K_v)$ would fix a non-zero vector of the subspace of such vectors; so $H^0(F_w,\operatorname{Hom}(T_pE,\mu_{p^\infty}))=0$, and in the same way $H^0(F,V)=H^0(F,V^\vee(1))=0$. Hypothesis 3.14(i) holds as $V$ is a line, and 3.14(ii) with $\tau=1$, as $U$ is free of rank one over $R$. For 3.14(iii), let $\widetilde F=F\,K(E[p^e])$. It contains $\mu_{p^e}$ by the Weil pairing and the $p^e$-th roots of the units of $K$, which are roots of unity of order dividing $4p^e$; as $K$ has class number one, it is the field denoted $K(T_{e,0})_{p^e}$ in \cite[\S3.3]{KataokaSano}. It is abelian over $K$ because $E$ has complex multiplication by $\OK$. Let $\tau_0\in\Gal(\widetilde F/K)$ be the image of the inertia element of (L2). It fixes $F$ by (L2) and $\mu_{p^e}$ as $K(\mu_{p^e})/K$ is unramified at $v_0$, and it acts on $U$ by $\zeta_0$ and on $U^\vee(1)$ by $\zeta_0^{-1}$. As $\tau_0$ is central, its action on $H^1(\Gal(\widetilde F/K),\mathcal N')$ for $\mathcal N'=U$ and $\mathcal N'=U^\vee(1)$ is both trivial and multiplication by $\zeta_0^{\pm1}$, and these groups vanish because $1-\zeta_0^{\pm1}$, of norm $2$ or $4$, is a unit of $\OO$. These arguments use only (L1), (L2) and that $F$ is a finite abelian $p$-extension of $K$ in $\mathcal K_T$ unramified outside $\mathcal S_T$, so the hypotheses also hold for every layer of $FK_\infty/F$ and every precision. A prime of $K$ outside $\mathcal S_T$ lies in the set $\mathcal P(U)$ of \cite[\S3.4.2]{KataokaSano} exactly when it splits completely in $\widetilde F$, since $U$ is free of rank one over the finite ring $R$. By \cite[Lemma~3.22]{KataokaSano} there is a finite set $\mathcal W$ of such primes whose product is large for $U$ \cite[Def.~3.21]{KataokaSano}: a class in $H^1(\OO_{K,\mathcal S_T},U^\vee(1))$ whose localizations at the primes of $\mathcal W$ vanish is zero.

For a module $\mathcal N'$ unramified outside $\mathcal S_T$, let $\Sha^1_{\mathcal W}(\mathcal N')$ be the group of classes in $H^1(\OO_{K,\mathcal S_T\cup\mathcal W},\mathcal N')$ whose localizations vanish at every finite place of $\mathcal S_T\cup\mathcal W$. Then $\Sha^1_{\mathcal W}(U^\vee(1))=0$, because such a class is unramified at the primes of $\mathcal W$ and so lies in $H^1(\OO_{K,\mathcal S_T},U^\vee(1))$. Also $\Sha^1_{\mathcal W}(V^\vee(1))=0$: the module $V^\vee(1)$ is the submodule of $U^\vee(1)$ killed by $\mathfrak m$, and $H^0(K,U^\vee(1)/V^\vee(1))=0$, so $H^1(\OO_{K,\mathcal S_T\cup\mathcal W},V^\vee(1))\to H^1(\OO_{K,\mathcal S_T\cup\mathcal W},U^\vee(1))$ is injective.

\emph{Freeness.} By Poitou--Tate duality \cite[I, Thm.~4.10]{Milne}, the kernel of
\[
H^2(\OO_{K,\mathcal S_T\cup\mathcal W},U)\to\bigoplus_{v\in\mathcal S_T\cup\mathcal W}H^2(K_v,U)
\]
is dual to $\Sha^1_{\mathcal W}(U^\vee(1))=0$, and the cokernel is dual to $H^0(K,U^\vee(1))=0$. At a finite $v\in\mathcal S_T$, $H^2(K_v,U)$ is dual to $H^0(K_v,U^\vee(1))=0$. At $v\in\mathcal W$ the module $U$ and $\mu_{p^e}$ are trivial for $G_{K_v}$, so $H^2(K_v,U)\cong U(-1)\cong R$. Hence $H^2(\OO_{K,\mathcal S_T\cup\mathcal W},U)\cong R^{|\mathcal W|}$. The same argument with $V$ in place of $U$ gives $H^2(\OO_{K,\mathcal S_T\cup\mathcal W},V)\cong\F_{p^2}^{|\mathcal W|}$; as $H^0(K,V)=0$ and $K$ has one complex place, Tate's global Euler characteristic formula gives $\dim_{\F_{p^2}}H^1(\OO_{K,\mathcal S_T\cup\mathcal W},V)=1+|\mathcal W|$. The cochain complex $\mathcal C$ of $G_{K,\mathcal S_T\cup\mathcal W}$ with values in $U$ is perfect over $R$ and commutes with base change, as for $\mathcal C_p$, and its cohomology vanishes outside degrees one and two since $p$ is odd. Its minimal free representative is therefore $R^{1+|\mathcal W|}\xrightarrow{\ \partial\ }R^{|\mathcal W|}$ in degrees one and two. The cokernel of $\partial$ is $H^2(\mathcal C)\cong R^{|\mathcal W|}$, a group of the same finite order as the target, so $\partial=0$. Thus $X$ is free of rank $1+|\mathcal W|$, and $X\otimes_RR'=H^1(\OO_{K,\mathcal S_T\cup\mathcal W},U\otimes_RR')$ for every finite $R$-algebra $R'$.

\emph{Part (ii).} The hypotheses of \cite[Thm.~3.20]{KataokaSano} hold: the family $(c_{F'})_{F'\in\mathcal K_T}$ is an Euler system of rank one for $T_pE$ with coefficient ring $\OO$; Hypothesis 2.3 of \cite{KataokaSano} holds, as every field in $\mathcal K_T$ is a $p$-extension of $K$ and $H^0(K,V)=0$; the union of the fields in $\mathcal K_T$ contains $FK_\infty$ and, as $K$ has class number one, the field $K(\mathfrak q)$ of \cite[Thm.~3.17]{KataokaSano} for every prime $\mathfrak q$ of $K$ outside $\mathcal S_T$; $p\ge5$; the basic rank is $1$, as $K$ has one complex place; Hypothesis 3.16 holds by the paragraph defining $c_F$, and Hypotheses 3.12, 3.13 and 3.14 by the paragraph on large sets of primes. By \cite[Thm.~3.20]{KataokaSano} and \cite[Prop.~3.3]{KataokaOsaka}, applied to the quotient $R$ of $\OO[[\Gal(FK_\infty/K)]]$, the image of $c_F$ in $H^1(\OO_{K,\mathcal S_T},U)$ is $\Pi(\mathfrak z)$ for an element $\mathfrak z$ of the inverse determinant over $R$ of the complex of continuous cochains of $G_{K,\mathcal S_T}$ with values in $U$, where $\Pi$ is the map of \cite[Def.~3.1]{KataokaOsaka}, a form of the map of Burns and Sano \cite[Def.~A.5]{BurnsSano}. For $v\in\mathcal W$ the singular quotient $H^1(K_v,U)/H^1_{\mathrm{ur}}(K_v,U)\cong U(-1)$ is free of rank one over $R$; fix a basis and let $D_v\colon X\to R$ be localization at $v$ followed by projection to it, so that the common kernel of the $D_v$ is the subgroup of classes unramified at every $v\in\mathcal W$. By \cite[Prop.~3.23]{KataokaSano} that complex is quasi-isomorphic to $X\to R^{\mathcal W}$, $\mathfrak c\mapsto(D_v\mathfrak c)_v$, placed in degrees one and two. Let $\xi_0,\dots,\xi_{|\mathcal W|}$ be an $R$-basis of $X$ and fix an order of $\mathcal W$. By \cite[Prop.~3.4]{KataokaOsaka}, $\Pi$ sends a basis of the determinant module to $\sum_j(-1)^j\det(D_v(\xi_{j'}))_{v\in\mathcal W,\,j'\ne j}\,\xi_j$, so that
\[
c_F=\varkappa'\sum_{j=0}^{|\mathcal W|}(-1)^j\det\big(D_v(\xi_{j'})\big)_{v\in\mathcal W,\,j'\ne j}\,\xi_j\qquad\text{in }H^1(\OO_{K,\mathcal S_T\cup\mathcal W},U)
\]
for some $\varkappa'\in R$. Applying $\varrho\circ\loc_p$ and expanding $\det \mathcal M_\varrho$, with its first $|\mathcal W|$ rows in this order, along its last row gives \eqref{eq:deepdet} with $\varkappa=(-1)^{|\mathcal W|}\varkappa'$.

\emph{Part (iii).} By part (i) and the freeness of $X$, $\aug_a(\mathcal M_\varrho)$ is the matrix, in the basis $(\aug_a\xi_j)$, of the map
\[
H^1(\OO_{K,\mathcal S_T\cup\mathcal W},E[p^a])\longrightarrow(\OO/p^a)^{1+|\mathcal W|},\qquad \mathfrak c\longmapsto\big((D_v\mathfrak c)_{v\in\mathcal W},\ \aug_a(\varrho)(\loc_p\mathfrak c)\big).
\]
Its kernel consists of the classes unramified outside $\mathcal S_T$ whose localization at $p$ is a Kummer class. At the finite places $v\ne(p)$ of $\mathcal S_T$ the group $H^1(K_v,E[p^a])$ is zero, by the vanishing of $H^0$ and $H^2$ there and the local Euler characteristic formula, and at the good places $v\nmid p$ outside $\mathcal S_T$ the Kummer condition is the unramified one. So the kernel is $\Sel_{p^a}(E/K)$, and since a square matrix over the finite ring $\OO/p^a$ has kernel and cokernel of the same order, the cokernel of $\aug_a(\mathcal M_\varrho)$ has the length of $\Sel_{p^a}(E/K)$.

\emph{Part (iv).} Now $X=H^1(\OO_{F,\mathcal S_T\cup\mathcal W},V)$ by Shapiro's lemma, and for $\mathfrak c=\sum_jr_j\xi_j$ the vector $\mathcal M_\varrho(r_j)_j$ is $((D_v\mathfrak c)_v,\varrho(\loc_p\mathfrak c))$. So $\ker \mathcal M_\varrho$ is identified with the classes of $H^1(F,V)$ that are unramified at the places above $\mathcal W$ and outside $\mathcal S_T$ and whose localizations above $p$ are Kummer classes; at the places of $F$ above the finite places $v\ne(p)$ of $\mathcal S_T$ the local $H^1$ vanishes by (L1), and at good places not above $p$ the Kummer condition is the unramified one. Hence $\ker \mathcal M_\varrho=\Sel_p(E/F)$ as $R$-modules. The ring $R=\F_{p^2}[G_F]$ is self-injective, so $\operatorname{Hom}_R(-,R)$ is exact, and applying it to $0\to\Sel_p(E/F)\to R^{1+|\mathcal W|}\xrightarrow{\mathcal M_\varrho}R^{1+|\mathcal W|}$ presents $\operatorname{Hom}_R(\Sel_p(E/F),R)$ as the cokernel of the transpose of $\mathcal M_\varrho$. Composition with the coefficient of $1$ identifies $\operatorname{Hom}_R(\Sel_p(E/F),R)$ with $\operatorname{Hom}_{\F_{p^2}}(\Sel_p(E/F),\F_{p^2})$ with $g\in G_F$ acting by composition with $g$. Hence, for the action fixed at the start of this section, $\Fitt_R(\Sel_p(E/F)^\vee)=(\det \mathcal M_\varrho)^\iota$, and \eqref{eq:deepdet} gives the last assertion.
\end{proof}

The next lemma states what the proof of \cref{prop:inertfitt}(ii) takes from Kataoka and Sano and from Burungale and Flach.

\begin{lemma}\label{lem:basic}
Let $T$ be a set of one or two admissible primes, let $F\in\mathcal K_T$ be unramified outside $\mathcal S_T$, put $R_F=\OO[\Gal(F/K)]$, and let $\mathcal C_F$ be the complex of continuous cochains of $G_{K,\mathcal S_T}$ with values in $T_pE\otimes_\OO R_F$, on which $G_K$ acts as in \cref{lem:deepcore}.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item The complex $\mathcal C_F$ is represented by a map $\partial$ from a free $R_F$-module of finite rank in degree one to a free $R_F$-module of rank one less in degree two. Kataoka's map $\mathcal X_F\colon\det^{-1}_{R_F}\mathcal C_F\to H^1(\mathcal C_F)=\ker\partial$ \cite[Defs.~3.1 and 3.2]{KataokaOsaka} sends a basis to the column of signed maximal minors of $\partial$, and $c_F=\mathcal X_F(\mathfrak z_F)$ for some $\mathfrak z_F\in\det^{-1}_{R_F}\mathcal C_F$. For a ring homomorphism from $R_F$ to $R'$, where $R'$ is $\OO[\Gal(F'/K)]$ for a field $F'\subset F$ or the ring of integers of a finite extension of $K_p$, the map $\mathcal X$ of $\mathcal C_F\otimes^{\mathbf L}_{R_F}R'$ sends the image of each $\mathfrak z\in\det^{-1}_{R_F}\mathcal C_F$ to the image of $\mathcal X_F(\mathfrak z)$.
\item Let $T=\{q\}$, let $\nu$ be a Dirichlet character of $p$-power order and conductor with $L(E,\bar\nu,1)\ne0$, let $K'$ be the finite layer of the cyclotomic $\Z_p$-extension of $K$ such that $\nu$ composed with the norm is a character of $\Gal(K'/K)$, and let $F=L_qK'$. Let $\mathrm{sp}_\nu$ be the homomorphism from $R_F$ to the ring of integers $\OO'$ of $K_p(\nu)$ that sends $h\in\Gal(F/K)$ to $\nu(h|_{K'})^{-1}$. Then $\mathcal X$ is injective on $\det^{-1}_{\OO'}(\mathcal C_F\otimes^{\mathbf L}_{R_F,\mathrm{sp}_\nu}\OO')$, and the image of $c_F$ in $H^1(\mathcal C_F\otimes^{\mathbf L}_{R_F,\mathrm{sp}_\nu}\OO')$ is $\mathcal X$ of a basis of this module.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The complex $\mathcal C_F$ is perfect over $R_F$ and commutes with base change \cite[Prop.~1.6.5]{FukayaKato}, and by (L1) and the Euler characteristic formula its minimal free representative is a map $\partial$ between free modules in degrees one and two whose ranks differ by one. The formula for $\mathcal X_F$ is \cite[Prop.~3.4]{KataokaOsaka}; a ring homomorphism carries $\partial$ to a representative of the base-changed complex and signed maximal minors to signed maximal minors, which gives the compatibility. The proof of \cref{lem:deepcore}(ii) checks the hypotheses of \cite[Thm.~3.20]{KataokaSano} for $L=F$, the $\Z_p^2$-extension $K_\infty$, $S=\mathcal S_T$ and $\Sigma=\emptyset$, and uses of $F$ only that it is a finite abelian $p$-extension of $K$ in $\mathcal K_T$ unramified outside $\mathcal S_T$. So the class of the Euler system over $FK_\infty$ is basic over $\OO[[\Gal(FK_\infty/K)]]$, and by \cite[Prop.~3.3]{KataokaOsaka}, applied to this ring and its quotients $(\OO/p^m)[\Gal(F/K)]$ and then to $R_F$ and the same quotients, $c_F$ is basic, which is the assertion.

(ii) This is \cite[Prop.~4.1]{BF}, which is proved for every prime $p$ \cite[\S4]{BF}, applied to the Hecke character $\phi$ of infinity type $(-1,0)$ for which $T_{\OO'}(\phi)(1)$ is $T_pE\otimes_{\OO,\mathrm{sp}_\nu}\OO'$, to the generator $\gamma$ fixed in the definition of $c_F$, and to $\mathfrak f=p^k\mathfrak f_Dq$ with $p^k$ divisible by the $p$-part of the conductor of $\phi$. The map $\OK^\times\to(\OK/\mathfrak f)^\times$ is injective (\cref{lem:localD}($\psi$)). The ring $\OK[1/p\mathfrak f]$ is that of $\mathcal S_T$-integers with $(\beta)$ omitted, which does not change the complex, as by (L1) the local cohomology at $(\beta)$ and its unramified part vanish. By definition of $c_F$, for the same $\gamma$, the image of $c_F$ is the class $z_{p^\infty\mathfrak f}(\gamma)$ of \cite{BF}: the modulus $\mathfrak f_Dq$ of $c_F$ differs from $\mathfrak f$ by a power of $p$, which does not change $z_{p^\infty\mathfrak f}$, and the twist by $\phi$ in \cite[proof of Prop.~4.1]{BF} is the twist to $T_pE$ followed by $\mathrm{sp}_\nu$. The hypothesis $L_{p\mathfrak f}(\bar\phi,1)\ne0$ of \cite[Prop.~4.1]{BF} holds, as up to complex conjugation this is the value at $s=1$ of $L(E,\bar\nu,s)$ with the Euler factors at the primes above $pq$ removed, and these factors do not vanish at $s=1$. Finally, the isomorphism there from the determinant to $H^1$ tensored with $\Q_p$ is $\mathcal X$ up to sign, so $\mathcal X$ is injective on the module of (ii), which is free of rank one over $\OO'$.
\end{proof}

At $p$ we use the following integral local functional. Since $p$ is inert and $L_T$ lies in a ring class field of conductor prime to $p$, the prime $p\OK$ splits completely in $L_T$ (\cref{sec:ringclass}); fix a prime $w$ of $L_T$ above $p$, consider the corresponding embedding $L_T\to K_p$, and write $A_T^{(w)}\in K_p[G]$ for the image of $A_T$ under it. The image of the Kummer map $E(K_p)\otimes\Z_p\to H^1(K_p,T_pE)$ is a saturated line, and the quotient of $H^1(K_p,T_pE)$ by it is identified with $\OO$ by $p\exp^*_\omega$, the dual exponential map of the differential $\omega$ multiplied by $p$, because the formal logarithm of $\omega$ maps the points of the kernel of reduction onto $p\OO$ and the different of $\OO/\Z_p$ is a unit \cite[proof of Prop.~2.1]{BF}. For the action of \cref{sec:curves}, $\exp^*_\omega$ is conjugate-linear: $\exp^*_\omega([\alpha]x)=\bar\alpha\exp^*_\omega(x)$ for $\alpha\in\OO$, because $[\alpha]$ acts on $\operatorname{Fil}^0D_{\mathrm{dR}}(V_pE)$, which Poincar\'e duality identifies with $K_p\,\omega$, as the push-forward $[\alpha]_*=N(\alpha)([\alpha]^*)^{-1}$, that is, by $\bar\alpha$. Let $J$ be the conjugation of $\OO$, also applied to the coefficients of $\OO[G]$. Identifying $\bigoplus_{w'\mid p}\OO$ with $\OO[G]$ by sending the image of an element $y\in L_T$ to $\sum_{h\in G}h(y)^{(w)}[h]^{-1}$, where $h(y)^{(w)}$ is the image of $h(y)$ in $K_p$, we obtain a $G$-equivariant map $\varrho_T\colon\bigoplus_{w'\mid p}H^1(L_{T,w'},T_pE)\to\OO[G]$ with $\varrho_T([\alpha]x)=\bar\alpha\,\varrho_T(x)$, whose kernel is the sum of the Kummer images; so $J\circ\varrho_T$ is $\OO[G]$-linear, with the same kernel. The reduction modulo $p$ of $J\circ\varrho_T$ is a map $H^1(K_p,V\otimes \F_{p^2}[G])\to \F_{p^2}[G]$ whose kernel is the sum of the residual Kummer images, by the local Kummer sequence, since $E(K_p)[p]=0$ and the local $H^2$ vanishes; so it satisfies the hypothesis of \cref{lem:deepcore}(iv).

\begin{proposition}\label{prop:inertfitt}
Let $p\equiv3\bmod4$ with $p\nmid D$, let $T$ be a set of one or two admissible primes, $L=L_T$, $G=G_T$, and let $w$ be as above.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\varrho_T(\loc_pc_L)=u\,(p+1)\,A_T^{(w)}$ with $u\in\OO[G]^\times$. In particular $A_T^{(w)}\in\OO[G]$, and the reduction of $A_T^{(w)}$ modulo $p$ lies in $\Fitt_{\F_{p^2}[G]}(\Sel_p(E/L)^\vee)$.
\item If $T=\{q\}$, then
\[
\Fitt_{\OO[G]}\big(\Sel_{p^\infty}(E/L)^\vee\big)=\big(A_q^{(w)}\big),
\]
where $\OO$ acts on the Pontryagin dual through its action on the Selmer group and $g\in G$ by composition with $g^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Kato's computation of the dual exponential of his zeta elements \cite[Prop.~15.9]{Kato}, with $r=1$ there, computes the dual exponential of the class $c_L$ at every character $\chi$ of $G$, including those at which the central value vanishes. Conjugating ideals gives $L(\bar\psi_D\Xi_{\chi^{-1}},s)=L(\psi_D\Xi_\chi,s)$, because complex conjugation inverts $G$; the Euler factors omitted by the modulus are exactly those at the primes above $T$, also at characters unramified there, and those at the primes above $2D$ are already $1$; and the Euler factor at $(p)$, where Frobenius acts as $\psi_D((p))=-p$ with trivial image in $G$, is $1+1/p$. The period: since the period lattice of $\omega$ is $\Gamma_D=\Omega_D\varepsilon_D\OK$ (\cref{lem:localD}($\Omega$)), a generator of the integral Betti lattice of $E$ over $\OK$ has period $\Omega_D\varepsilon_D$ times a unit of $\OK$, and $\varepsilon_D$ is a unit of $\OO$. Since the classes use one Betti generator and one smoothing for all characters, Fourier inversion gives $\varrho_T(\loc_pc_L)=u(p+1)A_T^{(w)}$ with a single unit $u$. Changing $w$ multiplies both sides by a group element. As $\varrho_T(\loc_pc_L)\in\OO[G]$ and $p+1$ is a unit, $A_T^{(w)}\in\OO[G]$. The reduction of $c_L$ modulo $p$ is the class $c_L$ of \cref{lem:deepcore} for $e=1$, so \cref{lem:deepcore}(iv), applied with the reduction of $J\circ\varrho_T$, gives the last assertion, because $J(\varrho_T(\loc_pc_L))=J(u)(p+1)J(A_T^{(w)})$ and $J(A_T^{(w)})=[h](A_T^{(w)})^\iota$ for some $h\in G$: the embeddings $J\circ(\cdot)^{(w)}$ and $(\cdot)^{(w)}\circ c$ of $L_T$ in $K_p$, $c$ complex conjugation, agree on $K$, so they differ by an element of $G$, and $\bar A_T=A_T^\iota$ and $h(A_T)=[h]A_T$ by \cref{lem:AT}. Hence $J(\varrho_T(\loc_pc_L))^\iota=J(u)^\iota(p+1)[h]^{-1}A_T^{(w)}$ is a unit of $\OO[G]$ times $A_T^{(w)}$.

(ii) Let $R=\OO[G]$, and let $\mathcal C_L$, $\partial$ and $\mathcal X_L$ be as in \cref{lem:basic} for $F=L$.

\emph{Integral membership.} Let $K'$ be a finite layer of the cyclotomic $\Z_p$-extension of $K$ and $F=LK'\in\mathcal K_T$, which is unramified outside $\mathcal S_T$. By \cref{lem:basic}(i), $c_F=\mathcal X_F(\mathfrak z_F)$ for some $\mathfrak z_F\in\det^{-1}_{\OO[\Gal(F/K)]}\mathcal C_F$.

\emph{The element $\mathfrak z_F$ is a basis.} The results of Burungale and Flach are stated for a Hecke character and a multiple $\mathfrak f$ of its conductor for which $\OK^\times\to(\OK/\mathfrak f)^\times$ is injective \cite[\S\S3.2--3.3]{BF}, which holds for $\mathfrak f=\mathfrak f_D\prod_{q\in T}q$ (\cref{lem:localD}($\psi$)). By Rohrlich's theorem \cite[p.~409]{Rohrlich84}, applied to the newform of $E$ and the set $\{p\}$, which does not meet its level, $L(E,\bar\nu,1)\ne0$ for all but finitely many Dirichlet characters $\nu$ of $p$-power order and conductor; fix such a $\nu$, of order $p^j$ with $j\ge1$; composed with the norm, $\nu$ is a character of $\Gal(K'/K)$ for a finite layer $K'$ of the cyclotomic $\Z_p$-extension of $K$, and $L(E,\bar\nu,1)$ is the value of the corresponding twist of $\psi_D$. Every non-trivial subextension of $L/K$ ramifies at $q$ while $K'/K$ is unramified there, so $\Gal(F/K)=G\times\Gal(K'/K)$. Let $\mathrm{sp}_\nu$ be the specialization of $\OO[\Gal(F/K)]$ that is trivial on $G$ and sends $h\in\Gal(K'/K)$ to $\nu(h)^{-1}$. At this character the value with both Euler factors at $q$ removed is non-zero. By \cref{lem:basic}(ii), $(\mathrm{sp}_\nu)_*(c_F)=\mathcal X(\mathfrak b)$ for a basis $\mathfrak b$ of the specialized determinant module, and by \cref{lem:basic}(i), $\mathcal X(\mathrm{sp}_\nu(\mathfrak z_F))=(\mathrm{sp}_\nu)_*(c_F)$. As $\mathcal X$ is injective on the specialized determinant module, $\mathrm{sp}_\nu(\mathfrak z_F)=\mathfrak b$ is a basis; as $\OO[\Gal(F/K)]$ is local and $\mathrm{sp}_\nu$ maps its maximal ideal into that of $\OO'$, $\mathfrak z_F$ is a basis. Projecting from $\Gal(F/K)$ to $G$ sends $\mathfrak z_F$ to a basis $\mathfrak z$ of the determinant module over $R$ and $c_F$ to $c_L$, by corestriction, since $p$ lies in $\mathcal S_T$ and both primes above $q$ are omitted at both levels. Hence $c_L=\mathcal X_L(\mathfrak z)$ with $\mathfrak z$ a basis.

\emph{The Fitting ideal.} Let $\mathcal M$ be the square matrix with rows $\partial$ and the row representing $J\circ\varrho_T\circ\loc_p$. At the finite places of $\mathcal S_T$ other than $p$ the local complexes vanish by (L1), and outside $\mathcal S_T$ the Kummer condition at a good place prime to $p$ is the unramified one; so the fiber of $\mathcal C_L\to R[-1]$ defined by this row is the Selmer complex with Kummer conditions everywhere, and by Poitou--Tate duality \cite[I, Thm.~4.10]{Milne} (compare the description of Selmer groups in the proof of \cite[Prop.~2.1]{BF}) the cokernel of $\mathcal M$ is the Pontryagin dual of $\Sel_{p^\infty}(E/L)$, with $G$ acting as stated in (ii) and $\alpha\in\OO$ acting by composition with $[\bar\alpha]$, since $[\bar\alpha]$ is adjoint to $[\alpha]$ for the Weil pairing. Expanding $\det\mathcal M$ along its last row and using that $\mathfrak z$ is a basis gives $J(\varrho_T(\loc_pc_L))=\text{unit}\cdot\det\mathcal M$, so by (i) the Fitting ideal of this cokernel is $(J(A_q^{(w)}))$. Applying $J$, which conjugates the action of $\OO$ on a module and the Fitting ideal with it, gives $\Fitt_R(\Sel_{p^\infty}(E/L)^\vee)=(A_q^{(w)})$ for the action in (ii).
\end{proof}

\subsection{The order of vanishing}\label{sec:order}

\begin{lemma}\label{lem:BDhyp}
For a set $T$ of one or two admissible primes, the curve $E$, the extension $L_T/K$ and the prime $p$ satisfy Assumptions 2.11 and 2.15 of Bertolini and Darmon \cite{BDDuke}. In particular $E(L_T)[p]=0$ and restriction is an isomorphism $\Sel_p(E/K)\to\Sel_p(E/L_T)^{G_T}$ \cite[Lemmas~2.12 and 2.19]{BDDuke}.
\end{lemma}

\begin{proof}
Assumption 2.11 asks that $p\nmid2\,\#(E/E^0)$, that $E$ have good reduction above $p$, and that the image of $\Gal(\bar K/K)$ in $\operatorname{Aut}(E[p])\cong\GL_2(\F_p)$ contain a Cartan subgroup. The component groups have order at most $4$ (\cref{lem:localD}(b)), the reduction above $p$ is good (\cref{lem:localD}(d)), and the image is $(\OK/p)^\times$ (\cref{lem:localD}(c)), a Cartan subgroup, split or not according as $p$ splits or is inert. Assumption 2.15, the surjectivity of the local norms, holds by Mazur's criterion \cite[Prop.~2.16]{BDDuke}: the primes ramified in $L_T$ are the $\lambda_q,\bar\lambda_q$ with $q\in T$, of residue characteristic $q\ne p$ and residue field $\F_q$, and $p\nmid\#E(\F_q)$.
\end{proof}

For a single conductor $q$ the derived heights of Bertolini and Darmon \cite[Thm.~3.18]{BDDuke} are defined for $L_q/K$; we write $\langle\ ,\ \rangle_1$ for the first, a pairing on $\Sel_p(E/K)$ with values in $I/I^2$, which we identify with $\F_p$ by $t\mapsto1$. Its null space is
\[
\Sel^{(2)}=\{\mathfrak c\in\Sel_p(E/K):\mathfrak c=t\tilde{\mathfrak c}\text{ for some }\tilde{\mathfrak c}\in\Sel_p(E/L_q)\}.
\]

\begin{lemma}\label{lem:fitt}
Let $\kappa$ be a field of characteristic $p$, $G$ a finite abelian $p$-group, $R=\kappa[G]$ and $I$ its augmentation ideal.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item If $Z$ is a finitely generated $R$-module and $s_Z=\dim_\kappa Z/IZ$, then $\Fitt_R(Z)\subset I^{s_Z}$.
\item Let $G=\langle g\rangle$ be cyclic of order $p$, $t=g-1$, and let $Y$ be a finite-dimensional $R$-module with $s=\dim_\kappa Y^G$. Then $\Fitt_R(Y^\vee)=(t^\rho)$ with $\rho=\dim_\kappa Y\ge s$, with the convention $t^\rho=0$ for $\rho\ge p$; and $\rho=s$ if and only if $Y^G\cap tY=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The ring $R$ is local with maximal ideal $I$. By Nakayama's lemma $Z$ has a presentation $R^{s_Z}\to Z\to0$ whose kernel is generated by elements with all coordinates in $I$, so $\Fitt_R(Z)$ is generated by maximal minors of a matrix with entries in $I$, which lie in $I^{s_Z}$ (it is zero if there are fewer than $s_Z$ relations).
(ii) Here $R=\kappa[t]/(t^p)$, whose ideals are the $(t^\rho)$, and $Y\cong\bigoplus_{j=1}^{s}R/(t^{\rho_j})$ with $1\le \rho_j\le p$, the number of summands being $\dim_\kappa Y[t]=s$. The dual of $R/(t^{\rho_j})$ is again cyclic of length $\rho_j$, since $\iota$ maps $t$ to a unit multiple of $t$; so $\Fitt_R(Y^\vee)=(t^{\rho})$ with $\rho=\sum_j\rho_j=\dim_\kappa Y\ge s$, and $\rho=s$ exactly when every $\rho_j$ is $1$, that is, when $Y[t]\cap tY=0$.
\end{proof}

\begin{lemma}\label{lem:control}
Let $T$ be a set of one or two admissible primes, $H$ a subgroup of $G_T$ and $F'\subset L_T$ its fixed field. Restriction is an isomorphism $\Sel_p(E/F')\to\Sel_p(E/L_T)^H$, and, if $p$ splits in $K$, it maps $\Sel_\fp(E/F')$ onto $\Sel_\fp(E/L_T)^H$ for each prime $\fp$ of $K$ above $p$. In particular the module $Z_T=\Sel_p(E/L_T)^\vee$ over $\F_{p^2}[G_T]$ if $p$ is inert, $Z_T=\Sel_\fp(E/L_T)^\vee$ over $\F_p[G_T]$ if $p$ splits, has $Z_T/IZ_T$ dual to the Selmer group of the same kind over $K$, and its coinvariants under $H$ are the dual of the Selmer group of the same kind over $F'$.
\end{lemma}

\begin{proof}
Since $E(L_T)[p]=0$ (\cref{lem:localD}(a)), restriction $H^1(F',E[p])\to H^1(L_T,E[p])^H$ is an isomorphism, and so is its part on which $\OK$ acts through $\OK/\fp$ when $p$ splits. At the places above $2D$ and above $T$ the local groups $H^1$ vanish over $F'$ and over $L_T$: by (L1) if $p$ is inert; if $p$ splits, by \cref{lem:localD}(b) above $2D$, and above $T$ because Frobenius acts on $E[p]$ by $\psi_D(\lambda_q)$ or $\psi_D(\bar\lambda_q)$, neither of which is $1$ modulo $\fp$ or $\bar\fp$, as the norm of $1-\psi_D(\lambda_q)$ is $\#E(\F_q)$, so that the argument given for (L1) applies. At the places not above $2D$, $T$ or $p$, $L_T/F'$ is unramified, so a class is unramified at a place exactly when its restriction is. At $p$, if $p$ is inert, both fields split completely, so the Kummer conditions correspond. If $p$ splits, let $v$ be a place of $F'$ above $p$ and $w$ a place of $L_T$ above $v$; both completions are unramified over $\Q_p$ of $p$-power degree, which is all that the proof of \cref{prop:splitfitt}(ii) uses of $L_w$. So above $\fp$ the part of the Kummer image on which $\OK$ acts through $\OK/\fp$ is all of $H^1(F'_v,E[\fp])$, respectively $H^1(L_{T,w},E[\fp])$; above $\bar\fp$ it is zero in both, and restriction $H^1(F'_v,E[\fp])\to H^1(L_{T,w},E[\fp])$ is injective because $E[\fp](L_{T,w})=0$. Hence the $\fp$-parts of the Kummer conditions correspond, and so, exchanging $\fp$ and $\bar\fp$, do the Kummer conditions.
\end{proof}

\begin{lemma}\label{lem:tau}
Let $\operatorname{rank}E(\Q)=2$. Put $s=\dim_{\F_p}\Sel_\fp(E/K)$ if $p$ splits in $K$, and $s=\dim_{\F_{p^2}}\Sel_p(E/K)$ if $p$ is inert, where $\Sel_\fp(E/K)$ is the part of $\Sel_p(E/K)$ on which $\OK$ acts through $\OK/\fp$. Then $s=2+\dim_{\F_p}\Sha(E/\Q)[p]$, and if $\Sha(E/\Q)[p]=0$ then $\Sel_p(E/K)=E(K)/p$.
\end{lemma}

\begin{proof}
The Kummer sequence $0\to E(K)/p\to\Sel_p(E/K)\to\Sha(E/K)[p]\to0$ is exact. As $E(K)[p]=0$, $E(K)/p$ has dimension $4$ over $\F_p$ (\cref{sec:curves}). For odd $p$, restriction and corestriction identify $\Sha(E/K)[p]$ with the sum of $\Sha(E/\Q)[p]$ and the same group for the twist of $E$ by $K/\Q$, which is isomorphic to $E$. So $\dim_{\F_p}\Sel_p(E/K)=4+2\dim_{\F_p}\Sha(E/\Q)[p]$. If $p$ is inert this is $2s$. If $p$ splits, complex conjugation, which satisfies $c\circ[i]=[-i]\circ c$, exchanges the parts of $\Sel_p(E/K)$ on which $\OK$ acts through $\OK/\fp$ and through $\OK/\bar\fp$, so each has half the dimension.
\end{proof}

\begin{proposition}\label{prop:order}
Let $q$ be admissible, $\fP$ a prime of $L_q$ above $p$, and $s$ as in \cref{lem:tau} (defined without any hypothesis on the rank).
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item Let $Y=\Sel_\fp(E/L_q)$ and $\kappa=\F_p$ if $p$ splits, and $Y=\Sel_p(E/L_q)$ and $\kappa=\F_{p^2}$ if $p$ is inert. Then $\ord_t(A_q\bmod\fP)=\dim_\kappa Y$ if $\dim_\kappa Y<p$, and $A_q\equiv0\bmod\fP$ otherwise. Moreover $\dim_\kappa Y\ge s$, with equality if and only if $Y^{G_q}\cap tY=0$; in particular $\ord_t(A_q\bmod\fP)\ge s$, and $A_q\equiv0\bmod\fP$ if $s\ge p$.
\item If $\operatorname{rank}E(\Q)=2$ and $\Sha(E/\Q)[p]=0$, then $M_0(A_q)=M_1(A_q)=0$, and $M_2(A_q)\ne0$ if and only if $\langle\ ,\ \rangle_1$ is non-degenerate on $E(K)/p$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $G=G_q$, and let $Y$ and $\kappa$ be as in (i), so that $Y$ is a module over $\kappa[G]$. By \cref{lem:BDhyp}, and by taking the parts on which $\OK$ acts through $\OK/\fp$ when $p$ splits, $Y^G$ is $\Sel_\fp(E/K)$, respectively $\Sel_p(E/K)$, of dimension $s$. By \cref{prop:splitfitt}(ii), respectively by \cref{prop:inertfitt}(ii) reduced modulo $p$, the residue of $A_q$ at $\fP$ generates $\Fitt(Y^\vee)$ after extension of scalars; for the reduction we use that Fitting ideals commute with base change and that $\Sel_{p^\infty}(E/L_q)[p]=\Sel_p(E/L_q)$, which follows from the Kummer sequences since $E(L_q)[p]=0$. By \cref{lem:fitt}(ii) this ideal is $(t^\rho)$ with $\rho=\dim_\kappa Y\ge s$, where $t^\rho=0$ for $\rho\ge p$ and $\rho=s$ exactly when $Y^G\cap tY=0$. For a field $k$, a generator of the ideal $(t^\rho)$ of $k[t]/(t^p)$ with $\rho<p$ has $\ord_t$ equal to $\rho$, and $\iota$ maps $t$ to a unit multiple of $t$; this gives (i).

For (ii), $s=2<p$ and $\Sel_p(E/K)=E(K)/p$ by \cref{lem:tau}, so by \cref{lem:fitt}(ii) $M_0(A_q)=M_1(A_q)=0$, and $M_2(A_q)\ne0$ if and only if $Y^G\cap tY=0$. If $p$ is inert, $Y^G\cap tY=\Sel^{(2)}$, the null space of $\langle\ ,\ \rangle_1$. If $p$ splits, $Y^G\cap tY$ is the part of $\Sel^{(2)}$ on which $\OK$ acts through $\OK/\fp$, since $\OK$ acts on $\Sel_p(E/L_q)$ commuting with $G$. Complex conjugation $c$ acts on $\Sel_p(E/L_q)$, because $L_q/\Q$ is Galois, with $c\,t\,c^{-1}=\sigma_q^{-1}-1=-\sigma_q^{-1}t$; so it preserves $\Sel^{(2)}$ and exchanges its two parts, and the part on which $\OK$ acts through $\OK/\fp$ vanishes exactly when $\Sel^{(2)}=0$. In both cases $M_2(A_q)\ne0$ if and only if $\langle\ ,\ \rangle_1$ is non-degenerate on $E(K)/p$.
\end{proof}

\begin{corollary}\label{cor:criterion}
Let $\operatorname{rank}E(\Q)=2$ and let $q$ be admissible. If $A_q\bmod\fP\notin(t^3)$ for one prime $\fP$ of $L_q$ above $p$, then $\Sha(E/\Q)[p]=0$. If $\Sha(E/\Q)[p]\ne0$, then $M_0(A_q)=M_1(A_q)=M_2(A_q)=0$ at every prime above $p$.
\end{corollary}

\begin{proof}
By \cref{lem:tau}, $s\ge3$ if $\Sha(E/\Q)[p]\ne0$, and then $\ord_t(A_q\bmod\fP)\ge3$ by \cref{prop:order}(i).
\end{proof}

\section{Derived heights and the tame pairing}\label{sec:heights}

This section identifies, up to sign, the first derived height of Bertolini and Darmon at $[i]P_1$ and $P_2$ with the tame pairing (\cref{thm:tan}), and shows that $j_q\ne0$ for a proportion $1-1/p$ of the admissible primes (\cref{thm:cheb}). Throughout this section $\operatorname{rank}E(\Q)=2$, $P_1,P_2$ is the basis of $E(\Q)$ modulo torsion fixed in \cref{sec:curves}, and $p\ge5$ is a prime with $p\nmid2D$, split or inert in $K$. Each admissible prime $q$ comes with the data $b$, $\lambda=(q,i-b)$, $g$ and $\sigma_q$ of \cref{sec:ringclass}. Put
\[
X_1=2[i]P_1,\qquad X_2=2P_2 .
\]
Since $E(K)\otimes\Z_p$ is free over $\OK\otimes\Z_p$ with basis $P_1,P_2$ and $E(K)[p]=0$, the group $E(K)/pE(K)$ is free over $\OK/p$ with basis $X_1,X_2$.

\subsection{The tame pairing}\label{sec:tamepairing}

Let $z=-x/y$, a uniformizer at the origin $O$ of $E$. Let $\Psi_p$ be the $p$-division polynomial of $E$, as in the proof of \cref{lem:AT}: since $p$ is odd it is a polynomial in $x$ with integer coefficients and leading term $p\,x^{(p^2-1)/2}$, so $\Psi_p(-W)=\Psi_p(W)$. It is the function $F_p$ of Silverman \cite[Def.~1]{SilvermanDiv}, the rational function on $E$ with divisor $[p]^*(O)-p^2(O)$ and $\big(z^{p^2}\Psi_p/[p](z)\big)(O)=1$, where $[p](z)$ is the power series of multiplication by $p$ on the formal group; since $[p](z)=pz+O(z^2)$, the normalization says $(z^{p^2-1}\Psi_p)(O)=p$.

Let $q$ be admissible and $v\in\{\lambda,\bar\lambda\}$. Then $K_v=\Q_q$, with residue field $\OK/v=\F_q$, and $E$ has good reduction at $v$. Multiplication by $p$ is bijective on $E(K_v)$: it is bijective on the kernel of reduction, where $[p](z)=pz+O(z^2)$ with $p$ a unit, and on $\tilde E(\F_q)$, whose order is prime to $p$. So every $X\in E(K)$ has a unique point $Y_v(X)\in E(K_v)$ with $pY_v(X)=X$. For $X\in E(K)$ of infinite order the denominator ideal of $x(X)$ is a square (at a prime $v'$ where $x(X)$ is not integral, $v'(x(X))=-2v'(z(X))$), and we let $\mathfrak d_X\in\OK$ be a generator of its square root; it is determined up to a unit.

The valuation of $\Psi_p(Y_v(X))/\mathfrak d_X$ is divisible by $p$. Indeed, if $X$ reduces to $O$ at $v$, then so does $Y_v(X)$, and $v(z(Y_v(X)))=v(z(X))=v(\mathfrak d_X)>0$; as $z^{p^2-1}\Psi_p$ is a power series in $z$ with integral coefficients and constant term $p$, $v(\Psi_p(Y_v(X))/\mathfrak d_X)=-p^2v(\mathfrak d_X)$. Otherwise $Y_v(X)$ reduces to a point of $\tilde E(\F_q)$ that is neither $O$ nor of order $p$, so $\Psi_p(Y_v(X))$ and $\mathfrak d_X$ are units. For $u\in K_v^\times$ with $p\mid v(u)$, let $\log_v(u)\in\Z/p$ be the discrete logarithm to the base $g$ of the residue of $uq^{-v(u)}$ in $\F_q^\times$, taken modulo $p$. It is additive, it vanishes on $p$-th powers, and it vanishes on the units of $\OK$, whose residues have order dividing $4$, prime to $p$.

\begin{definition}\label{def:jq}
For $X\in E(K)$ of infinite order put
\[
\mathfrak h_q(X)=\log_\lambda\frac{\Psi_p(Y_\lambda(X))}{\mathfrak d_X}-\log_{\bar\lambda}\frac{\Psi_p(Y_{\bar\lambda}(X))}{\mathfrak d_X}\in\Z/p,
\]
and define the \emph{tame pairing} at $q$ by
\[
j_q=\tfrac14\big(\mathfrak h_q(X_1+X_2)-\mathfrak h_q(X_1)-\mathfrak h_q(X_2)\big)\in\F_p .
\]
\end{definition}

By the remarks above $j_q$ does not depend on the choice of the generators $\mathfrak d_X$. It depends on $b$ and $g$ only through $\sigma_q$: replacing $g$ by $g^u$ replaces $\sigma_q$ by $\sigma_q^u$ and $j_q$ by $u^{-1}j_q$, and replacing $b$ by $-b$ exchanges $\lambda$ and $\bar\lambda$, replaces $\sigma_q$ by $\sigma_q^{-1}$ and $j_q$ by $-j_q$. The points $X_1,X_2$ are doubled so that they lie on the identity component of the N\'eron model at the odd primes dividing $D$, which the proof of \cref{thm:tan} uses; the factor $\frac14$ undoes the doubling. Up to sign, $j_q$ is the value at $[i]P_1$ and $P_2$ of the $p$-part of the canonical height pairing of Mazur and Tate \cite{MazurTate83} for $L_q/K$: by \cref{thm:tan} it is the first derived height of Bertolini and Darmon, which is that pairing by \eqref{eq:normresidue} and Tan's description of it \cite[Def.~2.6 and Lemma~2.4]{Tan}, extended $\Z_p$-linearly from the subgroup of index prime to $p$ on which it is defined, as in the comparison with Tan's conjecture after \cref{que:constant} (for the layers of a $\Z_p$-extension Bertolini and Darmon prove this in \cite[\S2.2 and Thm.~2.8]{BDAJM}; see also \cite[\S3.4.1]{BDDuke}).

\begin{theorem}\label{thm:cheb}
The admissible primes have positive natural density, and among them those with $j_q\ne0$ have relative natural density $1-1/p$. In particular there are infinitely many admissible primes $q$ with $j_q\ne0$.
\end{theorem}

\begin{proof}
We write $j_q$ as a discrete logarithm at $\lambda$ \eqref{eq:jlambda}, read it off from the Frobenius at $\lambda$ in a Kummer extension generated by $p$-th roots of the values of $\Psi_p$ at the points $Y$ with $pY=\pm X_1+X_2$, and count with Chebotarev's density theorem.

\emph{Reduction to $\lambda$.} Let $c$ be complex conjugation and $X_\pm=\pm X_1+X_2$. As $P_1,P_2$ are rational and $c\circ[i]=[-i]\circ c$, we have $cX_1=-X_1$, $cX_2=X_2$ and $cX_+=X_-$. Since $x(X_1)$ and $x(X_2)$ are rational we may take $\mathfrak d_{X_1},\mathfrak d_{X_2}\in\Z$, and we take $\mathfrak d_{X_-}=c(\mathfrak d_{X_+})$. Conjugation induces an isomorphism $K_\lambda\to K_{\bar\lambda}$ which is the identity on the common residue field $\F_q$, so $\log_{\bar\lambda}\circ c=\log_\lambda$; it maps $Y_\lambda(X)$ to $Y_{\bar\lambda}(cX)$, and $\Psi_p$ is even with rational coefficients. Hence $\mathfrak h_q(X_1)=\mathfrak h_q(X_2)=0$ and
\begin{equation}\label{eq:jlambda}
4j_q=\log_\lambda\left(\frac{\Psi_p(Y_\lambda(X_+))\,\mathfrak d_{X_-}}{\Psi_p(Y_\lambda(X_-))\,\mathfrak d_{X_+}}\right).
\end{equation}

\emph{Translates of the division polynomial.} Let $V=E[p]$ and $F_0=K(V)$, which contains the group $\mu_p$ of $p$-th roots of unity by the Weil pairing. For each $t\in V$ there is $\Lambda_t\in F_0(E)^\times$ with
\begin{equation}\label{eq:Lambda}
\Lambda_t(W)^p=\Psi_p(W+t)/\Psi_p(W).
\end{equation}
Put $\Lambda_0=1$. For $t\ne0$ the right side of \eqref{eq:Lambda} has divisor $p^2\big((O)-(-t)\big)$, and $p\big((O)-(-t)\big)$ is principal because $pt=O$; let $\Lambda_t$ have this divisor and the value $-1$ at $W_0=-t/2\in V$. The quotient $\Psi_p(W+t)/\Psi_p(W)$ has the same divisor as $\Lambda_t^p$ and also the value $-1$ at $W_0$: numerator and denominator vanish to order one there, and for $W=W_0+U$ the numerator is $\Psi_p(-W_0+U)=\Psi_p(W_0-U)$, because $W_0+t=-W_0$ and $\Psi_p$ is even. As $(-1)^p=-1$, the two sides of \eqref{eq:Lambda} have the same value at $W_0$, hence agree. The divisor and the value at $W_0$ are fixed by $\Gal(\bar K/F_0)$, so $\Lambda_t$ is defined over $F_0$. For $t,s\in V$ the function
\[
\{t,s\}=\frac{\Lambda_t(W)\,\Lambda_s(W+t)}{\Lambda_s(W)\,\Lambda_t(W+s)}
\]
has $p$-th power $1$ by \eqref{eq:Lambda}, so it is a constant in $\mu_p$. On the $p$-dimensional space of functions $v$ on $E$ over $\bar K$ with $\operatorname{div}(v)\ge-p(O)$, the operators $(\mathcal U_tv)(W)=v(W+t)/\Lambda_t(W)$ act, since $\operatorname{div}(\mathcal U_tv)+p(O)$ is the translate by $-t$ of $\operatorname{div}(v)+p(O)$. One computes $\mathcal U_s\mathcal U_t=\{t,s\}\,\mathcal U_t\mathcal U_s$, and $\mathcal U_t\mathcal U_s$ is a scalar multiple of $\mathcal U_{t+s}$, because the corresponding functions have the same $p$-th power. Hence $\{\ ,\ \}$ is bimultiplicative and alternating. It is not trivial: otherwise the $\mathcal U_t$ commute and have a common eigenvector $v\ne0$, and the effective divisor $\operatorname{div}(v)+p(O)$, of degree $p$, is invariant under the $p^2$ translations by $V$, which act freely on the points of $E$.

\emph{Division points.} Fix $Y_1,Y_2\in E(\bar K)$ with $pY_1=X_1$, $pY_2=X_2$, and let $F_1=F_0(Y_1,Y_2)$. The map
\begin{equation}\label{eq:divisionfield}
\Gal(F_1/F_0)\longrightarrow V^2,\qquad h\longmapsto(hY_1-Y_1,\ hY_2-Y_2)
\end{equation}
is an injective homomorphism; we show that it is onto. Its image $J$ is a subgroup stable under the action of $\Gal(F_0/K)$ on $V^2$, because $X_1,X_2$ are $K$-rational. By \cref{lem:localD}(c) this action is through all of $(\OK/p)^\times$, whose span over $\F_p$ is $\OK/p$; so $J$ is an $\OK/p$-submodule of $V^2$, which is free of rank two over $\OK/p$. If $J\ne V^2$, there is a non-zero $\OK/p$-linear map $V^2\to V$ vanishing on $J$ (if $p$ splits, $J$ is the sum of its two components, and one of them is proper); it has the form $(u,u')\mapsto[\alpha]u+[\alpha']u'$ with $\alpha,\alpha'\in\OK$ not both divisible by $p$. Then $[\alpha]Y_1+[\alpha']Y_2$ lies in $E(F_0)$, and applying the trace from $F_0$ to $K$ gives $[F_0:K]\big([\alpha]X_1+[\alpha']X_2\big)\in pE(K)$. As $[F_0:K]=\#(\OK/p)^\times$ is prime to $p$, this contradicts the freeness of $E(K)/pE(K)$ on $X_1,X_2$.

\emph{The Kummer extension.} The values $\Psi_p(Y)/\mathfrak d_{X_\pm}$ for $pY=X_\pm$ are finite and non-zero, as $Y$ has infinite order. Let $F_2$ be the field generated over $F_1$ by all their $p$-th roots. It is Galois over $\Q$, because conjugation exchanges $X_+$ and $X_-$ and their chosen denominators. Put $\mathcal G=\Gal(F_2/K)$, and call $\varphi\in\mathcal G$ \emph{good} if it fixes $\mu_p$ and $\varphi-1$ is invertible on $V$. Each of the sets $\{Y:pY=X_\pm\}$ is a principal homogeneous space under $V$, so a good $\varphi$ fixes exactly one point $Y_\pm$ in it, and we put
\[
\Phi(\varphi)=\frac{\varphi(\rho_+)/\rho_+}{\varphi(\rho_-)/\rho_-}\in\mu_p,\qquad \rho_\pm^p=\Psi_p(Y_\pm)/\mathfrak d_{X_\pm};
\]
this does not depend on the choice of the roots $\rho_\pm$, since $\varphi$ fixes $\mu_p$. The good elements form a non-empty set $\mathcal G^{\mathrm{good}}$: it contains the lifts of the element of $\Gal(F_0/K)$ acting as $-1$ on $V$ (\cref{lem:localD}(c)), which acts trivially on $\mu_p$ since $\Gal(F_0/K)$ acts on $\mu_p$ through the determinant.

\emph{Frobenius at $\lambda$.} Let $q$ be admissible. Then $F_2$ is unramified above $\lambda$: $V$ and $\mu_p$ are unramified at $q$; over $K_\lambda$ the points $Y$ with $pY=X$ are the $Y_\lambda(X)+t$ with $t\in V$; $\Psi_p(Y_\lambda(X_\pm))/\mathfrak d_{X_\pm}$ has valuation divisible by $p$, so its $p$-th roots generate an unramified extension of $K_\lambda$; and $\Psi_p(Y_\lambda(X)+t)=\Lambda_t(Y_\lambda(X))^p\,\Psi_p(Y_\lambda(X))$ with $\Lambda_t(Y_\lambda(X))\in K_\lambda(V)$. Let $\varphi\in\mathcal G$ be the Frobenius of a prime $\mathfrak Q$ of $F_2$ above $\lambda$. It is good, since $q\equiv1\bmod p$ and $\tilde E(\F_q)[p]=0$, and in the embedding of $F_2$ into $\bar K_\lambda$ defined by $\mathfrak Q$ its fixed points are $Y_\lambda(X_\pm)$. For a $p$-th root $\rho$ of $y\in K_\lambda^\times$ with $p\mid v(y)$ we have $\varphi(\rho)/\rho\equiv(yq^{-v(y)})^{(q-1)/p}$ modulo $\mathfrak Q$. Since $u\mapsto u^{(q-1)/p}$ maps $\F_q^\times/(\F_q^\times)^p$ isomorphically onto $\mu_p(\F_q)$, \eqref{eq:jlambda} gives
\[
\Phi(\varphi)\equiv\big(g^{(q-1)/p}\big)^{4j_q}\bmod\mathfrak Q ,
\]
and since reduction modulo $\mathfrak Q$ is injective on $\mu_p$, $j_q=0$ if and only if $\Phi(\varphi)=1$.

\emph{Counting.} Choose $t,s\in V$ with $\{t,s\}\ne1$ and, by \eqref{eq:divisionfield}, $\gamma_1,\gamma_2\in\Gal(F_2/F_0)$ with $\gamma_1Y_1=Y_1+t$, $\gamma_1Y_2=Y_2$, $\gamma_2Y_1=Y_1$, $\gamma_2Y_2=Y_2+s$. Let $\gamma=\gamma_1\gamma_2\gamma_1^{-1}\gamma_2^{-1}$, which fixes $F_1$. The points over $X_\pm$ are $\pm Y_1+Y_2+v$ with $v\in V$; $\gamma_1$ translates them by $\pm t$ and $\gamma_2$ by $s$. Let $\rho$ be a $p$-th root of $\Psi_p(Y)/\mathfrak d_{X_\pm}$ for such a point $Y$. By \eqref{eq:Lambda}, $\gamma_1\rho=\xi_1\Lambda_{\pm t}(Y)\rho$ and $\gamma_2\rho=\xi_2\Lambda_s(Y)\rho$ with $\xi_1,\xi_2\in\mu_p$, and as $\gamma_1,\gamma_2$ fix $F_0$, which contains $\mu_p$ and the coefficients of the functions $\Lambda$,
\[
\frac{\gamma_1\gamma_2\rho}{\gamma_2\gamma_1\rho}=\frac{\Lambda_s(Y\pm t)\,\Lambda_{\pm t}(Y)}{\Lambda_{\pm t}(Y+s)\,\Lambda_s(Y)}=\{\pm t,s\}=\{t,s\}^{\pm1}.
\]
As $\gamma_2\gamma_1\rho$ runs over all the roots over the points above $X_\pm$, $\gamma$ multiplies every root over $X_+$ by $\{t,s\}$ and every root over $X_-$ by $\{t,s\}^{-1}$. Hence $\gamma$ has order $p$, and for good $\varphi$ the element $\gamma^k\varphi$ is good with the same fixed points and $\Phi(\gamma^k\varphi)=\{t,s\}^{2k}\Phi(\varphi)$. As $p$ is odd, $\{t,s\}^2$ generates $\mu_p$, so each orbit of left multiplication by $\gamma$ on $\mathcal G^{\mathrm{good}}$ has $p$ elements, exactly one of which has $\Phi=1$.

\emph{Density.} The sets $\mathcal G^{\mathrm{good}}$ and $\{\varphi\in\mathcal G^{\mathrm{good}}:\Phi(\varphi)\ne1\}$ are unions of conjugacy classes of $\Gal(F_2/\Q)$: conjugation by an element of $\mathcal G$ changes $\Phi$ by the action of that element on $\mu_p$, and conjugation by an element inducing $c$ on $K$ also exchanges the points over $X_+$ and $X_-$ together with their radicands, so it inverts $\Phi$ up to that action. Let $q\nmid2Dp$ be a prime unramified in $F_2$. Its Frobenius class in $\Gal(F_2/\Q)$ lies in $\mathcal G^{\mathrm{good}}$ if and only if $q$ splits in $K$, $q\equiv1\bmod p$ and $\tilde E(\F_q)[p]=0$, that is, if and only if $q$ is admissible; and then it lies in the second set if and only if $j_q\ne0$. Every admissible prime is unramified in $F_2$, by the previous paragraph and conjugation. By Chebotarev's density theorem in the form with natural density \cite[\S2.1, Th\'eor\`eme~1]{Serre81}, the admissible primes have density $\#\mathcal G^{\mathrm{good}}/(2\#\mathcal G)>0$, and those with $j_q\ne0$ have density $(1-1/p)\,\#\mathcal G^{\mathrm{good}}/(2\#\mathcal G)$.
\end{proof}

\subsection{The first derived height}\label{sec:derived}

Let $T$ be $\{q\}$ or $\{q,\ell\}$ with $q\ne\ell$ admissible, each with its data from \cref{sec:ringclass}, and let $\chi\colon G_T\to\F_p$ be a non-zero homomorphism. Let $L_\chi\subset L_T$ be the fixed field of its kernel, $G_\chi=\Gal(L_\chi/K)$, and $\sigma_\chi\in G_\chi$ the element with $\chi(\sigma_\chi)=1$. Each prime of $K$ ramified in $L_\chi$ is one of the $\lambda_q,\bar\lambda_q$ with $q\in T$ and $\chi(\sigma_q)\ne0$; it is totally ramified, with residue field $\F_q$. The proof of \cref{lem:BDhyp} therefore applies to $L_\chi$ without change: Assumptions 2.11 and 2.15 of \cite{BDDuke} hold for $E$, $L_\chi/K$ and $p$, and $E(L_\chi)[p]=0$. We write $\langle\ ,\ \rangle_1$ for the first derived height of \cite[Thm.~3.18]{BDDuke} for $L_\chi/K$, with values identified with $\F_p$ by $g-1\mapsto\chi(g)$; for $T=\{q\}$ and $\chi(\sigma_q)=1$ this is the pairing of \cref{sec:order}. Its null space on $\Sel_p(E/K)$ is $\{\mathfrak c:\mathfrak c=(\sigma_\chi-1)\tilde{\mathfrak c}\text{ for some }\tilde{\mathfrak c}\in\Sel_p(E/L_\chi)\}$, as in \cref{sec:order}. Put
\[
j_\chi=\chi(\sigma_q)\,j_q+\chi(\sigma_\ell)\,j_\ell,
\]
the second term being omitted if $T=\{q\}$.

\begin{theorem}\label{thm:tan}
On $E(K)/p$, the first derived height of $L_\chi/K$ satisfies
\[
\langle[i]P_1,P_2\rangle_1=\pm j_\chi ,
\]
with a sign that is the same for all $T$ and $\chi$. In particular, for $L_q/K$ with $t\mapsto1$, $\langle[i]P_1,P_2\rangle_1=\pm j_q$, with one sign for every admissible $q$.
\end{theorem}

\begin{proof}
We write the derived height as a sum of local Tate pairings \eqref{eq:KS}, deriving this from its definition as Bertolini and Darmon do for the layers of a $\Z_p$-extension \cite[Thm.~2.8]{BDAJM}, express it through the Poincar\'e biextension as a sum of norm-residue symbols \eqref{eq:normresidue}, and evaluate these place by place; at the places above $q$ and $\ell$ local reciprocity turns them into the discrete logarithms of \cref{def:jq}.

Write $F=L_\chi$ and $G=G_\chi$, and let $\varepsilon$ be the $2$-cocycle on $G$ with $\varepsilon(\sigma_\chi^r,\sigma_\chi^{r'})=\lfloor(r+r')/p\rfloor$ for $0\le r,r'<p$. Under the coboundary $\operatorname{Hom}(G,\Z/p)=H^1(G,\Z/p)\to H^2(G,\Z)$ it represents the image of $\chi$, and $p\varepsilon$ is the coboundary of the integer-valued cochain $\sigma_\chi^r\mapsto r$. We inflate $\varepsilon$ to $G_K=\Gal(\bar K/K)$ and use the coboundary $(d\xi)(h,h')=h\xi(h')-\xi(hh')+\xi(h)$. We regard the values of $\langle\ ,\ \rangle_1$ as elements of $G$, through $I/I^2\cong G$, $g-1\mapsto g$; the identification in the statement is then $\chi$.

\emph{The pairing as a sum of local terms.} Let $X,X'\in E(K)$. The $2$-cocycle $X\varepsilon$ on $G_K$ with values in $E(\bar K)$ has class killed by $p$, and $H^2(K,E)$ has no $p$-torsion \cite[I, Cor.~6.24]{Milne} because $K$ has no real place; so there is a continuous $1$-cochain $\xi$ on $G_K$ with $d\xi=X\varepsilon$. Its restriction to $\Gal(\bar K/F)$ is a cocycle, whose class $\mathfrak c\in H^1(F,E)^G$ transgresses to the class of $X\varepsilon$. For each place $v$ of $K$ fix a place $w$ of $F$ above it and a class $\mathfrak c_v\in H^1(K_v,E)$ restricting to the localization of $\mathfrak c$ at $w$. We show that
\begin{equation}\label{eq:KS}
\chi(\langle X,X'\rangle_1)=\pm\sum_v\,[X',\mathfrak c_v]_v ,
\end{equation}
where $[\ ,\ ]_v\colon E(K_v)\times H^1(K_v,E)\to\Q/\Z$ is the local Tate pairing, which is given on $E(K_v)/p\times H^1(K_v,E)[p]$ by the cup product of the Kummer class of the point with a lift of the class to $H^1(K_v,E[p])$, followed by the Weil pairing and the invariant \cite[Prop.~2.2]{BDDuke}; $\Z/p$ is identified with $p^{-1}\Z/\Z$, and the sign depends only on the conventions; with those of \cite{BDDuke} recalled below it is $+$. The class $\mathfrak c_v$ exists and is unique: restriction $H^1(K_v,E)\to H^1(F\otimes_KK_v,E)^G$ is an isomorphism \cite[Lemma~2.18]{BDDuke}, and $H^1(F\otimes_KK_v,E)=\bigoplus_{w'\mid v}H^1(F_{w'},E)$ is induced from the $\Gal(F_w/K_v)$-module $H^1(F_w,E)$, so its $G$-invariants map isomorphically to $H^1(F_w,E)^{\Gal(F_w/K_v)}$. Changing $\xi$ by a global $1$-cocycle changes the $\mathfrak c_v$ by the localizations of a global class, and the sum by zero, by global reciprocity. When $F$ is a layer of a $\Z_p$-extension, \eqref{eq:KS} is \cite[Thm.~2.8]{BDAJM}, whose right side is a sum of local Tate pairings of the same form. That theorem is stated only for such layers, and $F$ is not one, being ramified at primes not above $p$; so we derive \eqref{eq:KS} from the definition of $\langle\ ,\ \rangle_1$.

\emph{The definition.} Let $N=\sum_{r=0}^{p-1}\sigma_\chi^r$ and $\mathcal D=\sum_{r=0}^{p-1}r\,\sigma_\chi^r$ in $\F_p[G]$, so that $(\sigma_\chi-1)\mathcal D=-N$. Choose a set $S$ of places of $K$ admissible for $(E,F/K,p)$ \cite[Def.~2.22 and Lemma~2.23]{BDDuke}, and let $H^1_S(F,E[p])$ be the group of classes whose image in $H^1(F_{w'},E)$ vanishes at every place $w'$ above a place not in $S$ \cite[Def.~2.24]{BDDuke}. For $P,Q\in E(K)$ let $\kappa_Q\in H^1(K,E[p])$ be the Kummer class of $Q$; choose $\mathbf a\in\bigoplus_{v\in S}E(F\otimes_KK_v)/p$ whose corestriction is the image of $P$ in $\bigoplus_{v\in S}E(K_v)/p$, and $\mathbf b\in H^1_S(F,E[p])$ with $N\mathbf b=\res\kappa_Q$, that is, $\cor\mathbf b=\kappa_Q$, restriction being injective as $E(F)[p]=0$. Then $\langle P,Q\rangle_1$ is the class modulo $I^2$ of $-\sum_r\langle\mathbf a,\sigma_\chi^r\mathbf b\rangle_F\,\sigma_\chi^r$, an element of $I$, where $\langle\ ,\ \rangle_F$ is the sum over the places $w'$ of $F$ of the pairings on $H^1(F_{w'},E[p])$ given by the cup product, the Weil pairing and the invariant, $\mathbf a$ entering through the Kummer map \cite[Def.~2.9 and \S3.4.1]{BDDuke}. As $\sigma_\chi^r\equiv1+r(\sigma_\chi-1)$ modulo $I^2$, $\chi(\langle P,Q\rangle_1)=-\langle\mathbf a,\mathcal D\mathbf b\rangle_F$. Let $\eta\in H^1(F,E)$ be the image of $\mathcal D\mathbf b$. It is fixed by $G$, since $(\sigma_\chi-1)\mathcal D\mathbf b=-\res\kappa_Q$ and $\kappa_Q$ maps to $0$ in $H^1(K,E)$; it is killed by $p$, and it vanishes at the places above those not in $S$. Let $\eta_v\in H^1(K_v,E)$ restrict to the localization of $\eta$ at $w$, so that $\eta_v=0$ for $v\notin S$. By the description of $[\ ,\ ]_v$ above and the projection formula \cite[Prop.~2.8(2)]{BDDuke}, $\langle\mathbf a,\mathcal D\mathbf b\rangle_F=\sum_v[P,\eta_v]_v$, so $\chi(\langle P,Q\rangle_1)=-\sum_v[P,\eta_v]_v$. We show below that for $X=Q$ the cochain $\xi$ can be chosen with $\mathfrak c=-\eta$. Then $\mathfrak c_v=-\eta_v$, so $\chi(\langle P,X\rangle_1)=\sum_v[P,\mathfrak c_v]_v$, and with $P=X'$ the symmetry of $\langle\ ,\ \rangle_1$ \cite[Thm.~3.18(1)]{BDDuke} gives \eqref{eq:KS}.

\emph{The class $-\eta$.} Define $\nu\colon G_K\to\{0,\dots,p-1\}$ by $h|_F=\sigma_\chi^{\nu(h)}$, choose $Q_1\in E(\bar K)$ with $pQ_1=Q$, and let $\kappa(h)=hQ_1-Q_1$, a cocycle representing $\kappa_Q$. Let $\mathrm{Ind}=\F_p[G]\otimes_{\F_p}E[p]$, with $h\in G_K$ acting by $h(g\otimes Y)=h|_Fg\otimes hY$, and for $g\in G$ let $\mathrm{pr}_g\colon\mathrm{Ind}\to E[p]$ take the coefficient of $g$. Sending $m$ to the function $h\mapsto\mathrm{pr}_1(hm)$ identifies $\mathrm{Ind}$ with the module induced from the $\Gal(\bar K/F)$-module $E[p]$, so by Shapiro's lemma \cite[II, Prop.~1.11 and Example~1.27(a)]{MilneCFT} there is $x\in H^1(K,\mathrm{Ind})$ with $\mathrm{pr}_{1*}\res x=\mathbf b$. The class $\res x$ is fixed by $G$ \cite[II, Example~1.27(d) and Remark~1.28(b)]{MilneCFT}, and $\tilde g\circ\mathrm{pr}_1\circ\tilde g^{-1}=\mathrm{pr}_g$ for a lift $\tilde g\in G_K$ of $g\in G$; hence $\mathrm{pr}_{g*}\res x=g\mathbf b$. So the augmentation $\mathrm{Ind}\to E[p]$ maps $\res x$ to $N\mathbf b=\res\kappa_Q$, and therefore maps $x$ to $\kappa_Q$. Now map $x$ to $\F_p[G]/I^2\otimes E[p]$, on which $h$ acts by $1\otimes Y+(\sigma_\chi-1)\otimes Y'\mapsto1\otimes hY+(\sigma_\chi-1)\otimes(\nu(h)hY+hY')$. The image is represented by a cocycle $h\mapsto1\otimes\kappa(h)+(\sigma_\chi-1)\otimes\beta(h)$, whose cocycle condition reads $(d\beta)(h,h')=-\nu(h)\,h\kappa(h')$; and since $\res x$ maps to $1\otimes N\mathbf b+(\sigma_\chi-1)\otimes\mathcal D\mathbf b$, the restriction of $\beta$ to $\Gal(\bar K/F)$ is a cocycle of class $\mathcal D\mathbf b$. Put $\xi=\nu Q_1-\beta+\nu\kappa$. From $\nu(h)+\nu(h')-\nu(hh')=p\,\varepsilon(h,h')$ and $p\kappa=0$ one finds $d(\nu Q_1)(h,h')=\nu(h')\kappa(h)+\varepsilon(h,h')Q$ and $d(\nu\kappa)(h,h')=-\nu(h)\,h\kappa(h')-\nu(h')\kappa(h)$, so $d\xi=Q\varepsilon$. On $\Gal(\bar K/F)$ we have $\xi=-\beta$, so this $\xi$ gives $\mathfrak c=-\eta$, which proves \eqref{eq:KS}.

\emph{Local classes from norms.} If $v$ splits in $F$, then $\varepsilon$ vanishes on $G_{K_v}\subset\Gal(\bar K/F)$ and we take for $\mathfrak c_v$ the class of $\xi|_{G_{K_v}}$. Otherwise $F_w/K_v$ is cyclic of degree $p$ with group $G$; choose $R_v\in E(F_w)$ with norm $X$ (Assumption 2.15), and let $\xi_v(h)=\sum_{k=0}^{r-1}\sigma_\chi^kR_v$ when $h\in G_{K_v}$ maps to $\sigma_\chi^r$, $0\le r<p$. Adding two such sums gives $d\xi_v=X\varepsilon$ on $G_{K_v}$, so $\xi-\xi_v$ is a cocycle on $G_{K_v}$; it agrees with $\xi$ on $G_{F_w}$, and we take for $\mathfrak c_v$ its class.

\emph{The biextension.} Let $\mathcal P$ be the Poincar\'e biextension of $E\times E$ by $\mathbb G_m$, $E$ being identified with its dual by the principal polarization, and for $X'\in E(K)$ let $\mathcal P_{X'}$ be its restriction to $E\times\{X'\}$, an extension $0\to\mathbb G_m\to\mathcal P_{X'}\to E\to0$ of commutative group varieties over $K$; we write its group law additively. With $\delta_{X'}\colon H^1(K_v,E)\to H^2(K_v,\mathbb G_m)$ the coboundary of this extension, $[X',\mathfrak c]_v=\pm\operatorname{inv}_v\delta_{X'}(\mathfrak c)$ with a sign fixed by the conventions \cite[I, Lemma~3.1, Thm.~3.2, Cor.~3.4 and Remark~3.5]{Milne}. Choose $\tilde X\in\mathcal P_{X'}(K)$ above $X$ (Hilbert's Theorem 90) and a lift $\tilde\xi$ of $\xi$ to $\mathcal P_{X'}(\bar K)$. Then $\mathcal B=d\tilde\xi-\tilde X\varepsilon$ is a $2$-cocycle with values in $\bar K^\times$: its image in $E$ is $d\xi-X\varepsilon=0$, and $\tilde X$ is rational. If $v$ splits in $F$, $\delta_{X'}(\mathfrak c_v)$ is the class of the restriction $\mathcal B_v$. Otherwise choose $\tilde R_v\in\mathcal P_{X'}(F_w)$ above $R_v$ and let $\tilde\xi_v$ be its partial sums; then $d\tilde\xi_v=(N\tilde R_v)\varepsilon$ with $N\tilde R_v=\sum_{k=0}^{p-1}\sigma_\chi^k\tilde R_v\in\mathcal P_{X'}(K_v)$ above $X$, and $\delta_{X'}(\mathfrak c_v)$ is represented by $d(\tilde\xi-\tilde\xi_v)=\mathcal B_v+(\tilde X-N\tilde R_v)\varepsilon$, where $\tilde X-N\tilde R_v\in K_v^\times$. For $y\in K_v^\times$ the class of $y\varepsilon$ is the cup product of $y$ with the coboundary of $\chi/p$, and by local class field theory \cite[III, Prop.~3.6]{MilneCFT}, $\operatorname{inv}_v(y\cup\delta\psi)=\psi(\operatorname{rec}_v(y))$ for every homomorphism $\psi\colon\Gal(F_w/K_v)\to\Q/\Z$, with $\operatorname{rec}_v$ the local reciprocity map. The local invariants of the global class $\mathcal B$ sum to zero \cite[VIII, Thm.~4.2]{MilneCFT}. With \eqref{eq:KS} this gives
\begin{equation}\label{eq:normresidue}
\chi(\langle X,X'\rangle_1)=\pm\sum_{v\text{ not split in }F}\chi\big(\operatorname{rec}_v(\tilde X-N\tilde R_v)\big),
\end{equation}
where $\operatorname{rec}_v\colon K_v^\times\to G$ is local reciprocity, sending uniformizers to arithmetic Frobenius in unramified extensions, and the sign depends only on the conventions above.

\emph{The choices.} Now take $X=X_1$ and $X'=X_2$. Let $\mathcal L$ be the line bundle of the divisor $(O)$ on $E$, $s_0$ its section with divisor $(O)$, and use $(s_0/z)(O)$ as a basis of the fiber $\mathcal L_O$. For one of the two signs of the polarization, which changes all the symbols below into their inverses, the fiber of $\mathcal P$ at $(Y,Y')$ is $\mathcal L_{Y+Y'}\otimes\mathcal L_Y^{-1}\otimes\mathcal L_{Y'}^{-1}\otimes\mathcal L_O$, its non-zero vectors forming the biextension \cite[III, App.~C, Example~C.1]{Milne}. For $Y,Y',Y+Y'\ne O$ let $\mathbf s(Y,Y')$ be the vector $s_0(Y+Y')\otimes s_0(Y)^{-1}\otimes s_0(Y')^{-1}\otimes(s_0/z)(O)$, and put
\[
\tilde X=\frac{\mathfrak d_{X_1}\mathfrak d_{X_2}}{\mathfrak d_{X_1+X_2}}\,\mathbf s(X_1,X_2)\in\mathcal P_{X_2}(K).
\]

\emph{Unramified places.} The prime $1+i$ splits completely in $F$, since its square is generated by the rational number $2$, which has trivial image under the maps \eqref{eq:classmap} for $q$ and $\ell$, and $G$ has odd order; the infinite place is complex. Let $v$ be any other place of $K$ that is unramified and not split in $F$. The Weierstrass model is minimal at $v$, since its discriminant $64D^3$ has valuation $3v(D)\in\{0,3,6,9\}$, and $X_1$, $X_2$ and $X_1+X_2$ lie on the identity component $\mathcal E^0$ of the N\'eron model at $v$: this is clear if $E$ has good reduction at $v$, and otherwise $v$ divides $D$ and the component group is killed by $2$ (\cref{lem:localD}(b)), while the three points are doubles. The biextension extends over $\mathcal E^0\times\mathcal E^0$ \cite[III, App.~C, Prop.~C.12]{Milne}, and the extension agrees with the four-factor line bundle formed from the integral model of $\mathcal L$: a generic isomorphism between them has a vertical divisor, a multiple of the irreducible special fiber, which is zero because both are rigidified along the zero section. On $\mathcal E^0$ the value $s_0(Y)$ has order $v(\mathfrak d_Y)$ relative to an integral generator of $\mathcal L_Y$, namely $v(z(Y))$ if $Y$ reduces to $O$ and $0$ otherwise; and $(s_0/z)(O)$ generates the integral fiber of $\mathcal L$ at $O$, since $z$ is a local equation of the zero section on the minimal Weierstrass model; so $\tilde X$ is an integral generator of its fiber. The integral points of the extension of $\mathcal E^0$ by $\mathbb G_m$ above $X_2$ form a smooth group scheme over the integers of $K_v$ with connected special fiber, and for the unramified extension $F_w/K_v$ of degree $p$ the norm is onto on its integral points: on the special fiber the norm $1+\mathrm{Fr}+\dots+\mathrm{Fr}^{p-1}$, with $\mathrm{Fr}$ the residual Frobenius, composed with $\mathrm{Fr}-1$ is the Lang map $\mathrm{Fr}^p-1$, which is onto, and a preimage of a point rational over the residue field of $v$ is rational over that of $w$; one then lifts successively through the powers of the maximal ideal, on whose graded pieces the norm is the surjective trace of the residue fields. Hence $\tilde X=N\tilde R_v$ for an integral $\tilde R_v$ above some $R_v\in\mathcal E^0(F_w)$ with norm $X_1$, and the term of $v$ in \eqref{eq:normresidue} is zero.

\emph{Ramified places.} Let $v\in\{\lambda_q,\bar\lambda_q\}$ with $\chi(\sigma_q)\ne0$, the case of $\ell$ being the same. Put $Y=Y_v(X_1)$ and $Y'=Y_v(X_2)$, points of $E(K_v)$. Take $R_v=Y$, whose norm is $pY=X_1$, and let $\tilde R_v$ be the vector above $(Y,X_2)$ obtained from $\mathbf s(Y,Y')$ by adding it $p$ times to itself in the second variable; it is rational over $K_v$, so $N\tilde R_v$ is its $p$-fold sum in the first variable, a vector above $(X_1,X_2)$. The isomorphism $[p]^*\mathcal L\cong\mathcal L^{\otimes p^2}$ that is the identity on the fiber at $O$ (with the basis chosen there) carries $s_0\circ[p]$ to $\Psi_p\,s_0^{p^2}$, since both have divisor $[p]^*(O)$ and by the normalization in Silverman's definition recalled above. Applied to the four factors it gives an isomorphism $(p,p)^*\mathcal P\cong\mathcal P^{\otimes p^2}$, which coincides with the one given by the two partial group laws, their ratio being an invertible function on $E\times E$, hence constant, and equal to $1$ on the axes. Therefore $\mathbf s(X_1,X_2)=\frac{\Psi_p(Y+Y')}{\Psi_p(Y)\Psi_p(Y')}\,N\tilde R_v$, and, as $Y+Y'=Y_v(X_1+X_2)$,
\[
\tilde X-N\tilde R_v=\frac{\Psi_p(Y_v(X_1+X_2))/\mathfrak d_{X_1+X_2}}{\big(\Psi_p(Y_v(X_1))/\mathfrak d_{X_1}\big)\big(\Psi_p(Y_v(X_2))/\mathfrak d_{X_2}\big)},
\]
whose valuation is divisible by $p$ (\cref{sec:tamepairing}).

\emph{Reciprocity at $q$.} For $u\in\Z_q^\times$ choose $\alpha\in\OK$ with $\alpha\equiv u\bmod\lambda_q$ and $\alpha\equiv1$ modulo $\bar\lambda_q$ and the primes above $T\smallsetminus\{q\}$. In the product formula $\prod_{v'}\operatorname{rec}_{v'}(\alpha)=1$ for $L_T/K$, the terms at $\bar\lambda_q$ and the other primes above $T$ are trivial, the term at $\lambda_q$ is $\operatorname{rec}_{\lambda_q}(u)$ because $L_T/K$ is tamely ramified, and the unramified terms give the Artin symbol of $(\alpha)$, whose image in $G_q$ is $\sigma_q^{-k}$ with $g^k\equiv u\bmod q$ by \eqref{eq:classmap}, and whose image in $G_\ell$ is trivial. So $\chi(\operatorname{rec}_{\lambda_q}(u))=\chi(\sigma_q)\log_g(u\bmod\lambda_q)$, and in the same way $\chi(\operatorname{rec}_{\bar\lambda_q}(u))=-\chi(\sigma_q)\log_g(u\bmod\bar\lambda_q)$. As $\chi(\operatorname{rec}_v(q^p))=0$, this gives $\chi(\operatorname{rec}_{\lambda_q}(y))=\chi(\sigma_q)\log_{\lambda_q}(y)$ and $\chi(\operatorname{rec}_{\bar\lambda_q}(y))=-\chi(\sigma_q)\log_{\bar\lambda_q}(y)$ whenever $p\mid v(y)$.

\emph{Conclusion.} By the last three paragraphs and \cref{def:jq}, the right side of \eqref{eq:normresidue} is $\pm\big(\chi(\sigma_q)\cdot4j_q+\chi(\sigma_\ell)\cdot4j_\ell\big)$, the terms at $\lambda_q$ and $\bar\lambda_q$ contributing, by additivity of the logarithms, $\chi(\sigma_q)\big(\mathfrak h_q(X_1+X_2)-\mathfrak h_q(X_1)-\mathfrak h_q(X_2)\big)$. Since $\langle X_1,X_2\rangle_1=4\langle[i]P_1,P_2\rangle_1$, the theorem follows. The sign is the product of the signs in \eqref{eq:KS}, in the description of the Tate pairing by the biextension, and of the choice of polarization; none of them depends on $T$ or $\chi$.
\end{proof}

\begin{lemma}\label{lem:shape}
Let $\langle\ ,\ \rangle$ be a symmetric $\F_p$-bilinear form on $E(K)/p$ such that
\begin{enumerate}
\item $\langle[\alpha]X,X'\rangle=\langle X,[\bar\alpha]X'\rangle$ for $\alpha\in\OK$, and
\item $\langle cX,cX'\rangle=-\langle X,X'\rangle$, with $c$ complex conjugation,
\end{enumerate}
and put $j=\langle[i]P_1,P_2\rangle$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For $k,k'\in\{1,2\}$, $\langle P_k,P_{k'}\rangle=\langle[i]P_k,[i]P_{k'}\rangle=\langle[i]P_k,P_k\rangle=0$, and $\langle[i]P_2,P_1\rangle=-j$. The determinant of the form in the basis $P_1,P_2,[i]P_1,[i]P_2$ is $j^4$; the form is zero if $j=0$ and non-degenerate otherwise.
\item For $T$ and $\chi$ as in \cref{thm:tan}, the first derived height of $L_\chi/K$ on $E(K)/p$ is symmetric and has the properties (a) and (b).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As $cP_k=P_k$ and $c[i]P_k=-[i]P_k$, (b) gives $\langle P_k,P_{k'}\rangle=\langle[i]P_k,[i]P_{k'}\rangle=0$, $p$ being odd. By (a) and symmetry, $\langle[i]X,X'\rangle=-\langle X,[i]X'\rangle=-\langle[i]X',X\rangle$, so $\langle[i]X,X\rangle=0$ and $\langle[i]P_2,P_1\rangle=-j$. In the basis $P_1,P_2,[i]P_1,[i]P_2$ the only non-zero entries of the Gram matrix are $\langle P_1,[i]P_2\rangle=\langle[i]P_2,P_1\rangle=-j$ and $\langle P_2,[i]P_1\rangle=j$ and their transposes, so its determinant is $j^4$.

(ii) We use the notation of the proof of \cref{thm:tan}, with $F=L_\chi$. The first derived height is symmetric and bilinear \cite[Thm.~3.18]{BDDuke}; on $E(K)/p$ it is taken through the Kummer map. We deduce (a) from \eqref{eq:KS} and (b) from \eqref{eq:normresidue}, which hold for all $X,X'\in E(K)$.

For (a), let $\alpha\in\OK$. The endomorphism $[\alpha]$ is defined over $K$, so if $d\xi=X\varepsilon$, then $d([\alpha]\circ\xi)=([\alpha]X)\varepsilon$, and the local classes in \eqref{eq:KS} for $[\alpha]X$ are the $[\alpha]_*\mathfrak c_v$; we take $\xi$ as in the proof of \eqref{eq:KS}, so that the $\mathfrak c_v$ are killed by $p$. The dual isogeny of $[\alpha]$ is $[\bar\alpha]$: the map $\phi\mapsto\hat\phi$ is additive, reverses composition, fixes $[m]$ for $m\in\Z$ and satisfies $\hat\phi\phi=[\deg\phi]$ \cite[Thm.~III.6.2]{SilvermanAEC}, so on $\OK$ it is a ring automorphism, and it is not the identity, since $\alpha^2$ is not a positive integer for $\alpha\in\OK\smallsetminus\Z$. Hence $e_p([\alpha]S,T)=e_p(S,[\bar\alpha]T)$ for $S,T\in E[p]$ and all $\alpha\in\OK$ \cite[Prop.~III.8.2]{SilvermanAEC}. As $[\alpha]$ commutes with the Galois action, taking cup products gives $[Y,[\alpha]_*\mathfrak c]_v=[[\bar\alpha]Y,\mathfrak c]_v$ for $Y\in E(K_v)$ and $\mathfrak c\in H^1(K_v,E)[p]$, by the description of $[\ ,\ ]_v$ after \eqref{eq:KS}. So \eqref{eq:KS} gives $\chi(\langle[\alpha]X,X'\rangle_1)=\pm\sum_v[X',[\alpha]_*\mathfrak c_v]_v=\pm\sum_v[[\bar\alpha]X',\mathfrak c_v]_v=\chi(\langle X,[\bar\alpha]X'\rangle_1)$.

For (b), let $\tilde c\in\Gal(\bar\Q/\Q)$ restrict to $c$ on $K$. The field $L_\chi$ is Galois over $\Q$ and $\tilde cg\tilde c^{-1}=g^{-1}$ for $g\in G_\chi$, since $L_T$ lies in a ring class field and $c$ acts on $G_T$ by inversion, which preserves the kernel of $\chi$. The curve $E$, its principal polarization and the biextension $\mathcal P$ are defined over $\Q$. The proof of \cref{thm:tan} gives \eqref{eq:normresidue} for every choice of the place $w$ above each $v$, of $\tilde X\in\mathcal P_{X'}(K)$ above $X$, of $R_v\in E(F_w)$ with norm $X$ and of $\tilde R_v\in\mathcal P_{X'}(F_w)$ above $R_v$. Applying $\tilde c$ to such choices for $(X,X')$ gives such choices for $(cX,cX')$: $\tilde c\tilde X\in\mathcal P_{cX'}(K)$ lies above $cX$; for $v$ not split in $F$, the place $cv$ is not split, $\tilde cw$ lies above it, and the norms from $F_{\tilde cw}$ to $K_{cv}$ of $\tilde cR_v$ and $\tilde c\tilde R_v$ are $\tilde c(NR_v)=cX$ and $\tilde c(N\tilde R_v)$, because $\tilde c$ normalizes $G_\chi$. So the term of \eqref{eq:normresidue} for $(cX,cX')$ at $cv$ is $\chi(\operatorname{rec}_{cv}(\tilde cy_v))$, where $y_v=\tilde X-N\tilde R_v$ and $\tilde c$ acts through the isomorphism $K_v\to K_{cv}$ that it induces. The map $b\mapsto\tilde c\operatorname{rec}_v(\tilde c^{-1}b)\tilde c^{-1}$, transported by $\tilde c$ from $K_v$ to $K_{cv}$, has the two properties that characterize the reciprocity map of $K_{cv}$ \cite[I, Thm.~1.1]{MilneCFT}, so $\operatorname{rec}_{cv}(\tilde cy_v)=\tilde c\operatorname{rec}_v(y_v)\tilde c^{-1}=\operatorname{rec}_v(y_v)^{-1}$ in $G_\chi$. As $v\mapsto cv$ permutes the places not split in $F$, and the sign in \eqref{eq:normresidue} depends only on the conventions, $\chi(\langle cX,cX'\rangle_1)=-\chi(\langle X,X'\rangle_1)$.
\end{proof}

\begin{corollary}\label{cor:heightform}
For $T$ and $\chi$ as in \cref{thm:tan}, the first derived height of $L_\chi/K$ vanishes identically on $E(K)/p$ if $j_\chi=0$ and is non-degenerate on $E(K)/p$ if $j_\chi\ne0$. In particular the first derived height of $L_q/K$ is non-degenerate on $E(K)/p$ if and only if $j_q\ne0$.
\end{corollary}

\begin{proof}
Combine \cref{thm:tan} with \cref{lem:shape}(i) and (ii).
\end{proof}

\section{One number per prime}\label{sec:onenumber}

Throughout this section $\operatorname{rank}E(\Q)=2$, $P_1,P_2$ is the basis of $E(\Q)$ modulo torsion fixed in \cref{sec:curves}, and $p\ge5$ is a prime with $p\nmid2D$, with $p\ne5$ if $D\equiv2\bmod5$, so that $p\nmid\#E(\F_p)$ if $p$ splits in $K$ (\cref{lem:localD}(d)). We prove \cref{thm:quarticA}(i), which for $D=n^2$ is \cref{thm:main}(i), (ii), with $C_{n,p}=C^{n^2}_p$, by comparing each conductor with a second one (\cref{prop:twocond}).

\subsection{Two conductors}\label{sec:twocond}

For admissible $q\ne\ell$ and a non-zero homomorphism $\chi\colon G_q\times G_\ell\to\F_p$, let $G_\chi$ and $\sigma_\chi$ be as in \cref{sec:derived}, and put $H_\chi=\chi(\sigma_\ell)\,t_q-\chi(\sigma_q)\,t_\ell$.

\begin{lemma}\label{lem:twovar}
Let $\kappa$ be a field of characteristic $p$, $q\ne\ell$ admissible, $R=\kappa[G_q\times G_\ell]$ with augmentation ideal $I$, and $\chi\colon G_q\times G_\ell\to\F_p$ a non-zero homomorphism. Let $Z$ be a finitely generated $R$-module with $\dim_\kappa Z/IZ=2$ such that the $\kappa[G_\chi]$-module $\kappa[G_\chi]\otimes_RZ$ is the direct sum of two cyclic modules, each of $\kappa$-dimension at least $2$. Then every element of $\Fitt_R(Z)$ lies in $I^2$, and its class in $I^2/I^3$ is a $\kappa$-multiple of $H_\chi^2$.
\end{lemma}

\begin{proof}
The ring $R$ is local with maximal ideal $I$. By Nakayama's lemma $Z$ has a presentation $R^m\to R^2\to Z\to0$ by a $2\times m$ matrix with all entries in $I$, and $\Fitt_R(Z)$ is generated by the $2\times2$ minors of this matrix (it is zero if $m<2$); in particular it lies in $I^2$. Let $R_\chi=\kappa[G_\chi]=\kappa[t]/(t^p)$, with $t=\sigma_\chi-1$, let $\operatorname{pr}_\chi\colon R\to R_\chi$ be the projection, and $Z_\chi=R_\chi\otimes_RZ$. By right exactness of the tensor product, the columns of the image of the matrix under $\operatorname{pr}_\chi$ generate the kernel of the induced surjection $R_\chi^2\to Z_\chi$. As $\operatorname{pr}_\chi(I)=tR_\chi$, $Z_\chi/tZ_\chi=Z/IZ$ has dimension two, so any two surjections $R_\chi^2\to Z_\chi$ differ by an automorphism of $R_\chi^2$ (lift one through the other; the lift is surjective by Nakayama's lemma). By hypothesis $Z_\chi\cong R_\chi/(t^{d_1})\oplus R_\chi/(t^{d_2})$ with $d_1,d_2\ge2$, so the kernel of $R_\chi^2\to Z_\chi$ is the image of $t^{d_1}R_\chi\oplus t^{d_2}R_\chi$ under an automorphism, and lies in $t^2R_\chi^2$. Hence the image under $\operatorname{pr}_\chi$ of every entry of the matrix lies in $t^2R_\chi$. Now $\operatorname{pr}_\chi(t_q)=\sigma_\chi^{\chi(\sigma_q)}-1\equiv\chi(\sigma_q)\,t$ and $\operatorname{pr}_\chi(t_\ell)\equiv\chi(\sigma_\ell)\,t$ modulo $t^2$, so an entry with linear part $\alpha t_q+\beta t_\ell$ ($\alpha,\beta\in\kappa$) satisfies $\alpha\chi(\sigma_q)+\beta\chi(\sigma_\ell)=0$; as $\chi\ne0$, $(\alpha,\beta)$ is a multiple of $(\chi(\sigma_\ell),-\chi(\sigma_q))$. So every entry of the matrix is congruent to a multiple of $H_\chi$ modulo $I^2$, and every $2\times2$ minor to a multiple of $H_\chi^2$ modulo $I^3$.
\end{proof}

\begin{proposition}\label{prop:twocond}
Suppose that $\Sha(E/\Q)[p]=0$, and let $q\ne\ell$ be admissible primes with $(j_q,j_\ell)\ne(0,0)$. At every prime of $L_{q\ell}$ above $p$ the reduction of $A_{q\ell}$ lies in $I^2$, and its class in $I^2/I^3$ is $\Upsilon_{q\ell}\,(j_qt_q+j_\ell t_\ell)^2$ with $\Upsilon_{q\ell}\in\F_p$ independent of the prime.
\end{proposition}

\begin{proof}
Let $T=\{q,\ell\}$, $L=L_T$, $G=G_T$ and $H=j_qt_q+j_\ell t_\ell$, a non-zero linear form with coefficients in $\F_p$. By \cref{lem:tau}, $\Sel_p(E/K)=E(K)/p$, which is free over $\OK/p$ on $P_1,P_2$ (\cref{sec:heights}), and $s=2$. It suffices to show that at each prime above $p$ the reduction lies in $I^2$ and its class is a multiple of $H^2$ by an element of the residue field, or of $\bar\F_p$: by \cref{lem:AT}(iv) the class then has coefficients in $\F_p$ and is the same at every prime, and as one coefficient of $H^2$, $j_q^2$ or $j_\ell^2$, is a non-zero element of $\F_p$, the multiple is an element of $\F_p$ independent of the prime.

Fix a prime $\fP$ of $L$ above $p$. If $p$ splits in $K$, choose the embedding of \cref{sec:splitfitt} so that it determines $\fP$, let $\fp$ be the prime of $K$ below $\fP$, put $\kappa=\F_p$ and, for $K\subset F\subset L$, $Y_F=\Sel_\fp(E/F)$; if $p$ is inert, put $\kappa=\OO/p=\F_{p^2}$ and $Y_F=\Sel_p(E/F)$. Let $R=\kappa[G]$ and $Z=Y_L^\vee$, with the action of $G$ fixed in \cref{sec:criterion}, and let $\tilde A$ be the reduction of $A_T$ at $\fP$; if $p$ is inert this is the reduction modulo $p$ of $A_T^{(w)}$ for $w=\fP$. By \cref{prop:splitfitt}(ii), respectively \cref{prop:inertfitt}(i), $\tilde A$ lies in $\bar\F_p\otimes_\kappa\Fitt_R(Z)$. By \cref{lem:control,lem:tau}, $Z/IZ\cong Y_K^\vee$ has dimension two over $\kappa$. Let $\chi\colon G\to\F_p$ be the homomorphism with $\chi(\sigma_q)=j_\ell$ and $\chi(\sigma_\ell)=-j_q$. It is non-zero, $j_\chi=j_\ell j_q-j_qj_\ell=0$, and $H_\chi=-H$. By \cref{cor:heightform} the first derived height of $L_\chi/K$ vanishes on $E(K)/p=\Sel_p(E/K)$, so by the description of its null space in \cref{sec:derived}, $\Sel_p(E/K)\subset(\sigma_\chi-1)\Sel_p(E/L_\chi)$; if $p$ splits, taking the parts on which $\OK$ acts through $\OK/\fp$, which $\sigma_\chi$ and restriction preserve, gives $Y_K\subset(\sigma_\chi-1)Y_{L_\chi}$. Here restriction identifies $Y_K$ with the invariants of $G_\chi$ in $Y=Y_{L_\chi}$ (\cref{lem:control}). Over $\kappa[G_\chi]=\kappa[t]/(t^p)$, $t=\sigma_\chi-1$, the module $Y$ is the direct sum of $\dim_\kappa Y^{G_\chi}=2$ cyclic modules $\kappa[t]/(t^{d})$, and the invariants $t^{d-1}\kappa[t]/(t^d)$ of such a summand lie in $tY$ only if $d\ge2$; so both summands have dimension at least two. By \cref{lem:control}, $\kappa[G_\chi]\otimes_RZ$ is the module of coinvariants of $\ker\chi$ on $Z$, which is the dual of $Y$, again the sum of two cyclic modules of the same dimensions (see the proof of \cref{lem:fitt}(ii)). By \cref{lem:twovar}, every element of $\Fitt_R(Z)$ lies in $I^2$ and its class in $I^2/I^3$ is a $\kappa$-multiple of $H_\chi^2=H^2$; hence every element of $\bar\F_p\otimes_\kappa\Fitt_R(Z)$, $\tilde A$ among them, lies in $I^2$ with class a $\bar\F_p$-multiple of $H^2$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}(i) and (ii)}\label{sec:proofmain}

\begin{lemma}\label{lem:project}
Let $q\ne\ell$ be admissible, $\fP$ a prime of $L_{q\ell}$ above $p$ and $\fP_q$ the prime of $L_q$ below it. If the reductions of $A_q$ at $\fP_q$ and of $A_{q\ell}$ at $\fP$ lie in $I^2$, then the coefficient of $t_q^2$ in the class of the reduction of $A_{q\ell}$ at $\fP$ is $\#E(\F_\ell)\,M_2(A_q)$, with $M_2(A_q)$ taken at $\fP_q$.
\end{lemma}

\begin{proof}
By \cref{lem:AT}(ii) with $T'=\{q\}$, the projection of $A_{q\ell}$ to $\C[G_q]$ is $A_q$ times an element of $\OK[1/\ell][G_q]$ whose augmentation is $\#E(\F_\ell)/\ell$. The coefficients of this product lie in $L_q$, so its reduction at $\fP$ is its reduction at $\fP_q$; and the reduction of the projection is the projection of the reduction. The projection $G_q\times G_\ell\to G_q$ maps $I^2$ into $I^2$ and induces on $I^2/I^3$ the substitution $t_\ell=0$. The reduction of the element of $\OK[1/\ell][G_q]$ is congruent to $\#E(\F_\ell)/\ell\equiv\#E(\F_\ell)$ modulo $I$, as $\ell\equiv1\bmod p$; since the reduction of $A_q$ lies in $I^2$, the reduction of the projection is congruent to $\#E(\F_\ell)$ times that of $A_q$ modulo $I^3$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}(i) and (ii)]
If $\Sha(E/\Q)[p]\ne0$, then $M_2(A_q)=0$ at every admissible $q$ and every prime above $p$ (\cref{cor:criterion}), and (i) and (ii) hold with $C^D_p=0$. Suppose that $\Sha(E/\Q)[p]=0$. By \cref{prop:order}(ii), \cref{cor:heightform} and \cref{lem:AT}(iv), for every admissible $q$ we have $M_0(A_q)=M_1(A_q)=0$ at every prime above $p$, $M_2(A_q)$ is an element of $\F_p$ that does not depend on the prime, and $M_2(A_q)\ne0$ if and only if $j_q\ne0$. By \cref{thm:cheb} there is an admissible $\ell_0$ with $j_{\ell_0}\ne0$; put $C^D_p=-M_2(A_{\ell_0})/(\#E(\F_{\ell_0})\,j_{\ell_0}^2)$, an element of $\F_p^\times$, since $\#E(\F_{\ell_0})$ is prime to $p$. Then $M_2(A_q)=-C^D_p\,\#E(\F_q)\,j_q^2$ holds for $q=\ell_0$. For an admissible $q\ne\ell_0$, \cref{prop:twocond} with $\ell=\ell_0$, and \cref{lem:project} applied to $(q,\ell_0)$ and to $(\ell_0,q)$, give $\#E(\F_{\ell_0})M_2(A_q)=\Upsilon_{q\ell_0}j_q^2$ and $\#E(\F_q)M_2(A_{\ell_0})=\Upsilon_{q\ell_0}j_{\ell_0}^2$. The second gives $\Upsilon_{q\ell_0}=-C^D_p\,\#E(\F_q)\,\#E(\F_{\ell_0})$, and the first then gives $M_2(A_q)=-C^D_p\,\#E(\F_q)\,j_q^2$. This proves (i), and (ii) holds because $C^D_p\ne0$. In both cases $C^D_p$ is determined by this identity at any admissible $q$ with $j_q\ne0$, which exists by \cref{thm:cheb}; in particular it does not depend on the choice of $\ell_0$. Nor does it depend on the basis: if $P_k'=\sum_la_{kl}P_l$ modulo torsion with $(a_{kl})\in\GL_2(\Z)$, then by \cref{thm:tan} for both bases, bilinearity and \cref{lem:shape}(i) for the first derived height (\cref{lem:shape}(ii)), the tame pairing of $[i]P_1'$ and $P_2'$ is $\pm(a_{11}a_{22}-a_{12}a_{21})\,j_q=\pm j_q$, the torsion vanishing in $E(K)/p$; so $j_q^2$ and $M_2(A_q)$ do not change.
\end{proof}

\subsection{The constant in the cases computed}\label{sec:constvalue}

\Cref{thm:main} leaves the value of $C_{n,p}$ open, and \cref{thm:quarticA} that of $C^D_p$. We record the values found by computation. For $D$ as in \eqref{eq:ED} write $\operatorname{Tam}(E^D/\Q)$ for the product of the Tamagawa numbers of $E^D$ at the primes dividing $2D$, and $c_\infty(E^D)$ for the number of connected components of $E^D(\R)$, which is $2$ if $D>0$ and $1$ if $D<0$. For $D=n^2$ we write $\operatorname{Tam}(E_n/\Q)$, the product at the primes dividing $2n$.

\begin{remark}\label{rem:constvalue}
The table below lists the curves $E^D$ of rank two and the primes $p$ at which we computed $C^D_p$, which is $C_{n,p}$ for $D=n^2$. In it $\operatorname{Tam}$ is $\operatorname{Tam}(E^D/\Q)$, and $\#\Sha_{\mathrm{an}}$ is the order of $\Sha(E^D/\Q)$ predicted by the Birch and Swinnerton-Dyer formula, computed from $L''(E^D,1)$ and the regulator. For the curves with a label, the rank and a basis of $E^D(\Q)$ modulo torsion are those of Cremona's tables \cite{CremonaData}; for the others they were computed by $2$-descent with mwrank \cite{CremonaBook}. The Tamagawa numbers were computed by Tate's algorithm \cite{Tate}. For each $p$ we found $C^D_p$ from \cref{thm:quarticA}(i) at between one and five admissible primes $q$ with $j_q\ne0$: at two for the curves with $D$ not a square, and at between one and three for those with $\#\Sha_{\mathrm{an}}>1$. In all cases $j_q$ was computed exactly from \cref{def:jq}, and $M_2(A_q)$ from numerical values of $L(\psi_D\Xi_\chi,1)$, except for the six curves with $\#\Sha_{\mathrm{an}}>1$, where it was computed from numerical values of the theta coefficients of \cref{thm:theta} by \eqref{eq:Ahermitian}, and for $n=34$ at the primes $p\equiv1\bmod4$, where it was computed from the theta coefficients as in the proof of \cref{prop:squareS1}. The numerical values had about $33$ digits for $n=65$, $60$ or more for $D$ not a square and $80$ or more for the other curves; from them, numbers in $K$ formed from the coefficients of $A_q$ (the coefficients of a characteristic polynomial over $K$, a norm to $K$ or, for $n=65$, two traces to $K$) were recognized, and $M_2(A_q)$ read off from them. This step is not certified.

In every case $C^D_p$ is the reduction modulo $p$ of
\[
\#\Sha_{\mathrm{an}}\cdot c_\infty(E^D)\operatorname{Tam}(E^D/\Q)/(4\cdot\#E^D(\Q)_{\mathrm{tors}}^2),
\]
the number of \cref{que:constant} with $\#\Sha_{\mathrm{an}}$ in place of $\#\Sha(E^D/\Q)$. For $E_n$, where $c_\infty(E_n)=2$ and $\#E_n(\Q)_{\mathrm{tors}}=4$ (\cref{sec:curves}), this number is $\#\Sha_{\mathrm{an}}\operatorname{Tam}(E_n/\Q)/32$, and $d_n$ times it is a square, as \cref{thm:main}(iii) requires; for the five curves with $D$ not a square, $E^D(\Q)_{\mathrm{tors}}=\{O,(0,0)\}$. For example, for $n=34$, $p=5$ and $q=41$, with $b\equiv9\bmod41$, $g=6$ and the basis $P_1=(-16,120)$, $P_2=(-2,48)$, we find $\#E_{34}(\F_{41})=52$, $j_q=4$ and $M_2(A_q)=4$, so that $C_{34,5}=-4/(52\cdot4^2)=1/2$ in $\F_5$. At $(D,p)=(17,5)$, which \cref{thm:quarticA} does not cover (\cref{rem:fiveout}), the number $-M_2(A_q)/(\#E^D(\F_q)\,j_q^2)$ is $1/2$ modulo $5$ at $q=61$ and at $q=181$.
\begin{center}
\footnotesize
\begin{tabular}{@{}lrrll@{}}
\toprule
curve & $\operatorname{Tam}$ & $\#\Sha_{\mathrm{an}}$ & primes $p$ & $C^D_p$\\
\midrule
$E_{34}$, $18496\mathrm i2$ & $16$ & $1$ & $p\equiv1\bmod4$ with $5\le p\le197$, $p\ne17$; $7$, $11$, $19$, $23$ & $1/2$\\
$E_{65}$, $135200\mathrm w1$ & $32$ & $1$ & $23$, $37$ & $1$\\
$E_{137}$ & $8$ & $1$ & $5$, $7$, $11$, $13$ & $1/4$\\
$E_{138}$, $304704\mathrm{fb}2$ & $64$ & $1$ & $5$, $7$, $11$, $13$ & $2$\\
$E_{1513}$ & $32$ & $4$ & $7$, $11$, $13$, $29$ & $4$\\
$E_{2329}$ & $32$ & $4$ & $7$, $11$, $13$, $29$ & $4$\\
$E_{3026}$ & $64$ & $4$ & $7$, $11$, $13$, $29$ & $8$\\
$E_{4633}$ & $32$ & $4$ & $7$, $13$ & $4$\\
$E_{5986}$ & $64$ & $4$ & $7$, $13$ & $8$\\
$E_{110057}$ & $32$ & $25$ & $7$, $13$ & $25$\\
$E^{-14}$, $12544\mathrm b1$ & $4$ & $1$ & $5$, $11$, $13$, $19$ & $1/4$\\
$E^{-39}$, $48672\mathrm i1$ & $8$ & $1$ & $5$, $7$, $11$, $17$ & $1/2$\\
$E^{17}$, $9248\mathrm g1$ & $4$ & $1$ & $7$, $13$ & $1/2$\\
$E^{-34}$, $73984\mathrm m1$ & $4$ & $1$ & $5$, $7$ & $1/4$\\
$E^{-33}$, $69696\mathrm{eb}1$ & $4$ & $1$ & $7$, $13$ & $1/4$\\
\bottomrule
\end{tabular}
\end{center}
\end{remark}

\needspace{4\baselineskip}
\begin{question}\label{que:constant}
Let $D$ be a non-zero integer divisible by the fourth power of no prime, with $\operatorname{rank}E^D(\Q)=2$ and $\Sha(E^D/\Q)$ finite. Is $C^D_p$ the reduction modulo $p$ of $\#\Sha(E^D/\Q)\cdot c_\infty(E^D)\cdot\operatorname{Tam}(E^D/\Q)/(4\cdot\#E^D(\Q)_{\mathrm{tors}}^2)$ for every prime $p$ as in \cref{thm:quarticA}? For $D=n^2$ this asks whether $C_{n,p}$ is the reduction modulo $p$ of $\#\Sha(E_n/\Q)\cdot\operatorname{Tam}(E_n/\Q)/32$ for every prime $p\ge5$ with $p\nmid2n$.
\end{question}

By \cref{thm:quarticA}(i) the two sides vanish at the same primes $p$, since $c_\infty(E^D)\le2$, by \cref{lem:localD}(b) the reduction at each prime dividing $2D$ is additive, so each Tamagawa number of $E^D$ over $\Q$ is at most $4$, and $E^D(\Q)$ has no point of order $p$ (\cref{lem:localD}(a)).

At good primes $p\equiv1\bmod4$ at which the cyclotomic $p$-adic regulator is non-zero, \cref{que:constant} can be put in Calonge Fabregat's terms. His number \cite[(3.1)]{CalongeFabregat}
\[
A_E=\#\Sha(E^D/\Q)\operatorname{Tam}(E^D/\Q)/\#E^D(\Q)_{\rm tors}^2
\]
is $4/c_\infty(E^D)$ times the number in the question, and his number $q_\infty=L''(E^D,1)/(2\Omega\operatorname{Reg}_\infty)$ \cite[\S3.6]{CalongeFabregat}, with $\Omega$ the real period $\int_{E^D(\R)}|\omega|$ and $\operatorname{Reg}_\infty$ the N\'eron--Tate regulator of $E^D(\Q)$, is $A_E$ with $\#\Sha(E^D/\Q)$ replaced by its analytic order. With his Conjecture~3.8, $q_p=q_\infty$ \cite[Conj.~3.8]{CalongeFabregat}, the question therefore asks whether $C^D_p$ is the reduction modulo $p$ of $c_\infty(E^D)\,q_p/4$. For $D=-34$, $-39$, $17$, $-33$ his Table~2 gives $q_\infty=1$, $2$, $1$, $1$, and the values found in \cref{rem:constvalue} are $c_\infty(E^D)\,q_\infty/4$.

We compare \cref{que:constant} with the refined conjecture of Mazur and Tate \cite[Conj.~4]{MazurTate} in Tan's form over global fields \cite[Conj.~1]{Tan}, for $E^D$ over $K$ and $G_q$. In Tan's normalization the theta element is $q\,\Omega_D^2\,\Omega_{E^D/K}^{-1}A_qA_q^{\iota}$, with $\Omega_{E^D/K}$ Tan's period of $E^D$ over $K$, as the Gauss sums there equal $q$ and the measure there is $1$. The Mazur--Tate pairing is the sum of norm-residue symbols in \eqref{eq:normresidue}, so it is $\pm$ the first derived height (\cref{thm:tan}), whose determinant on the lattice spanned by $P_1,P_2,[i]P_1,[i]P_2$ is $j_q^4$ (\cref{lem:shape}); the corrected discriminant contributes $\#E^D(\F_q)^2$ at $\lambda_q,\bar\lambda_q$. The Birch and Swinnerton-Dyer formula over $K$, with heights relative to $K$, and over $\Q$, with $L(E^D/K,s)=L(E^D/\Q,s)^2$, turns $\#\Sha(E^D/K)$ and the Tamagawa, torsion and index factors into $c^2\Omega_D^2\Omega_{E^D/K}^{-1}$, with $c$ the number in \cref{que:constant}; its factor $4$ is $\sqrt{16}$, because heights over $K$ are twice those over $\Q$, so that the regulator of the lattice over $K$ is $16$ times the square of that of $P_1,P_2$ over $\Q$. So these conjectures predict $M_2(A_q)^2=c^2\,\#E^D(\F_q)^2j_q^4$, that is, $C^D_p=\pm c$; in \cref{rem:constvalue}, with $\#\Sha(E^D/\Q)$ replaced by its analytic order, the sign is $+$.

\section{A bound at inert primes}\label{sec:inerttest}

Throughout this section $p\ge7$ is a prime with $p\equiv3\bmod4$ and $p\nmid D$, so that $p$ is inert in $K$ and $E$ has good supersingular reduction at $p$ (\cref{lem:localD}(d)). We prove \cref{thm:quarticA}(ii), which for $D=n^2$ is \cref{thm:inert}, as the root number of $E_n$ is $+1$ exactly when $n\equiv1,2,3\bmod8$ \cite{BirchStephens}. We use the notation of \cref{sec:inertfitt} with $T=\emptyset$: $\OO=\Z_p[i]$, $V=E[p]$, the field $K_\infty$, and the classes $c_F$ for the finite extensions $F$ of $K$ contained in $K_\infty$. Put $f=8m$. We write $v_p$ for the valuation of $K$ at the prime $p\OK$, normalized by $v_p(p)=1$, and also for its extensions to the completions above $p$ of the fields $K(Q)$ generated by torsion points $Q$ of order prime to $p$; these completions are unramified over $K_p$, because $E$ has good reduction at $p$.

\subsection{Critical values and Kronecker theta functions}\label{sec:critical}

Put
\begin{equation}\label{eq:mu}
\mathfrak u=-\frac{D^{(p+1)/4}\,(-1)^{(p+1)/4}}{2(p+1)}\binom{(p+1)/2}{(p+1)/4}.
\end{equation}
It is a unit at $p$: $p$ does not divide $2D(p+1)$, and the binomial coefficient is a quotient of products of positive integers at most $(p+1)/2<p$. For $j\ge1$ let
\begin{equation}\label{eq:Vj}
V_j=\Big(\frac{p\,\pi}{\mathfrak u}\Big)^{j}\,\frac{f^{(p-1)j}\,L_f\big(\bar\psi_D^{\,(p+1)j+1},pj+1\big)}{\Omega_D^{(p+1)j+1}},
\end{equation}
where $L_f$ omits the Euler factors at the primes dividing $f$; thus
\[
V_1=(p/\mathfrak u)\,\pi f^{p-1}L_f(\bar\psi_D^{\,p+2},p+1)/\Omega_D^{p+2}.
\]
These Euler factors are $1$: as $4\mid p+1$ and $\psi^\circ_D$ takes values in the fourth roots of unity, $\psi_D^{(p+1)j+1}$ has the finite part $\psi^\circ_D$, and $\psi_D$ is ramified at every prime above $2D$ (\cref{lem:localD}($\psi$)). The values of $\bar\psi_D^{\,(p+1)j+1}$ on an ideal $\mathfrak a$ have absolute value $N\mathfrak a^{((p+1)j+1)/2}$, so at $s=pj+1$ its Euler product is that of a unitary character at the point $((p-1)j+1)/2>1$; it converges absolutely, and $V_j\ne0$.

Let $\Gamma=\Gamma_D$ be the period lattice of $\omega$ (\cref{lem:localD}($\Omega$)), and let $\sigma$, $\zeta$ and $\wp$ be its Weierstrass functions; then $\wp'^2=4\wp^3-4D\wp$, and $z\mapsto(\wp(z),\wp'(z)/2)$ identifies $\C/\Gamma$ with $E(\C)$, pulling $\omega$ back to $dz$. For a point $Q$ of $E(\C)$ let $z_Q\in\C$ be a complex number that maps to it, and let $E_1^*$ be the function of the proof of \cref{lem:AT}(i). For a non-zero torsion point $Q$ put
\[
\mathfrak K_Q(z_1,z_2)=\exp\Big(-\frac{\pi\,z_2\,\bar z_Q}{\Omega_D^2|\varepsilon_D|^2}\Big)\,\frac{\sigma(z_1+z_Q+z_2)}{\sigma(z_1+z_Q)\,\sigma(z_2)} .
\]
This is the Kronecker theta function of $\Gamma$ translated by $(z_Q,0)$, denoted $\Theta_{z_Q,0}(z_1,z_2)$ by Bannai and Kobayashi \cite[\S1.2 and (15)]{BK}: their constant $e_2^*$ vanishes because $i\Gamma=\Gamma$, and their $A(\Gamma)$, the area of a fundamental parallelogram divided by $\pi$, is $\Omega_D^2|\varepsilon_D|^2/\pi$. It does not depend on the choice of $z_Q$ \cite[\S1.3]{BK}. By \cite[Thm.~1.17]{BK}, for $z_Q\notin\Gamma$,
\[
\mathfrak K_Q(z_1,z_2)=z_2^{-1}+\sum_{k\ge0,\,l>0}(-1)^{k+l-1}\,\frac{e^*_{k,l}(z_Q,0)}{k!}\Big(\frac{\pi}{\Omega_D^2|\varepsilon_D|^2}\Big)^{k}z_1^{\,l-1}z_2^{\,k},
\]
where, by \cite[Def.~1.5 and (2)]{BK}, $e^*_{k,l}(z_Q,0)$ is the value at $s=l$ of the continuation of $\sum_{\gamma\in\Gamma}(\bar z_Q+\bar\gamma)^{k+l}|z_Q+\gamma|^{-2s}$. In particular $z_2\mathfrak K_Q$ is a power series in $z_1,z_2$ with constant term $1$, and its coefficient of $z_2$ is $e^*_{0,1}(z_Q,0)=E_1^*(z_Q)$. The coefficient of $z^{p+1}$ in $\log(\sigma(z)/z)$ has polar part $\mathfrak u/p$ at $p$, that is, it differs from $\mathfrak u/p$ by a rational number integral at $p$ (\cref{lem:gauss}(i)). Removing the two corresponding exponentials, we write
\[
z_2\,\mathfrak K_Q(z_1,z_2)=\exp\Big(\frac{\mathfrak u}{p}\,(z_1^{\,p}z_2+z_1z_2^{\,p})\Big)\,\mathfrak K^\circ_Q(z_1,z_2),\qquad \mathfrak K^\circ_Q(z_1,z_2)=\sum_{k,l\ge0}\mathfrak K^\circ_{k,l}(Q)\,z_1^{\,k}z_2^{\,l}.
\]
When $Q$ has order prime to $p$,
\begin{equation}\label{eq:Gauss}
v_p\big(\mathfrak K^\circ_{k,l}(Q)\big)\ge-\frac{k+l}{4(p-1)}\qquad(k,l\ge0)
\end{equation}
at every prime of $K(Q)$ above $p$, by the following lemma; that is, $\mathfrak K^\circ_Q$ is bounded at the Gauss weight $1/(4(p-1))$.

\begin{lemma}\label{lem:gauss}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item The coefficient $l_{p+1}$ of $z^{p+1}$ in $\log(\sigma(z)/z)$ satisfies $v_p(l_{p+1}-\mathfrak u/p)\ge0$.
\item Let $Q$ be a non-zero torsion point of $E$ of order prime to $p$. Then \eqref{eq:Gauss} holds at every prime of $K(Q)$ above $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a power series $F$ in one or two variables over a finite extension of $\Q_p$ and a real $r\ge0$, let $\|F\|_r$ be the infimum of $v_p(c)+r\delta$ over its terms $cz^\delta$ (in two variables, $\delta$ is the total degree); then $\|FG\|_r\ge\|F\|_r+\|G\|_r$, and $\|\cdot\|_r$ of a coefficientwise convergent sum is at least the infimum over its terms.

\emph{The parameter.} Let $w(z)=z+O(z^2)$ be the power series with $w(z)^{-2}=\wp(z)$. Since $\omega=dx/2y=(1-Dw^4)^{-1/2}dw$ for $x=w^{-2}$, its inverse is $z(w)=\sum_{j\ge0}b_jw^{4j+1}$ with $b_j=\binom{2j}{j}(D/4)^j/(4j+1)$, and $-x/y=w(1-Dw^4)^{-1/2}$, so $w$ is a parameter of the formal group of $E$ at $p$. If $p^a$ exactly divides $4j+1$, the $a$ lowest digits of $j$ in base $p$ are those of $-1/4=\frac{p^2-1}4(1-p^2)^{-1}$, namely $\frac{3p-1}4,\frac{p-3}4,\frac{3p-1}4,\dots$, so adding $j$ to itself carries at least $\lceil a/2\rceil$ times and, by Kummer's theorem, $v_p(b_j)\ge-\lfloor a/2\rfloor\ge-(p^a-1)/(p^2-1)\ge-4j/(p^2-1)$. For rational $s>1/(p^2-1)$ and $\eta$ in a finite extension of $\Q_p$ with $v_p(\eta)=s$, it follows that $z(\eta W)/\eta\equiv W$ modulo the ideal of elements of valuation at least $4s-4/(p^2-1)>0$; hence so is its compositional inverse $w(\eta Z)/\eta$, and the coefficient of $z^m$ in $w(z)$ has valuation at least $-(m-1)/(p^2-1)$, since $s>1/(p^2-1)$ is arbitrary. Thus $k(z)=w(z)/z-1$ satisfies $\|k\|_r\ge0$ for $r\ge1/(p^2-1)$, and only exponents divisible by $4$ occur in $k$.

\emph{Part (i).} Write $z(w)=w\varphi(w)$. By Lagrange inversion the coefficient $c$ of $z^{p-1}$ in $\wp(z)=w(z)^{-2}$ is $-\frac2{p-1}$ times the coefficient of $w^{p+1}$ in $\varphi(w)^{1-p}$. Below degree $p+2$ the coefficients of $\varphi$ are integral at $p$, and $\varphi(w)^p\equiv\varphi(w^p)\equiv1$ modulo $p$ and $w^{p+2}$, so $c\equiv2b_{(p+1)/4}\equiv\binom{(p+1)/2}{(p+1)/4}D^{(p+1)/4}2^{-(p+1)/2}\bmod p$. As $2^{(p-1)/2}\equiv\leg2p=(-1)^{(p+1)/4}$, this is $c\equiv-(p+1)\mathfrak u\bmod p$. Since $(\log(\sigma(z)/z))''=z^{-2}-\wp(z)$, $p(p+1)l_{p+1}=-c$, and $l_{p+1}-\mathfrak u/p=-(c+(p+1)\mathfrak u)/(p(p+1))$ is integral at $p$.

\emph{The function $\lambda$.} Let $\lambda(z)=\log(\sigma(z)/w(z))=\sum_dg_dz^d$ (the $g_d$ are rational, as $\sigma$ and $w$ have coefficients in $\Q[D]$); as $\sigma(iz)=i\sigma(z)$ and $w(iz)=iw(z)$, $g_d=0$ unless $d\ge4$ and $4\mid d$. Since $\lambda''=-w^{-2}-(\log w)''$ and $w=z(1+k)$,
\[
z^2\lambda''=1-(1+k)^{-2}-\frac{z^2k''(1+k)-(zk')^2}{(1+k)^2},
\]
and $k$, $zk'$, $z^2k''$ have $\|\cdot\|_r\ge0$ at $r=1/(p^2-1)$; hence $v_p(g_d)\ge-\lfloor d/(p^2-1)\rfloor-v_p(d(d-1))$. For $d\ne p+1$ this is at least $-(d-4)/(4(p-1))$. Indeed, put $\nu=\lfloor d/(p^2-1)\rfloor$ and $a=v_p(d(d-1))$; we need $\nu+a\le(d-4)/(4(p-1))$. If $a=0$ this is clear for $\nu=0$, and for $\nu\ge1$ it follows from $\nu\le d/(p^2-1)$ and $d\ge p^2-1\ge4(p+1)/(p-3)$. If $a=1$, then $d\ge4p$, because $4\mid d$, $d\ne p+1$ and $p\equiv3\bmod4$; this settles $\nu=0$, and for $\nu\ge1$ the inequality $d\ge \nu(p^2-1)$ gives $d\ge4(p-1)(\nu+1)+4$ unless $p=7$ and $\nu=1$, where $d\ge52$ since $48\cdot47$ is prime to $7$. If $a\ge2$, then $\nu\le d/(p^2-1)$ reduces the claim to $d(p-3)\ge4a(p^2-1)+4(p+1)$, which holds because $d\ge3p^2+1$ when $a=2$ (as $p^2\equiv1\bmod4$), and $(3p^2+1)(p-3)-8(p^2-1)-4(p+1)=3p^3-17p^2-3p+1>0$; and when $a\ge3$ because $d>p^a\ge a(p^2-1)+p+1$ (true for $a=3$, and the left side gains a factor $p$ as $a$ grows by one) and $p-3\ge4$. Moreover $g_{p+1}-\mathfrak u/p$ is integral at $p$, by (i), since the coefficient of $z^{p+1}$ in $\log(1+k)$ involves only $k^i/i$ with $i<p$ and coefficients of $k$ of degree below $p^2-1$.

\emph{Part (ii).} Let $N$ be the order of $Q$ and
\[
f_Q(z)=\mathfrak K_Q(0,z)=\exp(-\pi z\bar z_Q/(\Omega_D^2|\varepsilon_D|^2))\sigma(z+z_Q)/(\sigma(z_Q)\sigma(z)).
\]
For $\gamma\in\Gamma$, $\zeta(z+\gamma)-\zeta(z)=\pi\bar\gamma/(\Omega_D^2|\varepsilon_D|^2)$ (it is additive in $\gamma$ and multiplied by $-i$ when $\gamma$ is multiplied by $i$, and Legendre's relation fixes the constant), so $f_Q(z+\gamma)=\exp\big(\pi(\bar\gamma z_Q-\gamma\bar z_Q)/(\Omega_D^2|\varepsilon_D|^2)\big)f_Q(z)$, an $N$-th root of unity times $f_Q(z)$. So $f_Q^N$ is a rational function on $E$ with divisor $N(-Q)-N(O)$ and leading Laurent coefficient $1$; its Laurent coefficients lie in $K(Q)$ (proof of \cref{lem:interp}(i)), so it is a rational function over $K(Q)$. Let $v$ be a prime of $K(Q)$ above $p$ and $\OO_v$ the integers of the completion. On the smooth model of $E$ over $\OO_v$ the closure of $-Q$ does not meet the origin of the special fiber, since $Q$ has order prime to $p$ \cite[Prop.~VII.3.1]{SilvermanAEC}; in the completed local ring $\OO_v[[w]]$ at that origin, $f_Q^N$ is therefore a power of $p$ times $w^{-N}$ times a unit, and the leading coefficient $1$ makes the power of $p$ trivial. So $U_Q(w)=wf_Q(z(w))$, the $N$-th root of $w^Nf_Q^N$ with constant term $1$, lies in $1+w\OO_v[[w]]$, as $p\nmid N$. With $A_Q(z)=\sigma(z)f_Q(z)=U_Q(w(z))e^{\lambda(z)}$, the definition of $\mathfrak K_Q$ gives
\[
z_2\,\mathfrak K_Q(z_1,z_2)=\frac{A_Q(z_1+z_2)}{A_Q(z_1)}\,\frac{z_2}{\sigma(z_2)}=\frac{U_Q(w(z_1+z_2))}{U_Q(w(z_1))}\,\exp\big(\lambda(z_1+z_2)-\lambda(z_1)-\lambda(z_2)\big)\,\frac{z_2}{w(z_2)}.
\]
Let $r=1/(4(p-1))$, which is at least $1/(p^2-1)$. As $\|w(z)-z\|_r\ge r$, the first factor and $z_2/w(z_2)=(1+k(z_2))^{-1}$ have $\|\cdot\|_r\ge0$. In $\Delta=\lambda(z_1+z_2)-\lambda(z_1)-\lambda(z_2)-\frac{\mathfrak u}p(z_1^pz_2+z_1z_2^p)$ the coefficient of $z_1^az_2^b$ is $\binom{a+b}a g_{a+b}$, except that at $(a,b)=(1,p),(p,1)$ it is $(g_{p+1}-\mathfrak u/p)+pg_{p+1}$; for $a+b=p+1$ these are integral at $p$, as $p$ divides $\binom{p+1}a$ for $1<a<p$, and otherwise they have valuation at least $-(a+b-4)/(4(p-1))$. So $\|\Delta\|_r\ge4r=1/(p-1)$, hence $\|\Delta^m/m!\|_r\ge m/(p-1)-v_p(m!)>0$ for $m\ge1$, and $\|\exp\Delta\|_r\ge0$. Therefore $\|\mathfrak K^\circ_Q\|_r\ge0$, which is \eqref{eq:Gauss}.
\end{proof}

The following rescaled coefficients of $z_2\mathfrak K_Q$ are congruent to $E_1^*(z_Q)$ modulo $pj$ at the primes above $p$ (\cref{lem:interp}). For $j\ge0$ put
\begin{equation}\label{eq:Rj}
\mathcal R_j(Q)=j!\,\Big(\frac p{\mathfrak u}\Big)^{j}\,\big[z_1^{\,pj}z_2^{\,j+1}\big]\big(z_2\,\mathfrak K_Q(z_1,z_2)\big),
\end{equation}
where $[z_1^{\,k}z_2^{\,l}]$ denotes the coefficient of $z_1^{\,k}z_2^{\,l}$. Expanding the exponential, with multiplicity $j-l$ for $z_1^{\,p}z_2$ and $h$ for $z_1z_2^{\,p}$, gives
\begin{equation}\label{eq:interp}
\mathcal R_j(Q)=\sum_{\substack{h,l\ge0\\ pl\ge h,\ l+1\ge ph}}(j)_l\,\Big(\frac p{\mathfrak u}\Big)^{l-h}\frac{\mathfrak K^\circ_{pl-h,\,l-ph+1}(Q)}{h!},
\end{equation}
where $(j)_l=j(j-1)\cdots(j-l+1)$; the sum is finite because $(j)_l=0$ for $l>j$.

\begin{lemma}\label{lem:interp}
Let $Q$ be a non-zero torsion point of $E$ of order prime to $p$, and $j\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\mathcal R_j(Q)$ is the value at $(x(Q),y(Q),E_1^*(z_Q))$ of a polynomial with rational coefficients that does not depend on $Q$; it lies in $K(Q)$, and $\mathcal R_0(Q)=E_1^*(z_Q)$.
\item $\mathcal R_j(Q)-\mathcal R_0(Q)$ is $pj$ times an element of $K(Q)$ that is integral at every prime above $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\log\big(\sigma(z_1+z_Q+z_2)/\sigma(z_1+z_Q)\big)=\sum_{k\ge1}\zeta^{(k-1)}(z_1+z_Q)\,z_2^{\,k}/k!$,
\[
z_2\,\mathfrak K_Q(z_1,z_2)=\frac{z_2}{\sigma(z_2)}\exp\Big(\big(\zeta(z_1+z_Q)-\pi\bar z_Q/(\Omega_D^2|\varepsilon_D|^2)\big)z_2+\sum_{k\ge2}\zeta^{(k-1)}(z_1+z_Q)\frac{z_2^{\,k}}{k!}\Big).
\]
The coefficients of $z_2/\sigma(z_2)$ are polynomials in $D$ with rational coefficients, since $g_2=4D$ and $g_3=0$. Taking $z_1=0$ and comparing coefficients of $z_2$ with the expansion above gives $\zeta(z_Q)-\pi\bar z_Q/(\Omega_D^2|\varepsilon_D|^2)=E_1^*(z_Q)$, so
\[
\zeta(z_1+z_Q)-\pi\bar z_Q/(\Omega_D^2|\varepsilon_D|^2)=E_1^*(z_Q)+\sum_{k\ge1}\zeta^{(k)}(z_Q)z_1^{\,k}/k!;
\]
in particular $E_1^*$ differs from $\zeta$ by a real-linear function. For $k\ge1$, $\zeta^{(k)}=-\wp^{(k-1)}$, and the Taylor coefficients of $\wp^{(k-1)}$ at $z_Q$ are polynomials in $x(Q)=\wp(z_Q)$ and $y(Q)=\wp'(z_Q)/2$ with rational coefficients. So every coefficient of $z_2\mathfrak K_Q$, and every $\mathfrak K^\circ_{k,l}(Q)$, is such a polynomial in $x(Q)$, $y(Q)$ and $E_1^*(z_Q)$, independent of $Q$. As in the proof of \cref{lem:AT}(i), with the order $N_Q$ of $Q$ in place of $N$ and $2N_Q+1$ in place of $N\pm1$, $E_1^*(z_Q)$ is a rational function over $K$ of $Q$, so $\mathcal R_j(Q)\in K(Q)$. For $j=0$ only the term $h=l=0$ of \eqref{eq:interp} survives, and it is $\mathfrak K^\circ_{0,1}(Q)=E_1^*(z_Q)$.

(ii) In \eqref{eq:interp} the term $h=l=0$ is $\mathcal R_0(Q)$, and every other term has $l\ge1$, since $pl\ge h$. For such a term the indices of $\mathfrak K^\circ_{pl-h,\,l-ph+1}(Q)$ add up to $(p+1)(l-h)+1$, and by \eqref{eq:Gauss}, as $\mathfrak u$ is a unit at $p$, the valuation of $(p/\mathfrak u)^{l-h}\mathfrak K^\circ_{pl-h,\,l-ph+1}(Q)/h!$ is at least
\[
(l-h)\Big(1-\frac{p+1}{4(p-1)}\Big)-\frac1{4(p-1)}-v_p(h!).
\]
For $h=0$ and $l\ge1$ this is at least $1-(p+2)/(4(p-1))>0$. For $h\ge1$, $l-h\ge(p-1)h-1$ and $v_p(h!)\le(h-1)/(p-1)$, and the bound is at least $\big(h((p-1)(3p-5)-4)-3p+8\big)/(4(p-1))>0$. The completions of $K(Q)$ above $p$ are unramified over $\Q_p$, so a positive valuation is at least $1$. Finally $(j)_l=j\,(j-1)_{l-1}$ with $(j-1)_{l-1}\in\Z$.
\end{proof}

\subsection{An interpolating local functional}\label{sec:edgerow}

We first construct, on power series in a parameter of the formal group of $E$ at $p$, the functional that the proof of \cref{prop:edgerow} applies to Coleman power series. Let $\breve\OO$ be the ring of integers of the completion of the maximal unramified extension of $K_p$, and fix an embedding over $K$ into its field of fractions of the field generated over $K$ by the torsion points of $E$ of order prime to $p$. Such a point $Q\ne O$ has coordinates in $\breve\OO$, as $E$ has good reduction at $p$ and $Q$ does not reduce to the origin \cite[Prop.~VII.3.1]{SilvermanAEC}. Moreover $E_1^*(z_Q)\in\breve\OO$, since $E_1^*(z_Q)=\mathfrak K^\circ_{0,1}(Q)$ (proof of \cref{lem:interp}(i)) satisfies \eqref{eq:Gauss} and the valuation is an integer, and hence $\mathcal R_j(Q)\in\breve\OO$ for $j\ge0$ by \cref{lem:interp}(ii).

Let $w$ be the parameter of the formal group $\widehat E$ of $E$ at $p$ of the proof of \cref{lem:gauss}: $x=w^{-2}$, $w$ is a power series in $-x/y$ with coefficients in $\Z_p$, and $[i](w)=iw$. The action of $\OK$ on $\widehat E$ extends by continuity to an action of $\OO$, and we write $[u]\in\OO[[w]]$ for the action of $u\in\OO$. As $\psi_D((p))=-p$ is the Frobenius endomorphism of the reduction of $E$ relative to $\F_{p^2}$ (\cref{lem:localD}(d) and its proof), $[-p](w)\equiv w^{p^2}\bmod p$; with $[-p](w)\equiv-pw\bmod w^2$, this says that $\widehat E$ is a Lubin--Tate formal group over $\OO$ for the uniformizer $-p$. We write $q=p^2$ and
\[
[-p](w)=w^{q}+p\,h(w),\qquad h\in w\OO[[w]],
\]
and regard elements of $\breve\OO[[w]]$ as functions on the points of $\widehat E$; $\oplus$ denotes the group law of $\widehat E$.

For a non-zero torsion point $Q$ of order prime to $p$ let $\mathcal Z_Q$ be the rational function
\[
\mathcal Z_Q(P)=E_1^*(z_Q)-\frac{x(Q)\,y(Q)}{x(P)^2-x(Q)^2}
\]
of a point $P$ of $E$. For complex points $P$ it is the average of $E_1^*(z_Q+u\,z_P)$ over the four units $u$ of $\OK$, by the addition law $\zeta(z+z')-\zeta(z)-\zeta(z')=(\wp'(z)-\wp'(z'))/(2(\wp(z)-\wp(z')))$, which $E_1^*$ shares as it differs from $\zeta$ by a real-linear function (proof of \cref{lem:interp}(i)), and since $E_1^*(uz)=u^{-1}E_1^*(z)$ by its definition as a lattice sum. As $x(P)^{-2}=w^4$, $\mathcal Z_Q$ is the power series $E_1^*(z_Q)-\sum_{m\ge1}x(Q)^{2m-1}y(Q)\,w^{4m}$, an element of $\breve\OO[[w^4]]$.

Let $\mathcal T$ be the normalized trace,
\[
(\mathcal TG)(P)=(-p)^{-1}\sum_{[-p]P'=P}G(P');
\]
that is, $(\mathcal TG)\circ[-p]=(-p)^{-1}\sum_tG(w\oplus t)$, where $t$ runs over $\widehat E[-p]$. It maps $\breve\OO[[w]]$ into itself. Indeed, by Weierstrass division $\breve\OO[[w]]$ is free over $\breve\OO[[Y]]$, $Y=[-p](w)$, with basis $1,w,\dots,w^{q-1}$; the conjugates of $w$ over the field of fractions of $\breve\OO[[Y]]$ are the $w\oplus t$, so $\sum_tG(w\oplus t)$ is the trace of multiplication by $G$; and modulo $p$ this trace is the trace of $\bar\F_p[[w]]$ over $\bar\F_p[[w^q]]$, which vanishes, the extension of fields of fractions being purely inseparable of degree $q$.

Summing the lattice sum that defines $E_1^*$ over the lattice $\alpha^{-1}\Gamma$ gives
\[
\sum_tE_1^*(z+z_t)=\alpha E_1^*(\alpha z)
\]
for $0\ne\alpha\in\OK$, where $t$ runs over $E[\alpha]$. With the description of $\mathcal Z_Q$ as an average, this gives $\mathcal T\mathcal Z_Q=\mathcal Z_{[-p]Q}$ for $\alpha=-p$, and for $\alpha$ prime to $p$
\begin{equation}\label{eq:Zdist}
\mathcal Z_Q\circ[\alpha]=\alpha^{-1}\sum_{[\alpha]Q'=Q}\mathcal Z_{Q'} .
\end{equation}
By the expansion of $\mathfrak K_Q$ in \cref{sec:critical} with $(k,l)=(j,pj+1)$, whose sign is $(-1)^{(p+1)j}=1$, for $j\ge1$
\begin{equation}\label{eq:Rjlattice}
\mathcal R_j(Q)=\Big(\frac{p\,\pi}{\mathfrak u\,\Omega_D^2|\varepsilon_D|^2}\Big)^{j}\sum_{\gamma\in\Gamma}\frac{(\bar z_Q+\bar\gamma)^j}{(z_Q+\gamma)^{pj+1}},
\end{equation}
a sum that converges absolutely since $(p-1)j+1>2$.

Let $\breve\OO[[w]]^{\mathrm{per}}$ be the $\breve\OO$-module of the series $G\in\breve\OO[[w]]$ with $\mathcal T^rG=G$ for some $r\ge1$, a period of $G$, and $\OO[[w]]^{\mathrm{per}}=\breve\OO[[w]]^{\mathrm{per}}\cap\OO[[w]]$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:colfun}
Let $j\ge0$. There is an $\breve\OO$-linear map $\ell_j\colon\breve\OO[[w]]^{\mathrm{per}}\to\breve\OO$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\ell_j$ maps $\OO[[w]]^{\mathrm{per}}$ into $\OO$.
\item For every non-zero torsion point $Q$ of $E$ of order prime to $p$, $\mathcal Z_Q\in\breve\OO[[w]]^{\mathrm{per}}$ and $\ell_j(\mathcal Z_Q)=\mathcal R_j(Q)$.
\item Let $G\in\breve\OO[[w]]^{\mathrm{per}}$. For $u\in\OO^\times$, $G\circ[u]\in\breve\OO[[w]]^{\mathrm{per}}$ and $\ell_j(G\circ[u])=(u^p/\bar u)^j\,\ell_j(G)$. In particular the average $e_\Delta G=(p^2-1)^{-1}\sum_\zeta G\circ[\zeta]$ over the roots of unity $\zeta\in\OO^\times$ lies in $\breve\OO[[w]]^{\mathrm{per}}$, and in $\OO[[w]]^{\mathrm{per}}$ if $G$ does, and $\ell_j(e_\Delta G)=\ell_j(G)$.
\item For $G\in\breve\OO[[w]]^{\mathrm{per}}$, $\ell_0(G)=G(0)$ is the constant term of $G$, and $\ell_j(G)-\ell_0(G)\in pj\,\breve\OO$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c_n(G)$ for the coefficient of $w^n$ in $G\in\breve\OO[[w]]$.

\emph{Two properties of $\mathcal T$.} For $u\in\OO^\times$, $\mathcal T(G\circ[u])=(\mathcal TG)\circ[u]$, as $[u]$ commutes with $[-p]$ and permutes $\widehat E[-p]$. As $[i](w)=iw$, $\mathcal T$ therefore preserves each eigenspace $w^a\breve\OO[[w^4]]$, $0\le a\le3$, of $G\mapsto G\circ[i]$. Next, $\mathcal T((H\circ[-p])\,G)=H\,\mathcal TG$, and $w^{qa}=([-p](w)-p\,h)^a=\sum_b\binom ab(-p)^b\,(w^{a-b}\circ[-p])\,h^b$; as $\mathcal T$ preserves $\breve\OO[[w]]$, it follows that for $a\ge0$ and $v\ge1$
\begin{equation}\label{eq:Tcont}
\mathcal T\big(w^{qa}\breve\OO[[w]]\big)\subset p^v\breve\OO[[w]]+w^{a-v+1}\breve\OO[[w]].
\end{equation}

\emph{Functions on the reduction.} Let $A=\OO[x,y]/(y^2-x^3+Dx)$, and let $\hat A\subset\breve A$ be the $p$-adic completions of $A$ and of $\breve\OO\otimes_\OO A$; their elements can be evaluated at the points $Q$. Every point of the reduction of $E$ over $\bar\F_p$ other than the origin is the reduction of such a point $Q$: these points form a torsion group whose elements have order prime to $p$, as the reduction is supersingular, and for $N$ prime to $p$ the reduction maps $E[N]$ injectively \cite[Prop.~VII.3.1]{SilvermanAEC}, hence bijectively, onto the $N$-torsion of the reduction. A function on the affine curve $y^2=x^3-Dx$ over $\bar\F_p$ that vanishes at all its points is zero, and $\breve A/p$ is the ring of such functions. Hence:
\begin{enumerate}
\item[(I)] If $b\in\breve A[1/p]$ and $b(Q)\in\breve\OO$ for every $Q$, then $b\in\breve A$. Otherwise $p^sb\in\breve A\smallsetminus p\breve A$ for some $s\ge1$, and its reduction is a non-zero function that vanishes at every point.
\item[(S)] If $v,M\ge1$ and an $\breve\OO$-linear map $\mu\colon\breve\OO[[w^4]]\to\breve\OO/p^v$ vanishes on $w^{4M}\breve\OO[[w^4]]$, on $1$ and on every $\mathcal Z_Q$, then $\mu=0$. Otherwise let $s$ be the largest integer with $p^s\mu\ne0$. Then $p^s\mu$ vanishes on $p\breve\OO[[w^4]]$ and takes values in $p^{v-1}\breve\OO/p^v$, which we identify with $\bar\F_p$; if $\mu_m$ is its value at $w^{4m}$, it maps $\mathcal Z_Q$ to $-\sum_{1\le m<M}\mu_m\,\bar x^{2m-1}\bar y$, where $(\bar x,\bar y)$ is the reduction of $Q$. So the function $\sum_{m<M}\mu_mx^{2m-1}y$ vanishes at every point, all $\mu_m$ vanish, as the functions $x^ay$ are linearly independent, and with $p^s\mu(1)=0$ this gives $p^s\mu=0$, a contradiction.
\end{enumerate}
Let $\breve A^-$ be the set of $\phi\in\breve A$ with $\phi\circ[i]=-i\phi$; as $[i](x,y)=(-x,iy)$, its elements are the sums $\phi=\sum_{m\ge1}d_mx^{2m-1}y$ with $d_m\in\breve\OO$ tending to $0$. For such $\phi$ and $G\in\breve\OO[[w]]$ put
\[
\langle\phi,G\rangle=-\sum_{m\ge1}d_m\,c_{4m}(G).
\]
Then $\langle\phi,\mathcal Z_Q\rangle=\phi(Q)$ and $\langle\phi,1\rangle=0$; $\langle\phi,\cdot\rangle$ vanishes on $w^a\breve\OO[[w^4]]$ for $a=1,2,3$; it maps $\OO[[w]]$ into $\OO$ if $\phi\in\hat A$; and modulo $p^v$ it vanishes on $w^{4M}\breve\OO[[w]]$ if $d_m\in p^v\breve\OO$ for $m\ge M$.

\emph{Approximating functions.} For $k\ge0$ the function
\[
\rho_k(z)=E_1^*((-p)^kz)-(-p)^kE_1^*(z)=\zeta((-p)^kz)-(-p)^k\zeta(z)
\]
is elliptic, with Laurent coefficients at $0$ in $\Q$, so it is a rational function on $E$ over $\Q$, regular outside $E[p^k]$. Let $P_j$ be the polynomial of \cref{lem:interp}(i), so that $\mathcal R_j(Q)=P_j(x(Q),y(Q),E_1^*(z_Q))$ for every $Q$, taking $P_0(X,Y,Z)=Z$, and let $c_j\ge0$ be such that $p^{c_j}P_j$ has coefficients integral at $p$. Put
\[
F_k=P_j\big(x\circ[-p]^k,\,y\circ[-p]^k,\,\rho_k\big),\qquad \Phi_k=\frac14\sum_{m=0}^3i^m\,F_k\circ[i^m].
\]
These are rational functions on $E$ over $K$ regular outside $E[p^k]$, so they lie in $A[1/p,1/\mathcal H]$ with $\mathcal H=\prod_T(x-x(T))\in\Q[x]$, the product over $T\in E[p^k]\smallsetminus\{O\}$. Each such $T$ reduces to the origin, so $x(T)$ has negative valuation, and $\mathcal H=\mathcal H(0)\,\mathcal H_1$ with $\mathcal H_1\in1+p\Z_p[x]$, a unit of $\hat A$; hence $F_k,\Phi_k\in\hat A[1/p]$. For every $Q$, $E_1^*((-p)^kz_Q)=\rho_k(Q)+(-p)^kE_1^*(z_Q)$ with all three terms in $\breve\OO$, so
\[
F_k(Q)\equiv P_j\big(x([-p]^kQ),\,y([-p]^kQ),\,E_1^*((-p)^kz_Q)\big)=\mathcal R_j([-p]^kQ)\pmod{p^{k-c_j}\breve\OO}.
\]
By \eqref{eq:Rj}, since $\sigma(iz)=i\sigma(z)$ and $4\mid(p+1)j$, we have $\mathcal R_j([i]Q)=-i\,\mathcal R_j(Q)$; so $\Phi_k(Q)\equiv\mathcal R_j([-p]^kQ)\bmod p^{k-c_j}$ as well. For $k\ge c_j$ all values of $\Phi_k$ are therefore integral, and $\Phi_k\in\breve A^-\cap\hat A$ by (I). For $k\ge c_j$ put $\ell_{j,k}=\langle\Phi_k,\cdot\rangle$; then
\begin{equation}\label{eq:ljk}
\ell_{j,k}(\mathcal Z_Q)\equiv\mathcal R_j([-p]^kQ)\pmod{p^{k-c_j}}.
\end{equation}

\emph{Stabilization.} For $k\ge c_j$, $\ell_{j,k+1}\equiv\ell_{j,k}\circ\mathcal T\bmod p^{k-c_j}$ on $\breve\OO[[w]]$. Indeed, both sides vanish on the eigenspaces $w^a\breve\OO[[w^4]]$ with $a\ne0$, which $\mathcal T$ preserves. On $\breve\OO[[w^4]]$ their difference modulo $p^{k-c_j}$ vanishes on $1$, as $\mathcal T1=-p$, on every $\mathcal Z_Q$, by \eqref{eq:ljk} and $\mathcal T\mathcal Z_Q=\mathcal Z_{[-p]Q}$, and on $w^{4M}\breve\OO[[w^4]]$ for $M$ large, by \eqref{eq:Tcont}; so it vanishes by (S).

\emph{The functional; parts (i) and (ii).} Let $G\in\breve\OO[[w]]^{\mathrm{per}}$ have period $r$. Applying the stabilization $r$ times, $\ell_{j,k+r}(G)\equiv\ell_{j,k}(\mathcal T^rG)=\ell_{j,k}(G)\bmod p^{k-c_j}$; so the values $\ell_{j,k}(G)$, for $k\ge c_j$ divisible by $r$, converge, and we let $\ell_j(G)$ be their limit. It does not depend on $r$, as two periods have a common multiple, and $\ell_j$ is $\breve\OO$-linear, with
\begin{equation}\label{eq:ljlim}
\ell_j(G)\equiv\ell_{j,k}(G)\pmod{p^{k-c_j}}\qquad(k\ge c_j,\ r\mid k).
\end{equation}
Part (i) holds because each $\ell_{j,k}$ maps $\OO[[w]]$ into $\OO$. For (ii), if $Q$ has order $N$ and $r$ is the order of $-p$ modulo $N$, then $\mathcal T^r\mathcal Z_Q=\mathcal Z_Q$, and \eqref{eq:ljk} and \eqref{eq:ljlim} give $\ell_j(\mathcal Z_Q)\equiv\mathcal R_j(Q)\bmod p^{k-c_j}$ for all large $k$ divisible by $r$.

\emph{Part (iii).} Let $u\in\OO^\times$. As $\mathcal T$ commutes with $G\mapsto G\circ[u]$, the series $G\circ[u]$ lies in $\breve\OO[[w]]^{\mathrm{per}}$, with the same period $r$ as $G$. First let $u=\alpha\in\OK$, so that $\alpha$ is prime to $p$. The $z_{Q'}+\Gamma$ for the points $Q'$ with $[\alpha]Q'=Q$ make up $\alpha^{-1}(z_Q+\Gamma)$, so \eqref{eq:Rjlattice} gives $\sum_{[\alpha]Q'=Q}\mathcal R_j(Q')=\alpha^{pj+1}\bar\alpha^{-j}\mathcal R_j(Q)$ for $j\ge1$, and the distribution relation of $E_1^*$ gives it for $j=0$. As $[-p]^k$ maps the set of these $Q'$ onto the set of $Q''$ with $[\alpha]Q''=[-p]^kQ$, \eqref{eq:Zdist} and \eqref{eq:ljk} give
\[
\ell_{j,k}(\mathcal Z_Q\circ[\alpha])\equiv\alpha^{-1}\sum_{[\alpha]Q''=[-p]^kQ}\mathcal R_j(Q'')=\Big(\frac{\alpha^p}{\bar\alpha}\Big)^j\mathcal R_j([-p]^kQ)\equiv\Big(\frac{\alpha^p}{\bar\alpha}\Big)^j\ell_{j,k}(\mathcal Z_Q)\bmod p^{k-c_j}.
\]
The substitution $G\mapsto G\circ[\alpha]$ fixes $1$, preserves the eigenspaces of $G\mapsto G\circ[i]$ and maps each $w^n\breve\OO[[w]]$ into itself; so (S) gives $\ell_{j,k}(G\circ[\alpha])\equiv(\alpha^p/\bar\alpha)^j\ell_{j,k}(G)\bmod p^{k-c_j}$ for all $G\in\breve\OO[[w]]$, and \eqref{eq:ljlim} gives (iii) for $\alpha$. For general $u$, let $v\ge1$, fix $k\ge c_j+v$ divisible by $r$, and let $M$ be such that $\ell_{j,k}$ vanishes modulo $p^v$ on $w^{4M}\breve\OO[[w]]$. Since $[-p](w)-w^q\in pw\OO[[w]]$, $[p]$ maps $(p,w)^m\cap w\OO[[w]]$ into $(p,w)^{m+1}$, so $[p^n](w)\in(p,w)^{n+1}$. Choose $n\ge v+4M$ and $\alpha\in\OK$ with $u=\alpha+p^n\beta$, $\beta\in\OO$. As $[u](w)=[\alpha](w)\oplus[\beta]([p^n](w))$, $[u](w)-[\alpha](w)\in(p,w)^{n+1}$, so $G\circ[u]-G\circ[\alpha]\in(p,w)^{n+1}\breve\OO[[w]]\subset p^v\breve\OO[[w]]+w^{4M}\breve\OO[[w]]$. By \eqref{eq:ljlim},
\[
\ell_j(G\circ[u])\equiv\ell_{j,k}(G\circ[u])\equiv\ell_{j,k}(G\circ[\alpha])\equiv\ell_j(G\circ[\alpha])=\Big(\frac{\alpha^p}{\bar\alpha}\Big)^j\ell_j(G)\equiv\Big(\frac{u^p}{\bar u}\Big)^j\ell_j(G)\pmod{p^v},
\]
and $v$ is arbitrary. Finally, complex conjugation of $\OO$ induces the Frobenius of $\OO/p=\F_{p^2}$ and preserves the group of roots of unity of order $p^2-1$, which reduction maps isomorphically onto $\F_{p^2}^\times$; so $\bar\zeta=\zeta^p$ for these $\zeta$, and $\ell_j(G\circ[\zeta])=\ell_j(G)$. As $p^2-1$ is a unit and $[\zeta]\in\OO[[w]]$, the assertions on $e_\Delta G$ follow.

\emph{Part (iv).} For $j=0$, $c_0=0$, $F_k=\rho_k$ and $\Phi_k=\rho_k$, as $\rho_k\circ[i]=-i\rho_k$. So $\ell_{0,k}(\mathcal Z_Q)=\rho_k(Q)=\mathcal Z_{[-p]^kQ}(0)-(-p)^k\mathcal Z_Q(0)$, which is the value at $\mathcal Z_Q$ of
\[
\nu_k(G)=(\mathcal T^kG)(0)-(-p)^kG(0).
\]
The two functionals also agree on $1$ and on the eigenspaces $w^a\breve\OO[[w^4]]$, $a\ne0$, where both vanish, and modulo every $p^v$ both vanish on $w^{4M}\breve\OO[[w]]$ for $M$ large, by \eqref{eq:Tcont}; so $\ell_{0,k}=\nu_k$ by (S). For $G$ of period $r$ and $r\mid k$ this gives $\ell_{0,k}(G)=(1-(-p)^k)\,G(0)$, whose limit is $G(0)$. Let $j\ge1$, write $\Phi_k^{(j)}$ for the functions above and $\Phi_k^{(0)}=\rho_k$, and let $k\ge c_j+1+v_p(j)$. The values of $\Phi_k^{(j)}-\Phi_k^{(0)}$ are congruent modulo $p^{k-c_j}$ to $\mathcal R_j([-p]^kQ)-\mathcal R_0([-p]^kQ)$, which lies in $pj\breve\OO$ by \cref{lem:interp}(ii). So $(\Phi_k^{(j)}-\Phi_k^{(0)})/(pj)\in\breve A^-$ by (I), $\ell_{j,k}-\ell_{0,k}$ takes values in $pj\breve\OO$ on $\breve\OO[[w]]$, and by \eqref{eq:ljlim} so does $\ell_j-\ell_0$ on $\breve\OO[[w]]^{\mathrm{per}}$.
\end{proof}

Let $\vartheta\colon\Gal(K_\infty/K)\to1+p\OO$ be the character attached by class field theory, through the identification of $\Gal(K_\infty/K)$ with $1+p\OO$ in \cref{sec:inertfitt} under which $u$ corresponds to the elements whose lifts to $G_K$ act on $T_pE$ as $[\zeta u]$ with $\zeta$ a root of unity, to the homomorphism $u\mapsto\bar u^p/u$ of $\OO^\times$; equivalently, $\vartheta(\gamma)=\bar a^{\,p}/a$ when a lift of $\gamma$ to $G_K$ acts on $T_pE$ as $[a]$; this homomorphism is trivial on the roots of unity in $\OO^\times$, because Frobenius on $\OO/p=\F_{p^2}$ is complex conjugation, and it takes values in $1+p\OO$. For $j\ge1$ and $e\ge1$ let $F\subset K_\infty$ be the fixed field of the kernel of $\vartheta^j$ modulo $p^e$, $G_F=\Gal(F/K)$, $R=(\OO/p^e)[G_F]$, and $\vartheta^j_e\colon R\to\OO/p^e$ the homomorphism induced by $\vartheta^j$; let $U=T_pE\otimes_\OO R$ be as in \cref{lem:deepcore}.

\begin{proposition}\label{prop:edgerow}
Let $j\ge1$ and $e\ge1$. There is an $R$-linear map $\varrho\colon H^1(K_p,U)\to R$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $V_j\in K$, and $\vartheta^j_e\big(\varrho(\loc_pc_F)\big)$ is congruent modulo $p^e$ to the product of $V_j$ and a unit of $\OO$ that does not depend on $e$.
\item If $1\le a\le e$ and $p^{a-1}\mid j$, then the kernel of the reduction
\[
\aug_a(\varrho)\colon H^1(K_p,E[p^a])\to\OO/p^a
\]
is the image of the Kummer map $E(K_p)/p^a\to H^1(K_p,E[p^a])$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Local Iwasawa cohomology.} Let $\Phi=K_p$, let $\Theta_\infty$ be the completion of $K_\infty$ at its prime above $p$, and let $H^1_{\mathrm{Iw}}=\varprojlim_\Theta H^1(\Theta,T_pE)$, the limit under corestriction over the finite extensions $\Theta$ of $\Phi$ in $\Theta_\infty$, a module over $\Lambda_2=\OO[[\Gal(K_\infty/K)]]$. We use the results of Burungale, Kobayashi and Ota \cite[\S2]{BKO}, \cite[\S2]{BKO24} with their Lubin--Tate group for the uniformizer $-p$ equal to $\widehat E$, with the action of $\OO$ defined above, and its logarithm $\lambda$ normalized by $d\lambda=\omega$, as in \cite[\S3, after (3.6)]{BKO}. Since $K_\infty/K$ is unramified outside $p$ and $\Gal(K_\infty/K)$ is the image of the principal units of $K_p$ (\cref{sec:inertfitt}), $p$ is totally ramified in $K_\infty$, $\Gal(K_\infty/K)=\Gal(\Theta_\infty/\Phi)\cong\Z_p^2$, and the norm group of $\Theta_\infty/\Phi$ contains the roots of unity of $K_p$, whose Artin symbols lie in the torsion-free group $\Gal(K_\infty/K)$, and $-p$, whose Artin symbol in $K_\infty/K$ is that of the idele equal to $(-p)^{-1}$ at the places other than $p$, hence trivial. By local class field theory, $\Theta_\infty$ is therefore contained in, and as both are $\Z_p^2$-extensions of $\Phi$ equal to, the subfield of $\Phi_\infty=\Phi(\widehat E[p^\infty])$ fixed by the torsion subgroup $\Delta$ of $\Gal(\Phi_\infty/\Phi)$, whose norm group is generated by $-p$ and the roots of unity; this is the field $\Theta_\infty$ of \cite[\S2.1.1]{BKO24}, the union of the subfields $\Theta_n$ of $\Phi_n=\Phi(\widehat E[p^{n+1}])$ of degree $p^{2n}$ over $\Phi$. The $\pi$-adic Tate module of \cite{BKO24} is $T_pE$ as an $\OO[G_\Phi]$-module (the inverse systems for $[-p]$ and $[p]$ differ by the signs $(-1)^n$). Through the trace of $\OO/\Z_p$, the Weil pairing $y\mapsto e(\cdot,y)$ identifies $T_pE$ with $T_pE^{\otimes-1}(1)=\operatorname{Hom}_\OO(T_pE,\OO)(1)$, compatibly with $G_\Phi$, so that $\alpha\in\OO$ acts as $[\bar\alpha]$, since $e([\alpha]s,s')=e(s,[\bar\alpha]s')$; any isomorphism of $G_\Phi$-modules between these two modules is conjugate-linear, as $G_\Phi$ acts on them through the Lubin--Tate character and its conjugate. With the isomorphism $U^*_\infty\cong\varprojlim_nH^1(\Theta_n,T_pE^{\otimes-1}(1))$ of $\Lambda_2$-modules \cite[(2.4)]{BKO24}, where $U^*_\infty$ is the module of twisted norm-compatible principal units of the tower $(\Phi_n)_n$ fixed by $\Delta$ \cite[\S2.1.1]{BKO24}, we obtain a bijection $\Upsilon\colon H^1_{\mathrm{Iw}}\to U^*_\infty$ that commutes with $\Gal(K_\infty/K)$ and is conjugate-linear for $\OO$. As $U^*_\infty$ is free of rank two over $\Lambda_2$ \cite[\S2.1.1]{BKO24}, so is $H^1_{\mathrm{Iw}}$.

\emph{Logarithmic derivatives of Coleman power series.} Fix a generator $v=(v_n)_n$ of the $\pi$-adic Tate module, $v_n\in\widehat E[p^{n+1}]$, and let $\delta_n(x)\in\Phi_n$ and $\delta(x)\in\OO$ be the Coates--Wiles derivatives of $x\in U^*_\infty$ \cite[\S2]{BKO}: if $x=u\otimes a\otimes v^{\otimes-1}$ with $u=(u_n)_n$ a norm-compatible system of principal units and $a\in\OO$, and $\kappa\in\OO[[w]]^\times$ is the Coleman power series with $\kappa(v_n)=u_n$ for all $n$, then $\delta_n(x)=a\,\kappa'(v_n)/(\lambda'(v_n)\kappa(v_n))$ and $\delta(x)=a\,\kappa'(0)/\kappa(0)$; moreover $\delta_n(\gamma x)=\delta_n(x)^\gamma$ for $\gamma\in\Gal(\Phi_\infty/\Phi)$ \cite[\S2]{BKO}. As a non-zero element of $\OO[[w]]$ has only finitely many zeros in the maximal ideal of an algebraic closure of $\Phi$ (Weierstrass preparation), there is a unique $g_x\in\OO[[w]]$ with $g_x(\tau v_n)=\tau(\delta_n(x))$ for all $n\ge0$ and $\tau\in\Gal(\Phi_\infty/\Phi)$, namely $a\,\kappa'/(\lambda'\kappa)$ for $x$ as above, and $x\mapsto g_x$ is $\OO$-linear, with $g_x(0)=\delta(x)$. It has two further properties.
\begin{enumerate}
\item[(a)] $\mathcal Tg_x=g_x$. For $x$ as above the series $\prod_t\kappa(w\oplus t)$, $t\in\widehat E[-p]$, and $\kappa([-p](w))$ agree at every $\tau v_{n+1}$, because the points $\tau v_{n+1}\oplus t$ are the conjugates of $\tau v_{n+1}$ over $\Phi_n$ and $u$ is norm-compatible; so they are equal. Their logarithmic derivatives, divided by $\lambda'$, are $\sum_tg(w\oplus t)$ and $-p\,g([-p](w))$ with $g=\kappa'/(\lambda'\kappa)$, because $\lambda(w\oplus t)=\lambda(w)+\lambda(t)$ and $\lambda\circ[-p]=-p\lambda$.
\item[(b)] $g_{\gamma x}=g_x\circ[a]$ if $\gamma\in\Gal(\Phi_\infty/\Phi)$ acts on $\widehat E[p^\infty]$ as $[a]$, as both take the value $\tau(\delta_n(x)^\gamma)$ at $\tau v_n$. In particular $g_x\circ[\zeta]=g_x$ for the roots of unity $\zeta\in\OO^\times$, since $\Delta$ acts trivially on $U^*_\infty$.
\end{enumerate}
By (a), $g_x\in\OO[[w]]^{\mathrm{per}}$. For $\xi\in H^1_{\mathrm{Iw}}$ put $\mathcal L_j(\xi)=\overline{\ell_j(g_{\Upsilon(\xi)})}$, an element of $\OO$ by \cref{lem:colfun}(i). The map $\mathcal L_j\colon H^1_{\mathrm{Iw}}\to\OO$ is $\OO$-linear, as $\Upsilon$ and the conjugation are conjugate-linear, and if a lift of $\gamma\in\Gal(K_\infty/K)$ to $G_K$ acts on $T_pE$ as $[a]$, then by (b) and \cref{lem:colfun}(iii)
\[
\mathcal L_j(\gamma\xi)=\overline{(a^p/\bar a)^j}\,\mathcal L_j(\xi)=\vartheta(\gamma)^j\,\mathcal L_j(\xi).
\]

\emph{Descent.} Let $F_w$ be the completion of $F$ at $p$, so that $H^1(K_p,U)=H^1(F_w,T_pE/p^e)$ (\cref{lem:deepcore}), and let $I_F$ be the kernel of $\Lambda_2\to R$. The natural map $H^1_{\mathrm{Iw}}\to H^1(F_w,T_pE/p^e)$ induces an isomorphism $H^1_{\mathrm{Iw}}/I_FH^1_{\mathrm{Iw}}\cong H^1(K_p,U)$ of $\Lambda_2$-modules. Indeed, for finite extensions $\Theta\subset\Theta'$ of $\Phi$ in $\Theta_\infty$, corestriction $H^1(\Theta',T_pE)\to H^1(\Theta,T_pE)$ is surjective: by local duality, under which $T_pE$ is dual to $E[p^\infty]$ through the Weil pairing, it is dual to restriction $H^1(\Theta,E[p^\infty])\to H^1(\Theta',E[p^\infty])$, whose kernel $H^1(\Gal(\Theta'/\Theta),E(\Theta')[p^\infty])$ vanishes because $E(\Theta')[p]=0$, as a $p$-group acting on a non-zero finite $p$-group fixes a non-zero element and $E(K_p)[p]=0$ (\cref{lem:localD}(d)). These groups being compact, $H^1_{\mathrm{Iw}}\to H^1(F_w,T_pE)$ is surjective, and so is $H^1(F_w,T_pE)\to H^1(F_w,T_pE/p^e)$, as $H^2(F_w,T_pE)$ is dual to $H^0(F_w,E[p^\infty])=0$. The map commutes with $\Gal(K_\infty/K)$, and $\Gal(K_\infty/F)$ acts trivially on its target, so it factors through $H^1_{\mathrm{Iw}}/I_FH^1_{\mathrm{Iw}}$, which is free of rank two over $R$; and $H^1(K_p,U)$ is free of rank two over $R$ (\cref{lem:deepcore}(i)). A surjection between finite sets of the same size is a bijection.

\emph{The map $\varrho$.} By the descent, the reduction of $\mathcal L_j$ modulo $p^e$, which is $\OO$-linear and equivariant for $\vartheta^j$, factors through the specialization $H^1(K_p,U)\otimes_{R,\vartheta^j_e}\OO/p^e$, which is $H^1(K_p,T_pE\otimes_{\OO,\vartheta^j_e}\OO/p^e)$ by \cref{lem:deepcore}(i). Since $H^1(K_p,U)$ is free over $R$ by the same lemma, the resulting $\OO/p^e$-linear map lifts to an $R$-linear map $\varrho$ with $\vartheta^j_e\circ\varrho$ equal to it.

\emph{Weight zero.} By \cref{lem:colfun}(iv), $\mathcal L_0(\xi)=\overline{g_{\Upsilon(\xi)}(0)}=\overline{\delta(\Upsilon(\xi))}$. For $x\in U^*_\infty$, (a) gives
\[
\sum_{\tau\in\Gal(\Phi_0/\Phi)}\delta_0(x)^\tau=\sum_{t\ne0}g_x(t)=-p\,(\mathcal Tg_x)(0)-g_x(0)=-(p+1)\,\delta(x),
\]
the sum over the non-zero $t\in\widehat E[-p]$. The left side is $\delta^{\mathrm{ac}}_0(x)$ in the notation of \cite[(2.8)]{BKO24}, as the field $\Psi_0$ there is $\Phi$, and by \cite[(2.8), (2.10) and Lemma~2.2(2)]{BKO24} with $n=0$ it depends only on the image $x_0$ of $x$ in $H^1(\Phi,T_pE^{\otimes-1}(1))$, and it vanishes exactly when $x_0$ lies in the finite part $H^1_f(\Phi,T_pE^{\otimes-1}(1))$. As $\Upsilon$ comes from an isomorphism of $G_\Phi$-modules $T_pE\cong T_pE^{\otimes-1}(1)$, $\mathcal L_0(\xi)$ therefore depends only on the image $\xi_0$ of $\xi$ in $H^1(K_p,T_pE)$, and it vanishes exactly when $\xi_0$ lies in $H^1_f(K_p,T_pE)$, which is the image of the Kummer map $E(K_p)\otimes\Z_p\to H^1(K_p,T_pE)$ \cite[Example~3.11]{BlochKato}, this image being saturated (\cref{sec:inertfitt}). Every class of $H^1(K_p,T_pE)$ is such a $\xi_0$, as $H^1_{\mathrm{Iw}}\to H^1(K_p,T_pE)$ is surjective (descent, with $F=K$). The map $\delta$ factors through the anticyclotomic quotient $V^*_\infty$ of $U^*_\infty$, being $p/(p+1)$ times the derivative $\delta_\chi$ of \cite[\S2]{BKO} at the trivial character $\chi$ by the display above, and by \cite[Thm.~3.4]{BKO} it is a unit at some element of $V^*_\infty$; so $\mathcal L_0$ is a surjection $H^1(K_p,T_pE)\to\OO$ whose kernel is the Kummer image.

\emph{Part (ii).} As $\vartheta$ takes values in $1+p\OO$ and $p^{a-1}\mid j$, $\vartheta^j\equiv1\bmod p^a$, so $\vartheta^j_e$ and the augmentation agree modulo $p^a$, and $\aug_a(\varrho)$ is the reduction modulo $p^a$ of the map induced by $\mathcal L_j$ on $H^1(K_p,T_pE\otimes_{\OO,\vartheta^j_e}\OO/p^e)$, whose reduction modulo $p^a$ is $H^1(K_p,E[p^a])$. Since $\ell_j-\ell_0$ takes values in $pj\OO\subset p^a\OO$ on $\OO[[w]]^{\mathrm{per}}$ (\cref{lem:colfun}(i) and (iv)), which contains every $g_x$, $\mathcal L_j\equiv\mathcal L_0\bmod p^a$, and this is the reduction modulo $p^a$ of $\mathcal L_0$, a surjection $H^1(K_p,T_pE)\to\OO$ whose kernel is the Kummer image. Since $E(K_p)[p]=0$ (\cref{lem:localD}(d)) and $H^2(K_p,E[p])$ is dual to it, the local Kummer sequence shows that the kernel of its reduction modulo $p^a$ is the image of $E(K_p)/p^a$.

\emph{Part (i).} Let $\psi^\circ_D$ be the finite character of \cref{lem:localD}($\psi$), so that $\psi_D((\alpha))=\alpha\,\psi^\circ_D(\alpha)$ for $\alpha\in\OK$ prime to $2D$; it factors through $(\OK/f)^\times$, takes values in the fourth roots of unity and satisfies $\psi^\circ_D(u)=u^{-1}$ for units $u$. For $c\in(\OK/f)^\times$ let $Q_c$ be the $f$-division point with $z_{Q_c}=\Omega_D\varepsilon_Dc/f$, and put $\mathcal F=\sum_c\overline{\psi^\circ_D}(c)\,\mathcal Z_{Q_c}$. The system $\xi=(\loc_pc_{F'})_{F'}$, $F'$ running over the finite extensions of $K$ in $K_\infty$, is an element of $H^1_{\mathrm{Iw}}$ whose image in $H^1(K_p,U)$ is $\loc_pc_F$, so the value in (i) is congruent modulo $p^e$ to $\mathcal L_j(\xi)=\overline{\ell_j(g_{\Upsilon(\xi)})}$.

We identify $g_{\Upsilon(\xi)}$. Put $\Omega'=\Omega_D\varepsilon_D$, let $\phi_D\in\OK$ generate $\mathfrak f_D$, let $H_D$ be the kernel of $\psi^\circ_D$ on $(\OK/\mathfrak f_D)^\times$, and for $c\in\OK$ prime to $\mathfrak f_D$ let $Q'_c$ be the point with $z_{Q'_c}=\Omega'c/\phi_D$. By \cref{lem:localD}($\psi$), (d) and (e), $\psi^\circ_D(-1)=\psi^\circ_D(p)=\psi^\circ_D(\beta)=-1$, so $-p\in H_D$ and $\beta H_D=-H_D$; as Frobenius at $\mathfrak b$ acts on torsion as $[\psi_D(\mathfrak b)]$ and $\psi^\circ_D(\psi_D(\mathfrak b))=1$, $\Gal(K(E[\mathfrak f_Dp^{n+1}])/K(E[p^{n+1}]))$ acts on $E[\mathfrak f_D]$ through all of $H_D$ (given $h\in H_D$, choose $\tilde h\in\OK$ with $\tilde h\equiv h\bmod\mathfrak f_D$ and $\tilde h\equiv1\bmod p^{n+1}$; then $\psi_D((\tilde h))=\psi^\circ_D(h)\,\tilde h=\tilde h$, so the product of the Frobenius elements of the prime factors of $(\tilde h)$ fixes $E[p^{n+1}]$ and acts on $E[\mathfrak f_D]$ as $h$, as in the proof of \cref{lem:localD}(c)), and its decomposition group at $p$ acts through the powers of $-p$.

Let ${}_\beta\theta$ be Kato's theta function of the ideal $(\beta)$, with divisor $\beta^2(O)-E[\beta]$ \cite[15.4 and (15.4.1)]{Kato}, and $\alpha_n$ the point with $z_{\alpha_n}=\Omega'/(\phi_Dp^{n+1})$; the elliptic units of \cref{sec:inertfitt} with $T=\emptyset$ are $\zeta_n={}_\beta\theta(\alpha_n)^{-1}$ \cite[15.5]{Kato}. Write $\alpha_n=Q'_{a_n}+P_n$ with $a_np^{n+1}\equiv1\bmod\mathfrak f_D$ and $P_n\in E[p^{n+1}]$; then $[p]P_{n+1}=P_n$, so $v^{\mathrm K}=((-1)^nP_n)_n$ generates the Tate module of $\widehat E$ for $-p$. The localization at $p$ of the corestriction of $\zeta_n$ to $K(E[p^{n+1}])$ is the unit $u_n=\prod_{c\in H_D}{}_\beta\theta(Q'_{ca_n}+P_n)^{-1}$ of $\Phi_n$; since $\psi^\circ_D(a_n)=(-1)^{n+1}$ and ${}_\beta\theta$ is even, $u_n=\kappa(v^{\mathrm K}_n)$ for $\kappa(P)=\prod_{c\in H_D}{}_\beta\theta(Q'_c-P)^{-1}$. As a series in $w$, $\kappa$ lies in $\OO[[w]]^\times$: no $Q'_c$ reduces into $E[\beta]$, ${}_\beta\theta(Q'_c)$ is a unit at $p$ \cite[15.5]{Kato}, and Frobenius at $p$ fixes the coefficients, as it acts on the $Q'_c$ as $[-p]$. The $\zeta_n$ are norm-compatible \cite[15.5]{Kato}, hence so are the $u_n$, as $p$ has one prime above it in $K(E[p^{n+1}])$; so $\kappa$ is the Coleman power series of $(u_n)_n$ for $v^{\mathrm K}$ \cite[\S2]{BKO}. Let $\varsigma\in\OO^\times$ be the root of unity of order prime to $p$ with $\varsigma\equiv\kappa(0)\bmod p$. As $u_n\equiv\kappa(0)$ modulo the maximal ideal of $\Phi_n$ for every $n$, $[\Phi_{n+1}:\Phi_n]=p^2$ and $\varsigma^{p^2}=\varsigma$, the $u_n/\varsigma$ form a norm-compatible system of principal units with the same Kummer classes as the $u_n$; it is through $(u_n/\varsigma)_n$ that the system enters $U^*_\infty$, which is built from principal units, and its Coleman power series $\kappa/\varsigma$ has the same logarithmic derivative as $\kappa$. As $d\log{}_\beta\theta/\omega=\beta^2E_1^*(z)-\beta E_1^*(\beta z)$, on complex points $\kappa'/(\lambda'\kappa)=\beta^2G+\beta\,G\circ[-\beta]$ with $G(P)=\sum_{c\in H_D}E_1^*(z_{Q'_c}-z_P)$, and the average of $G\circ[u]$ over the units $u$ of $\OK$ is $\frac14\mathcal F'\circ[-1]=\frac14\mathcal F'$, as each $\mathcal Z_Q$ is a series in $w^4$, where $\mathcal F'=\sum_{c\in(\OK/\mathfrak f_D)^\times}\overline{\psi^\circ_D}(c)\,\mathcal Z_{Q'_c}=4\sum_{c\in H_D}\mathcal Z_{Q'_c}$, because $\mathcal Z_{[u]Q}=u^{-1}\mathcal Z_Q$ and $\psi^\circ_D(u)=u^{-1}$. Under \cite[(2.3), (2.4)]{BKO24} corestriction from $\Phi_n$ to $\Theta_n$ becomes $(p^2-1)e_\Delta$; the twist uses $\eta\,(v^{\mathrm K})^{\otimes-1}$ with $\eta\in\OO^\times$ fixed by the Betti generator; and by property (b) of $g_x$ the smoothing factor acts on $g$ as $\mathcal S_\beta(g)=\beta^2g+\beta\,g\circ[-\beta]$, since $\psi_D((\beta))=-\beta$. Hence, for $v=v^{\mathrm K}$, $\mathcal S_\beta(g_{\Upsilon(\xi)})=\mathcal S_\beta\big(\tfrac14\eta(p^2-1)\,e_\Delta\mathcal F'\big)$; and $\mathcal S_\beta$ is injective on the series fixed by every $[\zeta]$, $\zeta$ a root of unity in $\OO^\times$, as both of these are (by property (b) of $g_x$, and by construction): in the variable $\lambda(w)$, $[\zeta]$ multiplies the coefficient of $\lambda^k$ by $\zeta^k$, so such a series involves only the $\lambda^k$ with $(p^2-1)\mid k$, and $\mathcal S_\beta$ multiplies the coefficient of $\lambda^k$ by $\beta^2+\beta(-\beta)^k=\beta^2+\beta^{k+1}\ne0$ for these $k$.

Finally, the $Q_c$ with $c\equiv c_0\bmod\mathfrak f_D$ are the $f_0$-division points of $Q'_{c_0}$, where $f_0=f/\phi_D$ is a unit at $p$, so $\mathcal F=f_0\,\mathcal F'\circ[f_0]$ by \eqref{eq:Zdist}; and replacing $v$ by $[b]v$ replaces $g_{\Upsilon(\xi)}$ by $g_{\Upsilon(\xi)}\circ[b^{-1}]$. Therefore, writing $v=[b\,f_0^{-1}]\,v^{\mathrm K}$ with $b\in\OO^\times$,
\[
g_{\Upsilon(\xi)}=\frac{\eta\,(p^2-1)}{4f_0}\,(e_\Delta\mathcal F)\circ[b^{-1}],
\]
where $\eta(p^2-1)/(4f_0)\in\OO^\times$ and $b$ do not depend on $F'$; $b=1$ when $v_n=(-1)^n$ times the point with $z=\Omega'f^*/p^{n+1}$, $ff^*\equiv1\bmod p^{n+1}$. By \cref{lem:colfun}(iii),
\[
\ell_j(g_{\Upsilon(\xi)})=\eta(p^2-1)(4f_0)^{-1}(\bar b/b^p)^j\,\ell_j(e_\Delta\mathcal F).
\]
The sum $\mathcal F$ is fixed by $\mathcal T$, because $[-p]Q_c=Q_{-pc}$ and $\psi^\circ_D(-p)=1$, as $\psi_D((p))=-p$ (\cref{lem:localD}(d)), and hence so is $e_\Delta\mathcal F$. By \cref{lem:colfun}(ii) and (iii),
\[
\ell_j(e_\Delta\mathcal F)=\ell_j(\mathcal F)=\sum_c\overline{\psi^\circ_D}(c)\,\mathcal R_j(Q_c).
\]

Hence the value in (i) is a unit of $\OO$ times the conjugate of $\sum_c\overline{\psi^\circ_D}(c)\,\mathcal R_j(Q_c)$, which we now compute from \eqref{eq:Rjlattice}. For $Q=Q_c$ and $\gamma=\Omega_D\varepsilon_D\alpha$ we have $z_{Q_c}+\gamma=\Omega_D\varepsilon_D\alpha'/f$ with $\alpha'=c+f\alpha$, and $f$ and $\Omega_D$ are real, so that
\[
\frac{(\bar z_{Q_c}+\bar\gamma)^j}{(z_{Q_c}+\gamma)^{pj+1}}=\Big(\frac{f}{\Omega_D}\Big)^{(p-1)j+1}\bar\varepsilon_D^{\,j}\,\varepsilon_D^{-pj-1}\,\frac{\bar\alpha'^{\,j}}{\alpha'^{\,pj+1}}.
\] Since $(p+1)j\equiv0\bmod4$ and $\psi^\circ_D$ takes values in the fourth roots of unity,
\[
\overline{\psi^\circ_D}(\alpha')\bar\alpha'^{\,j}\alpha'^{-pj-1}=\bar\psi_D^{\,(p+1)j+1}((\alpha'))\,N\alpha'^{-pj-1},
\]
which depends only on the ideal $(\alpha')$; each ideal prime to $f$ has four generators, and $K$ has class number one. Hence
\begin{align*}
\sum_{c\in(\OK/f)^\times}\overline{\psi^\circ_D}(c)\,\mathcal R_j(Q_c)&=\Big(\frac{p\,\pi}{\mathfrak u\,\Omega_D^2|\varepsilon_D|^2}\Big)^{j}\Big(\frac{f}{\Omega_D}\Big)^{(p-1)j+1}\bar\varepsilon_D^{\,j}\,\varepsilon_D^{-pj-1}\cdot4\,L_f\big(\bar\psi_D^{\,(p+1)j+1},pj+1\big)\\
&=4f\,V_j\cdot|\varepsilon_D|^{-2j}\,\bar\varepsilon_D^{\,j}\,\varepsilon_D^{-pj-1} .
\end{align*}
The last three factors form a unit of $\OO$, equal to $1$ if $D>0$. This gives the congruence in (i), the unit being the product of $4f$, these three factors and the units above, none of which depends on $e$. Finally $V_j\in K$: by \cref{lem:interp}(i) and the argument of the proof of \cref{lem:AT}(i), Frobenius at an ideal $\mathfrak b$ prime to $fp$ sends $\mathcal R_j(Q_c)$ to $\mathcal R_j(Q_{c'})$ with $c'\equiv\psi_D(\mathfrak b)c$, and $\psi^\circ_D(\psi_D(\mathfrak b))=1$, so the sum is fixed by $\Gal(K(E[f])/K)$ and lies in $K$; as $\varepsilon_D\in K$, $V_j\in K$. Moreover $V_j$ is real, since conjugating ideals, as in the proof of \cref{lem:AT}(iii), shows that the Dirichlet series of $\bar\psi_D^{\,(p+1)j+1}$ prime to $f$ has real coefficients; so $V_j\in\Q$ and $V_j$ equals its conjugate.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:inert}}{Theorem 1.2}}\label{sec:proofinert}

\begin{lemma}\label{lem:sellength}
Let $\operatorname{rank}E(\Q)=2$, $a\ge1$, and $l_a=\log_p\#\Sha(E/\Q)[p^a]$. Then $\Sel_{p^a}(E/K)$ is an $\OO$-module of length $2a+l_a$.
\end{lemma}

\begin{proof}
The Kummer sequence $0\to E(K)/p^a\to\Sel_{p^a}(E/K)\to\Sha(E/K)[p^a]\to0$ is exact. As $E(K)[p]=0$ (\cref{lem:localD}(a)) and $E(K)\otimes\Z_p\cong\OO^2$ (\cref{sec:curves}), $E(K)/p^a\cong(\OO/p^a)^2$ has length $2a$. As in the proof of \cref{lem:tau}, $\Sha(E/K)[p^a]$ is the sum of $\Sha(E/\Q)[p^a]$ and the same group for the twist of $E$ by $K/\Q$, which is isomorphic to $E$; so it has order $p^{2l_a}$, and its length over $\OO$, whose residue field has $p^2$ elements, is $l_a$.
\end{proof}

\begin{lemma}\label{lem:parity}
Let $\operatorname{rank}E(\Q)=2$ and let $p$ be an odd prime.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item If the root number of $E$ is $+1$, then $\dim_{\F_p}\Sha(E/\Q)[p]$ is even.
\item If the root number of $E$ is $-1$, then $\Sha(E/\Q)[p^\infty]$ contains a copy of $\Q_p/\Z_p$; in particular $\Sha(E/\Q)[p]\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\Sha(E/\Q)[p^\infty]\cong(\Q_p/\Z_p)^{\delta_\infty}\oplus\Sha_0$ with $\Sha_0$ finite; a divisible subgroup is a direct summand. By the theorem of Dokchitser and Dokchitser \cite[Thm.~1.4]{DD}, which proves their Conjecture~1.2 for every elliptic curve over $\Q$ and every prime $p$, $2+\delta_\infty$ is even if and only if the root number of $E$ is $+1$. This gives (ii), as then $\delta_\infty$ is odd. In case (i) $\delta_\infty$ is even. The Cassels--Tate pairing induces a non-degenerate alternating pairing on $\Sha_0$ \cite{Cassels62}, so for odd $p$, $\Sha_0\cong\Sha_1\oplus\Sha_1$ for a finite group $\Sha_1$, and $\dim_{\F_p}\Sha(E/\Q)[p]=\delta_\infty+2\dim_{\F_p}\Sha_1[p]$ is even.
\end{proof}

\begin{proof}[Proof of \cref{thm:inert}]
Let $a\ge1$, $j=p^{a-1}$, $e\ge a$, and let $F$, $R$, $\vartheta^j_e$ and $\varrho$ be as in \cref{prop:edgerow}. The field $F$ is a finite extension of $K$ contained in $K_\infty$. By \cref{lem:deepcore}(ii), $\varrho(\loc_pc_F)=\varkappa\det\mathcal M_\varrho$, and by \cref{prop:edgerow}(ii) and \cref{lem:deepcore}(iii) the cokernel of $\aug_a(\mathcal M_\varrho)$ has the length of $\Sel_{p^a}(E/K)$, which is $2a+l_a$ by \cref{lem:sellength}. Since $\vartheta^j\equiv1\bmod p^a$, the reduction of $\vartheta^j_e(\mathcal M_\varrho)$ modulo $p^a$ is $\aug_a(\mathcal M_\varrho)$. By the elementary divisor theorem over the principal ideal ring $\OO/p^e$, $\vartheta^j_e(\mathcal M_\varrho)$ is the product of invertible matrices and a diagonal matrix with entries $p^{k_0},\dots,p^{k_{|\mathcal W|}}$, $0\le k_i\le e$; the cokernel of its reduction modulo $p^a$ is $\bigoplus_i\OO/p^{\min(k_i,a)}$, so $2a+l_a=\sum_i\min(k_i,a)\le\sum_ik_i$, and $\det\vartheta^j_e(\mathcal M_\varrho)\in p^{\min(e,2a+l_a)}\OO/p^e$. By \cref{prop:edgerow}(i), $V_j$ times a unit of $\OO$ is congruent modulo $p^e$ to $\vartheta^j_e(\varkappa)\det\vartheta^j_e(\mathcal M_\varrho)$, so $v_p(V_j)\ge\min(e,2a+l_a)$ for every $e\ge a$; as $V_j\ne0$, taking $e>v_p(V_j)$ gives $2a+l_a\le v_p(V_j)<\infty$, which is (i), and $a=1$ gives $2+\dim_{\F_p}\Sha(E/\Q)[p]\le v_p(V_1)$. For (ii), let the root number of $E$ be $+1$ and $v_p(V_1)\le3$: then $\dim_{\F_p}\Sha(E/\Q)[p]\le1$, it is even by \cref{lem:parity}(i), so $\Sha(E/\Q)[p]=0$, and $C^D_p\ne0$ by \cref{thm:main}(ii) for $E$ (\cref{sec:proofmain}).
\end{proof}

\section{The square class when every odd prime factor of \texorpdfstring{$n$}{n} is \texorpdfstring{$1\bmod4$}{1 mod 4}}\label{sec:squareS1}

In this section every odd prime factor of $n$ is congruent to $1$ modulo $4$. We write $A_q$ as a Hermitian square of an element whose coefficients are values of unary theta series at one CM point, and deduce \cref{thm:main}(iii) for these $n$.

\subsection{A Hermitian-square formula}\label{sec:hermS1}

For $\tau$ in the upper half-plane let
\[
F(\tau)=\sum_{w_1,w_2\in\Z}e^{2\pi i\tau(w_1^2+w_2^2)}.
\]
A Gaussian integer $\beta=u+iv$ is primary if $\beta\equiv1\bmod(2+2i)$, that is, if $v$ is even and $u+v\equiv1\bmod4$.

\begin{lemma}\label{lem:GYY}
For $\tau$ in the upper half-plane the series
\[
\mathcal G_\tau(s)=\sum_{\substack{j\equiv1\bmod4\\ k\equiv0\bmod2}}\frac1{(j+k\tau)\,|j+k\tau|^{2s-2}},
\]
absolutely convergent for $\operatorname{Re}s>3/2$, continues to an entire function of $s$, and
\[
\mathcal G_\tau(1)=\frac\pi4F(\tau/2).
\]
\end{lemma}

This is \cite[Lemma~4.2]{GYY}; we include a proof.

\begin{proof}
\emph{Continuation.} The series is a sum over the coset $\Lambda'=1+4\Z+2\tau\Z$, which does not contain $0$. For $y>0$, the function $w\mapsto\bar w\,e^{-\pi y|w|^2}$ on $\C$ has vanishing integral, since it is odd; so by Poisson summation $\sum_{w\in\Lambda'}\bar w\,e^{-\pi y|w|^2}$ decays exponentially as $y\to0$, up to a power of $y$, and also as $y\to\infty$, since $0\notin\Lambda'$. Its Mellin transform is $\pi^{-s}\Gamma(s)\sum_{w\in\Lambda'}\bar w|w|^{-2s}$, which is therefore entire, and $\bar w|w|^{-2s}=w^{-1}|w|^{2-2s}$.

\emph{The value at $s=1$.} Let $\operatorname{Re}s>3/2$ and sum first over $j$. The term $k=0$ is $\sum_{j\equiv1\bmod4}\operatorname{sgn}(j)|j|^{1-2s}=L(2s-1,\chi_{-4})$, where $\chi_{-4}$ is the non-trivial character modulo $4$; at $s=1$ it is $\pi/4$. For $k\ne0$, Poisson summation in $j$ gives the zero mode $\frac14\int_{\R}(t+iy_k)^{-1}|t+iy_k|^{2-2s}\,dt$ with $y_k=k\operatorname{Im}\tau$, which is odd in $k$ and cancels between $k$ and $-k$, and further terms that decay exponentially in $|k|$ and are entire in $s$. At $s=1$ the further terms for fixed $k\ne0$ add up to $\frac\pi4\cot\big(\pi(1+k\tau)/4\big)+\frac{i\pi}4\operatorname{sgn}(k)$, and the terms $\frac{i\pi}4\operatorname{sgn}(k)$ cancel between $k$ and $-k$. Hence
\[
\mathcal G_\tau(1)=\frac\pi4\sum_{k\equiv0\bmod2}\cot\Big(\frac{\pi(1+k\tau)}4\Big),\qquad\text{the terms $k$ and $-k$ taken together.}
\]
For $k=2k'>0$ put $x_{k'}=\pi k\tau/4$ and $Q_{k'}=e^{2ix_{k'}}=e^{\pi ik'\tau}$, so $|Q_{k'}|<1$. Then $\cot(\pi/4+x_{k'})+\cot(\pi/4-x_{k'})=2/\cos(2x_{k'})=4Q_{k'}/(1+Q_{k'}^2)=4\sum_{r\ge1}\chi_{-4}(r)Q_{k'}^{\,r}$. Summing over $k'\ge1$ and adding the term $k=0$,
\[
\mathcal G_\tau(1)=\frac\pi4\Big(1+4\sum_{N\ge1}\Big(\sum_{r\mid N}\chi_{-4}(r)\Big)e^{\pi iN\tau}\Big)=\frac\pi4\sum_{N\ge0}r_2(N)\,e^{\pi iN\tau}=\frac\pi4F(\tau/2),
\]
where $r_2(N)$ is the number of representations of $N$ as a sum of two squares,
\[
r_2(N)=4\sum_{r\mid N}\chi_{-4}(r)\quad\text{for }N\ge1.\qedhere
\]
\end{proof}

Now let $q\equiv1\bmod4$ be a prime with $q\nmid n$. Since every prime factor of $mq$ is $1\bmod4$, Hensel's lemma and the Chinese remainder theorem allow us to replace the integer $b$ of \cref{sec:ringclass} by an even integer congruent to it modulo $q$ with $b^2\equiv-1\bmod(mq)^2$; this does not change $\lambda=(q,i-b)$, and we do so. Put $B=b$ if $n$ is odd and $B=b+(mq)^2$ if $n$ is even, so that $B^2\equiv-1\bmod(mq)^2$ in both cases, and
\[
\tau_q=\frac{B+i}{2(mq)^2}.
\]
The Kronecker symbol $k\mapsto\leg mk$ is a Dirichlet character modulo $m$, because $m\equiv1\bmod4$. For a character $\chi$ of $\F_q^\times/\{\pm1\}$, viewed as a function on $\Z$ that vanishes on $q\Z$, put
\[
\theta_\chi(\tau)=\sum_{k\in\Z}\leg mk\chi(k)\,e^{2\pi ik^2\tau},
\]
and let $\Xi_\chi((\alpha))=\chi\big((\alpha\bmod\bar\lambda)/(\alpha\bmod\lambda)\big)$ for ideals $(\alpha)$ prime to $q$; through \eqref{eq:classmap} this is the notation of \cref{sec:setting}. For $a\in\F_q^\times/\{\pm1\}$ let $\sigma_a$ be the image of $a$ under \eqref{eq:classmap} and the Artin map, in the ring class group of conductor $q$ or in $G_q$, and put $\theta_a=\sum_{k\equiv\pm a\bmod q}\leg mk e^{2\pi ik^2\tau_q}$. Let
\[
\Pi_n=\begin{cases}2^{1/4}\sqrt{\varpi/\pi}&n\text{ odd},\\ \sqrt{\varpi/\pi}&n\text{ even},\end{cases}\qquad s_n=\begin{cases}4\sqrt n&n\text{ odd},\\ \sqrt{2n}&n\text{ even},\end{cases}
\]
and, when $q$ is admissible, $\Theta_q=\Pi_n^{-1}\sum_a\theta_a\,\sigma_a\in\C[G_q]$.

\begin{theorem}\label{thm:theta}
Let every odd prime factor of $n$ be $1\bmod4$, and let $q\equiv1\bmod4$ be a prime with $q\nmid n$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For every character $\chi$ of $\F_q^\times/\{\pm1\}$,
\begin{equation}\label{eq:thetaid}
\frac{\pi}{4\sqrt2\,n}\,\big|\theta_\chi(\tau_q)\big|^2=q\,L^{(q)}(\psi_n\Xi_\chi,1)\ \ (n\text{ odd}),\qquad\frac{\pi}{\sqrt2\,n}\,\big|\theta_\chi(\tau_q)\big|^2=q\,L^{(q)}(\psi_n\Xi_\chi,1)\ \ (n\text{ even}),
\end{equation}
where $L^{(q)}$ omits the Euler factors at $\lambda$ and $\bar\lambda$. For $\chi$ trivial,
\[
q\,L^{(q)}(\psi_n,1)=\#E(\F_q)\,L(E/\Q,1).
\]
\item If $q$ is admissible for $n$ and a prime $p$, then
\begin{equation}\label{eq:Ahermitian}
A_q=\frac{\Theta_q\,\overline{\Theta_q}^{\,\iota}}{q\,s_n}.
\end{equation}
\end{enumerate}
\end{theorem}

Without the prime $q$, (i) is the formula of Guo, Ye and Yin for $L(E_n,1)$ \cite[Thm.~1.1]{GYY}.

\begin{proof}
(i) \emph{Partial Hecke sums.} Let $H$ be a positive divisor of $mq$, which is squarefree with all prime factors $1\bmod4$. For $t\in(\Z/H)^\times$ let
\[
\mathcal A_t(H)=\{\beta=u+iv\in\Z[i]:u+Bv\equiv t(u-Bv)\bmod H\};
\]
both $\beta\mapsto u\pm Bv$ are ring homomorphisms $\Z[i]\to\Z/H$, as $B^2\equiv-1\bmod H$. For primary $\beta$ put $\mathfrak s(\beta)=1$ if $n$ is odd and $\mathfrak s(\beta)=\leg2{|\beta|^2}=(-1)^{v/2}$ if $n$ is even (the last equality because $u$ is odd and by $u^2+v^2$ modulo $8$), and let
\[
\mathcal I_t(H,s)=\sum_{\beta\in\mathcal A_t(H)\text{ primary}}\frac{\mathfrak s(\beta)}{\beta\,|\beta|^{2s-2}},
\]
with a star, $\mathcal I^*_t(H,s)$, when $\beta$ is restricted to $\gcd(|\beta|^2,H)=1$. These series converge absolutely for $\operatorname{Re}s>3/2$; they split into finitely many cosets of lattices, so by the continuation step of the proof of \cref{lem:GYY} they are entire, and we write $\mathcal I_t(H)$ for the value at $s=1$. Every ideal of $\OK$ prime to $2mq$ has exactly one primary generator $\alpha$; write $\beta=\bar\alpha=u+iv$, which is primary. As $i\equiv b\equiv B\bmod\lambda$, the residues of $\alpha$ modulo $\bar\lambda$ and $\lambda$ are $u+Bv$ and $u-Bv$ modulo $q$, so $\Xi_\chi((\alpha))=\chi(t)$ for the $t$ with $\beta\in\mathcal A_t(mq)$; modulo $m$ the product of the two residues is $|\beta|^2\equiv t(u-Bv)^2$, so $\leg m{|\beta|^2}=\leg mt$, and the remaining factor of $\leg n{N\alpha}$ is $\mathfrak s(\beta)$. Since $\psi_n((\alpha))N\alpha^{-s}=\leg n{|\beta|^2}\bar \beta|\beta|^{-2s}=\leg n{|\beta|^2}\beta^{-1}|\beta|^{2-2s}$,
\begin{equation}\label{eq:Hecke-partial}
L^{(q)}(\psi_n\Xi_\chi,s)=\sum_{t\in(\Z/mq)^\times}\leg mt\chi(t)\,\mathcal I^*_t(mq,s).
\end{equation}

\emph{Each partial sum.} Fix $t\in(\Z/H)^\times$ and an integer lift of it, let $H_1=\gcd(t-1,H)$ and $H_2=H/H_1$, both $\equiv1\bmod4$, and choose integers $c_1,c_2,c_3$ with $c_1(t-1)/H_1\equiv1\bmod H_2$ ($c_1=0$ if $H_2=1$), $c_2=2c_1+H_1$, $c_3\equiv c_2B\bmod H_2$, and $c_3\equiv1\bmod4$ if $n$ is odd, $c_3\equiv0\bmod4$ if $n$ is even. Put $\tau_t=(c_3+iH_1)/H_2$. For $\beta=u+iv\in\mathcal A_t(H)$, reduction modulo $H_1$ gives $2Bv\equiv0$, so $v=H_1k$ with $k\in\Z$; modulo $H_2$ the condition becomes $u\equiv c_2Bk\equiv c_3k$. Hence $\beta$ runs once through $H_2(j+k\tau_t)$, $j,k\in\Z$. If $n$ is odd, $\beta$ is primary exactly when $k$ is even and $j\equiv1\bmod4$, since then $u+v\equiv j\bmod4$. If $n$ is even, $c_3\equiv0\bmod4$, and the primary $\beta$ are those with $k\equiv0\bmod4$, $j\equiv1\bmod4$, where $\mathfrak s(\beta)=1$, and those with $k\equiv2\bmod4$, $j\equiv3\bmod4$, where $\mathfrak s(\beta)=-1$; replacing $(j,k)$ by $(-j,-k)$ in the second family turns it into the terms with $k\equiv2\bmod4$, $j\equiv1\bmod4$, with sign $+1$. In both cases \cref{lem:GYY}, after scaling by $H_2$, gives
\begin{equation}\label{eq:EtD}
\mathcal I_t(H)=\frac{\pi}{4H_2}F(\tau_t/2).
\end{equation}
If $n$ is odd we also need $\mathcal I_{-t}(H)$ in the same coordinates. Multiplication by $i$ maps $\mathcal A_t(H)$ bijectively onto $\mathcal A_{-t}(H)$, as the two homomorphisms send $i$ to $B$ and $-B$. For $\beta=H_2(j+k\tau_t)$, the number $i\beta$ has real part $-H_1k$ and imaginary part $H_2j+c_3k$, so it is primary exactly when $k$ is odd and $j\equiv1\bmod4$; and $1/(i\beta)=-i/\beta$. The sum over all $k$ with $j\equiv1\bmod4$ is \cref{lem:GYY} at $\tau_t/2$, with index $2k$; subtracting the sum over even $k$,
\begin{equation}\label{eq:EmtD}
\mathcal I_{-t}(H)=-\frac{i\pi}{4H_2}\big(F(\tau_t/4)-F(\tau_t/2)\big)\qquad(n\text{ odd}).
\end{equation}

\emph{The theta side.} For $H\mid mq$ and $t\in(\Z/H)^\times$ let
\[
\mathcal J_t(H)=\sum_{\substack{l_1,l_2\in\Z\\ l_1\equiv tl_2\bmod H}}\exp\Big(\frac{\pi iB(l_1^2-l_2^2)}{H^2}-\frac{\pi(l_1^2+l_2^2)}{H^2}\Big),
\]
and $\mathcal J^*_t(H)$ the same sum over $\gcd(l_2,H)=1$. With $H_1,H_2,c_1,c_2,c_3$ as above, the pairs $(l_1,l_2)$ are parametrized by $l_1-l_2=H_1h$ and $l_2\equiv c_1h\bmod H_2$, $h\in\Z$. For fixed $h$ put $X=(l_2+H_1h/2)/H$; the exponent is $-2\pi X^2-\pi h^2/(2H_2^2)+2\pi iBhX/H_2$, and $X$ runs through $(r+c_2h/(2H_2))/H_1$, $r\in\Z$. Poisson summation in $r$, with the Fourier transform $\frac1{\sqrt2}\exp\big(-\pi(\xi'-Bh/H_2)^2/2\big)$ of $X\mapsto\exp(-2\pi X^2+2\pi iBhX/H_2)$ at $\xi'$, gives
\begin{equation}\label{eq:Poisson}
\mathcal J_t(H)=\frac{H_1}{\sqrt2}\sum_{h,h'\in\Z}\exp\Big(\frac{\pi ic_2hh'}{H_2}\Big)\exp\Big(-\frac{\pi\,|Hh'-(B+i)h|^2}{2H_2^2}\Big),
\end{equation}
all sums converging absolutely. The numbers $Hh'-(B+i)h$ form the ideal $(H,B+i)$, the kernel of the homomorphism $\Z[i]\to\Z/H$ sending $i$ to $-B$, of index $H$. Let $\alpha_H$ be a generator with odd real part and even imaginary part, and put $w=(Hh'-(B+i)h)/\alpha_H$, which runs once through $\Z[i]$; then $|w|^2=Hh'^2-2Bhh'+h^2(B^2+1)/H$. The second factor in \eqref{eq:Poisson} is $|e^{\pi i\tau_t|w|^2/2}|$, and the summand of \eqref{eq:Poisson} equals $e^{\pi i\tau_t|w|^2/2}$ times
\begin{equation}\label{eq:phase}
\exp\Big(\pi i\Big[\frac{(c_2+c_3B)hh'}{H_2}-\frac{c_3H_1h'^2}2-\frac{c_3(B^2+1)h^2}{2HH_2}\Big]\Big),
\end{equation}
where $(c_2+c_3B)/H_2$ and $(B^2+1)/(HH_2)=H_1(B^2+1)/H^2$ are integers, because $c_3\equiv c_2B$ and $B^2\equiv-1\bmod H_2$, and $B^2\equiv-1\bmod H^2$.

If $n$ is even, $B$ is odd and $c_3\equiv0\bmod4$, so \eqref{eq:phase} is $(-1)^{hh'}$. Modulo $2$, $\alpha_H\equiv1$ and $w\equiv h'+(1+i)h$, so $w_1\equiv h'+h$ and $w_2\equiv h$ for $w=w_1+iw_2$. If $w_1,w_2$ have opposite parity, $h'$ is odd, and exchanging $w_1$ and $w_2$ changes the parity of $h$ and not $|w|^2$, so these terms cancel in pairs. If $w_1,w_2$ have the same parity, $h'$ is even and the phase is $1$; these $w$ form $(1+i)\Z[i]$, on which $|w|^2$ is twice a norm. With \eqref{eq:EtD},
\begin{equation}\label{eq:Keven}
\mathcal J_t(H)=\frac{H_1}{\sqrt2}F(\tau_t/2)=\frac{4H}{\pi\sqrt2}\,\mathcal I_t(H)\qquad(n\text{ even}).
\end{equation}
If $n$ is odd, $B$ is even and $c_3\equiv1\bmod4$; then $(c_2+c_3B)/H_2$ is odd, as $c_2$ is odd and $B$ even, and $(B^2+1)/(HH_2)\equiv1\bmod4$, so \eqref{eq:phase} is $(-1)^{hh'}i^{-h'^2-h^2}$, which is $1$ if $h,h'$ have the same parity and $-i$ otherwise. Here $w\equiv h'+ih\bmod2$, so the phase is $1$ when $|w|^2$ is even and $-i$ when it is odd. The sum of $e^{\pi i\tau_t|w|^2/2}$ over $|w|^2$ even is $F(\tau_t/2)$, and over $|w|^2$ odd it is $F(\tau_t/4)-F(\tau_t/2)$. With \eqref{eq:EtD} and \eqref{eq:EmtD},
\begin{equation}\label{eq:Kodd}
\mathcal J_t(H)=\frac{4H}{\pi\sqrt2}\big(\mathcal I_t(H)+\mathcal I_{-t}(H)\big)\qquad(n\text{ odd}).
\end{equation}

\emph{Units.} For a divisor $H'$ of $mq$ let $\omega(H')$ be its number of prime factors. If $H'\mid l_2$ and $l_1\equiv tl_2\bmod mq$ then $H'\mid l_1$, and dividing both by $H'$ gives the sum for the modulus $mq/H'$ with the same $B$. If a prime $r\mid mq$ divides $|\beta|^2$ for some $\beta\in\mathcal A_t(mq)$, the two residues $u\pm Bv$ have product $0$ modulo $r$ and one is $t$ times the other, so both vanish and $r$ divides $u$ and $v$; dividing $\beta$ by $H'\equiv1\bmod4$ preserves primarity and $\mathfrak s$, maps $\mathcal A_t(mq)$ to $\mathcal A_t(mq/H')$, and multiplies the summand by $H'^{\,1-2s}$, which is $1/H'$ at $s=1$. By inclusion--exclusion,
\[
\mathcal J^*_t(mq)=\sum_{H'\mid mq}(-1)^{\omega(H')}\mathcal J_t(mq/H'),\qquad \mathcal I^*_t(mq)=\sum_{H'\mid mq}\frac{(-1)^{\omega(H')}}{H'}\,\mathcal I_t(mq/H'),
\]
with $t$ reduced modulo $mq/H'$; so \eqref{eq:Keven} and \eqref{eq:Kodd} hold at $H=mq$ with stars on every term.

\emph{Conclusion.} Expanding $|\theta_\chi(\tau_q)|^2=\theta_\chi(\tau_q)\overline{\theta_\chi(\tau_q)}$ as a double sum over $l_1,l_2$ prime to $mq$, the weight is $\leg m{l_1}\chi(l_1)\leg m{l_2}\overline{\chi(l_2)}=\leg mt\chi(t)$ with $t\equiv l_1/l_2$, and the exponent is that of $\mathcal J_t(mq)$; so $|\theta_\chi(\tau_q)|^2=\sum_t\leg mt\chi(t)\mathcal J^*_t(mq)$. For odd $n$ the two starred terms in \eqref{eq:Kodd} have the same weighted sum, as $\leg m{-1}\chi(-1)=1$. By \eqref{eq:Hecke-partial},
\[
|\theta_\chi(\tau_q)|^2=\frac{4mq}{\pi\sqrt2}L^{(q)}(\psi_n\Xi_\chi,1)\ \ (n=2m),\qquad|\theta_\chi(\tau_q)|^2=\frac{8mq}{\pi\sqrt2}L^{(q)}(\psi_n\Xi_\chi,1)\ \ (n=m),
\]
which is \eqref{eq:thetaid}. For $\chi$ trivial the two omitted Euler factors multiply $L(\psi_n,1)$ by $(1-\psi_n(\lambda)/q)(1-\psi_n(\bar\lambda)/q)=\#E(\F_q)/q$, as in the proof of \cref{lem:AT}(ii).

(ii) Let $\chi$ be a character of $G_q$, and use the same letter for the character $a\mapsto\chi(\sigma_a)$ of $\F_q^\times/\{\pm1\}$; then $\Xi_\chi$ is the character of \cref{sec:setting}. Since $\chi$ is even,
\[
\chi(\Theta_q)=\Pi_n^{-1}\sum_a\chi(a)\theta_a=\Pi_n^{-1}\theta_\chi(\tau_q),
\]
and $\chi(\overline{\Theta_q}^{\,\iota})=\overline{\chi(\Theta_q)}$. By (i), $\chi(\Theta_q\overline{\Theta_q}^{\,\iota})=\Pi_n^{-2}|\theta_\chi(\tau_q)|^2$ is $q\,L^{(q)}(\psi_n\Xi_\chi,1)$ divided by $\Pi_n^2\pi/(4\sqrt2\,n)$ or $\Pi_n^2\pi/(\sqrt2\,n)$. Since $\Omega_n=\varpi/\sqrt n$, both are $\Omega_n/s_n$:
\[
\sqrt2\varpi\pi/(\pi\cdot4\sqrt2\,n)=\varpi/(4n)\quad\text{and}\quad\varpi/(\sqrt2\,n).
\]
Hence $\chi(\Theta_q\overline{\Theta_q}^{\,\iota})/(q\,s_n)=L^{(q)}(\psi_n\Xi_\chi,1)/\Omega_n=\chi(A_q)$ for every $\chi$, and Fourier inversion on $G_q$ gives \eqref{eq:Ahermitian}.
\end{proof}

\subsection{Theta quotients at CM points}\label{sec:thetaquot}

The coefficients of $\Theta_q$ become algebraic integers away from $2mq$ after division by one square root, and $\Gal(\bar K/K)$ permutes them by translating the index. This follows from the transformation law of partial theta series under congruence subgroups and Shimura's reciprocity law. In this subsection and the next, $H$ is a positive divisor of $mq$, so that $H$ is squarefree with all its prime factors $\equiv1\bmod4$, and $B'$ is an integer of the parity of $B$ (even if $n$ is odd, odd if $n$ is even) with $B'^2\equiv-1\bmod H^2$. For an ideal $\mathfrak b$ of $\OK$ prime to $2$ we write $\alpha_{\mathfrak b}$ for its primary generator, and for a Gaussian integer $\beta$ of odd norm we put $\mathfrak s(\beta)=1$ if $n$ is odd and $\mathfrak s(\beta)=\leg2{|\beta|^2}$ if $n$ is even, as in the proof of \cref{thm:theta}; $\mathfrak s$ is multiplicative. For an integer $N\ge1$, $\Gamma(N)$ is the group of matrices in $\SL_2(\Z)$ congruent to the identity modulo $N$, $\mu_N$ is the group of $N$-th roots of unity, and matrices are written $\gamma=\left(\begin{smallmatrix}\gamma_1&\gamma_2\\\gamma_3&\gamma_4\end{smallmatrix}\right)$.

We use the variable $z=2\tau$ on the upper half-plane $\mathbb H$. For $h\in\Z$ put
\[
\theta_{H,h}(\tau)=\sum_{k\equiv h\bmod H}e^{2\pi ik^2\tau},\qquad\theta(\tau)=\theta_{1,0}(\tau),\qquad \phi_{H,h}(z)=\frac{\theta_{H,h}(z/2)}{\theta(z/2)},
\]
so that $\theta_{H,h}(z/2)$ is the function $\theta^{(0)}_{H,h}(Hz)$ of Bengoechea \cite[(5)]{Bengoechea}. By Jacobi's triple product $\theta(z/2)$ has no zeros on $\mathbb H$, so $\phi_{H,h}$ is holomorphic there. Let
\[
z(H,B')=\frac{B'+i}{H^2},\qquad z_\ast=\begin{cases}i&n\text{ odd},\\1+i&n\text{ even},\end{cases}
\]
so that $\tau_q=z(mq,B)/2$.

\begin{lemma}\label{lem:thetaGamma2}
Let $\gamma\in\Gamma(2)$ with $H^2\mid\gamma_3$. Then $\phi_{H,h}(\gamma z)=\phi_{H,\gamma_1h}(z)$ for every $h\in\Z$. In particular $\phi_{H,h}$ is invariant under $\Gamma(2H^2)$.
\end{lemma}

\begin{proof}
Since $-1\in\Gamma(2)$ acts trivially on $\mathbb H$ and $\theta_{H,-h}=\theta_{H,h}$ (replace $k$ by $-k$), the assertion for $-\gamma$ is the assertion for $\gamma$; as $\gamma_4$ is odd, we may therefore assume $\gamma_4>0$. Bengoechea's Proposition~2.2 \cite[(7), (8)]{Bengoechea}, for a matrix $\gamma'\in\Gamma(2)$ with $H\mid\gamma'_3$ and $\gamma'_4>0$ (so $\gamma'_4$ is odd), reads
\[
\theta^{(0)}_{H,h}(\gamma'w)=\exp\Big(2\pi i\,\frac{\gamma_1'^{\,2}\gamma'_2\gamma'_4h^2}{2H}\Big)\,e^{2\pi i(\gamma'_4-1)/8}\leg{-\gamma'_2H}{\gamma'_4}(\gamma'_3w+\gamma'_4)^{1/2}\,\theta^{(0)}_{H,\gamma'_1h}(w),
\]
with the Kronecker symbol and the principal square root. Apply it at $w=Hz$ to $\gamma'=\left(\begin{smallmatrix}\gamma_1&H\gamma_2\\\gamma_3/H&\gamma_4\end{smallmatrix}\right)$, which lies in $\Gamma(2)$, since $H$ is odd and $\gamma_2$, $\gamma_3/H$ are even, and satisfies $\gamma'(Hz)=H\gamma z$. The exponential factor is $1$ because $\gamma_2$ is even, the automorphy factor is $(\gamma_3z+\gamma_4)^{1/2}$, and $\leg{-\gamma_2H^2}{\gamma_4}=\leg{-\gamma_2}{\gamma_4}$ because $\gamma_4$ is prime to $H$. So $\theta_{H,h}(\gamma z/2)=e^{2\pi i(\gamma_4-1)/8}\leg{-\gamma_2}{\gamma_4}(\gamma_3z+\gamma_4)^{1/2}\theta_{H,\gamma_1h}(z/2)$, and the case $H=1$, $h=0$ is the same formula for $\theta(\gamma z/2)$ with the same factor. Dividing gives the first assertion; for $\gamma\in\Gamma(2H^2)$, $\gamma_1\equiv1\bmod H$.
\end{proof}

The next lemma computes the value of $\theta$ at the points $z(H,B')/2$ exactly; its last assertion supplies the matrices used below.

\begin{lemma}\label{lem:period}
Let $\mathfrak a=(H,B'-i)$, an ideal of norm $H$. Then
\[
\theta\big(z(H,B')/2\big)=\mathfrak s(\alpha_{\mathfrak a})\,\alpha_{\mathfrak a}\,\Pi_n ,
\]
and there is $\gamma\in\Gamma(2)$ with $\gamma z_\ast=z(H,B')$ and $\gamma_3z_\ast+\gamma_4=\alpha_{\mathfrak a}^2$. In particular $\theta(\tau_q)=\mathfrak s(\alpha_{\mathfrak a})\alpha_{\mathfrak a}\Pi_n$ for $\mathfrak a=(mq,B-i)$.
\end{lemma}

\begin{proof}
Let $H=1$. Then $z(1,B')=B'+i\equiv z_\ast\bmod2$, $\alpha_{\mathfrak a}=1$, and $\theta(z/2)$ has period $2$ in $z$, so a translation by an even integer is the required $\gamma$, and the claim is $\theta(z_\ast/2)=\Pi_n$. For $n$ even this is Gauss's formula $\sum_k(-1)^ke^{-\pi k^2}=\sqrt{\varpi/\pi}$ \cite[(1.1)]{GYY}. With his formula $\sum_ke^{-\pi(k+1/2)^2}=\sqrt{\varpi/\pi}$ \cite[(1.2)]{GYY} and Jacobi's identity $(\sum_ke^{-\pi k^2})^4=(\sum_k(-1)^ke^{-\pi k^2})^4+(\sum_ke^{-\pi(k+1/2)^2})^4$ it gives $\theta(i/2)=2^{1/4}\sqrt{\varpi/\pi}$, the case $n$ odd.

Let $H>1$ and write $\alpha_{\mathfrak a}=u+iv$, with $u$ odd and $v$ even, both non-zero because $H$ is squarefree. Let $B''=B'$ if $n$ is odd and $B''=B'-H^2$ if $n$ is even, so that $B''$ is even, $B''^2\equiv-1\bmod H^2$ and $(H,B''-i)=\mathfrak a$. No prime of $\mathfrak a$ contains $B''+i$, since such a prime would contain $2B''$, while $H^2\mid B''^2+1$; hence $B''+i\in\bar{\mathfrak a}^2$ and $(B''+i)\alpha_{\mathfrak a}^2/H^2=(B''+i)/\bar\alpha_{\mathfrak a}^2\in\OK$. Put $\gamma_3=2uv$, $\gamma_4=u^2-v^2$, so that $\alpha_{\mathfrak a}^2=\gamma_4+i\gamma_3$, and let $\gamma_1$ and $\gamma_2$ be the imaginary and real parts of $(B''+i)\alpha_{\mathfrak a}^2/H^2$, namely $(B''\gamma_3+\gamma_4)/H^2$ and $(B''\gamma_4-\gamma_3)/H^2$. A direct computation gives $\gamma_1\gamma_4-\gamma_2\gamma_3=(\gamma_3^2+\gamma_4^2)/H^2=1$ and $\gamma_0i=(B''+i)/H^2$ for $\gamma_0=\left(\begin{smallmatrix}\gamma_1&\gamma_2\\\gamma_3&\gamma_4\end{smallmatrix}\right)$, with $\gamma_3i+\gamma_4=\alpha_{\mathfrak a}^2$. As $\gamma_4$ is odd and $4\mid\gamma_3$, $\gamma_1$ is odd, and $\gamma_2\equiv B''\gamma_4\bmod2$ is even; so $\gamma_0\in\Gamma(2)$. If $n$ is odd, $\gamma=\gamma_0$ has the required properties. If $n$ is even, $\gamma=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\gamma_0\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$ lies in $\Gamma(2)$, maps $1+i$ to $\gamma_0i+1=z(H,B')$ and has lower row $(\gamma_3,\gamma_4-\gamma_3)$, so again $\gamma_3z_\ast+(\gamma_4-\gamma_3)=\alpha_{\mathfrak a}^2$. This proves the last assertion.

For the first, replace $\gamma$ by $\gamma\left(\begin{smallmatrix}1&-2l\\0&1\end{smallmatrix}\right)$ for an integer $l$, which maps $z_\ast+2l$ to $z(H,B')$ with the same automorphy factor $\alpha_{\mathfrak a}^2$ there, while $\theta((z_\ast+2l)/2)=\theta(z_\ast/2)$; since $\gamma_3\ne0$ we may thus assume that the lower right entry is positive, and we keep writing $\gamma_2$, $\gamma_4$ for the new upper right and lower right entries. It is congruent modulo $2\gamma_3=4uv$ to $u^2-v^2$ if $n$ is odd and to $u^2-v^2-2uv$ if $n$ is even; in particular $\gamma_4\equiv1\bmod4$. Bengoechea's formula with $H=1$ and $h=0$ gives
\[
\theta\big(z(H,B')/2\big)=e^{2\pi i(\gamma_4-1)/8}\leg{-\gamma_2}{\gamma_4}\big(\alpha_{\mathfrak a}^2\big)^{1/2}\,\theta(z_\ast/2).
\]
Here $e^{2\pi i(\gamma_4-1)/8}=\leg2{\gamma_4}$, and $-\gamma_2\gamma_3\equiv1\bmod\gamma_4$ gives $\leg{-\gamma_2}{\gamma_4}=\leg{\gamma_3}{\gamma_4}$, so the root of unity is $\leg{2\gamma_3}{\gamma_4}=\leg{uv}{\gamma_4}$. Let $2^k\Vert v$ and $v=2^kv_1$. Since $\gamma_4\equiv1\bmod4$, $\gamma_4\equiv-v^2\bmod u$ and $\gamma_4\equiv u^2\bmod v_1$, quadratic reciprocity gives $\leg{uv}{\gamma_4}=\leg2{\gamma_4}^k\leg{-1}{|u|}$. Modulo $8$, $\gamma_4\equiv1-v^2$ if $n$ is odd and $\gamma_4\equiv1$ if $n$ is even, so $\leg2{\gamma_4}^k$ is $(-1)^{v/2}$ for $n$ odd and $1$ for $n$ even. The principal square root of $\alpha_{\mathfrak a}^2$ is $\operatorname{sgn}(u)\alpha_{\mathfrak a}$, and $\operatorname{sgn}(u)\leg{-1}{|u|}=(-1)^{(u-1)/2}=(-1)^{v/2}$ because $\alpha_{\mathfrak a}$ is primary. Hence the factor in front of $\theta(z_\ast/2)$ is $\alpha_{\mathfrak a}$ for $n$ odd and $(-1)^{v/2}\alpha_{\mathfrak a}=\leg2H\alpha_{\mathfrak a}$ for $n$ even, as $H=u^2+v^2$. With the case $H=1$ this is the claim.
\end{proof}

Let $\mathfrak m=(m,B-i)$, so that $(mq,B-i)=\mathfrak m\lambda$, fix a square root $\sqrt{-\alpha_{\mathfrak m}}$, and for $a\in\F_q^\times/\{\pm1\}$ put
\[
\hat\theta_a=\frac{\theta_a}{\Pi_n\sqrt{-\alpha_{\mathfrak m}}},\qquad \theta_a=\sum_{\substack{h\bmod mq\\ h\equiv\pm a\bmod q}}\leg mh\,\theta_{mq,h}(\tau_q),
\]
the second formula being the definition of $\theta_a$ above, regrouped. For an integer $N\ge1$ let $K(N)$ be the ray class field of $K$ of conductor $N$.

\begin{lemma}\label{lem:galois}
Let $M=8(mq)^2$ and $\mathfrak H=K(M)\big(\sqrt{-\alpha_{\mathfrak m}}\big)$, an abelian extension of $K$ unramified outside $2mq$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For every $h\in\Z$, $2mq\,\theta_{mq,h}(\tau_q)/(\Pi_n\sqrt{-\alpha_{\mathfrak m}})$ is an algebraic integer in $\mathfrak H$. In particular the numbers $2mq\,\hat\theta_a$ are algebraic integers in $\mathfrak H$.
\item For every ideal $\mathfrak b$ of $\OK$ prime to $2mq$ there is $u_{\mathfrak b}\in\F_q^\times$ with $\Art(\mathfrak b)(\hat\theta_a)=\hat\theta_{u_{\mathfrak b}a}$ for all $a\in\F_q^\times/\{\pm1\}$, where $\Art(\mathfrak b)\in\Gal(\mathfrak H/K)$ is the Artin symbol.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $z=2\tau_q=z(mq,B)$ and let $\gamma\in\Gamma(2)$ be as in \cref{lem:period} for $H=mq$ and $B'=B$, so that $\gamma z_\ast=z$.

(i) Fix $h$ and let $\phi=2mq\,\phi_{mq,h}$; it is holomorphic on $\mathbb H$ and, by \cref{lem:thetaGamma2}, invariant under $\Gamma(2(mq)^2)$. Its expansions at all cusps have algebraic integer coefficients. To see this, write $mq\,\theta_{mq,h}(z/2)=\sum_{l\bmod mq}e^{-2\pi ihl/mq}\,\theta[0,l/mq](z)$, where $\theta[c_1,c_2](z)=\sum_{k\in\Z}e^{\pi i(k+c_1)^2z+2\pi i(k+c_1)c_2}$, and use that $z\mapsto z+1$ and, by Poisson summation, $z\mapsto-1/z$ take every $\theta[c_1,c_2]$ with $c_1,c_2\in\frac1{2mq}\Z$ to a root of unity times some $\theta[c_1',c_2']$ of the same kind, times a factor common to all of them. Hence for every $\gamma'\in\SL_2(\Z)$, $\phi\circ\gamma'$ is $2$ times a sum of roots of unity times such theta constants, divided by a root of unity times the image of $\theta(z/2)=\theta[0,0](z)$, which is $\theta[0,0]$, $\theta[0,\frac12]$ or $\theta[\frac12,0]$ (not $\theta[\frac12,\frac12]=0$). The first two have expansions $1+\cdots$ and the third $2e^{\pi iz/4}(1+\cdots)$, with integer coefficients, while the numerators have algebraic integer coefficients; so $\phi\circ\gamma'$ has an expansion in powers of $e^{2\pi iz/M}$ with algebraic integer coefficients. The elementary symmetric functions of the $\phi\circ\gamma'$, $\gamma'$ running over $\Gamma(2(mq)^2)\backslash\SL_2(\Z)$, are therefore invariant under $\SL_2(\Z)$, holomorphic on $\mathbb H$, with expansions in powers of $e^{2\pi iz}$ having algebraic integer coefficients and finitely many negative exponents. Subtracting multiples of powers of the modular invariant, whose expansion $e^{-2\pi iz}+744+\cdots$ has integer coefficients, shows that they are polynomials in the modular invariant with algebraic integer coefficients. The modular invariant takes the value $1728$ at $z_\ast$, hence at $z=\gamma z_\ast$; so $\phi(z)$, a root of a monic polynomial with these values as coefficients, is an algebraic integer. By \cref{lem:period}, $\theta(\tau_q)/(\Pi_n\sqrt{-\alpha_{\mathfrak m}})=\mathfrak s(\alpha_{\mathfrak m\lambda})\alpha_{\mathfrak m}\alpha_\lambda/\sqrt{-\alpha_{\mathfrak m}}=-\mathfrak s(\alpha_{\mathfrak m\lambda})\alpha_\lambda\sqrt{-\alpha_{\mathfrak m}}$, which is integral; multiplying gives (i), once we know that $\phi_{mq,h}(z)\in K(M)$. This is the second main theorem of complex multiplication \cite[\S3]{Bengoechea}: $\phi_{mq,h}\circ\gamma$ lies in the field $\mathfrak F_M$ of modular functions of level $M$ with Fourier coefficients in $\Q(\mu_M)$, $z_\ast$ generates $\OK$ over $\Z$, and $\phi_{mq,h}(z)=(\phi_{mq,h}\circ\gamma)(z_\ast)$.

(ii) Shimura's reciprocity law \cite[Thm.~6.31(i)]{Shimura}, in the form of Gee and Stevenhagen given in \cite[\S3, p.~7]{Bengoechea}, states that for $\phi'\in\mathfrak F_M$ and $\alpha\in(\OK/M)^\times$, the image $\Art(\alpha)\in\Gal(K(M)/K)$ of $\alpha$ under the Artin map acts by $\phi'(z_\ast)^{\Art(\alpha)}=\phi'^{\,\mathbf g_{z_\ast}(\alpha^{-1})}(z_\ast)$. Here $\mathbf g_{z_\ast}(\alpha)\in\GL_2(\Z/M)$ is the matrix of multiplication by $\alpha$ in the basis $(z_\ast,1)$, and $\GL_2(\Z/M)$ acts on $\mathfrak F_M$ through its factorization as the product of the matrices $\left(\begin{smallmatrix}1&0\\0&k\end{smallmatrix}\right)$, acting on Fourier coefficients by $e^{2\pi i/M}\mapsto e^{2\pi ik/M}$, and $\SL_2(\Z/M)$, acting by composition. Since $\gamma\,\mathbf g_{z_\ast}(\alpha)\gamma^{-1}$ is the matrix $\mathbf g_z(\alpha)$ of multiplication by $\alpha$ in the basis $(z,1)$, this gives $\phi'(z)^{\Art(\alpha)}=\phi'^{\,\mathbf g_z(\alpha^{-1})}(z)$ for $\phi'\in\mathfrak F_M$. For primary $\alpha=\alpha_1+i\alpha_2$ prime to $2mq$,
\[
\mathbf g_z(\alpha)=\begin{pmatrix}\alpha_1+B\alpha_2&-\alpha_2(B^2+1)/(mq)^2\\(mq)^2\alpha_2&\alpha_1-B\alpha_2\end{pmatrix},
\]
which is congruent to the identity modulo $2$. Write $\mathbf g_z(\alpha)^{-1}=\left(\begin{smallmatrix}1&0\\0&N\alpha^{-1}\end{smallmatrix}\right)\gamma'$; then $\gamma'\in\SL_2(\Z/M)$ is congruent to the identity modulo $2$, its lower left entry is divisible by $(mq)^2$, and its upper left entry is $(\alpha_1-B\alpha_2)/N\alpha\equiv\alpha(B)^{-1}\bmod mq$, where $\alpha(B)=\alpha_1+B\alpha_2$ is the image of $\alpha$ under $\OK\to\Z/mq$, $i\mapsto B$. Lift $\gamma'$ to $\SL_2(\Z)$ with the same properties. As $\phi_{mq,h}$ has rational Fourier coefficients, \cref{lem:thetaGamma2} gives $\phi_{mq,h}(z)^{\Art(\alpha)}=\phi_{mq,\alpha(B)^{-1}h}(z)$, and since $\theta(\tau_q)/\Pi_n\in K$ by \cref{lem:period},
\[
\Art(\alpha)\Big(\frac{\theta_a}{\Pi_n}\Big)=\sum_{h\equiv\pm a}\leg mh\frac{\theta_{mq,\alpha(B)^{-1}h}(\tau_q)}{\Pi_n}=\leg m{\alpha(B)}\frac{\theta_{\alpha(B)^{-1}a}}{\Pi_n},
\]
where $\alpha(B)^{-1}a$ is formed in $\F_q^\times/\{\pm1\}$. Here $\leg m{\alpha(B)}$ is the product over the prime factors $r$ of $m$ of the Legendre symbols of $\alpha$ modulo the prime $(r,B-i)$, that is, the quadratic residue symbol $\leg{\alpha}{\alpha_{\mathfrak m}}_2$ of $\OK$.

Now let $\mathfrak b$ be prime to $2mq$, with primary generator $\alpha$. On $K(M)$, $\Art(\mathfrak b)$ is $\Art(\alpha)$ for all $\mathfrak b$ or $\Art(\alpha)^{-1}=\Art(\alpha^{-1})$ for all $\mathfrak b$, according to the normalization of the Artin map in \cite{Bengoechea}. For $\phi'$ the constant $e^{2\pi i/M}$ the law gives $\Art(\alpha)(e^{2\pi i/M})=e^{2\pi i(N\alpha)^{-1}/M}$, as $\det\mathbf g_{z_\ast}(\alpha^{-1})\equiv(N\alpha)^{-1}\bmod M$, while $\Art(\mathfrak b)$ raises $\mu_M$ to the power $N\alpha$; since $q$ splits in $K$ and $q^2\mid M$, some primary $\alpha$ prime to $2mq$ has $(N\alpha)^2\not\equiv1\bmod M$, so $\Art(\mathfrak b)=\Art(\alpha')$, where $\alpha'$ is primary with $\alpha\alpha'\equiv1\bmod M$. As $\alpha'(B)\equiv\alpha(B)^{-1}\bmod mq$ and $\leg m{\alpha'(B)}=\leg m{\alpha(B)}$, the display above for $\alpha'$ gives $\Art(\mathfrak b)(\theta_a/\Pi_n)=\leg m{\alpha(B)}\theta_{\alpha(B)a}/\Pi_n$. On $\sqrt{-\alpha_{\mathfrak m}}$, $\Art(\mathfrak b)$ acts by the quadratic residue symbol $\leg{-\alpha_{\mathfrak m}}{\alpha}_2=\leg{\alpha_{\mathfrak m}}{\alpha}_2$, $-1$ being a square in $\OK$. By the quadratic reciprocity law of $\OK$ for the coprime primary elements $\alpha$ and $\alpha_{\mathfrak m}$, the square of the biquadratic reciprocity law \cite[Ch.~9]{IrelandRosen}, $\leg{\alpha_{\mathfrak m}}{\alpha}_2=\leg{\alpha}{\alpha_{\mathfrak m}}_2$. So $\Art(\mathfrak b)(\hat\theta_a)=\hat\theta_{u_{\mathfrak b}a}$ with $u_{\mathfrak b}=\alpha(B)$.
\end{proof}

\begin{lemma}\label{lem:residue}
Let $q$ be admissible for $n$ and $p$, let $g$ be the least primitive root modulo $q$, suppose that $L(E/\Q,1)=0$, and put
\[
\mathfrak D_q=\frac1{\Pi_n}\sum_{k=0}^{(q-3)/2}k\,\theta_{g^k}.
\]
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\sum_a\theta_a=0$.
\item For every $u\in\F_q^\times$, $\Pi_n^{-1}\sum_kk\,\theta_{ug^k}-\mathfrak D_q$ is $p\sqrt{-\alpha_{\mathfrak m}}$ times an element of $\mathfrak H$ integral at the primes above $p$.
\item $\mathfrak D_q/\sqrt{-\alpha_{\mathfrak m}}$ is integral at the primes of $\mathfrak H$ above $p$, and for each prime $\fp$ of $K$ above $p$ its residues at all primes of $\mathfrak H$ above $\fp$ are one element of $\OK/\fp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $\sum_a\theta_a=\theta_\chi(\tau_q)$ for the trivial character $\chi$, and by \cref{thm:theta}(i) its absolute square is a non-zero multiple of $\#E(\F_q)L(E/\Q,1)=0$.

(ii) Write $u=\pm g^{k_u}$ with an integer $k_u$. For each $k$ write $ug^k=\pm g^{k'}$ with $0\le k'\le(q-3)/2$; then $k'\equiv k+k_u\bmod(q-1)/2$, hence modulo $p$, as $p\mid(q-1)/2$. So the coefficient of $\theta_{g^{k'}}$ in $\sum_kk\,\theta_{ug^k}$ is an integer congruent to $k'-k_u$ modulo $p$, and the difference in (ii) is $\Pi_n^{-1}\sum_ac_a\theta_a$ with integers $c_a\equiv-k_u\bmod p$. By (i) it equals $\Pi_n^{-1}\sum_a(c_a+k_u)\theta_a$, and the $c_a+k_u$ are divisible by $p$; now apply \cref{lem:galois}(i), as $p\nmid2mq$.

(iii) Integrality is \cref{lem:galois}(i). Let $\hat{\mathfrak D}_q=\mathfrak D_q/\sqrt{-\alpha_{\mathfrak m}}=\sum_kk\,\hat\theta_{g^k}$. For an ideal $\mathfrak b$ prime to $2mq$, \cref{lem:galois}(ii) and (ii) show that $\Art(\mathfrak b)(\hat{\mathfrak D}_q)\equiv\hat{\mathfrak D}_q$ modulo every prime of $\mathfrak H$ above $p$; and every element of $\Gal(\mathfrak H/K)$ is such an Artin symbol, since $\mathfrak H/K$ is abelian and unramified outside $2mq$. Applied to the elements of the decomposition group of a prime $\fP$ above $\fp$, this says that the residue of $\hat{\mathfrak D}_q$ at $\fP$ is fixed by the image of the decomposition group in the Galois group of the residue field extension, which is all of it; so the residue lies in $\OK/\fp$. For any element of $\Gal(\mathfrak H/K)$, the isomorphism of residue fields at $\fP$ and at the image of $\fP$ that it induces is the identity on $\OK/\fp$ and maps the residue of $\hat{\mathfrak D}_q$ at $\fP$ to the residue at the image of the transform of $\hat{\mathfrak D}_q$, which is congruent to $\hat{\mathfrak D}_q$. As $\Gal(\mathfrak H/K)$ permutes the primes above $\fp$ transitively, the residues agree.
\end{proof}

\subsection{Changing the root of \texorpdfstring{$-1$}{-1}}\label{sec:flips}

The residues of \cref{lem:residue}(iii) depend on $B$. We compare them for two choices of $B$ that differ at one prime factor of $mq$; the comparison is a finite Fourier transform in the residue at that prime.

\begin{lemma}\label{lem:thetaflip}
Let $r$ be a prime factor of $mq$ and $H=mq/r$. Let $B^+$, $B^-$ be integers of the parity of $B$ with $(B^\pm)^2\equiv-1\bmod(mq)^2$, $B^+\equiv B^-\bmod H^2$ and $B^+\equiv-B^-\bmod r^2$; put $\tau^\pm=(B^\pm+i)/(2(mq)^2)$, $\mathfrak r=(r,B^+-i)$ and $\mathfrak e=(H,B^+-i)$. For $h\in\Z/H$ and $k\in\Z/r$ let $[h,k]$ be the class modulo $mq$ with these residues. Then for all $h\in\Z/H$ and $l\in\Z/r$,
\[
\sum_{k\in\Z/r}e^{2\pi ikl/r}\,\theta_{mq,[h,k]}(\tau^+)=\mathfrak s(\alpha_{\mathfrak r})\,\alpha_{\mathfrak r}\,\theta_{mq,[u_{\mathfrak r}h,\check u_{\mathfrak r}l]}(\tau^-),
\]
where $u_{\mathfrak r}\in(\Z/H)^\times$ is $r$ times the inverse square of the image under $\OK\to\OK/\mathfrak e=\Z/H$ ($i\mapsto B^+$) of $\bar\alpha_{\mathfrak r}$, and $\check u_{\mathfrak r}\in(\Z/r)^\times$ is $-H^2/(2B^+)$ times the square of the image under $\OK\to\OK/\bar{\mathfrak r}=\Z/r$ ($i\mapsto-B^+$) of $\alpha_{\mathfrak r}$.
\end{lemma}

\begin{proof}
For $w\in\C$ and $z\in\mathbb H$ let $\mathfrak T(w,z)=\sum_{k\in\Z}e^{\pi ik^2z+2\pi ikw}$, and for $h\in\Z/H$ let $\mathfrak T_h(w,z)$ be the same sum over $k\equiv h\bmod H$. Thus $\mathfrak T(0,z)=\theta(z/2)$, $\mathfrak T(w+1,z)=\mathfrak T(w,z)$ and $\mathfrak T(w+k_2z,z)=e^{-\pi ik_2^2z-2\pi ik_2w}\mathfrak T(w,z)$ for $k_2\in\Z$, and the same holds for $\mathfrak T_h$ when $H\mid k_2$. By the triple product the zeros of $\mathfrak T(\cdot,z)$ are simple and form the coset $(1+z)/2+\Z+\Z z$.

\emph{Step 1.} For $\gamma\in\Gamma(2)$ and $J=\gamma_3z+\gamma_4$,
\[
\mathfrak T(w/J,\gamma z)=\frac{\theta(\gamma z/2)}{\theta(z/2)}\,e^{\pi i\gamma_3w^2/J}\,\mathfrak T(w,z).
\]
Indeed, the quotient of the left side by $e^{\pi i\gamma_3w^2/J}\mathfrak T(w,z)$ is invariant under $w\mapsto w+1$ and $w\mapsto w+z$: using $1/J=\gamma_1-\gamma_3\,\gamma z$ and $z/J=\gamma_4\,\gamma z-\gamma_2$ one finds the factors $e^{-\pi i\gamma_1\gamma_3}$ and $e^{-\pi i\gamma_2\gamma_4}$, both $1$. The numerator vanishes exactly on
\[
J(1+\gamma z)/2+J(\Z+\Z\gamma z)=(1+z)/2+\Z+\Z z,
\]
as $\gamma_1,\gamma_4$ are odd and $\gamma_2,\gamma_3$ even. So the quotient is an entire elliptic function, hence constant, equal to its value at $w=0$.

\emph{Step 2.} If moreover $H^2\mid\gamma_3$, then $\mathfrak T_h(w/J,\gamma z)=\frac{\theta(\gamma z/2)}{\theta(z/2)}e^{\pi i\gamma_3w^2/J}\mathfrak T_{\gamma_4^{-1}h}(w,z)$, the index taken modulo $H$. Write $\mathfrak T_h(w,z)=H^{-1}\sum_{k_0\bmod H}e^{-2\pi ik_0h/H}\mathfrak T(w+k_0/H,z)$ and apply Step~1 with $w+k_0J/H$ in place of $w$. Since $k_0J/H=(k_0\gamma_3/H)z+k_0\gamma_4/H$ and $H\mid k_0\gamma_3/H$, the quasi-periodicity turns $e^{\pi i\gamma_3(w+k_0J/H)^2/J}\mathfrak T(w+k_0J/H,z)$ into $e^{\pi i\gamma_3w^2/J}e^{-\pi ik_0^2\gamma_3\gamma_4/H^2}\mathfrak T(w+k_0\gamma_4/H,z)$, and the middle factor is $1$ because $\gamma_3/H^2$ is even. Replacing $k_0$ by $k_0\gamma_4^{-1}$ gives the claim.

\emph{Step 3.} Let $z_H=z(H,B^-)$; here $(H,B^--i)=\mathfrak e$ and $(mq,B^+-i)=\mathfrak e\mathfrak r$. By \cref{lem:period} there are $\gamma^+,\gamma^-\in\Gamma(2)$ with $\gamma^+z_\ast=2\tau^+$, $\gamma^-z_\ast=z_H$ and automorphy factors $\alpha_{\mathfrak e}^2\alpha_{\mathfrak r}^2$ and $\alpha_{\mathfrak e}^2$ at $z_\ast$. Then $\gamma=\gamma^+(\gamma^-)^{-1}\in\Gamma(2)$ maps $z_H$ to $2\tau^+$ with $J=\gamma_3z_H+\gamma_4=\alpha_{\mathfrak r}^2$. Comparing imaginary parts, $\gamma_3=H^2\operatorname{Im}(\alpha_{\mathfrak r}^2)$, so $H^2\mid\gamma_3$ and $\gamma_3/H^2$ is even; and $\gamma_4=\operatorname{Re}(\alpha_{\mathfrak r}^2)-B^-\operatorname{Im}(\alpha_{\mathfrak r}^2)$ is the image of $\alpha_{\mathfrak r}^2$ in $\OK/\bar{\mathfrak e}=\Z/H$ ($i\mapsto-B^-$), that is, of $\bar\alpha_{\mathfrak r}^2$ in $\OK/\mathfrak e$, so $r\gamma_4^{-1}\equiv u_{\mathfrak r}\bmod H$. By \cref{lem:period}, $\theta(\tau^+)/\theta(z_H/2)=\mathfrak s(\alpha_{\mathfrak r})\alpha_{\mathfrak r}$.

\emph{Step 4.} Let $l$ be even and $w_0=\alpha_{\mathfrak r}^2l/r$, so that $w_0/J=l/r$ and $\gamma_3w_0^2/J=H^2w_0\operatorname{Im}w_0$. Steps 2 and 3 give
\begin{gather*}
\sum_ke^{2\pi ikl/r}\theta_{mq,[h,k]}(\tau^+)=\mathfrak T_h(l/r,2\tau^+)=\mathfrak s(\alpha_{\mathfrak r})\alpha_{\mathfrak r}\,\mathfrak E(w_0),\\
\mathfrak E(w)=e^{\pi iH^2w\operatorname{Im}w}\,\mathfrak T_{u_{\mathfrak r}h/r}(w,z_H).
\end{gather*}

\emph{Step 5.} Let $l'$ be an even integer with $Hl'\equiv\check u_{\mathfrak r}l\bmod r$, and $w_0'=l'(B^-+i)/(Hr)$. Writing each integer $k_1$ in the class $[u_{\mathfrak r}h,\check u_{\mathfrak r}l]$ as $k_1=rk'+Hl'$, the conditions on $k_1$ become $k'\equiv u_{\mathfrak r}h/r\bmod H$, and $2k_1^2\tau^-=k'^2z_H+2k'w_0'+H^2w_0'\operatorname{Im}w_0'$. So $\theta_{mq,[u_{\mathfrak r}h,\check u_{\mathfrak r}l]}(\tau^-)=\mathfrak E(w_0')$.

\emph{Step 6.} We show $\mathfrak E(w_0)=\mathfrak E(w_0')$. Let $\Lambda_H=\Z+\Z Hz_H$. As $\Z(B^-+i)+\Z H=\bar{\mathfrak e}$, $\Lambda_H=H^{-1}\bar{\mathfrak e}=\alpha_{\mathfrak e}^{-1}\OK$, so that $\Lambda_H\bar\Lambda_H=H^{-1}\OK$. For $c_1,c_2\in\Z$ the quasi-periodicity of $\mathfrak T_{u_{\mathfrak r}h/r}$ gives, with $\Delta=c_1+c_2Hz_H$,
\[
\mathfrak E(w+\Delta)=e^{\pi i(H^2\operatorname{Im}(w\bar\Delta)+Hc_1c_2)}\,\mathfrak E(w).
\]
The element $B^-+i$ lies in $\bar{\mathfrak e}^2\mathfrak r^2$, by the argument used for $B''+i$ in the proof of \cref{lem:period}; so $rw_0'=l'(B^-+i)/H\in2\alpha_{\mathfrak r}^2\Lambda_H$, and also $rw_0=\alpha_{\mathfrak r}^2l\in2\alpha_{\mathfrak r}^2\Lambda_H$. Modulo $\bar{\mathfrak r}\Lambda_H$, where $i\equiv B^-\equiv-B^+$, the elements $rw_0/2$ and $rw_0'/2$ are congruent to $(\alpha_{\mathfrak r}\bmod\bar{\mathfrak r})^2l/2$ and $-B^+l'/H$, which agree by the choice of $l'$ and the definition of $\check u_{\mathfrak r}$. Hence $r(w_0-w_0')/2\in\alpha_{\mathfrak r}^2\bar\alpha_{\mathfrak r}\Lambda_H$, that is, $\Delta=w_0-w_0'\in2\alpha_{\mathfrak r}\Lambda_H$. Then $w_0'\bar\Delta\in4\alpha_{\mathfrak r}(\alpha_{\mathfrak r}\bar\alpha_{\mathfrak r}/r)\Lambda_H\bar\Lambda_H\subset4H^{-1}\OK$, so $H^2\operatorname{Im}(w_0'\bar\Delta)\in4H\Z$, and $c_1$, $c_2$ are even because $\Delta\in2\Lambda_H$. So $\mathfrak E(w_0)=\mathfrak E(w_0'+\Delta)=\mathfrak E(w_0')$.

Steps 4 to 6 prove the identity for even $l$, and every class modulo $r$ contains an even integer.
\end{proof}

\begin{corollary}\label{cor:flips}
In the setting of \cref{lem:thetaflip}, write $\theta^\pm_a$, $\mathfrak m^\pm$, $\lambda^\pm$ and $\mathfrak D^\pm$ for $\theta_a$, $\mathfrak m$, $\lambda$ and $\mathfrak D_q$ formed with $B^\pm$ in place of $B$, and fix square roots $\sqrt{-\alpha_{\mathfrak m^\pm}}$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item If $r\mid m$, then $\lambda^+=\lambda^-$, $\alpha_{\mathfrak m^-}=\alpha_{\mathfrak m^+}\bar\alpha_{\mathfrak r}/\alpha_{\mathfrak r}$, and $\theta^+_a=\mathfrak s(\alpha_{\mathfrak r})\leg r{m/r}\frac{\alpha_{\mathfrak r}}{\sqrt r}\,\theta^-_{ua}$ for all $a$, where $\sqrt r>0$ and $u\in\F_q^\times$ is the reduction of $u_{\mathfrak r}$ modulo $q$.
\item If $r=q$, then $\mathfrak m^+=\mathfrak m^-$ and $\lambda^-=\bar\lambda^+=\bar{\mathfrak r}$, and
\[
\sum_{k\in\F_q}e^{2\pi ikl/q}\,b^+_k=\psi_n(\lambda^+)\,b^-_{\check u_{\mathfrak r}l}\qquad(l\in\F_q),
\]
where $b^\pm_k=\Pi_n^{-1}\sum_{h\bmod m}\leg mh\,\theta_{mq,[h,k]}(\tau^\pm)$ for $k\in\F_q$.
\end{enumerate}
Suppose moreover that $q$ is admissible for $n$ and $p$ and that $L(E/\Q,1)=0$, and let $\mathfrak V^\pm=\mathfrak D^\pm/\big((\psi_n(\lambda^\pm)-1)\sqrt{-\alpha_{\mathfrak m^\pm}}\big)$. Then for one of the two signs, $\mathfrak V^+\pm\mathfrak V^-$ is $p$ times an element integral at the primes above $p$ of a number field containing $\mathfrak V^+$ and $\mathfrak V^-$.
\end{corollary}

\begin{proof}
(i) Here $q\mid H$, so $\lambda^\pm$ agree, and $\mathfrak m^\pm$ differ only at $r$. As $r\equiv1\bmod4$, the Gauss sum $\sum_l\leg lre^{2\pi ikl/r}$ is $\leg kr\sqrt r$; and $\check u_{\mathfrak r}$ is a square modulo $r$ because $-2B^+\equiv(1-B^+)^2\bmod r$. So multiplying \cref{lem:thetaflip} by $\leg lr$ and summing over $l$ gives
\[
\sqrt r\sum_k\leg kr\theta_{mq,[h,k]}(\tau^+)=\mathfrak s(\alpha_{\mathfrak r})\alpha_{\mathfrak r}\sum_k\leg kr\theta_{mq,[u_{\mathfrak r}h,k]}(\tau^-).
\]
Since $\leg{m}{k_1}=\leg{k_1}r\leg{m/r}{k_1}$ for every integer $k_1$, $\theta^\pm_a=\sum_{h\equiv\pm a\bmod q}\leg{m/r}h\sum_k\leg kr\theta_{mq,[h,k]}(\tau^\pm)$, the outer sum over $h\in\Z/H$; substituting $h\mapsto u_{\mathfrak r}h$ and using $\leg{m/r}{u_{\mathfrak r}}=\leg{m/r}r=\leg r{m/r}$ gives the formula.

(ii) Here $H=m$. Multiply \cref{lem:thetaflip} by $\leg mh$, sum over $h$ and substitute $h\mapsto u_{\mathfrak r}h$: the factor is $\mathfrak s(\alpha_{\mathfrak r})\leg m{u_{\mathfrak r}}\alpha_{\mathfrak r}=\mathfrak s(\alpha_{\mathfrak r})\leg mq\alpha_{\mathfrak r}$, which is $\leg nq\alpha_{\mathfrak r}=\psi_n(\mathfrak r)$.

For the congruences, note $\theta^\pm_a/\Pi_n=b^\pm_a+b^\pm_{-a}=2b^\pm_a$, as $b^\pm_{-k}=b^\pm_k$; by \cref{lem:galois}(i) every $b^\pm_k/\sqrt{-\alpha_{\mathfrak m^\pm}}$ is integral above $p$, and by \cref{lem:residue}(i) $\sum_{k\ne0}b^\pm_k=0$. In case (i), $\mathfrak D^+=\mathfrak s(\alpha_{\mathfrak r})\leg r{m/r}\frac{\alpha_{\mathfrak r}}{\sqrt r}\Pi_n^{-1}\sum_kk\,\theta^-_{ug^k}$, and \cref{lem:residue}(ii) replaces the last sum by $\mathfrak D^-$ modulo $p\sqrt{-\alpha_{\mathfrak m^-}}$; the factors $\psi_n(\lambda^\pm)-1$ agree, so $\mathfrak V^+$ is congruent modulo $p$ to $\mathfrak V^-$ times
\[
\mathfrak s(\alpha_{\mathfrak r})\leg r{m/r}\frac{\alpha_{\mathfrak r}\sqrt{-\alpha_{\mathfrak m^-}}}{\sqrt r\sqrt{-\alpha_{\mathfrak m^+}}},
\]
whose square is $\alpha_{\mathfrak r}^2\alpha_{\mathfrak m^-}/(r\alpha_{\mathfrak m^+})=\alpha_{\mathfrak r}\bar\alpha_{\mathfrak r}/r=1$. In case (ii), let $\operatorname{ind}k\in\{0,\dots,q-2\}$ be the index (discrete logarithm) of $k\in\F_q^\times$ to the base $g$, multiply the identity by $\operatorname{ind}l$ and sum over $l\ne0$. For $k\ne0$, $\sum_{l\ne0}\operatorname{ind}(l)\,e^{2\pi ikl/q}$ is congruent modulo $(q-1)\Z[\mu_q]$ to $\operatorname{ind}k+\sum_{l\ne0}\operatorname{ind}(l)\,e^{2\pi il/q}$, because $\sum_{l\ne0}e^{2\pi il/q}=-1$; for $k=0$ it is $(q-1)(q-2)/2$. On the right, $\operatorname{ind}l\equiv\operatorname{ind}(\check u_{\mathfrak r}l)-\operatorname{ind}\check u_{\mathfrak r}\bmod q-1$. As $p\mid(q-1)/2$ and $\sum_{k\ne0}b^\pm_k=0$, we obtain $\sum_{k\ne0}\operatorname{ind}(k)\,b^+_k\equiv\psi_n(\lambda^+)\sum_{k\ne0}\operatorname{ind}(k)\,b^-_k$ modulo $p\sqrt{-\alpha_{\mathfrak m^+}}$ times elements integral above $p$ of the field $\mathfrak H(\mu_q)$. Since $\operatorname{ind}(-k)\equiv\operatorname{ind}k\bmod(q-1)/2$, $\sum_{k\ne0}\operatorname{ind}(k)\,b^\pm_k\equiv\mathfrak D^\pm$ modulo the same, so $\mathfrak D^+\equiv\psi_n(\lambda^+)\mathfrak D^-$. Finally $\psi_n(\lambda^-)-1=\psi_n(\bar\lambda^+)-1\equiv-(\psi_n(\lambda^+)-1)/\psi_n(\lambda^+)$ modulo $p$, because $\psi_n(\lambda^+)\psi_n(\bar\lambda^+)=q\equiv1\bmod p$, and $\psi_n(\lambda^+)-1$ is prime to $p$, its norm being $\#E(\F_q)$; so $\mathfrak V^+\equiv-\big(\sqrt{-\alpha_{\mathfrak m^-}}/\sqrt{-\alpha_{\mathfrak m^+}}\big)\mathfrak V^-$, and the factor is $\pm1$ as $\mathfrak m^+=\mathfrak m^-$.
\end{proof}

\subsection{The square class}\label{sec:squareproofS1}

\begin{proposition}\label{prop:squareS1}
Let every odd prime factor of $n$ be $1\bmod4$, let $\operatorname{rank}E_n(\Q)=2$, let $p\ge5$ be a prime with $p\nmid2n$, and let $q$ be admissible. Then $-d_n\,M_2(A_q)/\#E(\F_q)$ is a square in $\F_p$.
\end{proposition}

\begin{proof}
By the theorem of Coates and Wiles \cite{CoatesWiles}, $L(E/\Q,1)=0$, so \cref{lem:residue,cor:flips} apply. Let $\mathfrak V_q=\mathfrak D_q/\big((\psi_n(\lambda)-1)\sqrt{-\alpha_{\mathfrak m}}\big)$, which is integral above $p$ because $\psi_n(\lambda)-1$ has norm $\#E(\F_q)$, prime to $p$. By \cref{lem:residue}(iii) it has a residue $\tilde{\mathfrak V}_q\in\OK/p=\prod_{\fp\mid p}\OK/\fp$, the same at every prime above each $\fp$; let $\tilde{\mathfrak V}_{\fp}\in\OK/\fp$ be its component at $\fp$.

\emph{The quadratic coefficient.} By \cref{thm:theta}(ii), $A_q=\Theta_q\overline{\Theta_q}^{\,\iota}/(qs_n)$ with
\[
\Theta_q=\sum_{k}(\theta_{g^k}/\Pi_n)\sigma_q^k,
\]
where $k$ runs from $0$ to $(q-3)/2$. Let $\fP'$ be a prime above $p$ of the compositum of $L_q$, $\mathfrak H$ and its complex conjugate. The coefficients of $\Theta_q$ and $\overline{\Theta_q}$ are integral at $\fP'$ by \cref{lem:galois}(i), and by \cref{lem:residue}(i), modulo $\fP'$ and $t^2$, $\Theta_q\equiv\sum_k(\theta_{g^k}/\Pi_n)(1+kt)\equiv\mathfrak D_q\,t$ and $\overline{\Theta_q}^{\,\iota}\equiv-\overline{\mathfrak D_q}\,t$. As the constant terms of both vanish, $M_2(A_q)\equiv-\mathfrak D_q\overline{\mathfrak D_q}/(qs_n)$ modulo $\fP'$. Now $(\psi_n(\lambda)-1)(\psi_n(\bar\lambda)-1)=q+1-\psi_n(\lambda)-\psi_n(\bar\lambda)=\#E(\F_q)$ and $|\alpha_{\mathfrak m}|=\sqrt m$, while $s_n=d_n\sqrt m$; so $-d_nM_2(A_q)/\#E(\F_q)\equiv\mathfrak V_q\overline{\mathfrak V_q}/q$ modulo $\fP'$, and $q\equiv1\bmod p$.

\emph{Complex conjugation.} Let $c$ also denote the automorphism of $\OK/p$ induced by complex conjugation. We claim $c(\tilde{\mathfrak V}_q)=\pm\tilde{\mathfrak V}_q$ for one of the two signs. Order the prime factors of $mq$, and for $0\le j\le\omega(mq)$, where $\omega(mq)$ is their number, choose by the Chinese remainder theorem an integer $B_j$ of the parity of $B$ with $B_j\equiv-B$ modulo the squares of the first $j$ prime factors and $B_j\equiv B$ modulo the squares of the others, with $B_0=B$ and $B_{\omega(mq)}=-B$. Each $B_j$ is $b'$ or $b'+(mq)^2$ for an even integer $b'$ with $b'^2\equiv-1\bmod(mq)^2$, a choice of $b$ allowed in \cref{sec:ringclass}, with $\lambda=(q,B_j-i)$; so \cref{lem:residue} applies with $B_j$ in place of $B$. Consecutive $B_{j-1}$, $B_j$ are as in \cref{lem:thetaflip}, with $r$ the $j$-th prime factor, so by \cref{cor:flips} the residues of the numbers $\mathfrak V_q$ formed with $B_{j-1}$ and with $B_j$ differ by a sign, whatever square roots are chosen. On the other hand, replacing $B$ by $-B$ replaces $\tau_q$ by $-\bar\tau_q$, hence each $\theta_a$ by $\overline{\theta_a}$, and $\mathfrak m$, $\lambda$ by $\bar{\mathfrak m}$, $\bar\lambda$; with the square root $\overline{\sqrt{-\alpha_{\mathfrak m}}}$ of $-\alpha_{\bar{\mathfrak m}}=-\bar\alpha_{\mathfrak m}$, and since $\psi_n(\bar\lambda)=\overline{\psi_n(\lambda)}$, the number $\mathfrak V_q$ formed with $-B$ is $\overline{\mathfrak V_q}$. The residue of $\overline{\mathfrak V_q}$ at a prime $\fP$ above $\fp$ is the complex conjugate of the residue of $\mathfrak V_q$ at $\bar\fP$, which lies above $\bar\fp$; so the residue of $\overline{\mathfrak V_q}$ is $c(\tilde{\mathfrak V}_q)$, and the claim follows.

\emph{The square.} Let $\fP'$ lie above $\fp$. By the two preceding paragraphs, with the sign of the claim, $-d_nM_2(A_q)/\#E(\F_q)=\pm\tilde{\mathfrak V}_{\fp}^2$ in $\OK/\fp$. If $p$ splits, $\OK/\fp=\F_p$ and $-1$ is a square in $\F_p$, so $\pm\tilde{\mathfrak V}_{\fp}^2$ is a square. If $p$ is inert, $\OK/p=\F_{p^2}$, $c$ is its Frobenius, and $\tilde{\mathfrak V}_{\fp}^p=\pm\tilde{\mathfrak V}_{\fp}$. For the sign $+$, $\tilde{\mathfrak V}_{\fp}\in\F_p$. For the sign $-$, $(i\tilde{\mathfrak V}_{\fp})^p=i\tilde{\mathfrak V}_{\fp}$, as $i^p=-i$ for $p\equiv3\bmod4$, so $i\tilde{\mathfrak V}_{\fp}\in\F_p$ and $-\tilde{\mathfrak V}_{\fp}^2=(i\tilde{\mathfrak V}_{\fp})^2$. In all cases $-d_nM_2(A_q)/\#E(\F_q)$ is a square in $\F_p$.
\end{proof}

With \cref{thm:cheb} and \cref{thm:main}(i), \cref{prop:squareS1} gives \cref{thm:main}(iii) for these $n$; the proof for all $n$ is completed at the end of \cref{sec:proofsquare}.

\section{The curve \texorpdfstring{$E_{34}$}{E34}}\label{sec:E34}

This section proves \cref{thm:E34}: the prime $2$ by a $2$-descent (\cref{lem:E34two}), the prime $3$ through the plus Selmer group of Pollack and Rubin (\cref{lem:E34three}), the prime $17$ by a descent through $1-4i$ and a class number (\cref{lem:E34seventeen,lem:classnumber}), and every other prime $p\le840{,}000$ through \cref{thm:quaternion}, which writes $M_2(A_q)$ as a sum $S_q$ over the quaternions of norm $q$. \Cref{sec:proofE34} also proves \cref{cor:sha,thm:quarticA}. In this section $n=34$, so that $m=17$, $d_n=2$, $E=E_{34}$, $\Pi_{34}=\sqrt{\varpi/\pi}$ and $s_{34}=2\sqrt{17}$. Since $17\equiv1\bmod4$, the results of \cref{sec:squareS1} apply, and $L(E/\Q,1)=0$ by the theorem of Coates and Wiles \cite{CoatesWiles}, as $E(\Q)$ has rank two. When $q$ is admissible we choose the even integer $b$ of \cref{sec:hermS1} with $b\equiv4\bmod17$, which Hensel's lemma allows; then $B=b+(17q)^2$ is odd, $B\equiv4\bmod17$, and $\mathfrak m=(17,B-i)=(1+4i)$, with primary generator $\alpha_{\mathfrak m}=1+4i$. The reduction modulo $\mathfrak m$ is $\OK\to\F_{17}$, $i\mapsto4$.

\subsection{Quaternions of norm \texorpdfstring{$q$}{q}}\label{sec:quatsums}

We write integral Hamilton quaternions as matrices
\[
\mathfrak A=\begin{pmatrix}a&b'\\-\bar b'&\bar a\end{pmatrix},\qquad a=a_0+a_1i,\quad b'=a_2+a_3i,\quad a_0,a_1,a_2,a_3\in\Z,
\]
acting on column vectors. They form a ring, stable under $\mathfrak A\mapsto\mathfrak A^*=\bar{\mathfrak A}^{\mathsf T}$, and $\mathfrak A^*\mathfrak A=N\mathfrak A\cdot I$ with the norm $N\mathfrak A=a_0^2+a_1^2+a_2^2+a_3^2=\det\mathfrak A$. We say $\mathfrak A\equiv I\bmod2$ if $a_0$ is odd and $a_1,a_2,a_3$ are even, and $\mathfrak A$ is in \emph{normal form} if moreover $a_0>0$. For $\mathfrak A\equiv I\bmod2$ put
\[
\mathfrak s(\mathfrak A)=\leg2{N\mathfrak A}(-1)^{a_2/2}.
\]
For a diagonal $\mathfrak A=\operatorname{diag}(z,\bar z)$ this is the number $\mathfrak s(z)=\leg2{|z|^2}$ of \cref{sec:thetaquot} for even $n$. The map $\mathfrak s$ is multiplicative: the Jacobi symbol is multiplicative in the norm, and the coordinate $a_2$ of a product $\mathfrak A\mathfrak A'$ is $a_0a_2'-a_1a_3'+a_2a_0'+a_3a_1'\equiv a_2+a_2'\bmod4$. Also $\mathfrak s(-\mathfrak A)=\mathfrak s(\mathfrak A)$.

Let $r\equiv1\bmod4$ be a prime and $\mathfrak r$ a prime of $\OK$ above $r$, so that $\OK/\mathfrak r=\F_r$. A quaternion is reduced modulo $\mathfrak r$ entry by entry.

\begin{lemma}\label{lem:quatlattice}
For every non-zero $v\in\F_r^2$ there is exactly one quaternion $\mathfrak J_{\mathfrak r}(v)$ of norm $r$ in normal form whose reduction modulo $\mathfrak r$ kills $v$. It depends only on the line $\F_rv$, and $\F_rv\mapsto\mathfrak J_{\mathfrak r}(v)$ is a bijection from $\mathbf P^1(\F_r)$ onto the set of quaternions of norm $r$ in normal form, which therefore has $r+1$ elements. The kernel of the reduction of $\mathfrak J_{\mathfrak r}(v)$ modulo $\bar{\mathfrak r}$ is the line orthogonal to $v$ for the dot product $(x_1,x_2)\cdot(y_1,y_2)=x_1y_1+x_2y_2$.
\end{lemma}

\begin{proof}
For $\gamma\in\OK$ write $\gamma(\mathfrak r)$ and $\gamma(\bar{\mathfrak r})$ for its residues in $\F_r$, and likewise for vectors; then $\bar\gamma(\mathfrak r)=\gamma(\bar{\mathfrak r})$. Let $v=(v_1,v_2)$ and $v^\perp=(-v_2,v_1)$; the vectors orthogonal to $v$ form the line $\F_rv^\perp$, and those orthogonal to $v^\perp$ the line $\F_rv$. The reduction of $\mathfrak A$ modulo $\mathfrak r$ kills $v$ if and only if its first row $x=(a,b')$ satisfies $x(\mathfrak r)\cdot v=0$ and $x(\bar{\mathfrak r})\cdot v^\perp=0$: the first condition is the first row, and the second row reduces to $(-b'(\bar{\mathfrak r}),a(\bar{\mathfrak r}))$, whose product with $v$ is $-x(\bar{\mathfrak r})\cdot v^\perp$. Let $R\subset\OK^2$ be the set of such rows. By the Chinese remainder theorem $R$ is an $\OK$-submodule of index $r^2$ in $\OK^2\cong\Z^4$. For $x,y\in R$ the Hermitian product $\langle x,y\rangle=x_1\bar y_1+x_2\bar y_2$ lies in $\mathfrak r\bar{\mathfrak r}=r\OK$: modulo $\mathfrak r$ it is $x(\mathfrak r)\cdot y(\bar{\mathfrak r})$, the product of a multiple of $v^\perp$ and a multiple of $v$, and modulo $\bar{\mathfrak r}$ it is $x(\bar{\mathfrak r})\cdot y(\mathfrak r)$, likewise $0$. So $h=\langle\ ,\ \rangle/r$ is an integral positive definite Hermitian form on the free $\OK$-module $R$ of rank two, and its Gram determinant on a basis is $r^{-2}$ times the index $r^2$, that is $1$. Let $e_1$ be a vector of $R$ with $l=h(e_1,e_1)$ minimal; it is primitive, so it extends to a basis $e_1,e_2$, and subtracting from $e_2$ a nearest Gaussian integer multiple of $e_1$ we may assume $|h(e_2,e_1)|^2\le l^2/2$. Then $1=h(e_1,e_1)h(e_2,e_2)-|h(e_1,e_2)|^2\ge l^2-l^2/2$, so $l=1$, and $e_2-h(e_2,e_1)e_1$ completes $e_1$ to a basis orthonormal for $h$. The vectors of $R$ with $\langle x,x\rangle=r$ are therefore exactly the eight products of the two basis vectors with the units of $\OK$. If $x=(a,b')$ is one of them, so is $y=(-\bar b',\bar a)$: $y(\mathfrak r)\cdot v=-x(\bar{\mathfrak r})\cdot v^\perp=0$ and $y(\bar{\mathfrak r})\cdot v^\perp=x(\mathfrak r)\cdot v=0$, so $y\in R$, and $\langle x,y\rangle=0$, $\langle y,y\rangle=r$. So the eight vectors are $\pm x,\pm ix,\pm y,\pm iy$, and the quaternions with first rows $x$, $ix$, $y$, $iy$ have the coordinates $(a_0,a_1,a_2,a_3)$, $(-a_1,a_0,-a_3,a_2)$, $(-a_2,a_3,a_0,-a_1)$, $(-a_3,-a_2,a_1,a_0)$. As $r\equiv1\bmod4$, exactly one of $a_0,\dots,a_3$ is odd, so exactly one of the eight is the first row of a quaternion in normal form. This proves existence and uniqueness, and the dependence on the line only. Conversely, a quaternion $\mathfrak A$ of norm $r$ in normal form has a reduction modulo $\mathfrak r$ of determinant $0$ which is not $0$, since otherwise $a$ and $b'$ would lie in $\mathfrak r\cap\bar{\mathfrak r}=r\OK$ and $N\mathfrak A$ would be divisible by $r^2$; so it kills exactly one line, and $\mathfrak A=\mathfrak J_{\mathfrak r}(v)$ for $v$ on that line. Finally, for $\mathfrak A=\mathfrak J_{\mathfrak r}(v)$ with rows $x$ and $y$ as above, the reduction of $\mathfrak A$ modulo $\bar{\mathfrak r}$ has rows $x(\bar{\mathfrak r})$ and $(-b'(\mathfrak r),a(\mathfrak r))$, and kills $x(\mathfrak r)$ and $y(\mathfrak r)$, the products being $(|a|^2+|b'|^2)(\mathfrak r)=0$ or $0$. These two vectors are orthogonal to $v$, as $x,y\in R$, and are not both $0$, since otherwise $a,b'\in r\OK$. As this reduction also has rank one, its kernel is the line orthogonal to $v$.
\end{proof}

For an invertible matrix $\mathsf M\in\GL_2(\F_{17})$ put
\[
w_{17}(\mathsf M)=\frac12\sum_{z\in\F_{17}^\times}\leg z{17}\,\mathfrak s\big(\mathfrak J_{\mathfrak m}(\mathsf M(1,z)^{\mathsf T})\big),
\]
with $\mathfrak m=(1+4i)$. One checks on the eighteen quaternions of norm $17$ in normal form that $\mathfrak s\big(\mathfrak J_{\mathfrak m}((1,z)^{\mathsf T})\big)$ is $-1$ exactly for $z\in\{2,3,6,8,9,11,14,15\}$, and that $\mathfrak s\big(\mathfrak J_{\mathfrak m}((0,1)^{\mathsf T})\big)=1$; the sum has sixteen terms $\pm1$ and $\sum_z\leg z{17}=0$, so $w_{17}(\mathsf M)$ is an integer with $|w_{17}(\mathsf M)|\le8$. For an admissible prime $q$, with $\lambda=(q,i-b)$ as in \cref{sec:ringclass}, $g$ the least primitive root modulo $q$ and $\operatorname{ind}$ the index to the base $g$, let
\[
S_q=\sum_{h\in\F_q^\times}(\operatorname{ind}h)^2\,\mathfrak s(\mathfrak J_h)\,w_{17}(\mathfrak J_h\bmod\mathfrak m)\in\Z,\qquad\mathfrak J_h=\mathfrak J_\lambda\big((1,h)^{\mathsf T}\big).
\]
The reduction $\mathfrak J_h\bmod\mathfrak m$ is invertible, as $\det\mathfrak J_h=q$.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:quaternion}
Let $n=34$, let $p\ge5$ be a prime with $p\ne17$, and let $q$ be admissible. Then at every prime of $L_q$ above $p$,
\[
M_2(A_q)=\leg{34}q\frac{S_q}2\quad\text{in }\F_p .
\]
\end{theorem}

The proof is in \cref{app:quaternion}. It identifies the autocorrelation of the coefficients of $\Theta_q$ with values of theta functions on the square of the elliptic curve $\C/\OK$ at torsion points, which the quaternions $\mathfrak J_h$ transport to a fixed level.

\subsection{Proofs of \texorpdfstring{\cref{thm:E34}}{Theorem 1.3}, \texorpdfstring{\cref{cor:sha}}{Corollary 1.4} and \texorpdfstring{\cref{thm:quarticA}}{Theorem 1.5}}\label{sec:proofE34}

In this subsection $E=E_{34}$, $T_1=(0,0)$ and $T_2=(34,0)$, so that $E(\Q)[2]=\{O,T_1,T_2,T_1+T_2\}$, and $P_1=(-16,120)$, $P_2=(-2,48)$, which lie on $E$. For an endomorphism $\alpha\ne0$ of $E$ defined over a finite extension $k$ of $\Q_\ell$, acting on the invariant differential by multiplication by $\alpha'\in k$, we use
\begin{equation}\label{eq:index}
\#E(k)/\alpha E(k)=\#E(k)[\alpha]\cdot|\alpha'|_k^{-1},
\end{equation}
with $|\ |_k$ the normalized absolute value. Indeed, for a compact group $G$ with an endomorphism $\alpha$ and an $\alpha$-stable open subgroup $G'$ of finite index, the snake lemma shows that $\#(G/\alpha G)/\#G[\alpha]$ and $\#(G'/\alpha G')/\#G'[\alpha]$ are equal; and $E(k)$ has such a subgroup on which the formal logarithm is an isomorphism onto an open subgroup of $k$, isomorphic to $\OO_k$, carrying $\alpha$ to multiplication by $\alpha'$.

\begin{lemma}\label{lem:E34two}
$\dim_{\F_2}\Sel_2(E/\Q)=4$. Hence $\operatorname{rank}E(\Q)=2$ and $\Sha(E/\Q)[2^\infty]=0$.
\end{lemma}

\begin{proof}
A $2$-descent with full $2$-torsion \cite[Prop.~X.1.4]{SilvermanAEC}, with the places $2$, $17$ and $\infty$, gives $\dim_{\F_2}\Sel_2(E/\Q)=4$, and the Kummer images of $T_1$, $T_2$, $P_1$, $P_2$ span $\Sel_2(E/\Q)$ \cite{Record}. So $E(\Q)/2E(\Q)\cong\Sel_2(E/\Q)$; as $E(\Q)[2]$ has order $4$, $\operatorname{rank}E(\Q)=2$, and the Kummer sequence gives $\Sha(E/\Q)[2]=0$, hence $\Sha(E/\Q)[2^\infty]=0$.
\end{proof}

\begin{lemma}\label{lem:E34three}
$\Sha(E/\Q)[3^\infty]=0$.
\end{lemma}

\begin{proof}
We argue as Chang and Xiao do at the inert primes $p\ge7$ for $y^2=x^3+39x$ \cite[Prop.~3.5 and Lemma~3.7]{ChangXiao}. The curve $E$ has complex multiplication by the maximal order $\OK$ of $K$ and good supersingular reduction at $3$, which is inert in $K$; these are the hypotheses of Pollack and Rubin \cite[\S1, p.~450]{PollackRubin}. Let $\Q_\infty$ be the cyclotomic $\Z_3$-extension of $\Q$, $\Gamma=\Gal(\Q_\infty/\Q)$ with a topological generator $\gamma$, and $\Lambda=\Z_3[[\Gamma]]$, identified with $\Z_3[[T]]$ by $\gamma\mapsto1+T$. Let $\Sel^+(E/\Q_\infty)$ be the plus Selmer group, $X^+$ its Pontryagin dual, and $L^+\in\Lambda$ the plus $3$-adic $L$-function of $E$, normalized by its interpolation property \cite[(10)--(12)]{PollackRubin}. Pollack and Rubin prove that $X^+$ is a torsion $\Lambda$-module with characteristic ideal $L^+\Lambda$ \cite[Thm.~7.3]{PollackRubin}, that restriction $\Sel_{3^\infty}(E/\Q)\to\Sel^+(E/\Q_\infty)^\Gamma$ is an isomorphism \cite[Lemma~8.3]{PollackRubin}, and that $X^+$ has no non-zero finite $\Lambda$-submodule \cite[proof of Thm.~8.2]{PollackRubin}. Write $L^+=c_0+c_1T+c_2T^2+\cdots$. As $(1+T)^3-1\equiv T^3\bmod 3$ and $\Lambda/((1+T)^3-1)=\Z_3[\Gamma/\Gamma^3]$, the residues of $c_0,c_1,c_2$ modulo $3$ are determined by the values of $L^+$ at the three characters of $\Gamma/\Gamma^3$. By \cite[(10), (12)]{PollackRubin} these are $-\tau(\chi)L(E,\bar\chi,1)/\Omega_E$ (there $n=1$ and $\omega_1^+=1$) at the two characters $\chi$ of order $3$, viewed as Dirichlet characters of conductor $9$, and $2L(E,1)/\Omega_E=0$ at the trivial character. Let $\Omega_0$ be the least positive real period of $E$, so that $\Omega_E/\Omega_0$ is $1$ or $2$, and let $\theta_1=\sum_{a\in(\Z/9)^\times}[a/9]^+\sigma_a$, where $[r]^+$ is the plus modular symbol of $E$ normalized by $\Omega_0$ and $\sigma_a$ is the image of $a$ in $\Gamma/\Gamma^3$. Put $\lambda(r)=2\pi i\int_{i\infty}^{r}f(z)\,dz$ for the newform $f=\sum a_nq^n$ of $E$, so that $[r]^+=\operatorname{Re}\lambda(r)/\Omega_0$. For $\chi$ primitive modulo $9$, $\sum_a\chi(a)e^{2\pi ian/9}=\bar\chi(n)\tau(\chi)$ gives $\sum_a\chi(a)f(z+a/9)=\tau(\chi)\sum_n\bar\chi(n)a_nq^n$, and integrating from $i\infty$ to $0$ gives $\sum_a\chi(a)\lambda(a/9)=\tau(\chi)L(E,\bar\chi,1)$ (Birch's formula); as $\chi$ is even and $\lambda(-r)=\overline{\lambda(r)}$, also $\chi(\theta_1)=\tau(\chi)L(E,\bar\chi,1)/\Omega_0$, while at the trivial character $\sum_{a}[a/9]^+=a_3\big([1/3]^++[2/3]^+\big)-2[0]^+=0$, as $a_3=0$ and $[0]^+=L(E,1)/\Omega_0=0$. Hence $L^+\equiv-(\Omega_0/\Omega_E)\,\theta_1$ modulo $(1+T)^3-1$. An exact computation \cite{Record} gives $[a/9]^+=8$ for $a=\pm1$ and $-4$ for $a=\pm2,\pm4$; as $\sigma_{\pm1}=1$ while $\sigma_{\pm2}$ and $\sigma_{\pm4}$ are the images of $\gamma$ and $\gamma^2$ in some order, $\theta_1=16-8(1+T)-8(1+T)^2=-24T-8T^2$, so $c_0\equiv c_1\equiv0$ and $c_2\not\equiv0\bmod3$.

By the Weierstrass preparation theorem, $L^+$ is a unit of $\Lambda$ times a distinguished polynomial of degree $2$. So $X^+$ is finitely generated over $\Z_3$, of rank $2$; its $\Z_3$-torsion is a finite $\Lambda$-submodule, hence $0$, and $X^+\cong\Z_3^2$. Dually to the isomorphism of Pollack and Rubin, $X^+/TX^+$ is the Pontryagin dual of $\Sel_{3^\infty}(E/\Q)$, which contains $E(\Q)\otimes\Q_3/\Z_3\cong(\Q_3/\Z_3)^2$ by \cref{lem:E34two}; so $X^+/TX^+$ has $\Z_3$-rank at least $2$. Then $TX^+$ has rank $0$ and, lying in the torsion-free $X^+$, is $0$. Hence $\Sel_{3^\infty}(E/\Q)\cong(\Q_3/\Z_3)^2$, which equals its subgroup $E(\Q)\otimes\Q_3/\Z_3$, and $\Sha(E/\Q)[3^\infty]=0$.
\end{proof}

At the prime $17$ we use the prime $\bar{\mathfrak m}=(1-4i)$ of $\OK$, so that $\OK/\bar{\mathfrak m}=\F_{17}$ with $i\mapsto-4$. Let $E[\bar{\mathfrak m}]$ be the kernel of $[1-4i]$, a line over $\F_{17}$ on which $\Gal(\bar K/K)$ acts through a character with values in $\F_{17}^\times$, and $\mathbb L=K(E[\bar{\mathfrak m}])$, an abelian extension of $K$ of degree dividing $16$. Let $\Sel_{\bar{\mathfrak m}}(E/K)\subset H^1(K,E[\bar{\mathfrak m}])$ be the Selmer group of $[1-4i]$, and $h(\mathbb L)$ the class number of $\mathbb L$.

\begin{lemma}\label{lem:E34seventeen}
If $17^2\nmid h(\mathbb L)$, then $\Sha(E/\Q)[17^\infty]=0$.
\end{lemma}

\begin{proof}
\emph{Inertia.} The curve $E$ is the quadratic twist of $E_2\colon y^2=x^3-4x$ by $\Q(\sqrt{17})$, compatibly with the action of $\OK$, so $\Gal(\bar K/K)$ acts on $E[\bar{\mathfrak m}]$ and on $E[\mathfrak m]$ by the corresponding characters for $E_2$ times the quadratic character $\chi_{17}$ of $K(\sqrt{17})/K$, which is ramified at $\mathfrak m$ and $\bar{\mathfrak m}$ and unramified at $(1+i)$. The curve $E_2$ has good reduction at $\mathfrak m$ and $\bar{\mathfrak m}$. At $\bar{\mathfrak m}$, $[1-4i]$ multiplies the invariant differential by a uniformizer, so $E_2[\bar{\mathfrak m}]$ lies in the formal group, on which $1-4i$ acts as a Lubin--Tate endomorphism: inertia acts on $E_2[\bar{\mathfrak m}]$ through a character of order $16$, and on $E[\bar{\mathfrak m}]$ through its product with $\chi_{17}$, of order $16$ too, as $\chi_{17}$ is its eighth power there. At $\mathfrak m$, $[1-4i]$ is invertible on the formal group, so $E_2[\bar{\mathfrak m}]$ is unramified and inertia acts on $E[\bar{\mathfrak m}]$ by $-1$. In the same way, with $\mathfrak m$ and $\bar{\mathfrak m}$ exchanged, inertia at $\mathfrak m$ acts on $E[\mathfrak m]$ through a character of order $16$, and inertia at $\bar{\mathfrak m}$ acts on $E[\mathfrak m]$ by $-1$. At $(1+i)$, inertia acts on $E[17]$ by a scalar $\zeta\ne1$ with $\zeta^4=1$, by the argument in the proof of \cref{lem:localD}(b), which does not use $17\nmid D$. Hence, with $V=E[\bar{\mathfrak m}]$ and $V'=E[\mathfrak m]$, which is $\operatorname{Hom}(V,\mu_{17})$ by the Weil pairing, $H^0(K_v,V)=H^0(K_v,V')=0$ for $v=\mathfrak m,\bar{\mathfrak m},(1+i)$, and also $V^{I_v}=0$ for the inertia groups $I_v$ at these $v$.

\emph{Local conditions.} At $v=\bar{\mathfrak m}$, \eqref{eq:index} with $K_v=\Q_{17}$ gives $\#E(K_v)/(1-4i)E(K_v)=17$; by local duality $H^2(K_v,V)$ is dual to $H^0(K_v,V')=0$, and the local Euler characteristic formula gives $\#H^1(K_v,V)=17$, so there is no condition at $\bar{\mathfrak m}$. At $v=\mathfrak m$, $1-4i$ is a unit and $H^0(K_v,V)=0$, so the local image is $0$ by \eqref{eq:index}; as $V^{I_v}=0$, the unramified subgroup $H^1(G_v/I_v,V^{I_v})$ is $0$ and, by inflation and restriction, a class vanishes at $v$ if and only if it is unramified at $v$. At $v=(1+i)$, $H^0$ and $H^2$ vanish, so $H^1(K_v,V)=0$. At every other finite $v$, $E$ has good reduction and $v\nmid17$, so the local image is the unramified subgroup. Hence $\Sel_{\bar{\mathfrak m}}(E/K)$ is the group of classes in $H^1(K,V)$ that are unramified at every finite place other than $\bar{\mathfrak m}$.

\emph{The bound.} Let $\Sel^0$ be the subgroup of classes vanishing at $\bar{\mathfrak m}$. As $V^{I_{\bar{\mathfrak m}}}=0$, these are the classes unramified everywhere, and $\Sel_{\bar{\mathfrak m}}(E/K)/\Sel^0$ embeds in $H^1(K_{\bar{\mathfrak m}},V)$, of order $17$. Restriction $H^1(K,V)\to\operatorname{Hom}(\Gal(\bar K/\mathbb L),V)$ is injective, as $[\mathbb L:K]$ is prime to $17$, and maps $\Sel^0$ into the homomorphisms unramified at every place of the totally complex field $\mathbb L$, which factor through the class group. So $\dim_{\F_{17}}\Sel^0\le\dim_{\F_{17}}\mathrm{Cl}(\mathbb L)/17\le1$, as $17^2\nmid h(\mathbb L)$, and $\dim_{\F_{17}}\Sel_{\bar{\mathfrak m}}(E/K)\le2$.

\emph{Conclusion.} By \cref{sec:curves} and \cref{lem:E34two}, $E(K)\otimes\Z_{17}$ is free of rank two over $\OK\otimes\Z_{17}$, and $E(K)$ has no $\bar{\mathfrak m}$-torsion, as $H^0(K,V)=0$; so $E(K)/(1-4i)E(K)\cong\F_{17}^2$, and the Kummer sequence $0\to E(K)/(1-4i)E(K)\to\Sel_{\bar{\mathfrak m}}(E/K)\to\Sha(E/K)[\bar{\mathfrak m}]\to0$ gives $\Sha(E/K)[\bar{\mathfrak m}]=0$. The part $\Sha(E/K)[\bar{\mathfrak m}^\infty]$ killed by powers of $1-4i$ is a module over the completion $\Z_{17}$ of $\OK$ at $\bar{\mathfrak m}$, in which $1-4i$ is a uniformizer, with no non-zero element killed by $1-4i$; so it is $0$. Complex conjugation, which satisfies $c\circ[i]=[-i]\circ c$, maps it onto the part killed by powers of $1+4i$; so $\Sha(E/K)[17^\infty]=0$. The kernel of restriction $\Sha(E/\Q)\to\Sha(E/K)$ lies in $H^1(\Gal(K/\Q),E(K))$, which is killed by $2$; so $\Sha(E/\Q)[17^\infty]=0$.
\end{proof}

\begin{lemma}\label{lem:classnumber}
The field $\mathbb L$ has degree $32$ over $\Q$ and absolute discriminant $2^{72}\cdot17^{23}$, and $17\,\|\,h(\mathbb L)$.
\end{lemma}

\begin{proof}
The degree and the discriminant are computed exactly, the field being generated over $\Q$ by the coordinates of the points of $E[\bar{\mathfrak m}]$, and the conductor-discriminant formula over the characters of $\Gal(\mathbb L/K)$ gives the discriminant a second time. The field contains exactly $w=4$ roots of unity. Let $U$ be the group generated by fifteen independent units of $\mathbb L$, checked to be units by an exact computation of their valuations. By the analytic class number formula, with $\zeta_{\mathbb L}=\zeta_K\prod_\chi L(s,\chi)$ over the fifteen non-trivial characters $\chi$ of $\Gal(\mathbb L/K)$, viewed as Hecke characters of $K$,
\[
x=\frac{h(\mathbb L)}{[\OO_{\mathbb L}^\times:\mu_{\mathbb L}U]}=\frac{\pi}{4}\prod_\chi L(1,\chi)\cdot\frac{w\sqrt{|d_{\mathbb L}|}}{(2\pi)^{16}\operatorname{Reg}(U)},
\]
where $\mu_{\mathbb L}$ is the group of roots of unity of $\mathbb L$. The fifteen values $L(1,\chi)$, with proven bounds for the tails of their series and root numbers enclosed through the functional equation, and $\operatorname{Reg}(U)$, from certified approximations of the roots of a defining polynomial, enclosed in ball arithmetic, give $x=68\pm6\cdot10^{-114}$ and $\operatorname{Reg}(U)=1.97590\ldots\cdot10^{10}$. By Friedman's bound \cite[p.~620, Cor.]{Friedman}, a number field $F$ with $r_1$ real places and $w_F$ roots of unity has regulator greater than $0.0031\,w_F\exp(0.241[F:\Q]+0.497r_1)$; for $\mathbb L$, where $[\mathbb L:\Q]=32$ and $r_1=0$, this gives $\operatorname{Reg}(\OO_{\mathbb L}^\times)>6.928\,w$. So $u=[\OO_{\mathbb L}^\times:\mu_{\mathbb L}U]=\operatorname{Reg}(U)/\operatorname{Reg}(\OO_{\mathbb L}^\times)$ is at most $M=\operatorname{Reg}(U)/(4\cdot6.928)<7.2\cdot10^8$. As $x=h(\mathbb L)/u$ with $u\le M$, a value $x\ne68$ would satisfy $|x-68|\ge1/u\ge1/M>1.3\cdot10^{-9}$; hence $h(\mathbb L)=68u$. Finally the images of the fifteen generators of $U$ in $\bigoplus_{\mathfrak Q}(\OO_{\mathbb L}/\mathfrak Q)^\times/17$, over $64$ primes $\mathfrak Q$ of degree one with norm $\equiv1\bmod17$, have rank $15$ over $\F_{17}$. So an element of $U$ that is a $17$-th power in $\OO_{\mathbb L}^\times$ is a $17$-th power in $U$, and, as $17\nmid w$, $17\nmid u$. Hence $17\,\|\,68u=h(\mathbb L)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:E34}]
The prime $2$ is \cref{lem:E34two}, the prime $3$ is \cref{lem:E34three}, and the prime $17$ is \cref{lem:E34seventeen} with \cref{lem:classnumber}. Let $5\le p\le840{,}000$ with $p\ne17$; there are $66{,}887$ such primes. For each of them the deposit \cite{Record} lists a prime $q$, computed to be admissible for $p$ ($q$ prime, $q\equiv1\bmod4$, $q\ne17$, $p\mid(q-1)/2$, $p\nmid\#E(\F_q)$), together with the residue of $S_q$ modulo $p$, computed exactly, which is non-zero. This $q$ is the least admissible prime with $S_q\not\equiv0\bmod p$, and it is the least or the second least admissible prime for $p$; the largest $q$ that occurs is $230{,}550{,}629$, for $p=748{,}541$. We computed $S_q$ from the $q+1$ quaternions of norm $q$ in normal form and the lines they kill modulo $\lambda$ (\cref{lem:quatlattice}). By \cref{thm:quaternion}, $M_2(A_q)=\leg{34}qS_q/2\ne0$ in $\F_p$ at every prime $\fP$ of $L_q$ above $p$, so $A_q\bmod\fP\notin(t^3)$, and as $\operatorname{rank}E(\Q)=2$ (\cref{lem:E34two}), \cref{cor:criterion} gives $\Sha(E/\Q)[p]=0$, hence $\Sha(E/\Q)[p^\infty]=0$. So $\Sha(E/\Q)[p^\infty]=0$ for every prime $p\le840{,}000$.
\end{proof}

\begin{proof}[Proof of \cref{cor:sha}]
(i) If $\Sha(E_n/\Q)[p]=0$, then $C_{n,p}\ne0$ by \cref{thm:main}(ii), and for every admissible $q$ with $j_q\ne0$, \cref{thm:main}(i) gives $M_2(A_q)=-C_{n,p}\#E_n(\F_q)j_q^2\ne0$, since $p\nmid\#E_n(\F_q)$. Such $q$ exist by \cref{thm:cheb}. If $M_2(A_q)\ne0$ at a prime $\fP$ above $p$ for some admissible $q$, then $A_q\bmod\fP\notin(t^3)$ and \cref{cor:criterion} gives $\Sha(E_n/\Q)[p]=0$. The three conditions are therefore equivalent.

(ii) The root number of $E_n$ is $-1$, so by \cref{lem:parity}(ii) $\Sha(E_n/\Q)[p^\infty]$ contains a copy of $\Q_p/\Z_p$ for every odd $p$; so $\Sha(E_n/\Q)[p]\ne0$ and $C_{n,p}=0$ by \cref{thm:main}(ii), and $\Sha(E_n/\Q)$ is infinite.

(iii) If $\Sha(E_n/\Q)$ is finite, then $\Sha(E_n/\Q)[p]=0$ for every $p$ not dividing its order, and $C_{n,p}\ne0$ for these $p$ by \cref{thm:main}(ii).

(iv) As $\Sha(E_{34}/\Q)$ is a torsion group, it is $0$ if and only if $\Sha(E_{34}/\Q)[p]=0$ for every prime $p$. By \cref{thm:E34} this holds for $p\le840{,}000$, and for $p>840{,}000$, which satisfies $p\ge5$ and $p\nmid68$, it is equivalent to $C_{34,p}\ne0$ by \cref{thm:main}(ii), as $\operatorname{rank}E_{34}(\Q)=2$ (\cref{lem:E34two}).
\end{proof}

\begin{proof}[Proof of \cref{thm:quarticA}]
\Cref{sec:onenumber,sec:inerttest} prove (i) and (ii), for $E=E^D$. The proofs of (i)--(iii) of \cref{cor:sha} above prove (iii), with $E^D$ in place of $E_n$ and the root number of $E^D$ in place of the congruence on $n$.
\end{proof}

\section{Other imaginary quadratic fields of class number one}\label{sec:otherCM}

Throughout this section $K=\Q(\sqrt{-d})$, with $d\in\{1,2,3,7,11,19,43,67,163\}$, is an imaginary quadratic field of class number one, $\OK$ is its ring of integers, $w=\#\OK^\times$, which is $4$ if $d=1$, $6$ if $d=3$ and $2$ otherwise, and $c$ is complex conjugation. Let $E$ be an elliptic curve over $\Q$ with complex multiplication by $\OK$, let $N_E$ be its conductor, and let $\omega$ be the N\'eron differential of a global minimal Weierstrass model of $E$, the model we use throughout; the action of $\OK$ is normalized so that $[\alpha]^*\omega=\alpha\omega$. For $d=1$ these curves are the curves $E^D$ of \eqref{eq:ED}. We prove \cref{thm:otherCM} by the proofs of \cref{sec:setting,sec:criterion,sec:heights,sec:onenumber}. These sections use the curve only through the facts collected in \cref{lem:localD}, through its Hecke character and its period lattice, and at the places named in \cref{sec:otherCML,sec:otherCMcrit}, where they also use the element $i$ of $\OK$, the prime $1+i$ or the congruence $q\equiv1\bmod4$. We prove the facts for $E$ in \cref{lem:localK}, and at each named place we say what replaces the argument given for $E^D$. Everything else in those sections holds for $E$ as written, with $\psi_E$, $\psi^\circ_E$, $\mathfrak f_E$, $\Omega_E$, $\varepsilon_E$ and $\Gamma_E$ of \cref{sec:otherCMsetting} in place of $\psi_D$, $\psi^\circ_D$, $\mathfrak f_D$, $\Omega_D$, $\varepsilon_D$ and $\Gamma_D$, with $p\nmid N_E$ and $q\nmid N_E$ in place of $p\nmid2D$ and $q\nmid2D$, and with the places dividing $\mathfrak f_E$ in place of the places above $2D$.

\subsection{The curves and their local facts}\label{sec:otherCMsetting}

The element $\sqrt{-d}$ of $\OK$ has $\overline{\sqrt{-d}}=-\sqrt{-d}$ and norm $d$, so $c\circ[\sqrt{-d}]=[-\sqrt{-d}]\circ c$; for $d=1$ it is $i$. When $d\equiv3\bmod4$ it does not generate $\OK$ over $\Z$, and a generator would not do in its place, since the proofs use that $[\sqrt{-d}]$ exchanges the two eigenspaces of $c$. For a prime $p\nmid2d$, $\OK\otimes\Z_p=\Z_p[\sqrt{-d}]$, and $1,\sqrt{-d}$ is a basis of $\OK/p$ over $\F_p$. The isogeny $[\sqrt{-d}]$ of $E$ has degree $d$. Let $\phi$ be an isomorphism, defined over $K$, from $E$ to its twist $E^K$ by $K/\Q$, so that $\phi^c=\phi\circ[-1]$; then $\phi\circ[\sqrt{-d}]$ is fixed by $c$, and so is an isogeny of degree $d$ from $E$ to $E^K$ defined over $\Q$. For $d=1$, $E^K=E$, $\phi=[\pm i]$ (\cref{sec:curves}) and this isogeny is $[\mp1]$. For $R\in E(K)$ the point $S=R-cR$ has $cS=-S$, so $[\sqrt{-d}]S$ is rational and $dS=-[\sqrt{-d}]\big([\sqrt{-d}]S\big)$ lies in $[\sqrt{-d}]E(\Q)$; hence $2dR=d(R+cR)+dS$ lies in $E(\Q)+[\sqrt{-d}]E(\Q)$. So, when $\operatorname{rank}E(\Q)=2$ and $P_1,P_2$ is a basis of $E(\Q)$ modulo torsion, $E(K)$ has rank four and, for every prime $p\ge5$ with $p\nmid N_E$, $E(K)\otimes\Z_p$ is free of rank two over $\OK\otimes\Z_p$ with basis $P_1,P_2$, since $p\nmid2d$ and $E(K)[p]=0$ (\cref{lem:localK}(a) below).

Let $\psi_E$ be the Hecke character of $E$, a character with values in $K^\times$ of the ideals of $K$ prime to its conductor $\mathfrak f_E$ \cite[\S2]{BouganisVenjakob}, \cite[\S1]{PollackRubin}. Since $K$ has class number one, $\psi_E((\alpha))=\psi^\circ_E(\alpha)\,\alpha$ for $\alpha\in\OK$ prime to $\mathfrak f_E$, where $\psi^\circ_E$ is a character of $(\OK/\mathfrak f_E)^\times$ of finite order, hence with values in the roots of unity of $K$. Let $\Gamma_E$ be the period lattice of $\omega$ and $\Omega_E>0$ the generator of $\Gamma_E\cap\R$. As $[\alpha]^*\omega=\alpha\omega$, $\Gamma_E$ is an $\OK$-module containing $\Omega_E$, so $\Gamma_E=\Omega_E\varepsilon_E\OK$ with $\varepsilon_E\in K^\times$ and $\varepsilon_E^{-1}\in\OK$.

\begin{lemma}\label{lem:localK}
Let $p\ge5$ be a prime with $p\nmid N_E$.
\begin{enumerate}
\item[\textup{($\psi$)}] $L(E/\Q,s)=L(\psi_E,s)$, and Frobenius at a prime $\mathfrak b\nmid\mathfrak f_E$ of $K$ acts on the torsion of $E$ prime to $\mathfrak b$ as $[\psi_E(\mathfrak b)]$. Moreover $\psi_E(\bar{\mathfrak a})=\overline{\psi_E(\mathfrak a)}$, so $\bar{\mathfrak f}_E=\mathfrak f_E$; $N_E=|d_K|\,N\mathfrak f_E$, where $d_K$ is the discriminant of $K$, so that $p$ is split or inert in $K$ and $p\nmid2d$; the places of $K$ dividing $\mathfrak f_E$ are those at which $E$ has bad reduction; $\psi^\circ_E(u)=u^{-1}$ for $u\in\OK^\times$; and $\OK^\times\to(\OK/\mathfrak f)^\times$ is injective for every multiple $\mathfrak f$ of $\mathfrak f_E$.
\item $E(F)[p]=0$ for every finite extension $F$ of $K$ of $p$-power degree.
\item At every place $v\mid\mathfrak f_E$, $E$ has additive, potentially good reduction with component group of order at most $4$, hence killed by $12$, and an element of inertia acts on $T_pE$ by a scalar $\zeta_v\ne1$ in the group $\mu(K)$ of roots of unity of $K$; $1-\zeta_v$ is a unit at every prime above $p$, and $\zeta_v=-1$ if $w=2$. Consequently, for $V=E[p]$, or either of its two lines over $\OK/p$ when $p$ splits in $K$, and for every finite extension $F_{v'}$ of $K_v$ that is unramified or of $p$-power degree,
\[
H^0(F_{v'},V)=H^0(F_{v'},V^\vee(1))=H^1(F_{v'},V)=H^2(F_{v'},V)=0 .
\]
\item The action on $E[p]$ identifies $\Gal(K(E[p])/K)$ with $(\OK/p)^\times$.
\item If $p$ splits in $K$, $p=\fp\bar\fp$, then $E$ has good ordinary reduction at $\fp$ and $\bar\fp$, and $p\mid\#E(\F_p)$ if and only if $\psi_E(\bar\fp)\equiv1\bmod\fp$. This happens if and only if $a_p=1$, or $p=5$ and $a_5=-4$, where $a_p=p+1-\#E(\F_p)$; the first only if $4p-1=db^2$ for an odd integer $b$, hence only if $d\equiv3\bmod8$, and the second only if $d=1$. If $p$ is inert in $K$, then $E$ has good supersingular reduction at $p$, $\psi_E((p))=-p$, $\#E(\F_{p^2})=(p+1)^2$ and $E(K_p)[p]=0$.
\item There are infinitely many primes $\beta$ inert in $K$ with $\beta\nmid6N_Ep$ and $\beta\not\equiv-1\bmod p$. For each of them $\psi_E((\beta))=-\beta$, so Frobenius at $(\beta)$ acts on $T_pE$ as $-\beta\not\equiv1\bmod p$, and $N\beta-\psi_E((\beta))=\beta(\beta+1)$ is prime to $p$.
\item[\textup{($\Omega$)}] $\Gamma_E=\Omega_E\varepsilon_E\OK$ with $\Gamma_E\cap\R=\Omega_E\Z$, and $\varepsilon_E^{-1}\in\OK$ has norm dividing $2d$; so $\varepsilon_E$ is a unit at every prime not dividing $2d$, in particular at every prime above $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
($\psi$) The first assertion, and the description of $\psi_E$ by $\psi^\circ_E$, are the theory of complex multiplication for an elliptic curve over $\Q$ with complex multiplication by $\OK$ \cite[\S2]{BouganisVenjakob}, \cite[\S1]{PollackRubin}, and $N_E=|d_K|\,N\mathfrak f_E$ is \cite[\S2, before (2.1)]{BouganisVenjakob}. As $|d_K|$ is $4$, $8$ or $d$, a prime $p\ge5$ with $p\nmid N_E$ does not divide $2d$, and is unramified in $K$. Since $E$ is defined over $\Q$, Frobenius at $\bar{\mathfrak a}$ is conjugate by $c$ to Frobenius at $\mathfrak a$, and $c\circ[\alpha]\circ c=[\bar\alpha]$; so $\psi_E(\bar{\mathfrak a})=\overline{\psi_E(\mathfrak a)}$, and $\bar{\mathfrak f}_E=\mathfrak f_E$. An element of inertia at a place $v\nmid p$ acts on $T_pE$ through the local component at $v$ of $\psi^\circ_E$, which is non-trivial if and only if $v\mid\mathfrak f_E$; by the criterion of N\'eron, Ogg and Shafarevich \cite[Thm.~VII.7.1]{SilvermanAEC} these are the places of bad reduction prime to $p$, and $E$ has good reduction above $p$, which is prime to $N\mathfrak f_E$. As $\psi_E((\alpha))$ depends only on the ideal $(\alpha)$, $\psi^\circ_E(u)=\psi_E((1))/u=u^{-1}$ for units $u$; so $\psi^\circ_E$ is injective on $\OK^\times$, and as it factors through $(\OK/\mathfrak f)^\times$ for every multiple $\mathfrak f$ of $\mathfrak f_E$, $\OK^\times\to(\OK/\mathfrak f)^\times$ is injective.

(a) This follows from (c) as in the proof of \cref{lem:localD}(a).

(b) The $j$-invariant of $E$ is an integer, as $K$ has class number one, so the reduction of $E$ is potentially good everywhere, and by ($\psi$) it is bad at each $v\mid\mathfrak f_E$. The rest of the first assertion follows as in the proof of \cref{lem:localD}(b), with $\psi^\circ_E$, whose values lie in $\mu(K)$, in place of $\psi^\circ_D$, and a component group of order at most $4$ is killed by $12$. For $\zeta_v$ of order $2$, $4$, $3$ or $6$ the norm of $1-\zeta_v$ is $4$, $2$, $3$ or $1$, prime to $p$; and $\mu(K)=\{\pm1\}$ if $w=2$. The vanishing of the cohomology groups follows from the scalar $\zeta_v$ as in the proof of \cref{lem:localD}(b).\looseness=1

(c) Given a unit $u$ of $\OK/p$, choose $\alpha\in\OK$ with $\alpha\equiv1\bmod\mathfrak f_E$ and $\alpha\equiv u\bmod p$. Then $\psi_E((\alpha))=\alpha$, and the proof of \cref{lem:localD}(c) applies.

(d) Let $p$ split. The reduction is good at $p$, as $p\nmid N_E$, and ordinary at $\fp$ and $\bar\fp$ because $E$ has complex multiplication by $K$. As $\#E(\F_p)=(1-\psi_E(\fp))(1-\psi_E(\bar\fp))$ and $\psi_E(\fp)\in\fp$, $p\mid\#E(\F_p)$ is equivalent to $\psi_E(\bar\fp)\equiv1\bmod\fp$; and $a_p=\psi_E(\fp)+\psi_E(\bar\fp)$. If $p\mid\#E(\F_p)$ then $a_p\equiv1\bmod p$; for $p\ge7$, $|a_p|\le2\sqrt p<p-1$ forces $a_p=1$, and for $p=5$ the candidates are $a_5=1$ and $a_5=-4$. The element $\psi_E(\fp)$ of $\OK$ has norm $p$ and trace $a_p$. If $d\in\{1,2\}$ it is $a+b\sqrt{-d}$ with $a,b\in\Z$, and $a_p=2a$ is even. If $d\equiv3\bmod4$ it is $(a+b\sqrt{-d})/2$ with $a\equiv b\bmod2$ and $a^2+db^2=4p$; then $a_p=1$ means $4p-1=db^2$ with $b$ odd, and as $b^2\equiv1\bmod8$ and $4p-1\equiv3\bmod8$, $d\equiv3\bmod8$; and $a_5=-4$ would mean $db^2=4$, which is impossible. For $d=2$, $a_5=-4$ would mean $4+2b^2=5$; so $a_5=-4$ occurs only for $d=1$. Let $p$ be inert. The Euler factor at $p$ of $L(E/\Q,s)$ is $(1-a_pp^{-s}+p^{1-2s})^{-1}$, and that of $L(\psi_E,s)$ at the prime $(p)$, of norm $p^2$, is $(1-\psi_E((p))p^{-2s})^{-1}$; as the two $L$-functions are equal, $a_p=0$ and $\psi_E((p))=-p$. So the reduction is supersingular, Frobenius over $\OK/p=\F_{p^2}$ acts as $-p$, and $\#E(\F_{p^2})=(1+p)^2$, prime to $p$; and $E(K_p)[p]=0$ as in the proof of \cref{lem:localD}(d), the ring $\OK\otimes\Z_p$ being unramified over $\Z_p$.

(e) Let $\beta$ be a prime inert in $K$ with $\beta\nmid6N_Ep$. As in (d), $\psi_E((\beta))=-\beta$; the rest is as in the proof of \cref{lem:localD}(e), the primes $\beta\equiv1\bmod p$ being taken in a class modulo $|d_K|$ of primes inert in $K$.

($\Omega$) Since $\omega$ is defined over $\Q$, $c\Gamma_E=\Gamma_E$. Let $\Gamma^+=\Gamma_E\cap\R=\Omega_E\Z$ and $\Gamma^-=\Gamma_E\cap i\R$. The map $z\mapsto z+\bar z$ sends $\Gamma_E$ to a subgroup of $\Gamma^+$ containing $2\Gamma^+$, with kernel $\Gamma^-$, so $\Gamma^+\oplus\Gamma^-$ has index $1$ or $2$ in $\Gamma_E$. Multiplication by $\sqrt{-d}$ maps $\Gamma^+$ into $\Gamma^-$ and $\Gamma^-$ into $\Gamma^+$, and $[\Gamma^-:\sqrt{-d}\,\Gamma^+]\,[\Gamma^+:\sqrt{-d}\,\Gamma^-]=[\Gamma^-:d\,\Gamma^-]=d$. So $\Omega_E\Z[\sqrt{-d}]=\Gamma^+\oplus\sqrt{-d}\,\Gamma^+$ has index dividing $2d$ in $\Gamma_E$, and so has $\Omega_E\OK=\varepsilon_E^{-1}\Gamma_E$, which contains it; this index is the norm of $\varepsilon_E^{-1}$.
\end{proof}

\subsection{Theta elements and the tame pairing}\label{sec:otherCML}

Let $p\ge5$ be a prime with $p\nmid N_E$. A prime $q$ is \emph{admissible} if
\[
q\text{ splits in }K,\qquad q\nmid N_E,\qquad p\mid q-1,\qquad p\nmid\#E(\F_q);
\]
for $K=\Q(i)$ and $E=E^D$ this is \eqref{eq:admissible} with $q\nmid2D$. In \cref{sec:ringclass} choose $b\in\Z$ with $b^2\equiv-d\bmod q$ and let $\lambda=(q,\sqrt{-d}-b)$. The map \eqref{eq:classmap}, with values in $\F_q^\times$ modulo the image of $\OK^\times$, identifies the ring class group of $K$ of conductor $q$ with $\F_q^\times/\mu_{w/2}$: a root of unity $\zeta$ of $K$ goes to $\bar\zeta/\zeta=\zeta^{-2}$ modulo $\lambda$, and these elements form the subgroup $\mu_{w/2}$ of $\F_q^\times$, which is $\{1\}$, $\{\pm1\}$ or the cube roots of unity for $w=2$, $4$ or $6$. As $p\ge5$, $p$ divides the order $2(q-1)/w$ of this group if and only if $p\mid q-1$. The rest of \cref{sec:ringclass} holds as written: the fields $L_q$ and $L_T$, the generators $\sigma_q$, the group rings and the coefficients $M_k$ are defined in the same way, and the theta element $A_T$ is defined by \eqref{eq:AT} with $\psi_E$ and $\Omega_E$.

\Cref{lem:AT} holds for $E$ with $N=N\mathfrak f_E\prod_{q\in T}q$, except that in (i) we claim, and use, only that $A_T$ is integral at every prime above $p$, and \eqref{eq:Eisenstein} becomes
\begin{equation}\label{eq:EisensteinK}
A_T=\frac{\varepsilon_E}{wN}\sum_{c\in(\OK/N)^\times}\overline{\psi^\circ_E(c)}\,E_1^*(z_c)\,[g_c^{-1}],\qquad z_c=\Omega_E\varepsilon_Ec/N,
\end{equation}
with $E_1^*$ defined for the lattice $\Gamma_E$. The proof is that of \cref{lem:AT}: each ideal prime to $N$ has $w$ generators; the primes of $K$ dividing $N$ and not above $T$ divide $\mathfrak f_E$, as $\bar{\mathfrak f}_E=\mathfrak f_E$, and contribute nothing because $\psi_E$ is ramified there; $\psi^\circ_E$ factors through $(\OK/N)^\times$; and the rest uses the curve only through its division polynomials (when $N$ is odd we take $l=2N\pm1$ in place of $N\pm1$, and at a place above $p$ we take $l$ prime to $p$), the action of Frobenius on $E[N]$ (\cref{lem:localK}($\psi$)) and models with good reduction at each place. Part (iii) uses $\psi_E(\bar{\mathfrak a})=\overline{\psi_E(\mathfrak a)}$ and that $\Omega_E$ is real. As $\varepsilon_E$ and $N$ are units at $p$ (\cref{lem:localK}($\Omega$)), $A_T$ is integral at every prime above $p$.

When $\operatorname{rank}E(\Q)=2$, we put
\[
X_1=12[\sqrt{-d}]P_1,\qquad X_2=12P_2
\]
in place of the points of \cref{sec:heights}, and define $\mathfrak h_q$ and $j_q$ by \cref{def:jq} for the global minimal model of $E$, with $\lambda$ as above and the factor $\frac1{144}$ in place of $\frac14$; so $j_q$ is the tame pairing at $q$ of $[\sqrt{-d}]P_1$ and $P_2$. The group $E(K)/p$ is free over $\OK/p$ on $X_1,X_2$, as $12$ and $\sqrt{-d}$ are units modulo $p$. The points are multiplied by $12$ so that they lie on the identity component of the N\'eron model at every place of bad reduction, where the component group is killed by $12$ (\cref{lem:localK}(b)). In \cref{sec:tamepairing}, the $p$-division polynomial $\Psi_p$ of the minimal model is, as $p$ is odd, a polynomial in $x$ with integer coefficients and leading term $p\,x^{(p^2-1)/2}$, so $\Psi_p(-W)=\Psi_p(W)$; the generators $\mathfrak d_X$ exist because $K$ has class number one; and $\log_v$ vanishes on the units of $\OK$, whose residues have order dividing $w$, prime to $p$. \Cref{thm:cheb} holds for $E$ with the same proof: it uses that $E(K)/p$ is free over $\OK/p$ on $X_1,X_2$; that $cX_1=-X_1$ and $cX_2=X_2$, since $c\circ[\sqrt{-d}]=[-\sqrt{-d}]\circ c$, so that $x(X_1)$ and $x(X_2)$ are rational; that $\Psi_p(-W)=\Psi_p(W)$ with rational coefficients; that the image of Galois on $E[p]$ is $(\OK/p)^\times$ (\cref{lem:localK}(c)); and the description of the admissible primes by their Frobenius classes, with $q\nmid N_Ep$.

\subsection{The criterion and the derived heights}\label{sec:otherCMcrit}

\emph{Split primes.} Let $p$ split in $K$, and suppose that $p\nmid\#E(\F_p)$, that is, $\psi_E(\bar\fp)\not\equiv1\bmod\fp$ (\cref{lem:localK}(d)). This is exactly what the proof of \cref{prop:splitfitt} uses, at three places: for the unit $u$, for the correction factor at $\bar\fp$, and in part (ii). Then \cref{prop:splitfitt} holds for $E$, with $\mathfrak f_E$ a generator of the conductor of $\psi_E$, $\Omega_p$ the $p$-adic period of Bouganis and Venjakob attached to the lattice $\Gamma_E=(\Omega_E\varepsilon_E/\mathfrak f_E)\mathfrak f_E$, $\Sigma=\{\fp,\bar\fp\}\cup\{\lambda_q,\bar\lambda_q:q\in T\}\cup\{v\mid\mathfrak f_E\}$, and
\[
u=i\,\mathfrak f_E\,\Omega_p\,\varepsilon_E^{-1}\big(1-\psi_E(\bar\fp)^{-1}[\varphi_\fp]\big)^2 .
\]
In the proof, $L$ and $K(E[\fp^\infty])$ are linearly disjoint over $K$ because $K(E[\fp^\infty])/K$ is unramified outside $\mathfrak f_E\fp$ and $K$ has no non-trivial unramified extension; the correction factor is trivial at $\lambda_q$ and $\bar\lambda_q$ by admissibility, at $\bar\fp$ because $\psi_E(\bar\fp)\not\equiv1\bmod\fp$, and at $v\mid\mathfrak f_E$ by the scalar $\zeta_v$ of \cref{lem:localK}(b), of order prime to $p$. In the interpolation the Euler factors at the places dividing $\mathfrak f_E$ are $1$; the factor $i$ is the one in the interpolation formula of Bouganis and Venjakob \cite[Thm.~2.3]{BouganisVenjakob}; and $\mathfrak f_E$, which divides $N_E$, and $\varepsilon_E^{-1}$ are units at $p$ (\cref{lem:localK}($\Omega$)). Part (ii) uses $E(L)[\fp]=0$ (\cref{lem:localK}(a)), and $E[\fp](L_{v'})=0$ at $v'\mid\bar\fp$ and $E[\bar\fp](L_{v'})=0$ at $v'\mid\fp$, both from $\psi_E(\bar\fp)\not\equiv1\bmod\fp$ and its complex conjugate.

If $p$ splits and $p\mid\#E(\F_p)$, the proof of \cref{prop:splitfitt} fails at the same three places as for $p=5$ and $D\equiv2\bmod5$ (\cref{rem:fiveout}). By \cref{lem:localK}(d) these primes satisfy $4p-1=db^2$ with $b$ odd, so they occur only for $d\equiv3\bmod8$, that is for $d=3$, $11$, $19$, $43$, $67$ and $163$; \cref{tab:otherCM} lists those below $2000$ for one curve of rank two for each field.

\emph{Inert primes.} Let $p\ge5$ be inert in $K$, with $p\nmid N_E$. In \cref{sec:inertfitt} write $\OO=\OK\otimes\Z_p=\Z_p[\sqrt{-d}]$, which is unramified over $\Z_p$ with $\OO/p=\F_{p^2}$, and let $\mathcal S_T$ consist of the complex place, the places dividing $\mathfrak f_Ep$, the place $(\beta)$ for a prime $\beta$ as in \cref{lem:localK}(e), and the primes above $T$. As $p\nmid w$, class field theory again identifies $\Gal(K_\infty/K)$ with $1+p\OO$. Then (L1) holds, by \cref{lem:localK}(b) at the places dividing $\mathfrak f_E$, by (e) at $(\beta)$, by admissibility at the primes above $T$ and by (d) at $p$. In (L2) let $v_0$ be a place dividing $\mathfrak f_E$: an inertia element at $v_0$ acts on $T_pE$ by the scalar $\zeta_0=\zeta_{v_0}\ne1$ of \cref{lem:localK}(b), and every field in $\mathcal K_T$ is unramified at $v_0$, since $v_0\in\mathcal S_T$ is prime to $p$ and to $T$. In the check of Hypothesis 3.14(iii) of Kataoka and Sano in the proof of \cref{lem:deepcore}, the $p^e$-th roots of the units of $K$ are roots of unity of order dividing $wp^e$, and the image $\tau_0$ of this inertia element acts on $U$ by $\zeta_0$ and on $U^\vee(1)$ by $\zeta_0^{-1}$; the two groups $H^1(\Gal(\widetilde F/K),\mathcal N')$ vanish because $1-\zeta_0^{\pm1}$ is a unit of $\OO$. The rest of the proof of \cref{lem:deepcore} uses the curve only through (L1), (L2), the freeness of $T_pE$ of rank one over $\OO$ and $E(K_p)[p]=0$ (\cref{lem:localK}(d)). The Euler system is built from the elliptic units of modulus $\mathfrak f_E\prod_{q\in T}q$ smoothed at $(\beta)$ \cite{Kato,JLK}, and $\OK^\times\to(\OK/\mathfrak f_E)^\times$ is injective (\cref{lem:localK}($\psi$)), which is the hypothesis of \cite[\S\S3.2--3.3]{BF} for every multiple of $\mathfrak f_E$. In the proof of \cref{prop:inertfitt}(i) the Euler factors at the places dividing $\mathfrak f_E$ are $1$, the factor at $(p)$ is $1+1/p$ because $\psi_E((p))=-p$, and a generator of the integral Betti lattice has period $\Omega_E\varepsilon_E$ times a unit of $\OK$, where $\varepsilon_E$ is a unit of $\OO$. So \cref{lem:deepcore,lem:basic} and \cref{prop:inertfitt} hold for $E$.

\emph{The order of vanishing.} For every prime $p\ge5$ with $p\nmid N_E$, \cref{lem:BDhyp} holds for $E$: the component groups are killed by $12$, which is prime to $p$ (\cref{lem:localK}(b)), the reduction above $p$ is good, the image of Galois on $E[p]$ is $(\OK/p)^\times$, and Mazur's criterion applies at the primes above $T$ as before. \Cref{lem:control} holds, at inert $p$ by (L1) and \cref{lem:localK}(a), and at split $p$ with $p\nmid\#E(\F_p)$ by its proof, with \cref{lem:localK}(a), (b) in place of \cref{lem:localD}(a), (b) and the places dividing $\mathfrak f_E$ in place of those above $2D$; at the places above $p$ that proof uses only what the proof of \cref{prop:splitfitt}(ii) uses, which holds for $E$ as shown above. \Cref{lem:tau} holds: in its proof the twist of $E$ by $K/\Q$ is isogenous to $E$ over $\Q$ by an isogeny of degree $d$, prime to $p$ (\cref{sec:otherCMsetting}), so that its Tate--Shafarevich group has $p$-torsion isomorphic to $\Sha(E/\Q)[p]$; $E(K)/p$ has dimension four; and $c$, which satisfies $c\circ[\alpha]=[\bar\alpha]\circ c$, exchanges the parts on which $\OK$ acts through $\OK/\fp$ and through $\OK/\bar\fp$. Hence \cref{prop:order} and \cref{cor:criterion} hold for $E$, at split $p$ under the hypothesis $p\nmid\#E(\F_p)$, which enters through \cref{prop:splitfitt}.

\emph{Derived heights.} \Cref{thm:tan}, \cref{lem:shape} and \cref{cor:heightform} hold for $E$ and every prime $p\ge5$ with $p\nmid N_E$, with $[\sqrt{-d}]$ in place of $[i]$; in particular $\langle X_1,X_2\rangle_1=144\,\langle[\sqrt{-d}]P_1,P_2\rangle_1$, and $j_q$ is, up to the sign of \cref{thm:tan}, the first derived height of $[\sqrt{-d}]P_1$ and $P_2$. In the proof of \cref{thm:tan} the curve enters only in the paragraph on unramified places. There every prime $\mathfrak r$ of $K$ ramified over $\Q$ splits completely in $F$, since $\mathfrak r^2$ is generated by a rational prime, which has trivial image under the maps \eqref{eq:classmap} for $q$ and $\ell$, and $G$ has odd order; for $d=1$ this is the prime $1+i$. At any other place $v$ of $K$ that is unramified and not split in $F$, the global minimal model is minimal at $v$, since $v$ is unramified over $\Q$, and $X_1$, $X_2$ and $X_1+X_2$ lie on the identity component of the N\'eron model at $v$, since they are multiples of $12$ (\cref{lem:localK}(b)). In the proof of \cref{lem:shape}(i), $cP_k=P_k$ and $c[\sqrt{-d}]P_k=-[\sqrt{-d}]P_k$, and (a) gives $\langle[\sqrt{-d}]X,X'\rangle=-\langle X,[\sqrt{-d}]X'\rangle$; so the same zero pattern and the determinant $j^4$, with $j=\langle[\sqrt{-d}]P_1,P_2\rangle$, hold in the basis $P_1,P_2,[\sqrt{-d}]P_1,[\sqrt{-d}]P_2$ of $E(K)/p$. The rest of \cref{lem:shape} uses only that $E$ is defined over $\Q$, that $\OK$ acts on it over $K$, and that $L_\chi/\Q$ is Galois.

\begin{table}[tb]
\centering
\footnotesize
\begin{tabular}{@{}rllll@{}}
\toprule
$d_K$ & curve & $[a_1,a_2,a_3,a_4,a_6]$ & $N_E$ & excluded $p<2000$\\
\midrule
$-3$ & $4761\mathrm b1$ & $[0,0,1,0,-6]$ & $3^2\cdot23^2$ & $61$, $631$\\
$-7$ & $78400\mathrm v1$ & $[0,0,0,-3500,-98000]$ & $2^6\cdot5^2\cdot7^2$ & none\\
$-8$ & $73984\mathrm p1$ & $[0,1,0,-963,-10511]$ & $2^8\cdot17^2$ & none\\
$-11$ & $43681\mathrm c1$ & $[0,1,1,-2647,-54675]$ & $11^2\cdot19^2$ & $223$\\
$-19$ & $23104\mathrm x1$ & $[0,0,0,-152,-722]$ & $2^6\cdot19^2$ & $5$, $1069$, $1373$\\
$-43$ & $223729\mathrm h1$ & $[0,0,1,-104060,-12920350]$ & $11^2\cdot43^2$ & none\\
$-67$ & $4489\mathrm a1$ twisted by $-79$ & $[0,0,1,-45996170,-120068924852]$ & $67^2\cdot79^2$ & $17$, $419$\\
$-163$ & $26569\mathrm a1$ twisted by $-20$ & $[0,0,0,-869768000,-9873093538000]$ & $2^4\cdot5^2\cdot163^2$ & $1019$, $1997$\\
\bottomrule
\end{tabular}
\caption{One curve of rank two for each imaginary quadratic field $K$ of class number one other than $\Q(i)$, given by the coefficients of its minimal model, and the split primes $p<2000$ of good reduction with $p\mid\#E(\F_p)$.}\label{tab:otherCM}
\end{table}

\subsection{Proof of \texorpdfstring{\cref{thm:otherCM}}{Theorem 1.6}, and examples}\label{sec:otherCMproof}

Let $\operatorname{rank}E(\Q)=2$ and let $p\ge5$ be a prime with $p\nmid N_E$ and, if $p$ splits in $K$, $p\nmid\#E(\F_p)$. By \eqref{eq:EisensteinK}, $A_q$ is integral at every prime above $p$. The proofs of \cref{sec:onenumber} use the curve only through the results named in \cref{sec:otherCML,sec:otherCMcrit}. Each of these results holds for $E$ by \cref{sec:otherCML,sec:otherCMcrit}, the split-prime statements under the hypothesis $p\nmid\#E(\F_p)$. Hence \cref{prop:twocond} and \cref{lem:project} hold for $E$ with their proofs, and the proof of \cref{thm:main}(i) and (ii) in \cref{sec:proofmain} proves \cref{thm:otherCM}, with $C_{E,p}$ in place of $C^D_p$. The constant does not depend on the basis $P_1,P_2$ or on $\sigma_q$, for the reasons given after \cref{thm:main}.

\Cref{tab:otherCM} gives a curve of rank two with complex multiplication by $\OK$ for each of the eight fields other than $\Q(i)$. Six of them are in Cremona's tables \cite{CremonaData}; for $d=67$ and $d=163$ we give quadratic twists of the curves $4489\mathrm a1$ and $26569\mathrm a1$ of those tables. Each curve has $j(E)=j(\OK)$ and root number $+1$, and its rank is exactly two: a $2$-descent, in which the class groups of the fields used are certified trivial, bounds it by two, and two points of $E(\Q)$ have non-zero height regulator. The last column lists the primes $p<2000$ that split in $K$, do not divide $N_E$ and divide $\#E(\F_p)$, which \cref{thm:otherCM} excludes; at each of them $a_p=1$.

\FloatBarrier

\appendix

\section{The quaternion formula}\label{app:quaternion}

This appendix proves \cref{thm:quaternion}. As in \cref{sec:E34}, $n=34$, $m=17$, and $b$, $B$, $\mathfrak m=(1+4i)$ and $\alpha_{\mathfrak m}=1+4i$ are as chosen at the beginning of that section.

\subsection{Theta functions on \texorpdfstring{$(\C/\OK)^2$}{(C/OK)2}}\label{sec:thetatorus}

Write $\mathbb E=\C/\OK$. Put $\langle z,y\rangle=z_1\bar y_1+z_2\bar y_2$ and $\|y\|^2=\langle y,y\rangle$ for $z,y\in\C^2$, and for $\omega\in\OK^2$ let $\mathfrak q(\omega)=\sum_{j=1,2}\operatorname{Im}(\omega_j)(1+\operatorname{Re}\omega_j)$; the sign $(-1)^{\mathfrak q(\omega)}$ depends only on $\omega$ modulo $2\OK^2$. Matrices in $M_2(\OK)$ act on $\C^2$ and on $\mathbb E^2$. For an integer $N\ge1$ let $\mathfrak N_N$ be the space of entire functions $f$ on $\C^2$ with
\[
f(z+\omega)=(-1)^{\mathfrak q(\omega)}e^{\pi N\langle z,\omega\rangle+\pi N\|\omega\|^2/2}f(z)\qquad(z\in\C^2,\ \omega\in\OK^2),
\]
and for $y\in\C^2$ and a function $f$ on $\C^2$ put $(\mathfrak U^N_yf)(z)=e^{-\pi N\langle z,y\rangle-\pi N\|y\|^2/2}f(z+y)$. With $\mathfrak T(w,z)=\sum_{k\in\Z}e^{\pi ik^2z+2\pi ikw}$ as in the proof of \cref{lem:thetaflip}, let
\[
\mathfrak t(w)=e^{\pi w^2/2}\,\mathfrak T(w+\tfrac12,i)=e^{\pi w^2/2}\sum_{k\in\Z}(-1)^ke^{-\pi k^2+2\pi ikw},\qquad\mathfrak G(z)=\mathfrak t(z_1)\,\mathfrak t(z_2).
\]
If $N$ is odd, every $x\in\mathbb E^2[N]$ has a representative $y_x\in2N^{-1}\OK^2$, unique modulo $2\OK^2$: if $a/N$ represents $x$ with $a\in\OK^2$, the representatives in $2N^{-1}\OK^2$ are $a/N+\omega$ with $\omega\equiv a\bmod2$. We put $\mathfrak U^N_x=\mathfrak U^N_{y_x}$.

\begin{lemma}\label{lem:thetatorus}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\mathfrak N_1=\C\,\mathfrak G$, and $\mathfrak G(0)=\Pi_{34}^2$.
\item For $y\in N^{-1}\OK^2$, $\mathfrak U^N_y$ maps $\mathfrak N_N$ to itself; $\mathfrak U^N_y\mathfrak U^N_{y'}=e^{-\pi iN\operatorname{Im}\langle y,y'\rangle}\,\mathfrak U^N_{y+y'}$ for $y,y'\in\C^2$; and $\mathfrak U^N_\omega f=(-1)^{\mathfrak q(\omega)}f$ for $f\in\mathfrak N_N$ and $\omega\in\OK^2$.
\item Let $N$ be odd. On $\mathfrak N_N$ the operator $\mathfrak U^N_x$ does not depend on the choice of $y_x$. If $x,x'\in\mathbb E^2[N]$ and $N\operatorname{Im}\langle y_x,y_{x'}\rangle\in\Z$, then $\mathfrak U^N_x\mathfrak U^N_{x'}=\mathfrak U^N_{x+x'}=\mathfrak U^N_{x'}\mathfrak U^N_x$ on $\mathfrak N_N$; this holds in particular when $x$ and $x'$ have coprime orders.
\item Let $\mathfrak A\in M_2(\OK)$ with $\mathfrak A\equiv I\bmod2$ and $\mathfrak A^*\mathfrak A=M\cdot I$ for an odd integer $M$, and let $N$ be odd. If $f\in\mathfrak N_N$, then $f\circ\mathfrak A\in\mathfrak N_{NM}$, and $\mathfrak U^{NM}_x(f\circ\mathfrak A)=(\mathfrak U^N_{\mathfrak Ax}f)\circ\mathfrak A$ for $x\in\mathbb E^2[N]$.
\item Let $\mathfrak A$ be as in \textup{(iv)}. Then $\ker\mathfrak A\subset\mathbb E^2[M]$; for $x,x'\in\ker\mathfrak A$, $M\operatorname{Im}\langle y_x,y_{x'}\rangle\in\Z$ and $\mathfrak U^M_x(\mathfrak G\circ\mathfrak A)=\mathfrak G\circ\mathfrak A$; and every $f\in\mathfrak N_M$ with $\mathfrak U^M_xf=f$ for all $x\in\ker\mathfrak A$ equals $\Pi_{34}^{-2}f(0)\,\mathfrak G\circ\mathfrak A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By the quasi-periodicity of $\mathfrak T$ recalled in the proof of \cref{lem:thetaflip},
\[
\mathfrak t(w+1)=e^{\pi w+\pi/2}\mathfrak t(w),\qquad\mathfrak t(w+i)=-e^{-\pi iw+\pi/2}\mathfrak t(w).
\]
The factors $e_\omega(w)=(-1)^{\operatorname{Im}\omega(1+\operatorname{Re}\omega)}e^{\pi\bar\omega w+\pi|\omega|^2/2}$ satisfy $e_{\omega+\omega'}(w)=e_\omega(w+\omega')e_{\omega'}(w)$ for $\omega,\omega'\in\OK$, as one checks with $|\omega+\omega'|^2=|\omega|^2+|\omega'|^2+2\operatorname{Re}(\bar\omega\omega')$ and
\[
\operatorname{Im}(\bar\omega\omega')\equiv\operatorname{Re}\omega\operatorname{Im}\omega'+\operatorname{Im}\omega\operatorname{Re}\omega'\bmod2;
\]
so $\mathfrak t(w+\omega)=e_\omega(w)\mathfrak t(w)$ for all $\omega\in\OK$, and $\mathfrak G\in\mathfrak N_1$. The zeros of $\mathfrak T(\cdot,i)$ are simple and form $(1+i)/2+\OK$, so those of $\mathfrak t$ form $i/2+\OK$. If $f\in\mathfrak N_1$ and $z_1\in\C$, then $z_2\mapsto f(z_1,z_2)/\mathfrak t(z_2)$ is an elliptic function for $\OK$ with at most one simple pole modulo $\OK$, hence constant; so $f(z_1,z_2)=c(z_1)\mathfrak t(z_2)$ with $c$ entire, and the same argument for $c$ gives $f\in\C\mathfrak G$. Finally $\mathfrak t(0)=\sum_k(-1)^ke^{-\pi k^2}=\sqrt{\varpi/\pi}$ by Gauss's formula, as in the proof of \cref{lem:period}.

(ii) For $f\in\mathfrak N_N$ and $\omega\in\OK^2$, the definitions give
\[
(\mathfrak U^N_yf)(z+\omega)=(-1)^{\mathfrak q(\omega)}e^{\pi N\langle z,\omega\rangle+\pi N\|\omega\|^2/2}e^{2\pi iN\operatorname{Im}\langle y,\omega\rangle}(\mathfrak U^N_yf)(z),
\]
and $N\operatorname{Im}\langle y,\omega\rangle\in\Z$ for $y\in N^{-1}\OK^2$. The product formula follows from
\[
\|y+y'\|^2=\|y\|^2+\|y'\|^2+2\operatorname{Re}\langle y,y'\rangle,
\]
and the last assertion is the definition of $\mathfrak N_N$.

(iii) Two choices of $y_x$ differ by $2\omega$ with $\omega\in\OK^2$, and by (ii) $\mathfrak U^N_{y_x+2\omega}=e^{\pi iN\operatorname{Im}\langle y_x,2\omega\rangle}\mathfrak U^N_{y_x}\mathfrak U^N_{2\omega}$, where $\mathfrak U^N_{2\omega}=1$ and $N\operatorname{Im}\langle y_x,2\omega\rangle\in4\Z$, as $Ny_x\in2\OK^2$. Next, $y_x+y_{x'}$ represents $x+x'$ and lies in $2N^{-1}\OK^2$, and $N\operatorname{Im}\langle y_x,y_{x'}\rangle\in(4/N)\Z$; if it is an integer, it lies in $4\Z$, as $N$ is odd, and (ii) gives $\mathfrak U^N_x\mathfrak U^N_{x'}=\mathfrak U^N_{x+x'}$, symmetric in $x$ and $x'$. If $x$ and $x'$ have coprime orders $N_1$ and $N_2$, then $y_x$ and $y_{x'}$ may be taken in $2N_1^{-1}\OK^2$ and $2N_2^{-1}\OK^2$, and $N_1N_2\mid N$.

(iv) As $\mathfrak A\omega\equiv\omega\bmod2$ and $\langle\mathfrak Az,\mathfrak Ay\rangle=M\langle z,y\rangle$, the functional equation of $f$ at $\mathfrak Az$ and $\mathfrak A\omega$ is that of $\mathfrak N_{NM}$ at $z$ and $\omega$; and $\mathfrak U^{NM}_y(f\circ\mathfrak A)=(\mathfrak U^N_{\mathfrak Ay}f)\circ\mathfrak A$ for every $y\in\C^2$ by the same identities. For $x\in\mathbb E^2[N]$, $y_x\in2N^{-1}\OK^2$ is also the representative of $x$ in $2(NM)^{-1}\OK^2$, and $\mathfrak Ay_x\in2N^{-1}\OK^2$ represents $\mathfrak Ax$.

(v) As $M\mathfrak A^{-1}=\mathfrak A^*$ is integral, $\ker\mathfrak A=\mathfrak A^{-1}\OK^2/\OK^2\subset\mathbb E^2[M]$. For $x\in\ker\mathfrak A$, $y_x\in\mathfrak A^{-1}\OK^2$, so $\mathfrak Ay_x\in\OK^2\cap2M^{-1}\OK^2=2\OK^2$. Hence $M\operatorname{Im}\langle y_x,y_{x'}\rangle=\operatorname{Im}\langle\mathfrak Ay_x,\mathfrak Ay_{x'}\rangle\in4\Z$, and, by the functional equation of $\mathfrak G$, $\mathfrak U^M_{y_x}(\mathfrak G\circ\mathfrak A)=(-1)^{\mathfrak q(\mathfrak Ay_x)}\mathfrak G\circ\mathfrak A=\mathfrak G\circ\mathfrak A$. Let $f$ be as in (v), $\omega\in\OK^2$ and $y=\mathfrak A^{-1}\omega$. Write $y=y_x+\omega_0$ with $x$ the class of $y$ in $\ker\mathfrak A$ and $\omega_0\in\OK^2$. By (ii), $\mathfrak U^M_y=e^{\pi iM\operatorname{Im}\langle y_x,\omega_0\rangle}\mathfrak U^M_{y_x}\mathfrak U^M_{\omega_0}$, with $M\operatorname{Im}\langle y_x,\omega_0\rangle=\operatorname{Im}\langle\mathfrak Ay_x,\mathfrak A\omega_0\rangle\in2\Z$; so $\mathfrak U^M_yf=(-1)^{\mathfrak q(\omega_0)}f=(-1)^{\mathfrak q(\omega)}f$, because $\omega=\mathfrak Ay_x+\mathfrak A\omega_0\equiv\omega_0\bmod2$. With $M\langle\mathfrak A^{-1}z,\mathfrak A^{-1}\omega\rangle=\langle z,\omega\rangle$ and $M\|y\|^2=\|\omega\|^2$, this says that $f\circ\mathfrak A^{-1}$ lies in $\mathfrak N_1$, hence is a multiple of $\mathfrak G$ by (i).
\end{proof}

The operators $\mathfrak U^N_x$ are the symmetric translations of the theta structure of the line bundle with section $\mathfrak G$ on $\mathbb E^2$, and (v) is the analytic form of descent along a level subgroup \cite[\S1, Prop.~1]{Mumford66}.

\subsection{Traces along lines}\label{sec:quattrace}

In this subsection $B$ is an odd integer and $H\ge1$ a squarefree integer with $B^2\equiv-1\bmod H^2$, so that every prime factor of $H$ is $1\bmod4$. For $c\in\Z$ let
\[
\mathfrak t_H(c)=\Pi_{34}^{-1}\,\theta_{H,c}\big(z(H,B)/2\big)=\Pi_{34}^{-1}\sum_{k\equiv c\bmod H}e^{\pi ik^2(B+i)/H^2},
\]
which depends on $c$ modulo $H$ and on $B$ modulo $2H^2$. For a prime $r\equiv1\bmod4$ dividing $H$, let $\mathfrak r=(r,B-i)$, so that $i\equiv B\bmod\mathfrak r$, and for non-zero $v\in\F_r^2$ let
\[
\mathfrak k_{\mathfrak r}(v)=\sum_{c\in\F_r}\mathfrak t_r(cv_1)\,\mathfrak t_r(cv_2),
\]
which depends only on the line $\F_rv$. Let $\beta_H$ be the generator of $(H,B+i)$, which is the complex conjugate of $(H,B-i)$, with odd real part and even imaginary part; it is unique up to sign, $\beta_H\equiv1\bmod2$, $|\beta_H|^2=H$, and $B+i\in\beta_H^2\OK$ by the argument in the proof of \cref{lem:period}. Let $P_H\in\mathbb E$ be the class of $(B+i)/(H\beta_H)=\big((B+i)/\beta_H^2\big)/\bar\beta_H$; it generates the kernel $\mathbb E[\bar\beta_H]$ of multiplication by $\bar\beta_H$, a cyclic group of order $H$ on which $\OK$ acts through $\OK/(H,B-i)=\Z/H$, $i\mapsto B$, as $(B+i)/\beta_H^2$ is prime to $\bar\beta_H$.

\begin{lemma}\label{lem:quattrace}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For even $c_1,c_2\in\Z$, the vector $y=(c_1,c_2)(B+i)/(H\beta_H)$ is the representative in $2H^{-1}\OK^2$ of $x=(c_1P_H,c_2P_H)\in\mathbb E^2[H]$, and
\[
\mathfrak U^H_x(\mathfrak G\circ\beta_HI)(0)=\Pi_{34}^2\,\mathfrak t_H(c_1)\mathfrak t_H(c_2).
\]
\item Let $H=r$ be a prime $\equiv1\bmod4$ and $v\in\F_r^2$ non-zero, and let $\ell_v\subset\mathbb E^2[r]$ be the line of the points $(cv_1P_r,cv_2P_r)$, $c\in\F_r$. Then
\[
\sum_{x\in\ell_v}\mathfrak U^r_x(\mathfrak G\circ\beta_rI)=\mathfrak k_{\mathfrak r}(v)\;\mathfrak G\circ\mathfrak J_{\mathfrak r}(v).
\]
\item Let $r\ne r'$ be primes $\equiv1\bmod4$ dividing $H$, $\mathfrak r=(r,B-i)$ and $\mathfrak r'=(r',B-i)$. For non-zero $v\in\F_r^2$ and $v'\in\F_{r'}^2$,
\[
\mathfrak k_{\mathfrak r}(v)\,\mathfrak k_{\mathfrak r'}\big(\mathfrak J_{\mathfrak r}(v)v'\big)=\mathfrak k_{\mathfrak r'}(v')\,\mathfrak k_{\mathfrak r}\big(\mathfrak J_{\mathfrak r'}(v')v\big),
\]
where $\mathfrak J_{\mathfrak r}(v)v'$ is formed with the reduction modulo $\mathfrak r'$, and $\mathfrak J_{\mathfrak r'}(v')v$ with the reduction modulo $\mathfrak r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As $(B+i)/\beta_H^2\in\OK$ and $1/\bar\beta_H=\beta_H/H$, we have $y\in2H^{-1}\OK^2$. Put $u_j=c_j(B+i)/H=\beta_Hy_j$; then $H\|y\|^2=\|u\|^2$, so $\mathfrak U^H_y(\mathfrak G\circ\beta_HI)(0)=e^{-\pi\|u\|^2/2}\mathfrak t(u_1)\mathfrak t(u_2)$. For $u=c(B+i)/H$, $u^2-|u|^2=2ic^2(B+i)/H^2$, and $(-1)^ke^{-\pi k^2}=e^{\pi i(B+i)k^2}$ as $B$ is odd; so
\[
e^{-\pi|u|^2/2}\,\mathfrak t(u)=\sum_{k\in\Z}e^{\pi i(B+i)(c^2/H^2+2kc/H+k^2)}=\sum_{k'\equiv c\bmod H}e^{\pi ik'^2(B+i)/H^2}=\Pi_{34}\,\mathfrak t_H(c).
\]

(ii) Write $\mathfrak J=\mathfrak J_{\mathfrak r}(v)$, $\beta=\beta_r$ and $f$ for the left side, an element of $\mathfrak N_r$ by \cref{lem:thetatorus}(ii), (iv). The group $\mathbb E^2[r]$ is the direct sum of $\mathbb E[\bar\beta]^2$ and $\mathbb E[\beta]^2$, and $\mathfrak J$ preserves both. On $\mathbb E[\bar\beta]^2=\{(c_1P_r,c_2P_r)\}\cong\F_r^2$ it acts by its reduction modulo $\mathfrak r$, whose kernel is $\F_rv$, that is $\ell_v$; on $\mathbb E[\beta]^2$ it acts through its reduction modulo $\bar{\mathfrak r}$, of rank one by \cref{lem:quatlattice}, with kernel a line $\ell'$. So $\ker\mathfrak J=\ell_v\oplus\ell'$ and $\ell'\subset\mathbb E[\beta]^2=\ker(\beta I)$. By \cref{lem:thetatorus}(iii), (v), applied to $\mathfrak J$, the operators $\mathfrak U^r_x$, $x\in\ker\mathfrak J$, commute and satisfy $\mathfrak U^r_x\mathfrak U^r_{x'}=\mathfrak U^r_{x+x'}$, and by (v) applied to $\beta I$, $\mathfrak G\circ\beta I$ is fixed by $\mathfrak U^r_{x'}$ for $x'\in\ell'$. So for $x'\in\ell_v$, $\mathfrak U^r_{x'}f=\sum_x\mathfrak U^r_{x+x'}(\mathfrak G\circ\beta I)=f$, and for $x'\in\ell'$, $\mathfrak U^r_{x'}f=\sum_x\mathfrak U^r_x\mathfrak U^r_{x'}(\mathfrak G\circ\beta I)=f$. Hence $f$ is fixed by $\mathfrak U^r_x$ for all $x\in\ker\mathfrak J$, and by \cref{lem:thetatorus}(v), $f=\Pi_{34}^{-2}f(0)\,\mathfrak G\circ\mathfrak J$. Choosing even representatives of $cv_1$ and $cv_2$, (i) gives $f(0)=\Pi_{34}^2\sum_c\mathfrak t_r(cv_1)\mathfrak t_r(cv_2)=\Pi_{34}^2\,\mathfrak k_{\mathfrak r}(v)$.

(iii) Write $\beta=\beta_r$, $\beta'=\beta_{r'}$, $\mathfrak J=\mathfrak J_{\mathfrak r}(v)$, $\mathfrak J'=\mathfrak J_{\mathfrak r'}(v')$, and let $\ell'_{v'}\subset\mathbb E^2[r']$ be the line of (ii) for $r'$. The quantities $\mathfrak t_r$, $\mathfrak t_{r'}$, $\mathfrak r$, $\mathfrak r'$, $\beta$, $\beta'$, $P_r$, $P_{r'}$ are those formed with $H=r$ and $H=r'$. Consider $\mathfrak R=\sum_{x\in\ell_v}\sum_{x'\in\ell'_{v'}}\mathfrak U^{rr'}_x\mathfrak U^{rr'}_{x'}(\mathfrak G\circ\beta\beta'I)$; the two sums commute by \cref{lem:thetatorus}(iii). By \cref{lem:thetatorus}(iv) with $f=\mathfrak G\circ\beta I$ and $\mathfrak A=\beta'I$, and since $\beta'$ acts on $\mathbb E[\bar\beta]$ as a non-zero scalar and so preserves $\ell_v$, (ii) gives
\[
\sum_{x\in\ell_v}\mathfrak U^{rr'}_x(\mathfrak G\circ\beta\beta'I)=\Big(\sum_{x\in\ell_v}\mathfrak U^r_x(\mathfrak G\circ\beta I)\Big)\circ\beta'I=\mathfrak k_{\mathfrak r}(v)\,(\mathfrak G\circ\beta'I)\circ\mathfrak J.
\]
By \cref{lem:thetatorus}(iv) with $f=\mathfrak G\circ\beta'I$ and $\mathfrak A=\mathfrak J$, and since $\mathfrak J$ acts on $\mathbb E[\bar\beta']^2$ by its reduction modulo $\mathfrak r'$, which is invertible and maps $\ell'_{v'}$ onto the line of $\mathfrak Jv'$, (ii) for $r'$ gives $\mathfrak R=\mathfrak k_{\mathfrak r}(v)\mathfrak k_{\mathfrak r'}(\mathfrak Jv')\,\mathfrak G\circ\mathfrak J_{\mathfrak r'}(\mathfrak Jv')\mathfrak J$. Summing in the other order gives
\[
\mathfrak R=\mathfrak k_{\mathfrak r'}(v')\mathfrak k_{\mathfrak r}(\mathfrak J'v)\,\mathfrak G\circ\mathfrak J_{\mathfrak r}(\mathfrak J'v)\mathfrak J'.
\]
Evaluating at $0$ proves (iii), as $\mathfrak G(0)\ne0$.
\end{proof}

The case of the prime $5$ in the proof of \cref{lem:quatsign} below rests on an expression of the numbers $\mathfrak t_H(c)$ by rational functions on an elliptic curve. Let $\wp_1$ be the Weierstrass function of the lattice $\varpi\OK$, the period lattice of $dx/2y$ on $E_1\colon y^2=x^3-x$ (as in \cref{sec:curves}, where $E_n$ is a twist of $E_1$ and $\Omega_n=\varpi/\sqrt n$); so $\wp_1'^2=4\wp_1^3-4\wp_1$. We identify $\mathbb E$ with $E_1(\C)$ by $z\mapsto(\wp_1(\varpi z),\wp_1'(\varpi z)/2)$. Multiplication by $i$ on $\mathbb E$ is then $[i](x,y)=(-x,iy)$, since $\wp_1(iu)=-\wp_1(u)$ and $\wp_1'(iu)=i\wp_1'(u)$, and the class $\mathfrak o$ of $i/2$ is the point $(-1,0)$: at the real half-period $\varpi/2$ the function $\wp_1$ takes the value $1$, the largest root of $x^3-x$, and $\wp_1(i\varpi/2)=-\wp_1(\varpi/2)$. For $P\in\mathbb E[\bar\beta_H]$ we write $\tfrac12P$ for the point of $\mathbb E[\bar\beta_H]$ whose double is $P$; it exists and is unique because $H$ is odd. For $k\ge0$ let $\Psi^{(1)}_k$ be the $k$-division polynomial of $E_1$. For odd $k$ it is a polynomial in $x$ with leading term $kx^{(k^2-1)/2}$, its divisor is $\sum_{kQ=0}[Q]-k^2[0]$, and we write $\Psi^{(1)}_k(Q)$ for its value at $x(Q)$.

\begin{lemma}\label{lem:thetarational}
Let $P\in\mathbb E[\bar\beta_H]$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item There is exactly one rational function $\mathfrak X_P$ on $\mathbb E$ with divisor $\sum_{h\in\mathbb E[\beta_H]}\big([\mathfrak o+h-P]-[\mathfrak o+h]\big)$ and $\mathfrak X_P(-\tfrac12P)=1$, and $\mathfrak t_H(c)=\mathfrak X_{cP_H}(0)$ for every $c\in\Z$.
\item Let $P\ne0$ and let $f$ be a rational function on $\mathbb E$ with divisor $H[-P]-H[0]$. Then
\[
\mathfrak X_P(0)=\prod_h\frac{x(P+\mathfrak o)-x(h)}{-1-x(h)}\cdot\frac{f(\mathfrak o)}{f(\mathfrak o-\tfrac12P)},
\]
where $h$ runs over representatives of the non-zero elements of $\mathbb E[\beta_H]$ modulo $\pm1$.
\item For $c\in\Z$ and odd $k\ge1$, with $Q=\beta_H\,cP_H$,
\[
\mathfrak t_H(kc)=\mathfrak t_H(c)^{k^2}\,\frac{\Psi^{(1)}_k(Q+\mathfrak o)}{\Psi^{(1)}_k(\mathfrak o)},\qquad\Psi^{(1)}_k(\mathfrak o)=(-1)^{(k-1)/2}\,2^{(k^2-1)/4}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\beta=\beta_H$. The points $\mathfrak o+h$ and $\mathfrak o+h-P$, with $h\in\mathbb E[\beta]$, have even order, since $h$ and $h-P$ have odd order; the points of $\mathbb E[\bar\beta]$ have odd order.

(i) A rational function with the given divisor is unique up to a constant factor, and $-\tfrac12P$ is neither a zero nor a pole of it; so there is at most one function $\mathfrak X_P$. Let $c$ be an even integer with $P=cP_H$, and put $y=c(B+i)/(H\beta)$ and $u=\beta y=c(B+i)/H$. Then $y$ represents $P$, $Hy\in\OK$ because $(B+i)/\beta\in\OK$, and $-y/2$ represents $-\tfrac12P$ because $c/2$ is an integer. Consider the meromorphic function
\[
G(X)=e^{-\pi H\bar yX-\pi H|y|^2/2}\,\frac{\mathfrak t(\beta(X+y))}{\mathfrak t(\beta X)}\qquad(X\in\C).
\]
For $\omega\in\OK$, the relation $\mathfrak t(w+\omega')=e_{\omega'}(w)\mathfrak t(w)$ of the proof of \cref{lem:thetatorus}(i), applied with $\omega'=\beta\omega$ at $w=\beta(X+y)$ and at $w=\beta X$, gives
\[
G(X+\omega)=e^{\pi\overline{\beta\omega}\,\beta y-\pi H\bar y\omega}\,G(X)=e^{2\pi iH\operatorname{Im}(\bar\omega y)}\,G(X)=G(X),
\]
as $|\beta|^2=H$ and $Hy\in\OK$. So $G$ is a rational function on $\mathbb E$. The zeros of $\mathfrak t$ are simple and form $i/2+\OK$, and $\beta i/2\equiv i/2$ modulo $\OK$ because $\beta\equiv1\bmod2$; so the zeros of $X\mapsto\mathfrak t(\beta X)$ are simple and are the $X$ with $\beta(X-i/2)\in\OK$, that is the points of $\mathfrak o+\mathbb E[\beta]$, and $G$ has the divisor in (i). The function $\mathfrak t$ is even, as one sees by replacing $k$ by $-k$ in its series; hence $G(-y/2)=\mathfrak t(u/2)/\mathfrak t(-u/2)=1$, and $\mathfrak X_P=G$. Finally $G(0)=e^{-\pi|u|^2/2}\,\mathfrak t(u)/\mathfrak t(0)$, as $H|y|^2=|u|^2$, and this is $\mathfrak t_H(c)$ by the displayed formula in the proof of \cref{lem:quattrace}(i), which holds for every integer $c$, and by $\mathfrak t(0)=\Pi_{34}$. This proves (i) for even $c$, hence for all $c$, since $\mathfrak t_H(c)$ and $cP_H$ depend only on $c$ modulo $H$.

(ii) As $-\mathfrak o=\mathfrak o$, the function $X\mapsto x(X+\mathfrak o)$ is even, with a double pole at $\mathfrak o$ and no other pole. So $\mathfrak Y(X)=\prod_h\big(x(X+\mathfrak o)-x(h)\big)$ is even, with simple zeros at the points $\mathfrak o\pm h$ and a pole of order $H-1$ at $\mathfrak o$; its divisor is $\sum_{h\in\mathbb E[\beta]}[\mathfrak o+h]-H[\mathfrak o]$. The function $X\mapsto f(X+\mathfrak o)$ has divisor $H[\mathfrak o-P]-H[\mathfrak o]$. Hence $X\mapsto\mathfrak Y(X+P)\,\mathfrak Y(X)^{-1}f(X+\mathfrak o)$ has the divisor of $\mathfrak X_P$. Its value at $-\tfrac12P$ is $f(\mathfrak o-\tfrac12P)$, because $\mathfrak Y(\tfrac12P)=\mathfrak Y(-\tfrac12P)$, which is finite and not zero. So
\[
\mathfrak X_P(X)=\frac{\mathfrak Y(X+P)}{\mathfrak Y(X)}\cdot\frac{f(X+\mathfrak o)}{f(\mathfrak o-\tfrac12P)},
\]
and (ii) is the value at $X=0$, where $\mathfrak Y(0)=\prod_h(-1-x(h))$ as $x(\mathfrak o)=-1$.

(iii) By the formula quoted in (i), $\mathfrak t_H(c)=e^{-\pi|u|^2/2}\,\mathfrak t(u)/\mathfrak t(0)$ for $u=c(B+i)/H$ and every integer $c$; here $u$ represents $Q$, a point of odd order, so $\mathfrak t(u)\ne0$. Replacing $c$ by $kc$ replaces $u$ by $ku$, and the exponential factors cancel in the quotient:
\[
\frac{\mathfrak t_H(kc)}{\mathfrak t_H(c)^{k^2}}=\frac{\mathfrak t(ku)\,\mathfrak t(0)^{k^2-1}}{\mathfrak t(u)^{k^2}} .
\]
For $\omega\in\OK$ the factors $e_\omega$ of the proof of \cref{lem:thetatorus}(i) satisfy $e_{k\omega}(kw)=e_\omega(w)^{k^2}$, because $k$ is odd. So $w\mapsto\mathfrak t(kw)\,\mathfrak t(0)^{k^2-1}/\mathfrak t(w)^{k^2}$ is a rational function on $\mathbb E$. Its divisor is $\sum_{kQ'=\mathfrak o}[Q']-k^2[\mathfrak o]$ and its value at $0$ is $1$. The function $X\mapsto\Psi^{(1)}_k(X+\mathfrak o)/\Psi^{(1)}_k(\mathfrak o)$ has the same divisor, because $k\mathfrak o=\mathfrak o$, and the same value at $0$. So the two functions are equal, and their value at $Q$ gives the first formula. For the second, the division polynomials satisfy $\Psi^{(1)}_{2j+1}=\Psi^{(1)}_{j+2}\big(\Psi^{(1)}_j\big)^3-\Psi^{(1)}_{j-1}\big(\Psi^{(1)}_{j+1}\big)^3$ for $j\ge2$ \cite[Exercise~3.7]{SilvermanAEC}, those of even index vanish at the points of order two, $\Psi^{(1)}_1=1$ and $\Psi^{(1)}_3=3x^4-6x^2-1$ takes the value $-4$ at $x=-1$. So at $\mathfrak o$ the recurrence reads $\Psi^{(1)}_{2j+1}=-\Psi^{(1)}_{j-1}\big(\Psi^{(1)}_{j+1}\big)^3$ for even $j$ and $\Psi^{(1)}_{2j+1}=\Psi^{(1)}_{j+2}\big(\Psi^{(1)}_j\big)^3$ for odd $j$, and the formula follows by induction on $k$.
\end{proof}

\begin{lemma}\label{lem:transitive}
Let $r\equiv1\bmod4$ be a prime, $r\ne5$, and $\mathfrak r$ a prime of $\OK$ above $r$. The group generated by the images in $\operatorname{PGL}_2(\F_r)$ of the reductions modulo $\mathfrak r$ of the six quaternions of norm $5$ in normal form acts transitively on $\mathbf P^1(\F_r)$.
\end{lemma}

\begin{proof}
Let $i_{\mathfrak r}\in\F_r$ be the image of $i$, so $i_{\mathfrak r}^2=-1$, and let $G$ be the group. It contains the images of $\mathsf k_1=\operatorname{diag}(1+2i_{\mathfrak r},1-2i_{\mathfrak r})$ and $\mathsf k_2=\left(\begin{smallmatrix}1&2\\-2&1\end{smallmatrix}\right)$, of determinant $5\ne0$. If $((1+2i_{\mathfrak r})/(1-2i_{\mathfrak r}))^k=1$, then $\mathfrak r$ contains $(1+2i)^k-(1-2i)^k=2i\operatorname{Im}(1+2i)^k$, so $r$ divides $\operatorname{Im}(1+2i)^k$; for $k=1,\dots,5$ these are $2,4,-2,-24,-38$, whose odd prime factors $3$ and $19$ are not $1\bmod4$. So $\mathsf k_1$ has order at least $6$ in $\operatorname{PGL}_2(\F_r)$, and so does $\mathsf k_2$, which has the same eigenvalues $1\pm2i_{\mathfrak r}$. The fixed points of $\mathsf k_1$ and of $\mathsf k_1^2$ in $\mathbf P^1(\bar\F_r)$ are exactly the two coordinate lines, which $\mathsf k_2$ maps to the lines of $(1,-2)$ and $(2,1)$. Hence $G$ fixes no point of $\mathbf P^1(\bar\F_r)$ and preserves no set of two points: such a set would be fixed pointwise by $\mathsf k_1^2$.

Suppose first that $r\nmid|G|$. Then every element $\ne1$ of $G$ is semisimple with distinct eigenvalues, so it has exactly two fixed points in $\mathbf P^1(\bar\F_r)$, and the stabilizer $G_P$ of every point $P$ meets the unipotent radical of the stabilizer of $P$ in $\operatorname{PGL}_2(\bar\F_r)$ trivially, so it is cyclic. Counting pairs $(g,P)$ with $g\ne1$ and $gP=P$ gives $\sum_O(1-1/e_O)=2-2/|G|$, the sum over the orbits $O$ with stabilizers of order $e_O\ge2$. Each term is at least $1/2$ and the right side lies strictly between $1$ and $2$, so there are one, two or three such orbits. One orbit is impossible, as $|G|>2$; two orbits force $e_O=|G|$ for both, that is two fixed points; three orbits force $\sum_O1/e_O>1$, so either the $e_O$ are $2,2,e$, and the last orbit has $2$ points, or all $e_O$ are at most $5$, which contradicts $\mathsf k_1\in G_P$ for a coordinate line $P$. So $r$ divides $|G|$, and $G$ contains an element of order $r$. It is unipotent with exactly one fixed point $P_0\in\mathbf P^1(\F_r)$, and the group it generates acts transitively on the other $r$ points. As $G$ does not fix $P_0$, $G$ is transitive.
\end{proof}

\begin{lemma}\label{lem:quatsign}
Let $r$ be $17$ or an admissible prime, and $r\mid H$. Then $\mathfrak k_{\mathfrak r}(v)=\mathfrak s\big(\mathfrak J_{\mathfrak r}(v)\big)\,\alpha_{\mathfrak r}$ for every non-zero $v\in\F_r^2$.
\end{lemma}

\begin{proof}
By the remark on the dependence of $\mathfrak t_r$ on $B$ before \cref{lem:quattrace}, both sides depend only on $r$ and on $B$ modulo $2r^2$.

\emph{The sign function.} For $\mathfrak r$, $\mathfrak r'$, $v$ and $v'$ as in \cref{lem:quattrace}(iii) let $\mathfrak J=\mathfrak J_{\mathfrak r}(v)$, $\mathfrak J'=\mathfrak J_{\mathfrak r'}(v')$, $\mathfrak Q_1=\mathfrak J_{\mathfrak r'}(\mathfrak Jv')\mathfrak J$ and $\mathfrak Q_2=\mathfrak J_{\mathfrak r}(\mathfrak J'v)\mathfrak J'$. Both are quaternions $\equiv I\bmod2$ of norm $rr'$. For a quaternion $\mathfrak A$, write $\mathfrak A(\mathfrak r)$ and $\mathfrak A(\bar{\mathfrak r})$ for its reductions; as $\mathfrak A(\bar{\mathfrak r})=\bar{\mathfrak A}(\mathfrak r)$, $\mathfrak A(\bar{\mathfrak r})^{\mathsf T}\mathfrak A(\mathfrak r)=(\mathfrak A^*\mathfrak A)(\mathfrak r)=N\mathfrak A\cdot I$. The reductions of $\mathfrak Q_1$ and $\mathfrak Q_2$ modulo $\mathfrak r$ both have kernel $\F_rv$, since $\mathfrak J'(\mathfrak r)$ and $\mathfrak J_{\mathfrak r'}(\mathfrak Jv')(\mathfrak r)$, of determinant $r'$, are invertible. Modulo $\bar{\mathfrak r}$, the kernel of $\mathfrak Q_1$ is that of $\mathfrak J$, the line orthogonal to $v$ by \cref{lem:quatlattice}, and that of $\mathfrak Q_2$ is the set of $u$ with $\mathfrak J'(\bar{\mathfrak r})u$ orthogonal to $\mathfrak J'(\mathfrak r)v$, which is the same line, as $\mathfrak J'(\bar{\mathfrak r})u\cdot\mathfrak J'(\mathfrak r)v=r'\,u\cdot v$. The same holds modulo $\mathfrak r'$ and $\bar{\mathfrak r}'$ with the roles exchanged. So $\ker\mathfrak Q_1=\ker\mathfrak Q_2$ in $\mathbb E^2[rr']$, and $\mathfrak Q_0=\mathfrak Q_2\mathfrak Q_1^{-1}$ and its inverse lie in $M_2(\OK)$. It is a quaternion with $\mathfrak Q_0^*\mathfrak Q_0=I$, and $\mathfrak Q_0\equiv I\bmod2$, because $(\mathfrak Q_0-I)\mathfrak Q_1=\mathfrak Q_2-\mathfrak Q_1\equiv0$ and so $rr'(\mathfrak Q_0-I)\equiv0\bmod2$. A quaternion of norm $1$ has $(a,b')=(u,0)$ or $(0,u)$ with a unit $u$ of $\OK$, and the congruence forces $b'=0$ and $u=\pm1$. Hence $\mathfrak Q_2=\pm\mathfrak Q_1$, and by the multiplicativity of $\mathfrak s$, the numbers $\mathfrak k^\circ_{\mathfrak r}(v)=\mathfrak s(\mathfrak J_{\mathfrak r}(v))\alpha_{\mathfrak r}$ satisfy the identity of \cref{lem:quattrace}(iii) in place of $\mathfrak k$.

\emph{The prime $5$.} Let $r'=5$ and $B\equiv18\bmod25$, so that $\mathfrak r'=(5,3-i)=(-1+2i)$, $\alpha_{\mathfrak r'}=-1+2i$ and $\beta_5=\pm(1+2i)$. Let $P$ be a generator of $\mathbb E[\bar\beta_5]$, the kernel of $[1-2i]$ on $E_1$, and $c_0\in\F_5^\times$ the residue with $P=c_0P_5$. By \cref{lem:thetarational}, with $Q=\beta_5P=\pm2P$ in (iii), the five numbers $\mathfrak t_5(cc_0)$, $c\in\F_5$, are values of explicit rational functions at points generated by $P$ and $\mathfrak o$. Computed exactly in the quadratic extension $K(x(P))$ of $K$ \cite{Record}, the six sums $\mathfrak k_{\mathfrak r'}(v')=\sum_c\mathfrak t_5(cc_0v'_1)\,\mathfrak t_5(cc_0v'_2)$ are
\[
\mathfrak k_{\mathfrak r'}(v')=-\alpha_{\mathfrak r'}\ \text{ for }v'=(1,0),\,(0,1),\,(1,1),\,(1,4),\qquad\mathfrak k_{\mathfrak r'}(v')=\alpha_{\mathfrak r'}\ \text{ for }v'=(1,2),\,(1,3).
\]
On the other hand $i\equiv3\bmod\mathfrak r'$, so the quaternions $\mathfrak J_{\mathfrak r'}(v')$ for these six $v'$, in the same order, are those with first rows $(1-2i,0)$, $(1+2i,0)$, $(1,-2i)$, $(1,2i)$, $(1,2)$, $(1,-2)$; as $\leg25=-1$, their signs $\mathfrak s$ are $-1$ for the first four and $+1$ for the last two. Hence $\mathfrak k_{\mathfrak r'}(v')=\mathfrak k^\circ_{\mathfrak r'}(v')$ for the six lines $\F_5v'$.

\emph{Transport.} Let $r$ be as in the statement, so $r\ne5$. Given $B$, choose by the Chinese remainder theorem an odd $B'\equiv B\bmod2r^2$ with $B'\equiv18\bmod25$; it does not change the two sides of the identity. By \cref{lem:quattrace}(iii) for $B'$ and $r'=5$, by its analogue for $\mathfrak k^\circ$ and by the case $r'=5$, the function $\F_rv\mapsto\mathfrak k_{\mathfrak r}(v)/\mathfrak k^\circ_{\mathfrak r}(v)$ on $\mathbf P^1(\F_r)$ is invariant under the six quaternions $\mathfrak J_{\mathfrak r'}(v')$ acting through their reductions modulo $\mathfrak r$. By \cref{lem:transitive} it is constant. At $v=(1,0)$, $\mathfrak J_{\mathfrak r}(v)$ is diagonal with upper left entry a generator of $\mathfrak r$, so $\mathfrak k^\circ_{\mathfrak r}(v)=\leg2r\alpha_{\mathfrak r}$; and $\mathfrak t_r(0)=\Pi_{34}^{-1}\sum_k(-1)^ke^{-\pi k^2}=1$, so $\mathfrak k_{\mathfrak r}(v)=\sum_c\mathfrak t_r(c)=\Pi_{34}^{-1}\theta\big(z(r,B)/2\big)=\mathfrak s(\alpha_{\mathfrak r})\alpha_{\mathfrak r}=\leg2r\alpha_{\mathfrak r}$ by \cref{lem:period}, which applies with $H=r$ as $r$ divides $17q$ for an admissible $q$. So the constant is $1$.
\end{proof}

\begin{lemma}\label{lem:autocorr}
Let $q$ be admissible, with $B$ as in \cref{sec:E34}, and for $k\in\F_q$ let $b_k=\Pi_{34}^{-1}\sum_{k'\equiv k\bmod q}\leg{17}{k'}e^{2\pi ik'^2\tau_q}$, the number $b^+_k$ of \cref{cor:flips}(ii) for $B^+=B$. Then for every $h\in\F_q^\times$,
\[
\sum_{s\in\F_q}b_{hs}\,b_s=2\,\alpha_{\mathfrak m}\alpha_\lambda\,\mathfrak s(\mathfrak J_h)\,w_{17}(\mathfrak J_h\bmod\mathfrak m),\qquad\mathfrak J_h=\mathfrak J_\lambda\big((1,h)^{\mathsf T}\big).
\]
\end{lemma}

\begin{proof}
With this $B$, which is odd with $B^2\equiv-1\bmod(17q)^2$, apply the notation of \cref{sec:quattrace}. Let $H=17q$, so that $\tau_q=z(H,B)/2$ and $b_k=\sum_c\leg{17}c\mathfrak t_H(c)$, the sum over $c\in\Z/H$ with $c\equiv k\bmod q$. Then $(H,B-i)=\mathfrak m\lambda$, $\beta_H=\pm\beta_{17}\beta_q$, and the subgroups $\mathbb E[\bar\beta_q]$ and $\mathbb E[\bar\beta_{17}]$ of $\mathbb E[\bar\beta_H]$ are generated by $17P_H$ and $qP_H$. Let $\ell$ be the line of the points $(cP_q,chP_q)$, $c\in\F_q$, write $x'_a=(a_1qP_H,a_2qP_H)\in\mathbb E[\bar\beta_{17}]^2$ for $a\in\F_{17}^2$, and let
\[
\mathfrak R=\sum_{a\in\F_{17}^2}\leg{a_1a_2}{17}\,\mathfrak U^H_{x'_a}\sum_{x\in\ell}\mathfrak U^H_x\,(\mathfrak G\circ\beta_HI).
\]
By \cref{lem:thetatorus}(iii), $\mathfrak U^H_{x'_a}\mathfrak U^H_x=\mathfrak U^H_{x+x'_a}$, and $x+x'_a=(c_1P_H,c_2P_H)$ with $(c_1,c_2)$ running over the pairs modulo $H$ whose reduction modulo $q$ lies on the line of $(1,h)$, each once, with $\leg{a_1a_2}{17}=\leg{c_1c_2}{17}$; here we use that $P_q$ is a unit multiple of $17P_H$, and that $c_j\equiv qa_j\bmod17$. By \cref{lem:quattrace}(i), with even representatives,
\[
\mathfrak R(0)=\Pi_{34}^2\sum_{s\in\F_q}\sum_{\substack{c_1\equiv s,\ c_2\equiv hs\bmod q}}\leg{17}{c_1}\leg{17}{c_2}\mathfrak t_H(c_1)\mathfrak t_H(c_2)=\Pi_{34}^2\sum_{s\in\F_q}b_sb_{hs}.
\]
On the other hand, $\beta_{17}$ acts on $\mathbb E[\bar\beta_q]$ as a non-zero scalar, so by \cref{lem:thetatorus}(iv) and \cref{lem:quattrace}(ii), the inner sum is $\mathfrak k_\lambda((1,h))\,(\mathfrak G\circ\beta_{17}I)\circ\mathfrak J_h$ (the sign of $\beta_H$ does not matter, as $\mathfrak G$ is even). By \cref{lem:thetatorus}(iv) again, $\mathfrak R=\mathfrak k_\lambda((1,h))\big(\sum_a\leg{a_1a_2}{17}\mathfrak U^{17}_{\mathfrak J_hx'_a}(\mathfrak G\circ\beta_{17}I)\big)\circ\mathfrak J_h$. Since $qP_H$ is a unit multiple of $P_{17}$, we may write $x'_a=(a_1P_{17},a_2P_{17})$ instead, which does not change the Legendre symbols; let $\mathsf M=\mathfrak J_h\bmod\mathfrak m\in\GL_2(\F_{17})$, by which $\mathfrak J_h$ acts on $\mathbb E[\bar\beta_{17}]^2$. By \cref{lem:quattrace}(i) for $H=17$,
\[
\mathfrak R(0)=\Pi_{34}^2\,\mathfrak k_\lambda((1,h))\sum_{a\in\F_{17}^2}\leg{a_1a_2}{17}\mathfrak t_{17}\big((\mathsf Ma)_1\big)\mathfrak t_{17}\big((\mathsf Ma)_2\big).
\]
The terms with $a_1a_2=0$ vanish; writing $a=a_1(1,z)^{\mathsf T}$ with $a_1,z\in\F_{17}^\times$, the inner sum over $a_1$ is $\mathfrak k_{\mathfrak m}(\mathsf M(1,z)^{\mathsf T})-\mathfrak t_{17}(0)^2$, and $\mathfrak t_{17}(0)=1$, $\sum_z\leg z{17}=0$. So the last sum is $\sum_z\leg z{17}\mathfrak k_{\mathfrak m}(\mathsf M(1,z)^{\mathsf T})=2\alpha_{\mathfrak m}w_{17}(\mathsf M)$ by \cref{lem:quatsign} for $r=17$. With $\mathfrak k_\lambda((1,h))=\mathfrak s(\mathfrak J_h)\alpha_\lambda$, by \cref{lem:quatsign} for $r=q$, the two values of $\mathfrak R(0)$ give the lemma.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:quaternion}}{the quaternion formula}}\label{sec:proofquaternion}

Let $q$ be admissible, with $B$ as in \cref{sec:E34}, and let $\fP$ be a prime of $L_q$ above $p$. Choose an odd integer $B_1$ with $B_1\equiv-B\bmod q^2$ and $B_1\equiv B\bmod17^2$; then $B_1^2\equiv-1\bmod(17q)^2$. For $B'\in\{B,B_1,-B\}$ and $k\in\F_q$ put
\[
b_k(B')=\Pi_{34}^{-1}\sum_{k'\equiv k\bmod q}\leg{17}{k'}e^{\pi ik'^2(B'+i)/(17q)^2},
\]
so that $b_k(B)$ is the number $b_k$ of \cref{lem:autocorr}, $b_k(B')$ is the number $b^\pm_k$ of \cref{cor:flips}(ii) formed with $B^\pm=B'$, and $b_{-k}(B')=b_k(B')$. Each $B'$ is $b'+(17q)^2$ for an even integer $b'$ with $b'^2\equiv-1\bmod(17q)^2$, a choice allowed in \cref{sec:hermS1}, with $\lambda=(q,B'-i)$; so the results of \cref{sec:thetaquot} hold with $B'$ in place of $B$, and we write $\mathfrak D_q(B')$ for the number $\mathfrak D_q$ of \cref{lem:residue} formed with $B'$. The coefficient $\theta_a/\Pi_{34}$ formed with $B'$ is $b_a(B')+b_{-a}(B')=2b_a(B')$; for $0\le k\le(q-3)/2$, $\operatorname{ind}(-g^k)=k+(q-1)/2$; and $\sum_{k\in\F_q^\times}b_k(B')=0$ by \cref{lem:residue}(i). Hence
\begin{equation}\label{eq:Dind}
\mathfrak D_q(B')=\sum_{k=0}^{(q-3)/2}2k\,b_{g^k}(B')=\sum_{k\in\F_q^\times}\operatorname{ind}(k)\,b_k(B')-\frac{q-1}4\sum_{k\in\F_q^\times}b_k(B')=\sum_{k\in\F_q^\times}\operatorname{ind}(k)\,b_k(B').
\end{equation}
Let $F$ be a finite Galois extension of $\Q$ containing $L_q$, $\mu_q$, $\sqrt{17}$ and the fields $\mathfrak H$ of \cref{lem:galois} formed with $B$, $B_1$ and $-B$, and let $\fP'$ be a prime of $F$ above $\fP$. By \cref{lem:galois}(i), every $b_k(B')$ is integral at $\fP'$, as $p\nmid2\cdot17q$. Congruences are modulo $\fP'$.

\emph{Step 1: the quadratic coefficient.} The paragraph ``The quadratic coefficient'' of the proof of \cref{prop:squareS1}, up to its congruence for $M_2(A_q)$, which uses only \cref{thm:theta}(ii), \cref{lem:galois}(i) and \cref{lem:residue}(i), gives, as $s_{34}=2\sqrt{17}$,
\[
M_2(A_q)\equiv-\frac{\mathfrak D_q(B)\,\overline{\mathfrak D_q(B)}}{2\sqrt{17}\,q}.
\]

\emph{Step 2: complex conjugation.} We show $\mathfrak D_q(B)\equiv\psi_{34}(\lambda)\,(\alpha_{\mathfrak m}/\sqrt{17})\,\overline{\mathfrak D_q(B)}$, with $\sqrt{17}>0$. The pair $B^+=B$, $B^-=B_1$ satisfies the hypotheses of \cref{lem:thetaflip} with $r=q$, and $\lambda^+=\lambda$. Multiplying the identity of \cref{cor:flips}(ii) by $\operatorname{ind}l$ and summing over $l\ne0$, the proof of \cref{cor:flips} gives $\sum_{k\ne0}\operatorname{ind}(k)\,b_k(B)\equiv\psi_{34}(\lambda)\sum_{k\ne0}\operatorname{ind}(k)\,b_k(B_1)$, that is, $\mathfrak D_q(B)\equiv\psi_{34}(\lambda)\mathfrak D_q(B_1)$ by \eqref{eq:Dind}. Next, the pair $B^+=B_1$, $B^-=-B$ satisfies the hypotheses of \cref{lem:thetaflip} with $r=17$, and $(17,B_1-i)=(17,B-i)=\mathfrak m$, with $\mathfrak s(\alpha_{\mathfrak m})=\leg2{17}=1$ and $m/r=1$. So \cref{cor:flips}(i) gives $b_k(B_1)=(\alpha_{\mathfrak m}/\sqrt{17})\,b_{uk}(-B)$ for all $k\in\F_q^\times$, with $u\in\F_q^\times$ independent of $k$. As $\operatorname{ind}(u^{-1}k)-\operatorname{ind}k+\operatorname{ind}u$ is divisible by $q-1$, hence by $p$, and $\sum_kb_k(-B)=0$, this gives $\mathfrak D_q(B_1)\equiv(\alpha_{\mathfrak m}/\sqrt{17})\,\mathfrak D_q(-B)$ by \eqref{eq:Dind}. Finally, replacing $B$ by $-B$ replaces each term $e^{\pi ik'^2(B+i)/(17q)^2}$ by its complex conjugate, and $\Pi_{34}$ is real, so $b_k(-B)=\overline{b_k(B)}$ and $\mathfrak D_q(-B)=\overline{\mathfrak D_q(B)}$.

\emph{Step 3: the autocorrelation.} For every $h\in\F_q^\times$, by \cref{lem:autocorr},
\[
\sum_{s\in\F_q}b_{hs}(B)\,b_s(B)=2\alpha_{\mathfrak m}\alpha_\lambda\,\mathfrak s(\mathfrak J_h)\,w_{17}(\mathfrak J_h\bmod\mathfrak m).
\]

\emph{Step 4: the square.} Write $b_k=b_k(B)$. For $h,k\in\F_q^\times$, $\operatorname{ind}(hk)-\operatorname{ind}(k)\equiv\operatorname{ind}h$ modulo $q-1$, hence modulo $p$, so that $2\operatorname{ind}(k)\operatorname{ind}(hk)\equiv\operatorname{ind}(k)^2+\operatorname{ind}(hk)^2-\operatorname{ind}(h)^2\bmod p$. Squaring \eqref{eq:Dind} and writing the second index as $hk$,
\[
\mathfrak D_q(B)^2=\sum_{h,k\in\F_q^\times}\operatorname{ind}(k)\operatorname{ind}(hk)\,b_kb_{hk}\equiv\frac12\sum_{h,k\in\F_q^\times}\big(\operatorname{ind}(k)^2+\operatorname{ind}(hk)^2-\operatorname{ind}(h)^2\big)\,b_kb_{hk}.
\]
For fixed $k$, $\sum_hb_{hk}=\sum_{j\ne0}b_j=0$, which removes the first term; for fixed $hk$, $\sum_kb_k=0$ removes the second. The third is $-\frac12\sum_h\operatorname{ind}(h)^2\big(\sum_{s\in\F_q}b_sb_{hs}-b_0^2\big)$, and $\sum_{h\in\F_q^\times}\operatorname{ind}(h)^2=\sum_{j=0}^{q-2}j^2=(q-2)(q-1)(2q-3)/6$ is divisible by $p$, as $p\ge5$ and $p\mid q-1$. With Step 3,
\[
\mathfrak D_q(B)^2\equiv-\frac12\sum_{h\in\F_q^\times}\operatorname{ind}(h)^2\cdot2\alpha_{\mathfrak m}\alpha_\lambda\,\mathfrak s(\mathfrak J_h)\,w_{17}(\mathfrak J_h\bmod\mathfrak m)=-\alpha_{\mathfrak m}\alpha_\lambda\,S_q .
\]

\emph{Assembly.} The numbers $\alpha_{\mathfrak m}$, $\alpha_\lambda$, $\psi_{34}(\lambda)=\leg{34}q\alpha_\lambda$ and $\sqrt{17}$ are units at $\fP'$, their norms being powers of $17$ and $q$. By Step 2, $\overline{\mathfrak D_q(B)}\equiv\sqrt{17}\,\mathfrak D_q(B)/(\psi_{34}(\lambda)\alpha_{\mathfrak m})$, so Step 1 becomes $M_2(A_q)\equiv-\mathfrak D_q(B)^2/(2q\,\psi_{34}(\lambda)\alpha_{\mathfrak m})$, and Step 4 turns this into
\[
M_2(A_q)\equiv\frac{\alpha_{\mathfrak m}\alpha_\lambda S_q}{2q\leg{34}q\alpha_\lambda\alpha_{\mathfrak m}}=\leg{34}q\frac{S_q}{2q}\equiv\leg{34}q\frac{S_q}2,
\]
the last step because $q\equiv1\bmod p$. Both ends lie in the residue field of $\fP$, which embeds in that of $\fP'$; so $M_2(A_q)=\leg{34}q S_q/2$ at $\fP$. This proves \cref{thm:quaternion}.

\section{Weil representations at the primes \texorpdfstring{$3\bmod4$}{3 mod 4}}\label{sec:weil}

At a prime $r\equiv3\bmod4$ dividing $n$ the theta coefficients of \cref{sec:hermitian} are weighted by a vector of the Weil representation of $\SL_2(\F_r)$ fixed by a non-split torus. This section collects what is used about these representations: an explicit model, the kernels of its operators, the projection onto the torus-fixed line and its ambiguity function, and the exact norm of the primitive integral fixed vector. Nothing here concerns elliptic curves. Objects attached to $\SL_2(\F_r)$ are written in sans-serif type.

\subsection{The representation}\label{sec:weilrep}

Let $r$ be an odd prime. For $k\in\F_r$ put $\mathbf e_r(k)=e^{2\pi ik/r}$, let $\leg kr$ be the Legendre symbol and $\mathsf G=\sum_{k\in\F_r}\mathbf e_r(k^2)$, so that $\mathsf G^2=\leg{-1}r r$ and $\sum_{k}\mathbf e_r(ak^2)=\leg ar\mathsf G$ for $a\in\F_r^\times$. Functions $\mathsf f\colon\F_r\to\C$ form the space $\C[\F_r]$, with the Hermitian product $\langle \mathsf f,\mathsf f'\rangle=\sum_k\mathsf f(k)\overline{\mathsf f'(k)}$, the norm $\|\mathsf f\|^2=\langle \mathsf f,\mathsf f\rangle$ and the basis of indicator functions $\mathbb 1_k$. Fix $c_r\in\F_r^\times$, and let $\mathsf T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and $\mathsf S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$, which generate $\SL_2(\F_r)$.

\begin{lemma}\label{lem:weil}
The operators
\[
(\mathsf W_r(\mathsf T)\mathsf f)(k)=\mathbf e_r(-c_rk^2)\mathsf f(k),\qquad(\mathsf W_r(\mathsf S)\mathsf f)(k)=\leg{c_r}r\frac{\mathsf G}r\sum_{l\in\F_r}\mathbf e_r(2c_rkl)\mathsf f(l)
\]
extend uniquely to a representation $\mathsf W_r$ of $\SL_2(\F_r)$ on $\C[\F_r]$. Moreover $\leg{c_r}r\mathsf G/r$ is the only non-zero constant $\kappa_0$ for which the operator $\mathsf f\mapsto\kappa_0\sum_l\mathbf e_r(2c_rkl)\mathsf f(l)$, in place of $\mathsf W_r(\mathsf S)$, satisfies $\mathsf W_r(\mathsf S)^2=(\mathsf W_r(\mathsf S)\mathsf W_r(\mathsf T))^3$.
\end{lemma}

This is Weil's representation \cite{Weil64}; we give the argument from the theorems of Gurevich and Hadani \cite[\S2.1, Thm.~5, and \S2.3, Thm.~6]{GurevichHadani} in a model where the generator formulas can be read off. The existence of the linear representation is also \cite[Thm.~1.3.1]{GurevichHadaniQ}.

\begin{proof}
Write $c=c_r$. On $\mathsf V=\F_r^2$ let $\mathsf a((a_1,a_2),(a_1',a_2'))=a_2a_1'-a_1a_2'$, a non-degenerate alternating form whose symplectic group is $\SL_2(\F_r)$, and let $\mathsf H=\mathsf V\times\F_r$ be the Heisenberg group with the law $(\mathsf z,a)(\mathsf z',a')=(\mathsf z+\mathsf z',a+a'+\mathsf a(\mathsf z,\mathsf z')/2)$. Put $(\mathsf M_{a_1}\mathsf f)(k)=\mathbf e_r(a_1k)\mathsf f(k)$, $(\mathsf N_{a_2}\mathsf f)(k)=\mathsf f(k+a_2)$ and $\mathsf h(a_1,a_2,a)=\mathbf e_r(a+a_1a_2/2)\mathsf M_{a_1}\mathsf N_{a_2}$. Since $\mathsf N_{a_2}\mathsf M_{a_1}=\mathbf e_r(a_1a_2)\mathsf M_{a_1}\mathsf N_{a_2}$, $\mathsf h$ is a representation of $\mathsf H$ on $\C[\F_r]$ on which the center acts by $\mathbf e_r$; it is irreducible, because the $r^2$ operators $\mathsf M_{a_1}\mathsf N_{a_2}$ are linearly independent and so span the endomorphisms of $\C[\F_r]$. By the theorem of Stone and von Neumann and the existence of the Weil representation \cite[\S2.1, Thm.~5, and \S2.3, Thm.~6]{GurevichHadani}, there is a homomorphism $\mathsf R\colon\SL_2(\F_r)\to\GL(\C[\F_r])$ with $\mathsf R(\gamma)\mathsf h(\mathsf z,a)\mathsf R(\gamma)^{-1}=\mathsf h(\gamma\mathsf z,a)$ for all $\gamma$, $\mathsf z$, $a$.

Let $\mathsf F$ be the operator $(\mathsf F\mathsf f)(k)=\sum_l\mathbf e_r(2ckl)\mathsf f(l)$. Directly,
\[
\mathsf W_r(\mathsf T)\mathsf h(a_1,a_2,a)\mathsf W_r(\mathsf T)^{-1}=\mathsf h(a_1+2ca_2,a_2,a)
\]
and $\mathsf F\mathsf h(a_1,a_2,a)\mathsf F^{-1}=\mathsf h(-2ca_2,a_1/(2c),a)$; so $\mathsf W_r(\mathsf T)$ and $\mathsf F$ satisfy the identity above for $\mathsf d\mathsf T\mathsf d^{-1}=\left(\begin{smallmatrix}1&2c\\0&1\end{smallmatrix}\right)$ and $\mathsf d\mathsf S\mathsf d^{-1}=\left(\begin{smallmatrix}0&-2c\\(2c)^{-1}&0\end{smallmatrix}\right)$, where $\mathsf d=\operatorname{diag}(2c,1)$. By Schur's lemma $\mathsf W_r(\mathsf T)=u_1\mathsf R(\mathsf d\mathsf T\mathsf d^{-1})$ and $\mathsf F=u_2'\mathsf R(\mathsf d\mathsf S\mathsf d^{-1})$ with $u_1,u_2'\in\C^\times$. As $\mathsf S^2=(\mathsf S\mathsf T)^3=-1$, the operators $(\mathsf F\mathsf W_r(\mathsf T))^3$ and $\mathsf F^2$ are both non-zero multiples of $\mathsf R(-1)$, so exactly one non-zero constant $\kappa_0$ satisfies $(\kappa_0\mathsf F)^2=(\kappa_0\mathsf F\mathsf W_r(\mathsf T))^3$. To find it, evaluate the equivalent identity $\mathsf S\mathsf T\mathsf S=\mathsf T^{-1}\mathsf S\mathsf T^{-1}$ at $\mathbb 1_0$: completing the square, the left side gives $\kappa_0^2\leg{-c}r\mathsf G\,\mathbf e_r(ck^2)$ and the right side $\kappa_0\mathbf e_r(ck^2)$, so $\kappa_0=\leg{-c}r\mathsf G^{-1}=\leg cr\mathsf G/r$, using $\mathsf G^2=\leg{-1}rr$. Write $\mathsf W_r(\mathsf S)=\kappa_0\mathsf F=u_2\mathsf R(\mathsf d\mathsf S\mathsf d^{-1})$. Then (a) $\mathsf W_r(\mathsf T)^r=1$ gives $u_1^r=1$; (b) $(\mathsf F^2\mathsf f)(k)=r\mathsf f(-k)$ gives $\mathsf W_r(\mathsf S)^4=\kappa_0^4r^2=\mathsf G^4/r^2=1$, so $u_2^4=1$; (c) $\mathsf W_r(\mathsf S)^2=(\mathsf W_r(\mathsf S)\mathsf W_r(\mathsf T))^3$ and $\mathsf S^2=(\mathsf S\mathsf T)^3$ give $u_2^2=u_1^3u_2^3$, so $u_2=u_1^{-3}$. Hence $u_1^{12}=u_1^r=1$. If $r\ge5$, then $u_1=u_2=1$, and $\gamma\mapsto\mathsf R(\mathsf d\gamma\mathsf d^{-1})$ is the required representation. If $r=3$, then $u_1^3=1$ and $u_2=1$; the eight elements of $\SL_2(\F_3)$ of order dividing $4$ form a normal subgroup, the quaternion group, with quotient of order $3$, which contains $\mathsf S$ and not $\mathsf T$, so $\SL_2(\F_3)$ has a character with value $u_1$ at $\mathsf T$ and $1$ at $\mathsf S$, and its product with $\gamma\mapsto\mathsf R(\mathsf d\gamma\mathsf d^{-1})$ is the required representation. Uniqueness holds because $\mathsf T$ and $\mathsf S$ generate $\SL_2(\F_r)$.
\end{proof}

For $a\in\F_r^\times$ let $\mathsf s_a$ be the automorphism of $\Q(\mu_r)$ with $\mathsf s_a(\mathbf e_r(1))=\mathbf e_r(a)$; it acts on matrices and on vectors with entries in $\Q(\mu_r)$ entry by entry, and $\mathsf s_a(\mathsf G)=\leg ar\mathsf G$. Matrices $\gamma\in\SL_2(\F_r)$ are written with entries $\gamma_1,\dots,\gamma_4$ as in \cref{sec:thetaquot}.

\begin{lemma}\label{lem:weilkernel}
Let $r$ be an odd prime and $c_r\in\F_r^\times$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For $\gamma\in\SL_2(\F_r)$ with $\gamma_3\ne0$, $(\mathsf W_r(\gamma)\mathsf f)(k)=\sum_l\mathsf K_\gamma(k,l)\mathsf f(l)$ with
\[
\mathsf K_\gamma(k,l)=\leg{c_r\gamma_3}r\frac{\mathsf G}r\,\mathbf e_r\Big(-c_r\,\frac{\gamma_1k^2-2kl+\gamma_4l^2}{\gamma_3}\Big).
\]
\item $(\mathsf W_r(-1)\mathsf f)(k)=\leg{-1}r\mathsf f(-k)$, and $(\mathsf W_r(\operatorname{diag}(a,a^{-1}))\mathsf f)(k)=\leg ar\mathsf f(ak)$ for $a\in\F_r^\times$.
\item $\mathsf W_r$ is unitary, and its matrices in the basis $(\mathbb 1_k)$ have entries in $\Q(\mu_r)$.
\item $\mathsf s_a(\mathsf W_r(\gamma))=\mathsf W_r\big(\operatorname{diag}(a,1)\,\gamma\,\operatorname{diag}(a,1)^{-1}\big)$ for $a\in\F_r^\times$ and $\gamma\in\SL_2(\F_r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c=c_r$. (i) With $a_1=(\gamma_1-1)/\gamma_3$ and $a_4=(\gamma_4-1)/\gamma_3$ one has $\gamma=\mathsf T^{a_1}\mathsf L\,\mathsf T^{a_4}$ with $\mathsf L=\left(\begin{smallmatrix}1&0\\\gamma_3&1\end{smallmatrix}\right)=\mathsf S^{-1}\mathsf T^{-\gamma_3}\mathsf S$ (the upper right entry of the product is $a_4\gamma_1+a_1=(\gamma_1\gamma_4-1)/\gamma_3=\gamma_2$). The kernel of $\mathsf W_r(\mathsf S)^{-1}$ is $(\kappa_0r)^{-1}\mathbf e_r(-2ckl)$, so by completing the square the kernel of $\mathsf W_r(\mathsf L)$ is $r^{-1}\sum_z\mathbf e_r(c\gamma_3z^2-2cz(k-l))=\leg{c\gamma_3}r\frac{\mathsf G}r\mathbf e_r(-c(k-l)^2/\gamma_3)$. Multiplying by $\mathbf e_r(-ca_1k^2)$ on the left and $\mathbf e_r(-ca_4l^2)$ on the right gives the exponent $-c[(\gamma_1-1)k^2+(k-l)^2+(\gamma_4-1)l^2]/\gamma_3$, which is the claim.

(ii) $\mathsf W_r(-1)=\mathsf W_r(\mathsf S)^2=\kappa_0^2\mathsf F^2$ maps $\mathsf f$ to $\kappa_0^2r\mathsf f(-k)=\leg{-1}r\mathsf f(-k)$. Next, $\operatorname{diag}(a,a^{-1})=\mathsf S\gamma'$ with $\gamma'=\left(\begin{smallmatrix}0&a^{-1}\\-a&0\end{smallmatrix}\right)$, and by (i) the kernel of $\mathsf W_r(\mathsf S)\mathsf W_r(\gamma')$ is
\[
\leg cr\leg{-ca}r\frac{\mathsf G^2}{r^2}\sum_z\mathbf e_r(2cz(k-l/a))=\leg ar[l=ak].
\]

(iii) $\mathsf W_r(\mathsf T)$ is diagonal with roots of unity on the diagonal, and $\mathsf W_r(\mathsf S)=\kappa_0\mathsf F$ with $|\kappa_0|^2=1/r$ and $\mathsf F/\sqrt r$ unitary; and $\mathsf G\in\Q(\mu_r)$.

(iv) Both sides are representations of $\SL_2(\F_r)$ in $\gamma$, by \cref{lem:weil} and (iii). They agree at $\mathsf T$, since $\operatorname{diag}(a,1)\mathsf T\operatorname{diag}(a,1)^{-1}=\mathsf T^a$ and both multiply $\mathsf f(k)$ by $\mathbf e_r(-cak^2)$; and at $\mathsf S$, since $\operatorname{diag}(a,1)\mathsf S\operatorname{diag}(a,1)^{-1}=\left(\begin{smallmatrix}0&-a\\a^{-1}&0\end{smallmatrix}\right)$ has the kernel $\leg{ca}r\frac{\mathsf G}r\mathbf e_r(2cakl)$ by (i), which is $\mathsf s_a$ of the kernel of $\mathsf W_r(\mathsf S)$.
\end{proof}

\subsection{Tori and their fixed lines}\label{sec:weiltori}

From now on $r\equiv3\bmod4$, so that $-1$ is not a square in $\F_r$, $\mathsf G^2=-r$ and $(\mathsf W_r(-1)\mathsf f)(k)=-\mathsf f(-k)$. Let $\mathsf J\in\SL_2(\F_r)$ with $\mathsf J^2=-1$. Its characteristic polynomial is $X^2+1$, so $\mathsf J=\left(\begin{smallmatrix}\mathsf J_1&\mathsf J_2\\\mathsf J_3&-\mathsf J_1\end{smallmatrix}\right)$ with $\mathsf J_1^2+\mathsf J_2\mathsf J_3=-1$, hence $\mathsf J_2\mathsf J_3\ne0$. Put
\begin{gather*}
\mathsf C_{\mathsf J}=\{a_1+a_2\mathsf J:\ a_1,a_2\in\F_r,\ a_1^2+a_2^2=1\},\qquad\mathsf P_{\mathsf J}=\frac1{r+1}\sum_{\gamma\in\mathsf C_{\mathsf J}}\mathsf W_r(\gamma),\\
\mathsf q_{\mathsf J}(k_1,k_2)=\mathsf J_3k_1^2-2\mathsf J_1k_1k_2-\mathsf J_2k_2^2;
\end{gather*}
$\mathsf C_{\mathsf J}$ is the norm-one subgroup of $\F_r[\mathsf J]^\times\cong\F_{r^2}^\times$, cyclic of order $r+1$, and $\mathsf q_{\mathsf J}$ is an anisotropic binary quadratic form, of discriminant $-4$. We write $\mathsf P_{\mathsf J}(k,l)$ for the kernel of $\mathsf P_{\mathsf J}$, so $(\mathsf P_{\mathsf J}\mathsf f)(k)=\sum_l\mathsf P_{\mathsf J}(k,l)\mathsf f(l)$, and $\operatorname{Kl}(a_1,a_2)=\sum_{u\in\F_r^\times}\mathbf e_r(a_1u+a_2/u)$ for the Kloosterman sum.

\begin{lemma}\label{lem:weiltorus}
Let $r\equiv3\bmod4$ be prime, $c_r\in\F_r^\times$ and $\mathsf J$ as above.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For $a_1,a_2\in\F_r$, $\sum_{l\in\F_r}\leg{l^2+a_1}r\mathbf e_r(a_2l)=\operatorname{Kl}(a_1,-a_2^2/4)$.
\item $\operatorname{Tr}\mathsf P_{\mathsf J}=1$. Hence the vectors fixed by $\mathsf W_r(\mathsf C_{\mathsf J})$ form a line, $\mathsf P_{\mathsf J}$ is the orthogonal projection onto it, and $\mathsf P_{\mathsf J}(k,l)=\mathsf f(k)\overline{\mathsf f(l)}$ for every unit vector $\mathsf f$ on it.
\item The function $\mathsf A_{\mathsf J}(k_1,k_2)=\sum_{k\in\F_r}\mathsf P_{\mathsf J}(k+k_2/2,k-k_2/2)\,\mathbf e_r(k_1k)$ on $\F_r^2$ is given by $\mathsf A_{\mathsf J}(0,0)=1$ and, for $(k_1,k_2)\ne(0,0)$,
\[
\mathsf A_{\mathsf J}(k_1,k_2)=-\frac1{r+1}\operatorname{Kl}\Big(1,-\Big(\frac{\mathsf q_{\mathsf J}(k_1,2c_rk_2)}{16c_r}\Big)^2\Big).
\]
\item For $a\in\F_r^\times$, $\mathsf P_{\mathsf J'}(k,l)=\mathsf P_{\mathsf J}(ak,al)$, where $\mathsf J'=\left(\begin{smallmatrix}\mathsf J_1&a^2\mathsf J_2\\a^{-2}\mathsf J_3&-\mathsf J_1\end{smallmatrix}\right)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c=c_r$. (i) For every $l\in\F_r$, $\sum_{u\in\F_r}\leg ur\mathbf e_r(ul)=\leg lr\mathsf G$ (for $l\ne0$ substitute $u\mapsto u/l$; for $l=0$ both sides vanish). Hence, completing the square,
\begin{align*}
\sum_l\leg{l^2+a_1}r\mathbf e_r(a_2l)&=\mathsf G^{-1}\sum_{u\ne0}\leg ur\mathbf e_r(ua_1)\sum_l\mathbf e_r(ul^2+a_2l)\\
&=\mathsf G^{-1}\sum_{u\ne0}\leg ur\mathbf e_r(ua_1)\leg ur\mathsf G\,\mathbf e_r\Big(-\frac{a_2^2}{4u}\Big),
\end{align*}
which is $\operatorname{Kl}(a_1,-a_2^2/4)$.

(ii), (iii) Let $\gamma=a_1+a_2\mathsf J\in\mathsf C_{\mathsf J}$, so that $\gamma_1=a_1+a_2\mathsf J_1$, $\gamma_2=a_2\mathsf J_2$, $\gamma_3=a_2\mathsf J_3$, $\gamma_4=a_1-a_2\mathsf J_1$ and $\operatorname{tr}\gamma=2a_1$. If $\gamma\ne\pm1$, then $a_2\ne0$, so $\gamma_3\ne0$ and $a_1\ne1$. The Cayley parameter $h=a_2/(a_1-1)$ is a bijection from $\mathsf C_{\mathsf J}\smallsetminus\{1\}$ onto $\F_r$, with inverse $a_1=(h^2-1)/(h^2+1)$, $a_2=h(a_1-1)$ (indeed $a_1^2+h^2(a_1-1)^2=1$ factors as $(a_1-1)\big((h^2+1)a_1+1-h^2\big)=0$, and $h^2+1\ne0$); $h=0$ exactly for $\gamma=-1$, and $2(a_1-1)=-4/(h^2+1)$. For $\gamma\ne\pm1$ and $(k_1,k_2)\in\F_r^2$ put $\mathsf A_\gamma(k_1,k_2)=\sum_k\mathsf K_\gamma(k+k_2/2,k-k_2/2)\mathbf e_r(k_1k)$. By \cref{lem:weilkernel}(i), as
\[
\gamma_1(k+k_2/2)^2-2(k+k_2/2)(k-k_2/2)+\gamma_4(k-k_2/2)^2=(\operatorname{tr}\gamma-2)k^2+(\gamma_1-\gamma_4)k_2k+(\operatorname{tr}\gamma+2)k_2^2/4,
\]
$\mathsf A_\gamma(k_1,k_2)$ is $\leg{c\gamma_3}r\frac{\mathsf G}r\mathbf e_r\big(-c(\operatorname{tr}\gamma+2)k_2^2/(4\gamma_3)\big)\sum_k\mathbf e_r(\mathsf p_2k^2+\mathsf p_1k)$ with $\mathsf p_2=-c(\operatorname{tr}\gamma-2)/\gamma_3\ne0$ and $\mathsf p_1=k_1-c(\gamma_1-\gamma_4)k_2/\gamma_3$. The last sum is $\leg{\mathsf p_2}r\mathsf G\,\mathbf e_r(-\mathsf p_1^2/(4\mathsf p_2))$. The constant in front is $\frac{\mathsf G^2}r\leg{-1}r\leg{\operatorname{tr}\gamma-2}r=\leg{2(a_1-1)}r=\leg{-1}r\leg{h^2+1}r=-\leg{h^2+1}r$. With $k_3=2ck_2$, the phase is
\[
\frac{(2\gamma_3k_1-(\gamma_1-\gamma_4)k_3)^2-((\operatorname{tr}\gamma)^2-4)k_3^2}{16c\gamma_3(\operatorname{tr}\gamma-2)}=\frac{\gamma_3k_1^2-(\gamma_1-\gamma_4)k_1k_3-\gamma_2k_3^2}{4c(\operatorname{tr}\gamma-2)}=\frac{h\,\mathsf q_{\mathsf J}(k_1,k_3)}{8c},
\]
using $(\gamma_1-\gamma_4)^2-(\operatorname{tr}\gamma)^2+4=4(1-\gamma_1\gamma_4)=-4\gamma_2\gamma_3$. So
\[
\mathsf A_\gamma(k_1,k_2)=-\leg{h^2+1}r\mathbf e_r\Big(\frac{h\,\mathsf q_{\mathsf J}(k_1,2ck_2)}{8c}\Big)\qquad(\gamma\ne\pm1),
\]
and this also holds for $\gamma=-1$, $h=0$, where the sum is $-\sum_k[2k=0]\mathbf e_r(k_1k)=-1$ by \cref{lem:weilkernel}(ii). For $\gamma=1$ the sum is $r[k_1=k_2=0]$. Summing over $\mathsf C_{\mathsf J}$, the Cayley parameter runs once over $\F_r$, and (i) with $a_1=1$ and $a_2=\mathsf q_{\mathsf J}(k_1,2ck_2)/(8c)$ gives
\[
(r+1)\,\mathsf A_{\mathsf J}(k_1,k_2)=r[k_1=k_2=0]-\operatorname{Kl}\Big(1,-\Big(\frac{\mathsf q_{\mathsf J}(k_1,2ck_2)}{16c}\Big)^2\Big).
\]
At $(0,0)$ this is $r-\operatorname{Kl}(1,0)=r+1$, and elsewhere it is (iii). Finally $\operatorname{Tr}\mathsf P_{\mathsf J}=\mathsf A_{\mathsf J}(0,0)=1$; as $\mathsf W_r$ is unitary on the finite group $\mathsf C_{\mathsf J}$, $\mathsf P_{\mathsf J}$ is the orthogonal projection onto the fixed vectors, so these form a line, and (ii) follows.

(iv) By \cref{lem:weilkernel}(i), $\mathsf K_\gamma(ak,al)=\mathsf K_{\gamma'}(k,l)$ for $\gamma'=\left(\begin{smallmatrix}\gamma_1&a^2\gamma_2\\a^{-2}\gamma_3&\gamma_4\end{smallmatrix}\right)=\mathsf d_a\gamma\mathsf d_a^{-1}$, $\mathsf d_a=\operatorname{diag}(a,a^{-1})$, and $\mathsf K_{\pm1}(ak,al)=\mathsf K_{\pm1}(k,l)$ for the kernels of $\pm1$. As $\gamma$ runs over $\mathsf C_{\mathsf J}$, $\mathsf d_a\gamma\mathsf d_a^{-1}$ runs over $\mathsf C_{\mathsf d_a\mathsf J\mathsf d_a^{-1}}$, and $\mathsf d_a\mathsf J\mathsf d_a^{-1}=\mathsf J'$.
\end{proof}

\subsection{The norm of the fixed vector}\label{sec:weilnorm}

Keep the prime $r\equiv3\bmod4$ and $c_r$. The torus $\F_r[\mathsf J]^\times=\{a_1+a_2\mathsf J\ne0\}$, whose elements have determinant $a_1^2+a_2^2$, acts semilinearly on the space $\Q(\mu_r)^{\F_r}$ of functions $\F_r\to\Q(\mu_r)$ by
\[
\widetilde{\mathsf W}_{\mathsf J}(\gamma)\mathsf f=\mathsf W_r\big(\gamma\operatorname{diag}(\det\gamma,1)^{-1}\big)\,\mathsf s_{\det\gamma}(\mathsf f).
\]
A vector of $\Q(\mu_r)^{\F_r}$ is \emph{integral} if its entries lie in $\Z[\mu_r]$, and \emph{primitive integral} if moreover no rational integer $>1$ divides all of them.

\begin{lemma}\label{lem:semilinear}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\widetilde{\mathsf W}_{\mathsf J}(\gamma)\widetilde{\mathsf W}_{\mathsf J}(\gamma')=\widetilde{\mathsf W}_{\mathsf J}(\gamma\gamma')$, $\widetilde{\mathsf W}_{\mathsf J}(\gamma)(\mathsf g\mathsf f)=\mathsf s_{\det\gamma}(\mathsf g)\widetilde{\mathsf W}_{\mathsf J}(\gamma)\mathsf f$ for $\mathsf g\in\Q(\mu_r)$, $\langle\widetilde{\mathsf W}_{\mathsf J}(\gamma)\mathsf f,\widetilde{\mathsf W}_{\mathsf J}(\gamma)\mathsf f'\rangle=\mathsf s_{\det\gamma}\langle \mathsf f,\mathsf f'\rangle$, and $\widetilde{\mathsf W}_{\mathsf J}=\mathsf W_r$ on $\mathsf C_{\mathsf J}$.
\item The vectors $\mathsf f$ with $\widetilde{\mathsf W}_{\mathsf J}(\gamma)\mathsf f=\mathsf f$ for all $\gamma$ form a $\Q$-vector space of dimension at most one, and so do those with $\widetilde{\mathsf W}_{\mathsf J}(\gamma)\mathsf f=\leg{\det\gamma}r\mathsf f$ for all $\gamma$; all of them lie on the line of \cref{lem:weiltorus}(ii), and their norms are rational.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $\mathsf E_a=\operatorname{diag}(a,1)$, $a=\det\gamma$, $a'=\det\gamma'$. By \cref{lem:weilkernel}(iv),
\[
\mathsf s_a(\mathsf W_r(\gamma'\mathsf E_{a'}^{-1}))=\mathsf W_r(\mathsf E_a\gamma'\mathsf E_{a'}^{-1}\mathsf E_a^{-1}),
\]
so $\widetilde{\mathsf W}_{\mathsf J}(\gamma)\widetilde{\mathsf W}_{\mathsf J}(\gamma')=\mathsf W_r(\gamma\gamma'\mathsf E_{aa'}^{-1})\mathsf s_{aa'}=\widetilde{\mathsf W}_{\mathsf J}(\gamma\gamma')$. The second and fourth assertions are clear, and the third follows from the unitarity of $\mathsf W_r$, as $\mathsf s_a$ commutes with complex conjugation.

(ii) Both kinds of vectors are fixed by $\mathsf W_r(\mathsf C_{\mathsf J})$, so they lie on the line of \cref{lem:weiltorus}(ii). If $\mathsf f\ne0$ and $\mathsf f'$ are of the same kind, then $\mathsf f'=\mathsf g\mathsf f$ with $\mathsf g\in\C$, in fact $\mathsf g\in\Q(\mu_r)$, as both have entries there; applying $\widetilde{\mathsf W}_{\mathsf J}(\gamma)$ with $\det\gamma=a$, which exists for every $a\in\F_r^\times$ because the norm $\F_{r^2}^\times\to\F_r^\times$ is onto, gives $\mathsf s_a(\mathsf g)=\mathsf g$, so $\mathsf g\in\Q$. Finally $\mathsf s_a\|\mathsf f\|^2=\|\pm \mathsf f\|^2=\|\mathsf f\|^2$ for every $a$.
\end{proof}

A scalar $a\in\F_r^\times$, as an element of $\F_r[\mathsf J]^\times$, has determinant $a^2$ and
\[
\widetilde{\mathsf W}_{\mathsf J}(a)=\mathsf W_r(\operatorname{diag}(a^{-1},a))\,\mathsf s_{a^2}.
\]
So by \cref{lem:weilkernel}(ii) every vector $\mathsf f$ of either kind in \cref{lem:semilinear}(ii) is determined by $\mathsf f(1)$:
\begin{equation}\label{eq:fone}
\mathsf f(0)=0,\qquad\mathsf f(k)=\leg kr\mathsf s_{k^2}\big(\mathsf f(1)\big)\quad(k\in\F_r^\times),
\end{equation}
the first from $a=-1$, $k=0$, the second from $k=a$. Such an $\mathsf f$ is integral if and only if $\mathsf f(1)\in\Z[\mu_r]$, and a positive integer divides all entries of $\mathsf f$ in $\Z[\mu_r]$ if and only if it divides $\mathsf f(1)$. For a non-zero integral vector the largest such integer is its \emph{content}; the vector divided by its content is primitive integral, and the primitive integral vectors on a $\Q$-line are $\pm$ one of them, since $\Z[\mu_r]$ is a free $\Z$-module. If $\mathsf f$ satisfies \eqref{eq:fone} and $\mathsf f(1)=\sum_l\mathsf m_l\mathbf e_r(l)$ with $\mathsf m\in\Z^{\F_r}$, then, as $\mathbf e_r(1),\dots,\mathbf e_r(r-1)$ is a $\Z$-basis of $\Z[\mu_r]$ and $\sum_l\mathbf e_r(l)=0$, the content of $\mathsf f$ is $\gcd_l(\mathsf m_l-\mathsf m_0)$. For $l\in\F_r$ let $\operatorname{coord}_l\colon\Q(\mu_r)\to\Q$ be the map $\operatorname{Tr}_{\Q(\mu_r)/\Q}(\cdot\,\mathbf e_r(-l))$; then $\sum_l\operatorname{coord}_l(\cdot)\mathbf e_r(l)$ is $r$ times the identity, $\sum_l\operatorname{coord}_l=0$, and $\operatorname{coord}_l(\mathsf f(1))=r\mathsf m_l-\sum_k\mathsf m_k$, and
\begin{equation}\label{eq:normcoeff}
\|\mathsf f\|^2=\sum_{k\in\F_r^\times}\mathsf s_{k^2}\big(|\mathsf f(1)|^2\big)=\operatorname{Tr}_{\Q(\mu_r)/\Q}|\mathsf f(1)|^2=r\sum_l\mathsf m_l^2-\Big(\sum_l\mathsf m_l\Big)^2,
\end{equation}
because $k\mapsto k^2$ is two-to-one onto the squares, $-1$ is not a square, $\mathsf s_{-1}$ is complex conjugation, and $\sum_{a\in\F_r}\big|\sum_l\mathsf m_l\mathbf e_r(al)\big|^2=r\sum_l\mathsf m_l^2$.

From here until \cref{thm:normN}(iii), $\mathsf J=\mathsf S$, so that $\F_r[\mathsf S]^\times$ consists of the matrices $\left(\begin{smallmatrix}a_1&-a_2\\a_2&a_1\end{smallmatrix}\right)$, and we write $\widetilde{\mathsf W}=\widetilde{\mathsf W}_{\mathsf S}$. Let $\mathsf u=\mathbb 1_1-\mathbb 1_{-1}$ and, for $h\in\F_r$,
\[
\mathsf v_h=\sum_{\gamma\in\F_r[\mathsf S]^\times}\widetilde{\mathsf W}(\gamma)\big(\mathbf e_r(h)\mathsf u\big),\qquad\mathsf w_h=\sum_{\gamma\in\F_r[\mathsf S]^\times}\leg{\det\gamma}r\widetilde{\mathsf W}(\gamma)\big(\mathbf e_r(h)\mathsf u\big).
\]
For $h'\in\F_r$ put, with $\mathsf t=a_1^2+a_2^2$ and $\mathsf B=(1+\mathsf t)a_1-2\mathsf t$,
\[
\mathsf Q_r(h')=2(r-1)+2\sum_{a_1\in\F_r,\,a_2\in\F_r^\times}\leg{\mathsf t}r\leg{\mathsf B-h'a_2(\mathsf t-1)}r,
\]
and let $\mathsf Q'_r(h')$ be the same expression without the factor $\leg{\mathsf t}r$.

\begin{lemma}\label{lem:twinsum}
For every $h'\in\F_r$, $\mathsf Q'_r(h')=2r\big(1-\leg{1+h'^2}r\big)$; so $\mathsf Q'_r(h')=4r$ for the $(r+1)/2$ values of $h'$ with $1+h'^2$ a non-square, and $0$ otherwise. Moreover $\sum_{h'\in\F_r}\mathsf Q_r(h')=2r(r+1)$.
\end{lemma}

\begin{proof}
Let $\F_{r^2}=\F_r(i)$ with $i^2=-1$, $\bar w=w^r$, $\operatorname{Re}w=(w+\bar w)/2$, $\mathrm Nw=w\bar w$, and $\mathsf n(w)=\leg{\mathrm Nw}r$, the quadratic character of $\F_{r^2}^\times$ ($\mathsf n(0)=0$). For $w=a_1+a_2i\ne0$ one has $\mathsf t=\mathrm Nw$ and $\mathsf B-h'a_2(\mathsf t-1)=\mathsf t\big(\operatorname{Re}((1+h'i)(w+w^{-1}))-2\big)$. Put $\mathsf y(u)=\leg{\operatorname{Re}((1+h'i)u)-2}r$ for $u\in\F_{r^2}$; then the sum in $\mathsf Q'_r(h')$ is $S'=\sum_{w\in\F_{r^2}\smallsetminus\F_r}\mathsf n(w)\mathsf y(w+w^{-1})$. The terms $w\in\F_r^\times$, for which $\mathsf n(w)=1$ and $\mathsf y(w+w^{-1})=\leg{(w-1)^2/w}r$, would add $\sum_{w\ne0,1}\leg wr=-1$, so $S'=1+\sum_{w\in\F_{r^2}^\times}\mathsf n(w)\mathsf y(w+w^{-1})$. For $w\ne-1$ put $u=w+w^{-1}$: then $(w+1)^2=w(u+2)$, so $\mathsf n(w)=\mathsf n(u+2)$, and $u\ne-2$ has $1+\mathsf n(u^2-4)$ preimages, with $(1+\mathsf n(u^2-4))\mathsf n(u+2)=\mathsf n(u+2)+\mathsf n(u-2)$. The term $w=-1$ is $\mathsf y(-2)=\leg{-4}r=-1$, which equals the term $u=-2$ of the following sum, so
\[
\sum_{w\in\F_{r^2}^\times}\mathsf n(w)\mathsf y(w+w^{-1})=\sum_{u\in\F_{r^2}}\big(\mathsf n(u+2)+\mathsf n(u-2)\big)\mathsf y(u).
\]
For $c_0\in\F_{r^2}$, write $u+c_0=(k_1+k_2i)/(1+h'i)$ with $k_1,k_2\in\F_r$; then
\[
\operatorname{Re}((1+h'i)u)=k_1-\operatorname{Re}((1+h'i)c_0)\quad\text{and}\quad\mathsf n(u+c_0)=\leg{1+h'^2}r\leg{k_1^2+k_2^2}r,
\]
and $\sum_{k_2}\leg{k_1^2+k_2^2}r$ is $-1$ for $k_1\ne0$ and $r-1$ for $k_1=0$. With $k_0=\operatorname{Re}((1+h'i)c_0)+2$ this gives
\[
\sum_u\mathsf n(u+c_0)\mathsf y(u)=\leg{1+h'^2}r\big[-\sum_{k_1\ne0}\leg{k_1-k_0}r+(r-1)\leg{-k_0}r\big]=r\leg{1+h'^2}r\leg{-k_0}r,
\]
which is $-r\leg{1+h'^2}r$ for $c_0=2$ and $0$ for $c_0=-2$. So $S'=1-r\leg{1+h'^2}r$ and $\mathsf Q'_r(h')=2(r-1)+2S'$ is as stated. The number of $h'$ with $1+h'^2$ a non-square is $(r+1)/2$, as $\sum_{h'}\leg{1+h'^2}r=-1$.

For the last assertion sum the definition of $\mathsf Q_r$ over $h'$. If $\mathsf t\ne1$, then $h'\mapsto\mathsf B-h'a_2(\mathsf t-1)$ is a bijection of $\F_r$ and the inner sum vanishes; if $\mathsf t=1$, the inner sum is $r\leg{2(a_1-1)}r$. On the circle $a_1^2+a_2^2=1$ the points with $a_2\ne0$ are those with $a_1\ne\pm1$, each $a_1$ counted $1+\leg{1-a_1^2}r$ times, and
\[
\sum_{a_1\ne\pm1}\Big(1+\leg{1-a_1^2}r\Big)\leg{2(a_1-1)}r=\sum_{a_1\ne\pm1}\leg{2(a_1-1)}r+\sum_{a_1\ne\pm1}\leg{-2(a_1+1)}r=1+1,
\]
since each sum over all of $\F_r$ vanishes and the omitted terms are $0$ and $\leg{-4}r=-1$. So $\sum_{h'}\mathsf Q_r(h')=2r(r-1)+2r\cdot2=2r(r+1)$.
\end{proof}

\begin{lemma}\label{lem:averages}
Let $h\in\F_r$ and $h'=h/c_r$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\mathsf v_h$ and $\mathsf w_h$ have entries in $\Q(\mu_r)$, $\widetilde{\mathsf W}(\gamma)\mathsf v_h=\mathsf v_h$ and $\widetilde{\mathsf W}(\gamma)\mathsf w_h=\leg{\det\gamma}r\mathsf w_h$ for all $\gamma\in\F_r[\mathsf S]^\times$.
\item $\|\mathsf v_h\|^2=2(r+1)\,\mathsf Q_r(h')$ and $\|\mathsf w_h\|^2=2(r+1)\,\mathsf Q'_r(h')$.
\item For $l\in\F_r$, with $l'=l/c_r$,
\begin{gather*}
\operatorname{coord}_l(\mathsf v_h(1))=2r[l=h]-2+2\sum_{a_1,\,a_2\ne0}\leg{\mathsf t}r\leg{\mathsf B+a_2(l'-h'\mathsf t)}r,\\
\operatorname{coord}_l(\mathsf w_h(1))=2r[l=h]-2+2\sum_{a_1,\,a_2\ne0}\leg{\mathsf B+a_2(l'-h'\mathsf t)}r.
\end{gather*}
Both are symmetric in $(h,l)$, and at $l=h$ they are $\mathsf Q_r(h')$ and $\mathsf Q'_r(h')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $c=c_r$, $\mathsf f_0=\mathbf e_r(h)\mathsf u$, and $\mathsf x$ for either $\gamma\mapsto1$ or $\gamma\mapsto\leg{\det\gamma}r$. (i) Entries: \cref{lem:weilkernel}(iii). For $\gamma'$,
\[
\widetilde{\mathsf W}(\gamma')\sum_\gamma\mathsf x(\gamma)\widetilde{\mathsf W}(\gamma)\mathsf f_0=\sum_\gamma\mathsf x(\gamma)\widetilde{\mathsf W}(\gamma'\gamma)\mathsf f_0=\mathsf x(\gamma')\sum_\gamma\mathsf x(\gamma'\gamma)\widetilde{\mathsf W}(\gamma'\gamma)\mathsf f_0,
\]
by \cref{lem:semilinear}(i), as $\mathsf x$ takes rational values.

(ii) Let $\langle \mathsf f,\mathsf f'\rangle_\Q=\operatorname{Tr}_{\Q(\mu_r)/\Q}\langle \mathsf f,\mathsf f'\rangle$, which is invariant under $\widetilde{\mathsf W}$ by \cref{lem:semilinear}(i). For $\mathsf f=\sum_\gamma\mathsf x(\gamma)\widetilde{\mathsf W}(\gamma)\mathsf f_0$, as $\|\mathsf f\|^2\in\Q$ (\cref{lem:semilinear}(ii)),
\[
(r-1)\|\mathsf f\|^2=\langle \mathsf f,\mathsf f\rangle_\Q=\sum_{\gamma,\gamma'}\mathsf x(\gamma^{-1}\gamma')\big\langle \mathsf f_0,\widetilde{\mathsf W}(\gamma^{-1}\gamma')\mathsf f_0\big\rangle_\Q=(r^2-1)\sum_\gamma\mathsf x(\gamma)\big\langle \mathsf f_0,\widetilde{\mathsf W}(\gamma)\mathsf f_0\big\rangle_\Q.
\]
Let $\gamma=\left(\begin{smallmatrix}a_1&-a_2\\a_2&a_1\end{smallmatrix}\right)$ with $\det\gamma=\mathsf t$, and $\gamma^\circ=\gamma\operatorname{diag}(\mathsf t,1)^{-1}=\left(\begin{smallmatrix}a_1/\mathsf t&-a_2\\a_2/\mathsf t&a_1\end{smallmatrix}\right)$, so
\[
\widetilde{\mathsf W}(\gamma)\mathsf f_0=\mathbf e_r(h\mathsf t)\mathsf W_r(\gamma^\circ)\mathsf u.
\]
If $a_2\ne0$, then $\mathsf W_r(\gamma^\circ)\mathsf u$ is odd, as $\mathsf W_r(\gamma^\circ)$ commutes with $\mathsf W_r(-1)$, so
\[
\langle \mathsf f_0,\widetilde{\mathsf W}(\gamma)\mathsf f_0\rangle=2\mathbf e_r(h(1-\mathsf t))\overline{(\mathsf W_r(\gamma^\circ)\mathsf u)(1)},
\]
and by \cref{lem:weilkernel}(i), with $\mathsf B^\mp=(1+\mathsf t)a_1\mp2\mathsf t$ (so $\mathsf B^-=\mathsf B$),
\[
(\mathsf W_r(\gamma^\circ)\mathsf u)(1)=\leg{ca_2\mathsf t}r\frac{\mathsf G}r\big[\mathbf e_r(-c\mathsf B^-/a_2)-\mathbf e_r(-c\mathsf B^+/a_2)\big].
\]
Since $\bar{\mathsf G}=-\mathsf G$, $-\mathsf G/r=\mathsf G^{-1}$ and $\operatorname{Tr}(\mathsf G^{-1}\mathbf e_r(x))=\leg xr$ for $x\in\F_r$ (as $\operatorname{Tr}\mathbf e_r(y)$ is $r-1$ or $-1$ according as $y=0$ or not), this gives
\[
\big\langle \mathsf f_0,\widetilde{\mathsf W}(\gamma)\mathsf f_0\big\rangle_\Q=2\leg{\mathsf t}r\Big[\leg{\mathsf B^--h'a_2(\mathsf t-1)}r-\leg{\mathsf B^+-h'a_2(\mathsf t-1)}r\Big],
\]
and $(a_1,a_2)\mapsto(-a_1,-a_2)$ turns the second term into minus the first. If $a_2=0$, then $\gamma^\circ=\operatorname{diag}(a_1^{-1},a_1)$ and by \cref{lem:weilkernel}(ii) $\mathsf W_r(\gamma^\circ)\mathsf u=\leg{a_1}r(\mathbb 1_{a_1}-\mathbb 1_{-a_1})$, which is orthogonal to $\mathsf u$ unless $a_1=\pm1$; these two give $\operatorname{Tr}(2)=2(r-1)$ each, with $\mathsf x=1$. Hence $\sum_\gamma\langle \mathsf f_0,\widetilde{\mathsf W}(\gamma)\mathsf f_0\rangle_\Q=2\mathsf Q_r(h')$, and with the weight $\leg{\mathsf t}r$ the factor $\leg{\mathsf t}r$ disappears and the sum is $2\mathsf Q'_r(h')$. Dividing by $r-1$ gives (ii).

(iii) The terms with $a_2=0$ contribute $2\mathbf e_r(h)$ to $\mathsf w_h(1)$ and to $\mathsf v_h(1)$, whose $\operatorname{coord}_l$ is $2r[l=h]-2$. For $a_2\ne0$ the contribution to $\mathsf w_h(1)$ is
\[
\leg{ca_2}r\frac{\mathsf G}r\big[\mathbf e_r(h\mathsf t-c\mathsf B^-/a_2)-\mathbf e_r(h\mathsf t-c\mathsf B^+/a_2)\big],
\]
and $\operatorname{coord}_l$ of its first term is $-\leg{ca_2(h\mathsf t-l)-c^2\mathsf B^-}r=\leg{\mathsf B+a_2(l'-h'\mathsf t)}r$; the substitution $(a_1,a_2)\mapsto(-a_1,-a_2)$ turns the second term into the first. For $\mathsf v_h$ there is the extra factor $\leg{\mathsf t}r$. For the symmetry, write $w=a_1+a_2i\in\F_{r^2}\smallsetminus\F_r$ as in the proof of \cref{lem:twinsum}; then $\mathsf B+a_2(l'-h'\mathsf t)=\mathsf t\big(\operatorname{Re}((1+h'i)w+(1+l'i)w^{-1})-2\big)$, and $w\mapsto w^{-1}$ exchanges $h'$ and $l'$ and changes $\mathsf t$ to $\mathsf t^{-1}$, which does not change $\leg{\mathsf t}r$ or the Legendre symbol of the product.
\end{proof}

\begin{lemma}\label{lem:twinline}
Fix $h_2\in\F_r$ with $1+(h_2/c_r)^2$ a non-square, and put $\mathsf b_l=\operatorname{coord}_l(\mathsf w_{h_2}(1))/(4r)$ for $l\in\F_r$. Then $\mathsf b_l\in\{\pm1\}$ if $1+(l/c_r)^2$ is a non-square and $\mathsf b_l=0$ otherwise, and $\sum_l\mathsf b_l=0$. Let $\mathsf w^0$ be the vector with $\mathsf w^0(0)=0$ and $\mathsf w^0(k)=\leg kr\mathsf s_{k^2}\big(\sum_l\mathsf b_l\mathbf e_r(l)\big)$ for $k\ne0$. Then $\mathsf w_h=4\mathsf b_h\mathsf w^0$ for every $h\in\F_r$; the vectors $\mathsf f\in\Q(\mu_r)^{\F_r}$ with $\widetilde{\mathsf W}(\gamma)\mathsf f=\leg{\det\gamma}r\mathsf f$ for all $\gamma\in\F_r[\mathsf S]^\times$ form the $\Q$-line spanned by $\mathsf w^0$; and $\mathsf w^0$ is primitive integral with $\|\mathsf w^0\|^2=r(r+1)/2$. Another choice of $h_2$ multiplies $\mathsf b$ and $\mathsf w^0$ by $\pm1$.
\end{lemma}

\begin{proof}
By \cref{lem:averages}(i) and \cref{lem:semilinear}(ii), $\mathsf w_h=\mathsf g_h\mathsf w_{h_2}$ with $\mathsf g_h\in\Q$ and $\mathsf g_{h_2}=1$, as $\mathsf w_{h_2}\ne0$: its coordinate $\operatorname{coord}_{h_2}(\mathsf w_{h_2}(1))=\mathsf Q'_r(h_2/c_r)$ is $4r$ by \cref{lem:averages}(iii) and \cref{lem:twinsum}. As $\operatorname{coord}_l$ is $\Q$-linear, $\operatorname{coord}_l(\mathsf w_h(1))=4r\,\mathsf g_h\mathsf b_l$, and by the symmetry in \cref{lem:averages}(iii), $\mathsf g_h\mathsf b_l=\mathsf g_l\mathsf b_h$ for all $h,l$. By \cref{lem:averages}(iii) and \cref{lem:twinsum}, $4r\mathsf b_{h_2}=\mathsf Q'_r(h_2/c_r)=4r$, so $\mathsf b_{h_2}=1$, and $l=h_2$ gives $\mathsf g_h=\mathsf b_h$. Hence $\mathsf Q'_r(h/c_r)=\operatorname{coord}_h(\mathsf w_h(1))=4r\mathsf b_h^2$, and \cref{lem:twinsum} gives $\mathsf b_h^2=1$ or $0$ according as $1+(h/c_r)^2$ is a non-square or not; as $\mathsf b_h\in\Q$, this is the first assertion. Next $\sum_l\mathsf b_l=0$ because $\sum_l\operatorname{coord}_l=0$, and $\mathsf w_{h_2}(1)=r^{-1}\sum_l\operatorname{coord}_l(\mathsf w_{h_2}(1))\mathbf e_r(l)=4\mathsf w^0(1)$. Both $\mathsf w_{h_2}$ and $\mathsf w^0$ satisfy \eqref{eq:fone}, so $\mathsf w_{h_2}=4\mathsf w^0$ and $\mathsf w_h=\mathsf b_h\mathsf w_{h_2}=4\mathsf b_h\mathsf w^0$. So $\mathsf w^0$ is a non-zero eigenvector, and \cref{lem:semilinear}(ii) gives the line. The content of $\mathsf w^0$ is $\gcd_l(\mathsf b_l-\mathsf b_0)=1$, as $\mathsf b_0=0$ and $\mathsf b_{h_2}=1$, and \eqref{eq:normcoeff} with the count in \cref{lem:twinsum} gives $\|\mathsf w^0\|^2=r\sum_l\mathsf b_l^2=r(r+1)/2$. Finally, for another $h_2'$ the new vector $\mathsf b$ is $\operatorname{coord}_l(\mathsf w_{h_2'}(1))/(4r)=\mathsf b_{h_2'}\mathsf b_l$, with $\mathsf b_{h_2'}=\pm1$.
\end{proof}

\begin{theorem}\label{thm:normN}
Let $r\equiv3\bmod4$ be prime and $c_r\in\F_r^\times$; let $\mathsf b$ and $\mathsf w^0$ be as in \cref{lem:twinline}, and $\mathsf c_k=\sum_{l\in\F_r}\leg{k-l}r\mathsf b_l$ for $k\in\F_r$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\mathsf Q_r(h/c_r)=4\mathsf c_h^2$ for every $h\in\F_r$; in particular every $\mathsf Q_r(h')$ is the square of an even integer.
\item The vectors of $\Q(\mu_r)^{\F_r}$ fixed by $\widetilde{\mathsf W}_{\mathsf S}$ form the $\Q$-line spanned by $\mathsf v^0=\mathsf G\mathsf w^0$, and $\mathsf v^0(0)=0$, $\mathsf v^0(k)=\leg kr\mathsf s_{k^2}\big(\sum_l\mathsf c_l\mathbf e_r(l)\big)$ for $k\ne0$. Moreover $\sum_k\mathsf c_k=0$ and $\sum_k\mathsf c_k^2=r(r+1)/2$. If $r\ge7$, then $\mathsf v^0$ is primitive integral and $\|\mathsf v^0\|^2=r^2(r+1)/2$. If $r=3$, then the content of $\mathsf v^0$ is $3$, and $\|\mathsf v^0/3\|^2=2$.
\item Let $\mathsf J\in\SL_2(\F_r)$ with $\mathsf J^2=-1$. The vectors of $\Q(\mu_r)^{\F_r}$ fixed by $\widetilde{\mathsf W}_{\mathsf J}$ form a $\Q$-line; if $\mathsf v^0_{\mathsf J}$ is a primitive integral vector on it, then
\[
\frac{\|\mathsf v^0_{\mathsf J}\|^2}{2(r+1)}=\begin{cases}(r/2)^2,&r\ge7,\\(1/2)^2,&r=3.\end{cases}
\]
Hence every non-zero vector with entries in $\Q(\mu_r)$ fixed by $\widetilde{\mathsf W}_{\mathsf J}$ has norm in $2(r+1)\,\Q^{\times2}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(ii) For $\gamma\in\F_r[\mathsf S]^\times$, \cref{lem:semilinear}(i), $\mathsf s_a(\mathsf G)=\leg ar\mathsf G$ and \cref{lem:twinline} give
\[
\widetilde{\mathsf W}(\gamma)(\mathsf G\mathsf w^0)=\leg{\det\gamma}r\mathsf G\cdot\leg{\det\gamma}r\mathsf w^0=\mathsf G\mathsf w^0.
\]
So $\mathsf v^0$, which is non-zero with entries in $\Q(\mu_r)$, spans the fixed line by \cref{lem:semilinear}(ii), and it satisfies \eqref{eq:fone}. Since the number of $j\in\F_r$ with $j^2=k-l$ is $1+\leg{k-l}r$ and $\sum_l\mathsf b_l=0$,
\[
\mathsf v^0(1)=\sum_{j,l}\mathsf b_l\mathbf e_r(j^2+l)=\sum_k\Big(\sum_l\mathsf b_l\Big(1+\leg{k-l}r\Big)\Big)\mathbf e_r(k)=\sum_k\mathsf c_k\mathbf e_r(k).
\]
Next $\sum_k\mathsf c_k=\sum_l\mathsf b_l\sum_k\leg{k-l}r=0$, and as $\sum_k\leg{k-l}r\leg{k-l'}r=r[l=l']-1$, \[
\sum_k\mathsf c_k^2=r\sum_l\mathsf b_l^2-(\sum_l\mathsf b_l)^2=r(r+1)/2.
\]
By \eqref{eq:normcoeff}, $\|\mathsf v^0\|^2=r\sum_k\mathsf c_k^2=r^2(r+1)/2$.

The content of $\mathsf v^0$ is $\gcd_k(\mathsf c_k-\mathsf c_0)$. No prime other than $r$ divides all $\mathsf c_k-\mathsf c_0$: such a prime would divide $r\mathsf c_0=-\sum_k(\mathsf c_k-\mathsf c_0)$, hence $\mathsf c_0$ and every $\mathsf c_k$; but, as $\leg{-1}r=-1$, $\sum_k\leg{l-k}r\leg{k-l'}r$ is $-(r-1)$ for $l=l'$ and $1$ otherwise, so $\sum_k\leg{l-k}r\mathsf c_k=\sum_{l'}\mathsf b_{l'}-r\mathsf b_l=-r\mathsf b_l$ for every $l$, and the prime would divide $r\mathsf b_{h_2}=r$. Suppose that $r$ divides all $\mathsf c_k-\mathsf c_0$. If $r\mid\mathsf c_0$, then $r^2$ divides $\sum_k\mathsf c_k^2=r(r+1)/2$, which is false. Otherwise, modulo $r^2$, $\mathsf c_k^2\equiv\mathsf c_0^2+2\mathsf c_0(\mathsf c_k-\mathsf c_0)$, and summing, $r(r+1)/2\equiv r\mathsf c_0^2-2r\mathsf c_0^2$, so $2\mathsf c_0^2+1\equiv0\bmod r$. Then $2\mathsf c_k^2+1\equiv0\bmod r$ for every $k$, so the numbers $(2\mathsf c_k^2+1)/r$ are $r$ odd positive integers, with sum $(2\sum_k\mathsf c_k^2+r)/r=r+2$. Hence one of them is $3$ and the others are $1$: $\mathsf c_k^2=(r-1)/2$ for $r-1$ values of $k$ and $\mathsf c_{k}^2=(3r-1)/2$ for the remaining one, $k=k_0$ say. Two of the first $r-1$ values of $\mathsf c_k$ with opposite signs would differ by $(2(r-1))^{1/2}$, which lies strictly between $0$ and $r$ but is divisible by $r$; so they are all equal, and $\sum_k\mathsf c_k=0$ gives $\mathsf c_{k_0}^2=(r-1)^2\cdot(r-1)/2$. With $\mathsf c_{k_0}^2=(3r-1)/2$ this is $(r-1)^3=3r-1$, that is $r^2(r-3)=0$. So for $r\ge7$ the content is $1$. For $r=3$, $\mathsf b=(\mathsf b_0,\mathsf b_1,\mathsf b_2)=\pm(0,1,-1)$ and $\mathsf c=\mp(2,-1,-1)$, so the content is $3$, and \eqref{eq:normcoeff} applied to $\mathsf v^0/3$, with $\mathsf v^0(1)/3=\mp(2-\mathbf e_3(1)-\mathbf e_3(2))/3=\mp1$, gives $\|\mathsf v^0/3\|^2=3-1=2$.

(i) Let $h\in\F_r$ and $h'=h/c_r$. By \cref{lem:averages}(i) and \cref{lem:semilinear}(ii), $\mathsf v_h=\mathsf g'_h\mathsf v^0$ with $\mathsf g'_h\in\Q$. Since $\operatorname{coord}_h(\mathsf v^0(1))=r\mathsf c_h-\sum_k\mathsf c_k=r\mathsf c_h$, \cref{lem:averages}(iii) at $l=h$ and \cref{lem:averages}(ii) give
\[
\mathsf g'_h\,r\,\mathsf c_h=\mathsf Q_r(h'),\qquad\mathsf g_h'^2\,\frac{r^2(r+1)}2=2(r+1)\,\mathsf Q_r(h').
\]
If $\mathsf g'_h\ne0$, these give $r\mathsf g'_h=4\mathsf c_h$ and $\mathsf Q_r(h')=4\mathsf c_h^2$. If $\mathsf g'_h=0$, then $\mathsf Q_r(h')=0$, and for every $l\in\F_r$ the symmetry in \cref{lem:averages}(iii) gives $\mathsf g'_l\,r\,\mathsf c_h=\operatorname{coord}_h(\mathsf v_l(1))=\operatorname{coord}_l(\mathsf v_h(1))=0$. By \cref{lem:twinsum}, $\sum_{l}\mathsf Q_r(l/c_r)=2r(r+1)\ne0$, so $\mathsf Q_r(l/c_r)=\mathsf g'_l\,r\,\mathsf c_l\ne0$ for some $l$; for that $l$, $\mathsf g'_l\ne0$, so $\mathsf c_h=0$ and again $\mathsf Q_r(h')=4\mathsf c_h^2$.

(iii) The matrices $\mathsf J$ and $\mathsf S$ have the same characteristic polynomial $X^2+1$, which is irreducible over $\F_r$, so $\mathsf J=\gamma_0\mathsf S\gamma_0^{-1}$ with $\gamma_0\in\GL_2(\F_r)$. The determinant maps $\F_r[\mathsf S]^\times$ onto $\F_r^\times$ (it is the norm of $\F_{r^2}$), so there is $\gamma'\in\F_r[\mathsf S]^\times$ with $\det\gamma'=(\det\gamma_0)^{-1}$; then $\gamma=\gamma_0\gamma'\in\SL_2(\F_r)$ and $\mathsf J=\gamma\mathsf S\gamma^{-1}$. Conjugation by $\gamma$ maps $\F_r[\mathsf S]^\times$ onto $\F_r[\mathsf J]^\times$ and preserves determinants. For $\gamma''\in\F_r[\mathsf S]^\times$ with $\det\gamma''=a$, \cref{lem:weilkernel}(iv) gives $\mathsf s_a\circ\mathsf W_r(\gamma^{-1})=\mathsf W_r(\operatorname{diag}(a,1)\gamma^{-1}\operatorname{diag}(a,1)^{-1})\circ\mathsf s_a$, and so
\[
\mathsf W_r(\gamma)\,\widetilde{\mathsf W}_{\mathsf S}(\gamma'')\,\mathsf W_r(\gamma)^{-1}=\mathsf W_r\big(\gamma\gamma''\gamma^{-1}\operatorname{diag}(a,1)^{-1}\big)\,\mathsf s_a=\widetilde{\mathsf W}_{\mathsf J}(\gamma\gamma''\gamma^{-1}).
\]
By \cref{lem:weilkernel}(iii), $\mathsf W_r(\gamma)$ therefore maps the vectors fixed by $\widetilde{\mathsf W}_{\mathsf S}$ bijectively and isometrically onto those fixed by $\widetilde{\mathsf W}_{\mathsf J}$, which form the $\Q$-line spanned by $\mathsf W_r(\gamma)\mathsf v^0$. This vector is integral, and its content is $1$ or $r$. Indeed, if $\gamma_3\ne0$, then by \cref{lem:weilkernel}(i), $\mathsf W_r(\gamma)=\leg{c_r\gamma_3}r\frac{\mathsf G}r\mathsf X$ and $\mathsf W_r(\gamma^{-1})=\leg{-c_r\gamma_3}r\frac{\mathsf G}r\mathsf X'$, where $\mathsf X$ and $\mathsf X'$ are matrices with entries in $\mu_r$; so $\mathsf W_r(\gamma)\mathsf v^0=-\leg{c_r\gamma_3}r\mathsf X\mathsf w^0$ is integral, and $r\mathsf w^0=r\mathsf G^{-1}\mathsf W_r(\gamma^{-1})\mathsf W_r(\gamma)\mathsf v^0=\leg{-c_r\gamma_3}r\mathsf X'\mathsf W_r(\gamma)\mathsf v^0$, so the content of $\mathsf W_r(\gamma)\mathsf v^0$ divides $r$, as $\mathsf w^0$ is primitive integral. If $\gamma_3=0$, then $\gamma_1\gamma_4=1$, $\gamma=\operatorname{diag}(\gamma_1,\gamma_4)\mathsf T^{\gamma_2\gamma_4}$, and $\mathsf W_r(\gamma)$ is a monomial matrix whose non-zero entries lie in $\pm\mu_r$ (\cref{lem:weilkernel}(ii)), so the content of $\mathsf W_r(\gamma)\mathsf v^0$ is that of $\mathsf v^0$, which is $1$ or $3$ by (ii), and $3=r$ when it is $3$. Dividing $\mathsf W_r(\gamma)\mathsf v^0$ by its content gives $\pm\mathsf v^0_{\mathsf J}$, so $\|\mathsf v^0_{\mathsf J}\|^2$ is $\|\mathsf v^0\|^2=r^2(r+1)/2$ or $\|\mathsf v^0\|^2/r^2=(r+1)/2$. Now $\mathsf v^0_{\mathsf J}$ satisfies \eqref{eq:fone}, and $\beta=\mathsf v^0_{\mathsf J}(1)$ is a non-zero element of $\Z[\mu_r]$; by \eqref{eq:normcoeff}, $\|\mathsf v^0_{\mathsf J}\|^2=\sum_{a\in\F_r^\times}|\mathsf s_a(\beta)|^2$, a sum of $r-1$ positive terms whose product is $|N_{\Q(\mu_r)/\Q}(\beta)|^2\ge1$, so by the inequality of arithmetic and geometric means $\|\mathsf v^0_{\mathsf J}\|^2\ge r-1$, which exceeds $(r+1)/2$ if $r\ge7$. If $r=3$, \eqref{eq:fone} gives $\mathsf v^0_{\mathsf J}=\beta(\mathbb 1_1-\mathbb 1_2)$ and $\|\mathsf v^0_{\mathsf J}\|^2=2|\beta|^2$; the value $18$ would need $|\beta|^2=9$, but for $\beta=x+y\,\mathbf e_3(1)$ with $x,y\in\Z$ the equation $(2x-y)^2+3y^2=4|\beta|^2=36$ forces $\beta$ to be $3$ times a unit, and $\mathsf v^0_{\mathsf J}$ would not be primitive. This is the displayed assertion. A non-zero fixed vector with entries in $\Q(\mu_r)$ is a rational multiple of $\mathsf v^0_{\mathsf J}$, which gives the last assertion.
\end{proof}

\section{The Hermitian-square formula with inert primes}\label{sec:hermitian}

In this section $n$ has a prime factor congruent to $3$ modulo $4$. We extend \cref{thm:theta}(i) to these $n$: the unary theta series of \cref{sec:hermS1} acquire a weight built from the torus-fixed vectors of \cref{sec:weil}, one for each such prime factor, and a weight at $2$ when their number is odd.

\subsection{The statement}\label{sec:hermstatement}

Let $n_2$ be the product of the prime factors of $n$ congruent to $3$ modulo $4$, and $m_1=m/n_2$ the product of those congruent to $1$ modulo $4$. We assume $n_2>1$, and, if $n$ is even, that $n_2$ has an even number of prime factors; for even $n$ with an odd number of them, $n\equiv6\bmod8$ and the root number of $E_n$ is $-1$ \cite{BirchStephens}. So there are three cases: (I) $n$ is odd and $n_2$ has an even number of prime factors; (II) $n$ is odd and $n_2$ has an odd number of prime factors; (III) $n$ is even. Put $e_n=3$ in case (II) and $e_n=0$ otherwise, $R_n=2^{e_n}n_2$, and let $\mathfrak w(k)=1$ in cases (I) and (III) and $\mathfrak w(k)=\chi_{-8}(k)/2$ in case (II), where $\chi_{-8}(k)$ is $1$ for $k\equiv1,3\bmod8$, $-1$ for $k\equiv5,7\bmod8$ and $0$ for even $k$.

Let $q\equiv1\bmod4$ be a prime with $q\nmid n$, and let $b$, $\lambda=(q,i-b)$ and, for a character $\chi$ of $\F_q^\times/\{\pm1\}$, the character $\Xi_\chi$ be as in \cref{sec:hermS1}. As there, with $m_1$ in place of $m$, we take $b$ even with $b^2\equiv-1\bmod(m_1q)^2$, which does not change $\lambda$, and put $B=b$ if $n$ is odd and $B=b+(m_1q)^2$ if $n$ is even; so $B^2\equiv-1\bmod(m_1q)^2$, $B\equiv b\bmod q$, and $B$ is even exactly when $n$ is odd.

For a prime $r\mid n_2$ let $c_r\in\F_r^\times$ be the residue of $n_2/r$, and let $\mathsf W_r$ be the Weil representation of \cref{lem:weil} for this $c_r$. For a positive divisor $H$ of $m_1q$ let
\[
\mathsf J_{r,H}=\begin{pmatrix}B&-(B^2+1)/(2^{e_n+1}H^2)\\2^{e_n+1}H^2&-B\end{pmatrix}\bmod r,
\]
the upper right entry computed in $\F_r$; it lies in $\SL_2(\F_r)$ and $\mathsf J_{r,H}^2=-1$. Let $\mathsf P_{r,H}=\mathsf P_{\mathsf J_{r,H}}$ be the projection of \cref{lem:weiltorus}(ii), and fix for each $r\mid n_2$ a non-zero vector $\mathsf v_r$ on the line fixed by $\mathsf W_r(\mathsf C_{\mathsf J_{r,m_1q}})$. Finally let
\[
\tau_q=\frac{B+i}{2(m_1q)^2R_n},\qquad\theta_\chi(\tau)=\sum_{k\in\Z}\leg{m_1}k\chi(k)\,\mathfrak w(k)\prod_{r\mid n_2}\mathsf v_r(k/c_r)\,e^{2\pi ik^2\tau},
\]
where $\chi$ is viewed as a function on $\Z$ vanishing on $q\Z$, $\leg{m_1}{\cdot}$ is a Dirichlet character modulo $m_1$ as $m_1\equiv1\bmod4$, and $\mathsf v_r(k/c_r)$ is the value of $\mathsf v_r$ at the residue of $k/c_r$ modulo $r$. For $n_2=1$ (so $m_1=m$, $R_n=1$, $\mathfrak w=1$ and the product is empty) these are the $B$, $\tau_q$ and $\theta_\chi$ of \cref{sec:hermS1}.

\begin{theorem}\label{thm:hermitian}
Let $n_2>1$, and if $n$ is even let $n_2$ have an even number of prime factors. For every prime $q\equiv1\bmod4$ with $q\nmid n$ and every character $\chi$ of $\F_q^\times/\{\pm1\}$,
\begin{gather*}
q\,L^{(q)}(\psi_n\Xi_\chi,1)=\frac{\pi\sqrt{R_n}}{4\sqrt2\,n}\,\frac{\prod_r(r+1)}{\prod_r\|\mathsf v_r\|^2}\,\big|\theta_\chi(\tau_q)\big|^2\ \ (n\text{ odd}),\\
q\,L^{(q)}(\psi_n\Xi_\chi,1)=\frac{\pi\sqrt{n_2}}{\sqrt2\,n}\,\frac{\prod_r(r+1)}{\prod_r\|\mathsf v_r\|^2}\,\big|\theta_\chi(\tau_q)\big|^2\ \ (n\text{ even}),
\end{gather*}
the products running over the prime factors $r$ of $n_2$, and $L^{(q)}$ omitting the Euler factors at $\lambda$ and $\bar\lambda$. For $\chi$ trivial the left side is $\#E(\F_q)\,L(E/\Q,1)$; so if $E(\Q)$ has rank two, then $\theta_\chi(\tau_q)=0$ for trivial $\chi$.
\end{theorem}

For $n_2=1$ the same formulas are \cref{thm:theta}(i), and the proof below is that of \cref{thm:theta}(i) with weights: \cref{sec:hermclasses} writes both sides as sums over classes, \cref{sec:hermHecke} evaluates one class on the Hecke side as a $q$-series whose coefficients are local factors at the primes $r\mid n_2$, and \cref{sec:hermtheta} shows that Poisson summation turns the theta side of one class into the same $q$-series, the local factors arising as the ambiguity functions of \cref{lem:weiltorus}(iii). Unary theta series weighted at the inert primes by eigenfunctions of the Weil representation, with their norms in the constant, appear in Yang's formula for the fields $\Q(\sqrt{-d})$ with $d\equiv7\bmod8$ \cite[Thm.~2.1]{Yang99}.

\subsection{Class decompositions}\label{sec:hermclasses}

For a positive divisor $H$ of $m_1q$ and $t\in(\Z/H)^\times$ let $\mathcal A_t(H)$ and $\mathfrak s$ be as in the proof of \cref{thm:theta}, now with the $B$ above, and put
\[
\mathcal I_t(H,s)=\sum_{\beta\in\mathcal A_t(H)\text{ primary}}\frac{\mathfrak s(\beta)\leg{|\beta|^2}{n_2}}{\beta\,|\beta|^{2s-2}},
\]
with the Jacobi symbol $\leg{|\beta|^2}{n_2}$, and $\mathcal I^*_t(H,s)$ for the same sum over $\beta$ with $\gcd(|\beta|^2,H)=1$. The weight depends only on $\beta$ modulo $n_2$, so these series, absolutely convergent for $\operatorname{Re}s>3/2$, are finite combinations of sums over cosets of lattices not containing $0$; by the continuation step of the proof of \cref{lem:GYY} they are entire, and we write $\mathcal I_t(H)$ for the value at $s=1$. Further let
\begin{gather*}
\mathfrak W_H(l_1,l_2)=\mathfrak w(l_1)\mathfrak w(l_2)\prod_{r\mid n_2}\mathsf P_{r,H}(l_1/c_r,l_2/c_r),\\
\mathcal J_t(H)=\sum_{\substack{l_1,l_2\in\Z\\ l_1\equiv tl_2\bmod H}}\mathfrak W_H(l_1,l_2)\exp\Big(\frac{\pi iB(l_1^2-l_2^2)}{H^2R_n}-\frac{\pi(l_1^2+l_2^2)}{H^2R_n}\Big),
\end{gather*}
which converges absolutely, and $\mathcal J^*_t(H)$ for the same sum over $\gcd(l_2,H)=1$. For $n_2=1$ these are the sums of the proof of \cref{thm:theta}. The weight $\mathfrak W_H(l_1,l_2)$ depends only on $l_1,l_2$ modulo $R_n$.

\begin{lemma}\label{lem:hermclasses}
Let $\chi$ be a character of $\F_q^\times/\{\pm1\}$, and for a divisor $H'$ of $m_1q$ let $\omega(H')$ be its number of prime factors.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\displaystyle\big|\theta_\chi(\tau_q)\big|^2=\prod_{r\mid n_2}\|\mathsf v_r\|^2\sum_{t\in(\Z/m_1q)^\times}\leg{m_1}t\chi(t)\sum_{H'\mid m_1q}(-1)^{\omega(H')}\mathcal J_t(m_1q/H')$.
\item $\displaystyle L^{(q)}(\psi_n\Xi_\chi,1)=\sum_{t\in(\Z/m_1q)^\times}\leg{m_1}t\chi(t)\sum_{H'\mid m_1q}\frac{(-1)^{\omega(H')}}{H'}\,\mathcal I_t(m_1q/H')$.
\end{enumerate}
Here $t$ is reduced modulo $m_1q/H'$. If $n$ is odd, the right side of \textup{(ii)} does not change when $\mathcal I_t$ is replaced by $(\mathcal I_t+\mathcal I_{-t})/2$.
\end{lemma}

\begin{proof}
(i) By \cref{lem:weiltorus}(ii), $\mathsf v_r(k)\overline{\mathsf v_r(l)}=\|\mathsf v_r\|^2\,\mathsf P_{r,m_1q}(k,l)$. Expanding $|\theta_\chi(\tau_q)|^2$ as a double sum over $l_1,l_2$, only $l_1,l_2$ prime to $m_1q$ contribute, and for them the weight $\leg{m_1}{l_1}\chi(l_1)\leg{m_1}{l_2}\overline{\chi(l_2)}$ is $\leg{m_1}t\chi(t)$ with $t\equiv l_1/l_2\bmod m_1q$; since $2\pi i(l_1^2\tau_q-l_2^2\bar\tau_q)$ is the exponent of $\mathcal J_t(m_1q)$, this gives $|\theta_\chi(\tau_q)|^2=\prod_r\|\mathsf v_r\|^2\sum_t\leg{m_1}t\chi(t)\mathcal J^*_t(m_1q)$. If a prime factor of $m_1q$ divides $l_2$ and $l_1\equiv tl_2\bmod m_1q$, it divides $l_1$. For $H'\mid m_1q$, writing $l_1=H'l_1'$ and $l_2=H'l_2'$ turns the congruence into $l_1'\equiv tl_2'\bmod m_1q/H'$ and the exponent into that of $\mathcal J_t(m_1q/H')$; it leaves $\mathfrak w(l_1)\mathfrak w(l_2)$ unchanged, as $\chi_{-8}(H')^2=1$; and by \cref{lem:weiltorus}(iv) with $a=H'$ it turns $\mathsf P_{r,m_1q}(l_1/c_r,l_2/c_r)$ into $\mathsf P_{r,m_1q/H'}(l_1'/c_r,l_2'/c_r)$, because conjugating $\mathsf J_{r,m_1q}$ as there gives $\mathsf J_{r,m_1q/H'}$. Inclusion--exclusion over the prime factors of $m_1q$ dividing $l_2$ gives $\mathcal J^*_t(m_1q)=\sum_{H'}(-1)^{\omega(H')}\mathcal J_t(m_1q/H')$, and (i).

(ii) We argue as for \eqref{eq:Hecke-partial} and the step \emph{Units} in the proof of \cref{thm:theta}, with $m_1$ in place of $m$. Let $\alpha$ be the primary generator of an ideal prime to $2q$ and $\beta=\bar\alpha$. Then $\Xi_\chi((\alpha))=\chi(t)$ for the $t$ with $\beta\in\mathcal A_t(m_1q)$, and $\leg n{N\alpha}=\mathfrak s(\beta)\leg{m_1}{|\beta|^2}\leg{n_2}{|\beta|^2}$ with $\leg{m_1}{|\beta|^2}=\leg{m_1}t$ when $\gcd(|\beta|^2,m_1)=1$, as there, and $\leg{n_2}{|\beta|^2}=\leg{|\beta|^2}{n_2}$ by the reciprocity law for the Jacobi symbol, as $|\beta|^2\equiv1\bmod4$. The last symbol vanishes when $|\beta|^2$ has a prime factor in common with $n_2$, at the primes where $\psi_n$ is ramified. Hence, for $\operatorname{Re}s>3/2$, $L^{(q)}(\psi_n\Xi_\chi,s)=\sum_t\leg{m_1}t\chi(t)\mathcal I^*_t(m_1q,s)$. If a prime factor of $m_1q$ divides $|\beta|^2$ for some $\beta\in\mathcal A_t(m_1q)$, it divides $\beta$; dividing $\beta$ by $H'\mid m_1q$, which is $1\bmod4$, preserves primarity, $\mathfrak s$ and the Jacobi symbol, maps $\mathcal A_t(m_1q)$ to $\mathcal A_t(m_1q/H')$ and multiplies the summand by $H'^{\,1-2s}$. Inclusion--exclusion gives $\mathcal I^*_t(m_1q,s)=\sum_{H'}(-1)^{\omega(H')}H'^{\,1-2s}\mathcal I_t(m_1q/H',s)$; both sides of the resulting identity are entire, and $s=1$ gives (ii). If $n$ is odd, $\leg{m_1}{-t}\chi(-t)=\leg{m_1}t\chi(t)$, as $\chi$ is even and $m_1\equiv1\bmod4$, which gives the last assertion.
\end{proof}

\subsection{One class: the Hecke side}\label{sec:hermHecke}

Fix a positive divisor $H$ of $m_1q$ and $t\in(\Z/H)^\times$ with an integer lift. Let $H_1=\gcd(t-1,H)$, $H_2=H/H_1$, and let $c_1$ and $c_2=2c_1+H_1$ be as in the proof of \cref{thm:theta}; choose $c_3\in\Z$ with
\[
c_3\equiv c_2B\bmod H_2,\quad c_3\equiv0\bmod n_2,\quad c_3\equiv1\bmod4\ (n\text{ odd}),\quad c_3\equiv0\bmod4\ (n\text{ even}),
\]
which is possible as $\gcd(H_2,4n_2)=1$, and put $\tau_t=(c_3+iH_1)/H_2$. The proof of \cref{thm:theta} shows that $\beta$ runs once through $\mathcal A_t(H)$ as $\beta=H_2(j+k\tau_t)$ with $(j,k)\in\Z^2$, and describes which of these $\beta$, and which $i\beta$, are primary; that part of the proof uses only $c_3\equiv c_2B\bmod H_2$ and $c_3$ modulo $4$. For a prime $r\mid n_2$ and an integer $N\ge0$ let
\[
\mathfrak g_r(N)=\begin{cases}-\operatorname{Kl}\big(1,-(H_1N/(8H_2c_r))^2\big)/r,& r\nmid N,\\ (r+1)/r,& N=0,\text{ or }r\mid N\text{ to an even power},\\ 0,& r\mid N\text{ to an odd power},\end{cases}
\]
with the Kloosterman sum of \cref{sec:weiltori} for the prime $r$ and the argument computed in $\F_r$. Let $r_2(N)$ be the number of representations of $N$ as a sum of two squares, so $r_2(0)=1$.

\begin{lemma}\label{lem:hermHecke}
If $n$ is odd,
\[
\mathcal I_t(H)+\mathcal I_{-t}(H)=\frac\pi{4H_2}\Big(\sum_{N\ge0\text{ even}}-\,i\sum_{N\ge1\text{ odd}}\Big)\,r_2(N)\prod_{r\mid n_2}\mathfrak g_r(N)\,e^{2\pi iN\tau_t/(4n_2)}.
\]
If $n$ is even,
\[
\mathcal I_t(H)=\frac\pi{4H_2}\sum_{N\ge0\text{ even}}r_2(N)\prod_{r\mid n_2}\mathfrak g_r(N)\,e^{2\pi iN\tau_t/(4n_2)}.
\]
\end{lemma}

\begin{proof}
For $\beta=H_2(j+k\tau_t)$ and $r\mid n_2$ we have
\[
|\beta|^2=(H_2j+c_3k)^2+H_1^2k^2\equiv H_2^2\big(j^2+(H_1/H_2)^2k^2\big)\bmod r,
\]
as $r\mid c_3$. So $\leg{|\beta|^2}{n_2}=\mathfrak L(j,k)$, where $\mathfrak L(j,k)=\prod_{r\mid n_2}\leg{j^2+(H_1/H_2)^2k^2}r$ depends on $j,k$ modulo $n_2$ and $\mathfrak L(-j,-k)=\mathfrak L(j,k)$. For $\nu\in\{0,1\}$ and $\operatorname{Re}s>3/2$ let
\[
\mathfrak S_\nu(s)=\sum_{\substack{j\equiv1\bmod4\\ k\equiv\nu\bmod2}}\frac{\mathfrak L(j,k)}{(j+k\tau_t)\,|j+k\tau_t|^{2s-2}}.
\]

\emph{Reduction.} Let $n$ be odd. Then $\mathcal I_t(H,s)=H_2^{1-2s}\mathfrak S_0(s)$ by the description of the primary elements; and as $\beta\mapsto i\beta$ maps $\mathcal A_t(H)$ onto $\mathcal A_{-t}(H)$, preserves $|\beta|^2$ and $1/(i\beta)=-i/\beta$, also $\mathcal I_{-t}(H,s)=-iH_2^{1-2s}\mathfrak S_1(s)$. Let $n$ be even. The primary $\beta$ are those with $k\equiv0\bmod4$, $j\equiv1\bmod4$, where $\mathfrak s(\beta)=1$, and those with $k\equiv2\bmod4$, $j\equiv3\bmod4$, where $\mathfrak s(\beta)=-1$; replacing $(j,k)$ by $(-j,-k)$ in the second family changes the sign of $1/\beta$ and not $\mathfrak L$, so $\mathcal I_t(H,s)=H_2^{1-2s}\mathfrak S_0(s)$.

\emph{The value at $s=1$.} Let $\chi_{-4}$ be the non-trivial character modulo $4$. For $k\ge1$ with $k\equiv\nu\bmod2$, the terms of $\mathfrak S_\nu$ with second index $\pm k$ add up, after $j\mapsto-j$ in those with $-k$, to $\sum_{j\in\Z}\chi_{-4}(j)\mathfrak L(j,k)(j+k\tau_t)^{-1}|j+k\tau_t|^{2-2s}$. The coefficient $j\mapsto\chi_{-4}(j)\mathfrak L(j,k)$ has period $4n_2$ and sum zero over a period, since over each residue class modulo $n_2$ the classes $1$ and $3$ modulo $4$ cancel. So in Poisson summation in $j$ the zero mode vanishes, and, as in the proof of \cref{lem:GYY}, the other modes are entire in $s$ and decay exponentially in $k$; the terms with $k=0$, present for $\nu=0$, form $\sum_{j\ge1}\chi_{-4}(j)\mathfrak L(j,0)j^{1-2s}$, the Dirichlet series of a periodic function with sum zero over a period. Hence $\mathfrak S_\nu(1)$ is the sum over $k$ of the sums over $j$ at $s=1$, the latter taken over symmetric ranges. As $\mathfrak L(j,0)$ is $1$ or $0$ according as $j$ is prime to $n_2$ or not, the term $k=0$ is $L(1,\chi_{-4})\prod_r(1-\chi_{-4}(r)/r)=\frac\pi4\prod_r\frac{r+1}r$. For $k\ge1$, grouping $j$ by its residue $j_0$ modulo $4n_2$ and expanding $\pi\cot\big(\pi(j_0+k\tau_t)/(4n_2)\big)=-\pi i-2\pi i\sum_{l\ge1}e^{2\pi il(j_0+k\tau_t)/(4n_2)}$, valid as $\operatorname{Im}\tau_t>0$,
\begin{align*}
\sum_{j\in\Z}\frac{\chi_{-4}(j)\mathfrak L(j,k)}{j+k\tau_t}&=\sum_{j_0\bmod4n_2}\chi_{-4}(j_0)\mathfrak L(j_0,k)\,\frac\pi{4n_2}\cot\frac{\pi(j_0+k\tau_t)}{4n_2}\\
&=-\frac{2\pi i}{4n_2}\sum_{l\ge1}\widehat{\mathfrak L}_k(l)\,e^{2\pi ilk\tau_t/(4n_2)},
\end{align*}
where $\widehat{\mathfrak L}_k(l)=\sum_{j_0\bmod4n_2}\chi_{-4}(j_0)\mathfrak L(j_0,k)e^{2\pi ilj_0/(4n_2)}$; the constant term drops out because the coefficients sum to zero.

\emph{The Fourier coefficients.} Choose integers $n_2^*$ and $4^*$ such that $n_2n_2^*\equiv1\bmod4$ and \mbox{$4\cdot4^*\equiv1\bmod n_2$}, so that $1/(4n_2)\equiv n_2^*/4+4^*/n_2\bmod\Z$. Splitting $j_0$ into its residues modulo $4$ and modulo $n_2$,
\[
\widehat{\mathfrak L}_k(l)=\Big(\sum_{y\bmod4}\chi_{-4}(y)\,i^{\,ln_2^*y}\Big)\Big(\sum_{x\bmod n_2}\mathfrak L(x,k)\,e^{2\pi il4^*x/n_2}\Big),
\]
and the first factor is $2i\chi_{-4}(ln_2)$. In the second, split $x$ into its residues modulo the primes $r\mid n_2$; as $\sum_r(n_2/r)c_r^{-1}\equiv1\bmod n_2$, where $c_r^{-1}$ is an integer inverse of $n_2/r$ modulo $r$, we have $e^{2\pi iax/n_2}=\prod_r\mathbf e_r(ax/c_r)$, so by \cref{lem:weiltorus}(i) the second factor is
\[
\prod_{r\mid n_2}\sum_{x\in\F_r}\leg{x^2+(H_1k/H_2)^2}r\mathbf e_r\Big(\frac{lx}{4c_r}\Big)=\prod_{r\mid n_2}\operatorname{Kl}\Big(\Big(\frac{H_1k}{H_2}\Big)^2,-\Big(\frac l{8c_r}\Big)^2\Big).
\]
Since $\operatorname{Kl}(a_1u,a_2)=\operatorname{Kl}(a_1,a_2u)$ for $u\in\F_r^\times$, the factor at $r$ is $\operatorname{Kl}\big(1,-(H_1kl/(8H_2c_r))^2\big)$ if $r\nmid kl$, $-1$ if $r$ divides exactly one of $k$ and $l$, and $r-1$ if $r$ divides both. As $-(2\pi i/(4n_2))\cdot2i=\pi/n_2$, the terms with second index $\pm k$ contribute
\[
\frac{\pi\chi_{-4}(n_2)}{n_2}\sum_{l\ge1}\chi_{-4}(l)\prod_{r\mid n_2}(\text{factor at }r)\,e^{2\pi ikl\tau_t/(4n_2)}.
\]

\emph{Collecting by $N=kl$.} The terms with $l$ even vanish, so $k\equiv\nu\bmod2$ exactly when $N\equiv\nu\bmod2$. Fix $N\ge1$ with $N\equiv\nu\bmod 2$, and write $N=2^{a_0}N'\prod_rr^{a_r}$ with $N'$ prime to $2n_2$, and $l=l'\prod_rr^{j_r}$ with $l'\mid N'$ and $0\le j_r\le a_r$. Then $\chi_{-4}(l)=\chi_{-4}(l')\prod_r(-1)^{j_r}$; the factor at $r$ is $\operatorname{Kl}\big(1,-(H_1N/(8H_2c_r))^2\big)$ if $a_r=0$, while for $a_r\ge1$ it is $-1$ if $j_r\in\{0,a_r\}$ and $r-1$ otherwise. Hence the coefficient of $e^{2\pi iN\tau_t/(4n_2)}$ is
\[
\frac{\pi\chi_{-4}(n_2)}{n_2}\Big(\sum_{l'\mid N'}\chi_{-4}(l')\Big)\prod_{r\nmid N}\operatorname{Kl}\Big(1,-\Big(\frac{H_1N}{8H_2c_r}\Big)^2\Big)\prod_{r\mid N}\sum_{j=0}^{a_r}(-1)^j\big(\text{$-1$ if $j\in\{0,a_r\}$, else $r-1$}\big).
\]
The last sums are $0$ if $a_r$ is odd and $-1-1-(r-1)=-(r+1)$ if $a_r$ is even. Moreover $\sum_{l'\mid N'}\chi_{-4}(l')=r_2(N')/4$, which is $r_2(N)/4$ when every $a_r$ is even, while $r_2(N)=0$ when some $a_r$ is odd. As $\chi_{-4}(n_2)/n_2=\prod_r(-1/r)$, the coefficient is $\frac\pi4r_2(N)\prod_r\mathfrak g_r(N)$, and the term $N=0$ of the lemma is the term $k=0$ above. So $\mathfrak S_\nu(1)=\frac\pi4\sum_{N\equiv\nu\bmod2}r_2(N)\prod_r\mathfrak g_r(N)e^{2\pi iN\tau_t/(4n_2)}$, and the reduction gives the lemma.
\end{proof}

\subsection{One class: the theta side}\label{sec:hermtheta}

Keep $H$, $t$, $H_1$, $H_2$, $c_1$, $c_2$, $c_3$ and $\tau_t$. Choose integers $R_n'$ and $H_2'$ with $R_nR_n'\equiv1\bmod H_2$ and $H_2H_2'\equiv1\bmod R_n$, and put
\[
c_4=\frac{R_nR_n'-1}{H_2},\qquad c_5=\frac{c_3B+c_2}{H_2},\qquad\mathcal Q_H(h',h)=Hh'^2-2Bh'h+\frac{B^2+1}Hh^2\quad(h',h\in\Z);
\]
$c_5$ is an integer because $c_3B+c_2\equiv c_2(B^2+1)\equiv0\bmod H_2$, and $(B^2+1)/H$ and $(B^2+1)/(HH_2)=H_1(B^2+1)/H^2$ are integers. As in the proof of \cref{thm:theta}, the numbers $Hh'-(B+i)h$ form the ideal $(H,B+i)$ of index $H$; if $\alpha_H$ is a generator with odd real part and even imaginary part, then $(h',h)\mapsto(Hh'-(B+i)h)/\alpha_H$ is a bijection of $\Z^2$ onto $\Z[i]$ carrying $\mathcal Q_H$ to the norm. Let
\begin{gather*}
\widehat{\mathfrak W}_H(h',h)=\sum_{a\bmod R_n}\mathfrak W_H(a+H_1h,a)\,e^{2\pi ih'aH_2'/R_n},\\
\mathcal V_t(h',h)=\exp\Big(2\pi i\Big[\frac{(2c_1c_4+c_5)h'h}{2R_n}-\frac{c_3H_1h'^2+c_3\frac{B^2+1}{HH_2}h^2}{4R_n}\Big]\Big).
\end{gather*}
For $n_2=1$, $\widehat{\mathfrak W}_H=1$, $c_4=0$, and $\mathcal V_t$ is the phase \eqref{eq:phase}.

\begin{lemma}\label{lem:hermPoisson}
$\displaystyle\mathcal J_t(H)=\frac{H_1}{\sqrt{2R_n}}\sum_{h',h\in\Z}\widehat{\mathfrak W}_H(h',h)\,\mathcal V_t(h',h)\,e^{2\pi i\mathcal Q_H(h',h)\tau_t/(4R_n)}$, all sums converging absolutely.
\end{lemma}

\begin{proof}
As in the proof of \cref{thm:theta}, the pairs $(l_1,l_2)$ with $l_1\equiv tl_2\bmod H$ are given by $l_1-l_2=H_1h$ and $l_2\equiv c_1h\bmod H_2$, $h\in\Z$. As $\gcd(H_2,R_n)=1$, split $l_2$ further by its residue $a$ modulo $R_n$: then $l_2$ runs over $l_0+H_2R_n\Z$, where $l_0\equiv c_1h\bmod H_2$ and $l_0\equiv a\bmod R_n$, and the weight is $\mathfrak W_H(a+H_1h,a)$. Put $X=(l_2+H_1h/2)/H$. Then $l_1^2-l_2^2=2HH_1hX$ and $l_1^2+l_2^2=2H^2X^2+H_1^2h^2/2$, so the exponent of $\mathcal J_t(H)$ is $2\pi iBhX/(H_2R_n)-2\pi X^2/R_n-\pi h^2/(2H_2^2R_n)$, and $X$ runs over $x_0+(R_n/H_1)\Z$ with $x_0=(l_0+H_1h/2)/H$. The Fourier transform of $X\mapsto\exp(-2\pi X^2/R_n+2\pi iBhX/(H_2R_n))$ is $\sqrt{R_n/2}\exp\big(-\pi R_n(\xi'-Bh/(H_2R_n))^2/2\big)$ at $\xi'$, so Poisson summation over $x_0+(R_n/H_1)\Z$ gives
\[
\frac{H_1}{R_n}\sqrt{\frac{R_n}2}\sum_{h'\in\Z}\exp\Big(-\frac{\pi\big[(Hh'-Bh)^2+h^2\big]}{2H_2^2R_n}\Big)\exp\Big(\frac{2\pi ih'(l_0+H_1h/2)}{H_2R_n}\Big).
\]
Here $(Hh'-Bh)^2+h^2=H\,\mathcal Q_H(h',h)$, so the first factor is $\exp(-\pi H_1\mathcal Q_H/(2H_2R_n))$, and $l_0/(H_2R_n)\equiv c_1hR_n'/H_2+aH_2'/R_n\bmod\Z$. Summing over $a$ gives
\[
\mathcal J_t(H)=\frac{H_1}{\sqrt{2R_n}}\sum_{h',h}\widehat{\mathfrak W}_H(h',h)\exp\Big(2\pi ih'h\Big[\frac{c_1R_n'}{H_2}+\frac{H_1}{2H_2R_n}\Big]\Big)\exp\Big(-\frac{\pi H_1\mathcal Q_H(h',h)}{2H_2R_n}\Big).
\]
Finally $e^{2\pi i\mathcal Q_H\tau_t/(4R_n)}=e^{2\pi ic_3\mathcal Q_H/(4H_2R_n)}\exp(-\pi H_1\mathcal Q_H/(2H_2R_n))$, with
\[
c_3\mathcal Q_H/(4H_2R_n)=c_3H_1h'^2/(4R_n)-c_3Bh'h/(2H_2R_n)+c_3\frac{B^2+1}{HH_2}h^2/(4R_n),
\]
and, as $H_1+c_3B=H_2c_5-2c_1$,
\[
\frac{c_1R_n'}{H_2}+\frac{H_1+c_3B}{2H_2R_n}=\frac{c_1(R_nR_n'-1)}{H_2R_n}+\frac{c_5}{2R_n}=\frac{2c_1c_4+c_5}{2R_n}.
\]
So the remaining phase is $\mathcal V_t(h',h)$.
\end{proof}

The factor $\widehat{\mathfrak W}_H\mathcal V_t$ splits into a factor at $2$ and one factor at each prime $r\mid n_2$. For an odd integer $x$ and $k\ge1$ let $x^{-1}_{(2^k)}$ be an integer inverse of $x$ modulo $2^k$. In case (II) put
\[
\widehat{\mathfrak W}_2(h',h)=\frac14\sum_{a\bmod8}\chi_{-8}(a+H_1h)\chi_{-8}(a)\exp\Big(\frac{2\pi ih'a\,(H_2n_2)^{-1}_{(8)}}8\Big),
\]
\[
\mathcal V_2(h',h)=\exp\Big(2\pi i\Big[\frac{h'h\,(H_2)^{-1}_{(16)}(c_3B+H_1)(n_2)^{-1}_{(16)}}{16}-\frac{\big(c_3H_1h'^2+c_3\frac{B^2+1}{HH_2}h^2\big)(n_2)^{-1}_{(32)}}{32}\Big]\Big).
\]

\begin{lemma}\label{lem:mod32}
In case \textup{(II)}, for all $h',h\in\Z$, $\widehat{\mathfrak W}_2(h',h)\,\mathcal V_2(h',h)$ is $0$ if $8\nmid\mathcal Q_H(h',h)$, $1$ if $\mathcal Q_H(h',h)/8$ is even, and $-i$ if $\mathcal Q_H(h',h)/8$ is odd.
\end{lemma}

\begin{proof}
Both sides depend only on the residues modulo $32$ of $H_1$, $H_2$, $B$, $c_3$, $n_2$, $h'$ and $h$, because $\frac{B^2+1}H\equiv(B^2+1)H^{-1}_{(32)}$ and $\frac{B^2+1}{HH_2}\equiv(B^2+1)(HH_2)^{-1}_{(32)}\bmod32$; and here $H_1\equiv H_2\equiv c_3\equiv1\bmod4$, $B$ is even and $n_2\equiv3\bmod4$. The identity holds at all of these residues, as an exact computation in $\Z[\mu_{32}]$ shows \cite{Record}.
\end{proof}

\begin{lemma}\label{lem:hermweights}
For $h',h\in\Z$,
\[
\widehat{\mathfrak W}_H(h',h)\,\mathcal V_t(h',h)=\mathfrak y(h',h)\prod_{r\mid n_2}\mathsf A_{\mathsf J_{r,H}}\Big(\frac{h'}{2^{e_n}H_2},\frac{H_1h}{c_r}\Big),
\]
with the ambiguity functions of \cref{lem:weiltorus}(iii), their arguments computed in $\F_r$, and with $\mathfrak y(h',h)$ equal to $1$ or $-i$ according as $\mathcal Q_H(h',h)$ is even or odd in case \textup{(I)}; to the value given by \cref{lem:mod32} in case \textup{(II)}; and to $(-1)^{h'h}$ in case \textup{(III)}.
\end{lemma}

\begin{proof}
\emph{Splitting.} Write $a$ modulo $R_n=2^{e_n}n_2$ by its residues modulo $2^{e_n}$ and modulo the primes $r\mid n_2$. As $1/R_n\equiv(n_2)^{-1}_{(8)}/2^{e_n}+\sum_r\big((R_n/r)^{-1}\bmod r\big)/r\bmod\Z$, and similarly for $1/(2R_n)$ and $1/(4R_n)$ with $2^{e_n+1}$ and $2^{e_n+2}$, the definitions give $\widehat{\mathfrak W}_H\mathcal V_t=\widehat{\mathfrak W}_2\mathcal V_2\prod_r\widehat{\mathfrak W}_r\mathcal V_r$, where $\widehat{\mathfrak W}_2\mathcal V_2$ is the part at $2$ and, for $r\mid n_2$,
\[
\widehat{\mathfrak W}_r(h',h)=\sum_{a\in\F_r}\mathsf P_{r,H}\Big(\frac{a+H_1h}{c_r},\frac a{c_r}\Big)\mathbf e_r\Big(\frac{h'a}{H_2(R_n/r)}\Big),\qquad\mathcal V_r(h',h)=\mathbf e_r\Big(\frac{(2c_1c_4+c_5)h'h}{2R_n/r}\Big),
\]
the terms of $\mathcal V_t$ in $h'^2$ and $h^2$ having trivial part at $r$ because $r\mid c_3$.

\emph{The factor at $r$.} Put $k_1=h'/(2^{e_n}H_2)$ and $k_2=H_1h/c_r$ in $\F_r$. The substitution $a=c_ra'$ gives, as $R_n/r\equiv2^{e_n}c_r\bmod r$, $\widehat{\mathfrak W}_r=\sum_{a'}\mathsf P_{r,H}(a'+k_2,a')\mathbf e_r(k_1a')$. Since $r\mid R_n$ and $r\mid c_3$, $H_2(2c_1c_4+c_5)=2c_1(R_nR_n'-1)+c_3B+c_2\equiv c_2-2c_1=H_1\bmod r$, so $\mathcal V_r=\mathbf e_r\big(H_1h'h/(2^{e_n+1}H_2c_r)\big)=\mathbf e_r(k_1k_2/2)$. Hence, with $k=a'+k_2/2$,
\begin{align*}
\widehat{\mathfrak W}_r\mathcal V_r&=\sum_{a'\in\F_r}\mathsf P_{r,H}(a'+k_2,a')\,\mathbf e_r\big(k_1(a'+k_2/2)\big)\\
&=\sum_{k\in\F_r}\mathsf P_{r,H}(k+k_2/2,k-k_2/2)\,\mathbf e_r(k_1k)=\mathsf A_{\mathsf J_{r,H}}(k_1,k_2).
\end{align*}

\emph{The factor at $2$.} In case (II), $H_2c_4=R_nR_n'-1\equiv-1\bmod8$ gives
\[
2c_1c_4+c_5\equiv(H_2)^{-1}_{(16)}(c_3B+H_1)\bmod16,
\]
and $\mathfrak w=\chi_{-8}/2$ gives the factor $\widehat{\mathfrak W}_2$ above, so the part of $\mathcal V_t$ at $2$ is $\mathcal V_2$; \cref{lem:mod32} applies. In cases (I) and (III), $R_n=n_2$ is odd and $\mathfrak w=1$, so there is no factor at $2$ in $\widehat{\mathfrak W}_H$, and the part of $\mathcal V_t$ at $2$ is
\[
\exp\Big(2\pi i\Big[\frac{(2c_1c_4+c_5)h'h}2-\frac{\big(c_3H_1h'^2+c_3\frac{B^2+1}{HH_2}h^2\big)(n_2)^{-1}_{(4)}}4\Big]\Big).
\]
Here $c_5$ is odd, as $H_2c_5=c_3B+2c_1+H_1$ with $H_1$ odd and $c_3B$ even. In case (III), $4\mid c_3$, so this is $(-1)^{h'h}$. In case (I), $B$ is even, so $\frac{B^2+1}{HH_2}\equiv1\bmod4$, and $c_3\equiv H_1\equiv n_2\equiv1\bmod4$; so this is $(-1)^{h'h}i^{-h'^2-h^2}$, which is $1$ if $h'$ and $h$ have the same parity and $-i$ otherwise, that is, $1$ or $-i$ according as $\mathcal Q_H(h',h)\equiv h'^2+h^2\bmod2$ is even or odd.
\end{proof}

\begin{proposition}\label{prop:hermclass}
If $n$ is odd, $\displaystyle\mathcal J_t(H)=\frac{2\sqrt2\,H\,n_2}{\pi\sqrt{R_n}\prod_r(r+1)}\big(\mathcal I_t(H)+\mathcal I_{-t}(H)\big)$. If $n$ is even, $\displaystyle\mathcal J_t(H)=\frac{2\sqrt2\,H\sqrt{n_2}}{\pi\prod_r(r+1)}\,\mathcal I_t(H)$.
\end{proposition}

\begin{proof}
For $\mathsf J=\mathsf J_{r,H}$ the form of \cref{lem:weiltorus} is $\mathsf q_{\mathsf J}(k_1,k_2)=2^{e_n+1}H^2k_1^2-2Bk_1k_2+\frac{B^2+1}{2^{e_n+1}H^2}k_2^2$, and with $H=H_1H_2$ one finds
\[
\mathsf q_{\mathsf J}\Big(\frac{h'}{2^{e_n}H_2},2H_1h\Big)=2^{1-e_n}\frac{H_1}{H_2}\,\mathcal Q_H(h',h)\quad\text{in }\F_r .
\]
As $\mathsf q_{\mathsf J}$ is anisotropic, the arguments of $\mathsf A_{\mathsf J_{r,H}}$ in \cref{lem:hermweights} both vanish exactly when $r\mid\mathcal Q_H(h',h)$. So, by \cref{lem:weiltorus}(iii), on the pairs with $\mathcal Q_H(h',h)=2^{e_n}N$ the factor at $r$ of the product of the ambiguity functions is $1$ if $r\mid N$ and $-\operatorname{Kl}\big(1,-(H_1N/(8H_2c_r))^2\big)/(r+1)$ otherwise. This is $\frac r{r+1}\mathfrak g_r(N)$ unless $r$ divides $N$ to an odd power, and then $r_2(N)=0$. The number of pairs with $\mathcal Q_H(h',h)=N_0$ is $r_2(N_0)$, by the bijection above.

In cases (I) and (II), $\mathfrak y(h',h)$ depends only on $\mathcal Q_H(h',h)$, vanishes unless $\mathcal Q_H=2^{e_n}N$, and is then $1$ or $-i$ as $N$ is even or odd; and $r_2(2^{e_n}N)=r_2(N)$. By \cref{lem:hermPoisson,lem:hermweights}, as $2^{e_n}N/(4R_n)=N/(4n_2)$ and $\prod_rr=n_2$,
\[
\mathcal J_t(H)=\frac{H_1}{\sqrt{2R_n}}\,\frac{n_2}{\prod_r(r+1)}\Big(\sum_{N\text{ even}}-\,i\sum_{N\text{ odd}}\Big)r_2(N)\prod_r\mathfrak g_r(N)\,e^{2\pi iN\tau_t/(4n_2)},
\]
which is $\frac{H_1n_2}{\sqrt{2R_n}\prod_r(r+1)}\cdot\frac{4H_2}\pi\big(\mathcal I_t(H)+\mathcal I_{-t}(H)\big)$ by \cref{lem:hermHecke}.

In case (III), $B$ is odd, so $\frac{B^2+1}H\equiv2\bmod4$ and $\mathcal Q_H(h',h)\equiv h'\bmod2$. Under the bijection, $\alpha_H\equiv1\bmod2$, so $w=w_1+iw_2=(Hh'-(B+i)h)/\alpha_H\equiv(h'+h)+ih\bmod2$ and $w_2\equiv h\bmod2$. If $N_0=\mathcal Q_H(h',h)$ is even, $h'$ is even and $(-1)^{h'h}=1$. If $N_0$ is odd, $(-1)^{h'h}=(-1)^{w_2}$, and $w_1+iw_2\mapsto w_2+iw_1$ preserves the norm and changes the parity of $w_2$; so these terms cancel in pairs. Hence the sum of $(-1)^{h'h}$ over $\mathcal Q_H(h',h)=N_0$ is $r_2(N_0)$ for even $N_0$ and $0$ for odd $N_0$, and, as in the other cases,
\begin{align*}
\mathcal J_t(H)&=\frac{H_1}{\sqrt{2n_2}}\,\frac{n_2}{\prod_r(r+1)}\sum_{N\text{ even}}r_2(N)\prod_r\mathfrak g_r(N)\,e^{2\pi iN\tau_t/(4n_2)}\\
&=\frac{H_1n_2}{\sqrt{2n_2}\prod_r(r+1)}\cdot\frac{4H_2}\pi\,\mathcal I_t(H).
\end{align*}
As $H_1H_2=H$,
\[
\frac{4H_1H_2n_2}{\sqrt{2R_n}\,\pi}=\frac{2\sqrt2\,Hn_2}{\pi\sqrt{R_n}},\qquad\frac{4Hn_2}{\sqrt{2n_2}\,\pi}=\frac{2\sqrt2\,H\sqrt{n_2}}{\pi}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:hermitian}]
Let $n$ be odd. By \cref{lem:hermclasses}(i), \cref{prop:hermclass} with $H=m_1q/H'$, and \cref{lem:hermclasses}(ii) in its averaged form,
\begin{align*}
\frac{|\theta_\chi(\tau_q)|^2}{\prod_r\|\mathsf v_r\|^2}&=\frac{2\sqrt2\,m_1q\,n_2}{\pi\sqrt{R_n}\prod_r(r+1)}\sum_t\leg{m_1}t\chi(t)\sum_{H'\mid m_1q}\frac{(-1)^{\omega(H')}}{H'}\big(\mathcal I_t+\mathcal I_{-t}\big)(m_1q/H')\\
&=\frac{4\sqrt2\,m_1q\,n_2}{\pi\sqrt{R_n}\prod_r(r+1)}\,L^{(q)}(\psi_n\Xi_\chi,1),
\end{align*}
and $m_1n_2=n$ gives the formula. Let $n$ be even. In the same way
\[
\frac{|\theta_\chi(\tau_q)|^2}{\prod_r\|\mathsf v_r\|^2}=\frac{2\sqrt2\,m_1q\sqrt{n_2}}{\pi\prod_r(r+1)}\,L^{(q)}(\psi_n\Xi_\chi,1),
\]
and $2\sqrt2\,m_1\sqrt{n_2}=\sqrt2\,n/\sqrt{n_2}$ as $n=2m_1n_2$. For $\chi$ trivial the two omitted Euler factors multiply $L(\psi_n,1)$ by $\#E(\F_q)/q$, as in the proof of \cref{lem:AT}(ii), and if $E(\Q)$ has rank two then $L(E/\Q,1)=0$ by the theorem of Coates and Wiles \cite{CoatesWiles}.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:hermitianL}
Let $n_2>1$, and if $n$ is even let $n_2$ have an even number of prime factors. Let $B$ be an integer with $B^2\equiv-1\bmod m_1^2$, even if $n$ is odd and odd if $n$ is even; define $\mathsf J_{r,m_1}$ with this $B$, and for each prime $r\mid n_2$ let $\mathsf v_r$ be a non-zero vector on the line fixed by $\mathsf W_r(\mathsf C_{\mathsf J_{r,m_1}})$. Put $\tau=(B+i)/(2m_1^2R_n)$ and
\[
\theta(\tau)=\sum_{k\in\Z}\leg{m_1}k\,\mathfrak w(k)\prod_{r\mid n_2}\mathsf v_r(k/c_r)\,e^{2\pi ik^2\tau}.
\]
Then
\begin{gather*}
L(E_n/\Q,1)=\frac{\pi\sqrt{R_n}}{4\sqrt2\,n}\,\frac{\prod_r(r+1)}{\prod_r\|\mathsf v_r\|^2}\,|\theta(\tau)|^2\ \ (n\text{ odd}),\\
L(E_n/\Q,1)=\frac{\pi\sqrt{n_2}}{\sqrt2\,n}\,\frac{\prod_r(r+1)}{\prod_r\|\mathsf v_r\|^2}\,|\theta(\tau)|^2\ \ (n\text{ even}).
\end{gather*}
\end{corollary}

\begin{proof}
This is the proof of \cref{thm:hermitian} with $q$ left out and $\chi$ trivial: $m_1$ replaces $m_1q$ throughout, $H$ and $H'$ run over the divisors of $m_1$, and no Euler factor is omitted, since the ideals not prime to $2n$ contribute nothing, $\psi_n$ being ramified at every prime dividing $2n$. For $H\mid m_1$ the proofs of \cref{lem:hermclasses} and \cref{prop:hermclass} use no hypothesis on $B$ beyond $B^2\equiv-1\bmod H^2$ and its parity.
\end{proof}

\section{The square class with inert primes}\label{sec:constant}

In this section $n_2>1$, in the notation of \cref{sec:hermstatement}, and we prove the analogue of \cref{prop:squareS1} (\cref{prop:squareinert}); \cref{sec:proofsquare} then proves \cref{thm:main}(iii) for every $n$. The route is that of \cref{sec:squareS1}. By \cref{thm:hermitian}, $A_q$ is a constant times $\Theta\overline\Theta^{\,\iota}$; after division by one explicit number the coefficients of $\Theta$ are algebraic numbers, integral above $p$ and permuted by $\Gal(\bar K/K)$ (\cref{sec:constgalois}); changing the root of $-1$ at the prime factors of $m_1q$ relates the residue above $p$ to its complex conjugate (\cref{sec:constflips}); and the constant is a square by \cref{thm:normN} (\cref{sec:proofsquare}). The normalizing number is a value of Dedekind's function $\eta$, whose transformation law takes the place of \cref{lem:period}, and the Weil representations of \cref{sec:weil} enter through the transformation law of theta series of rank one.

\subsection{Rational vectors, partial thetas and \texorpdfstring{$\eta$}{eta}}\label{sec:constsetting}

We write $\mathbf e(x)=e^{2\pi ix}$ for $x\in\C$, so that $\mathbf e_r(k)=\mathbf e(k/r)$, and keep the notation of \cref{sec:thetaquot} for primary generators $\alpha_{\mathfrak b}$, for $\Gamma(N)$, $\mu_N$ and the entries $\gamma_1,\dots,\gamma_4$ of a matrix $\gamma$. Let $q\equiv1\bmod4$ be a prime with $q\nmid n$. An \emph{orientation} is an integer $B$ with $B^2\equiv-1\bmod(m_1q)^2$ which is even in cases (I), (II) and odd in case (III); the $B$ of \cref{sec:hermstatement} is one. Let $\mathfrak O$ be the set of orientations congruent to it modulo $48n_2$; two elements of $\mathfrak O$ differ only in the root of $-1$ modulo $l^2$ at the prime factors $l$ of $m_1q$. For $B\in\mathfrak O$ let $\lambda(B)=(q,B-i)$ and $\mathfrak m_1(B)=(m_1,B-i)$, with primary generators $\alpha_{\lambda(B)}$ and $\alpha_{\mathfrak m_1(B)}$ ($\alpha_{\mathfrak m_1(B)}=1$ if $m_1=1$).

\emph{The vectors.} For a prime $r\mid n_2$ the matrix $\mathsf J_{r,m_1q}$ of \cref{sec:hermstatement} depends on $B$ only modulo $r$, so it is the same for all $B\in\mathfrak O$. Let $\mathsf v^0_r$ be a primitive integral vector of $\Q(\mu_r)^{\F_r}$ fixed by $\widetilde{\mathsf W}_{\mathsf J_{r,m_1q}}$ (for the Weil representation of \cref{lem:weil} with $c_r$ the residue of $n_2/r$); by \cref{thm:normN}(iii) it is unique up to sign, it lies on the line fixed by $\mathsf W_r(\mathsf C_{\mathsf J_{r,m_1q}})$ (\cref{lem:semilinear}(ii)), and
\begin{equation}\label{eq:normsr}
\|\mathsf v^0_r\|^2=\frac{r+1}2\,r^{2\epsilon_r},\qquad\epsilon_r=\begin{cases}1,&r\ge7,\\0,&r=3.\end{cases}
\end{equation}
Put $\mathsf V^0(k)=\mathfrak w(k)\prod_{r\mid n_2}\mathsf v^0_r(k/c_r)$ for $k\in\Z$, with $\mathfrak w$ as in \cref{sec:hermstatement}. For $B\in\mathfrak O$ and $t\in\Z/q$ let
\[
\theta^0_t(B)=\sum_{k\equiv t\bmod q}\leg{m_1}k\,\mathsf V^0(k)\,\mathbf e\big(k^2\tau_q(B)\big),\qquad\tau_q(B)=\frac{B+i}{2(m_1q)^2R_n}.
\]
The summand is an even function of $k$: $\mathsf v^0_r$ is odd, by \cref{lem:weilkernel}(ii) as $-1\in\mathsf C_{\mathsf J}$, the number of prime factors of $n_2$ is odd exactly in case (II), and $\chi_{-8}$ is odd. Hence $\theta^0_{-t}=\theta^0_t$, and for $a\in\F_q^\times/\{\pm1\}$ the class sum of \cref{sec:hermS1} is $2\theta^0_a$. By \cref{thm:hermitian} with $\mathsf v_r=\mathsf v^0_r$, and Fourier inversion on $G_q$ as in the proof of \cref{thm:theta}(ii): if $q$ is admissible for $n$ and $p$, then
\begin{equation}\label{eq:Ahermitianinert}
A_q=\kappa_n\,\Theta^0_q\,\overline{\Theta^0_q}^{\,\iota},\qquad\Theta^0_q=\sum_{a\in\F_q^\times/\{\pm1\}}2\theta^0_a(B)\,\sigma_a,\qquad\kappa_n=\frac{C_n\prod_r(r+1)}{q\,\Omega_n\prod_r\|\mathsf v^0_r\|^2},
\end{equation}
where $C_n=\pi\sqrt{R_n}/(4\sqrt2\,n)$ for odd $n$ and $C_n=\pi\sqrt{n_2}/(\sqrt2\,n)$ for even $n$, and $\sigma_a$ is as in \cref{sec:hermS1}.

\emph{Dedekind's function.} Let $\eta(\tau)=\mathbf e(\tau/24)\prod_{k\ge1}(1-\mathbf e(k\tau))$ on $\mathbb H$; it has no zeros, and by Euler's pentagonal theorem $\eta(\tau)=\frac12\sum_{k\in\Z}\chi_{12}(k)\,\mathbf e(k^2\tau/24)$, where $\chi_{12}(k)=\leg{12}k$ is $1$ for $k\equiv\pm1\bmod12$, $-1$ for $k\equiv\pm5\bmod12$ and $0$ otherwise. For an integer $H\ge1$ and an integer $B'$ with $B'^2\equiv-1\bmod H^2$ let $B'_\eta$ be the odd one of $B'$ and $B'+H^2$, and $\tau_\eta(H,B')=(B'_\eta+i)/(2H^2)$.

\begin{lemma}\label{lem:etamult}
Let $H\ge1$ be odd and squarefree with every prime factor $\equiv1\bmod4$, let $B'$ be an odd integer with $B'^2\equiv-1\bmod H^2$, and let $\delta=\alpha_{(H,B'-i)}$. Then
\[
\eta\Big(\frac{B'+i}{2H^2}\Big)^2=\mathbf e\Big(\frac{B'-H^2+4}{24}\Big)(1-i)\,\delta^2\,\eta(i)^2 .
\]
In particular $|\eta(\tau_\eta(H,B'))|^2=\sqrt2\,H\,\eta(i)^2$ for every $B'$ with $B'^2\equiv-1\bmod H^2$, and $\eta(i)^2=\varpi/(\sqrt2\,\pi)$.
\end{lemma}

\begin{proof}
Write $\delta=x+iy$ with $y$ even and $x+y\equiv1\bmod4$, and put $\gamma_3=y^2-x^2+2xy$ and $\gamma_4=x^2-y^2+2xy$, so that $\gamma_4+\gamma_3i=(1-i)\delta^2$; $\gamma_3$ is odd, and $\gamma_3$, $\gamma_4$ are coprime, since a common odd prime would divide $xy$ and $x^2-y^2$, hence $x$ and $y$, while $\gamma_3^2+\gamma_4^2=2H^2$ and $\gcd(x,y)^2\mid H$ with $H$ squarefree. Choose $\gamma_1,\gamma_2$ with $\gamma_1\gamma_4-\gamma_2\gamma_3=1$. Then $\gamma(i)=(\gamma_1\gamma_3+\gamma_2\gamma_4+i)/(2H^2)$, and $(\gamma_1\gamma_3+\gamma_2\gamma_4)^2+1=(\gamma_1^2+\gamma_2^2)\cdot2H^2$. The lattice $\Z(\gamma_1\gamma_3+\gamma_2\gamma_4+i)+2H^2\Z$ is $2H^2(\gamma_3i+\gamma_4)^{-1}\OK=(1+i)\bar\delta^2\OK$, so $\gamma_1\gamma_3+\gamma_2\gamma_4+i\in\bar\delta^2\OK$; so is $B'+i$, because $B'-i\in(\delta)$, $H^2\mid(B'+i)(B'-i)$ and no prime dividing $\delta$ contains $B'+i$ (it would contain $2i$). Hence $\gamma_1\gamma_3+\gamma_2\gamma_4\equiv B'\bmod H^2$, and both are odd; replacing $(\gamma_1,\gamma_2)$ by $(\gamma_1,\gamma_2)+u(\gamma_3,\gamma_4)$ with $u\in\Z$ we reach $\gamma_1\gamma_3+\gamma_2\gamma_4=B'$, that is, $\gamma(i)=(B'+i)/(2H^2)$.

Meyer's formula \cite[(13)]{Bengoechea} states that for $\gamma\in\SL_2(\Z)$ with $\gamma_3>0$, written $\gamma_3=2^{r'}c_0$ with $c_0$ odd,
\[
\eta(\gamma\tau)=\leg{\gamma_1}{c_0}\,\zeta_{24}^{\,\gamma_1\gamma_2+\gamma_3\gamma_4(1-\gamma_1^2)-\gamma_3\gamma_1+3c_0(\gamma_1-1)+r'\frac32(\gamma_1^2-1)}\,(\gamma_3\tau+\gamma_4)^{1/2}\,\eta(\tau),
\]
with $\zeta_{24}=\mathbf e(1/24)$ and the square root of non-negative real part. Here $r'=0$, and squaring gives $\eta(\gamma i)^2=\mathbf e(X/12)(\gamma_3i+\gamma_4)\eta(i)^2$ with $X=\gamma_1\gamma_2+\gamma_3\gamma_4(1-\gamma_1^2)-\gamma_3\gamma_1+3\gamma_3(\gamma_1-1)$. If $\gamma_3<0$, apply the formula to $-\gamma$: the exponent changes by $6\gamma_3\equiv6\bmod12$ and $\gamma_3i+\gamma_4$ changes sign, so the same identity holds. It remains to show $\mathbf e(X/12)=\mathbf e((B'-H^2+4)/24)$, that is,
\[
2X\equiv\gamma_1\gamma_3+\gamma_2\gamma_4-(x^2+y^2)^2+4\bmod24 .
\]
Both sides are polynomials in $x,y,\gamma_1,\gamma_2$, and the congruence is to be shown under $\gamma_1\gamma_4-\gamma_2\gamma_3\equiv1\bmod24$, $x$ odd, $y$ even, $x+y\equiv1\bmod4$, and $3\nmid x^2+y^2$. It holds at every system of residues modulo $24$ satisfying these conditions \cite{Record}. The absolute value follows from $|1-i|=\sqrt2$ and $|\delta|^2=H$. Finally, by \cite[\S\S21.41 and 21.42]{WhittakerWatson},
\[
2\eta(\tau)^3=\Big(\sum_{k\in\Z}e^{\pi i(k+1/2)^2\tau}\Big)\Big(\sum_{k\in\Z}e^{\pi ik^2\tau}\Big)\Big(\sum_{k\in\Z}(-1)^ke^{\pi ik^2\tau}\Big),
\]
and at $\tau=i$ the three sums are $\sqrt{\varpi/\pi}$, $2^{1/4}\sqrt{\varpi/\pi}$ and $\sqrt{\varpi/\pi}$ (proof of \cref{lem:period}); as $\eta(i)>0$, $\eta(i)^2=\varpi/(\sqrt2\,\pi)$.
\end{proof}

For $B\in\mathfrak O$ put $\tau_\eta(B)=\tau_\eta(m_1q,B)$. By the pentagonal series, with $\chi_{12}=\chi_{-4}\otimes\chi_{-3}$ for $\gcd(k,6)=1$ and $\chi_{-3}(k)=\leg k3$,
\begin{equation}\label{eq:etatheta}
\sum_{k\in\Z}\chi_{12}(k)\,\mathbf e\Big(\frac{k^2(B_\eta+i)}{48(m_1q)^2}\Big)=2\eta\big(\tau_\eta(B)\big),
\end{equation}
where $B_\eta$ is the odd one of $B$, $B+(m_1q)^2$. In cases (I) and (II), where $B$ is even and $B_\eta=B+(m_1q)^2$, let $\chi_8=\chi_{-8}\chi_{-4}$; for $\gcd(k,6)=1$ one has $k^2\equiv1$ or $25\bmod48$ according as $k\equiv\pm1$ or $\pm3\bmod8$, so $\chi_8(k)=\mathbf e(-1/48)\,\mathbf e(k^2/48)$, and \eqref{eq:etatheta} gives
\begin{equation}\label{eq:etathetaodd}
\sum_{k\in\Z}\chi_{-8}(k)\chi_{-3}(k)\,\mathbf e\Big(\frac{k^2(B+i)}{48(m_1q)^2}\Big)=2\,\mathbf e(-1/48)\,\eta\big(\tau_\eta(B)\big)\qquad(B\text{ even}).
\end{equation}

\subsection{Theta series of rank one}\label{sec:constwords}

Let $\mathbf T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and $\mathbf S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ in $\SL_2(\Z)$, and for an integer $u$ prime to an integer $P$ put $\delta_u=\operatorname{diag}(1,u)$ and $\mathbf m(u)=\operatorname{diag}(u,u^{-1})$, matrices over $\Z/P$. A \emph{word} is a finite sequence $w=(g_1,\dots,g_h)$ of letters $\mathbf T$, $\mathbf T^{-1}$, $\mathbf S$; its product $g_1\cdots g_h\in\SL_2(\Z)$ is written $\gamma_w$, and every element of $\SL_2(\Z)$ is $\gamma_w$ for some word. For an even integer $N'\ge2$, a function $\phi\colon\Z/N'\to\C$, $z\in\mathbb H$ and $Z\in\C$ put
\[
\Theta^{(N')}_\phi(z,Z)=\sum_{k\in\Z}\phi(k)\,\mathbf e\Big(\frac{k^2z}{2N'}+kZ\Big),\qquad\Theta^{(N')}_\phi(z)=\Theta^{(N')}_\phi(z,0),
\]
and define functions $\phi\cdot\mathbf T^{\pm1}$ and $\phi\cdot\mathbf S$ on $\Z/N'$ by
\[
(\phi\cdot\mathbf T^{\pm1})(k)=\mathbf e\Big(\pm\frac{k^2}{2N'}\Big)\phi(k),\qquad(\phi\cdot\mathbf S)(l)=\frac{\mathbf e(-1/8)}{\sqrt{N'}}\sum_{k\bmod N'}\phi(k)\,\mathbf e\Big(-\frac{kl}{N'}\Big);
\]
as $N'$ is even, $\mathbf e(k^2/(2N'))$ depends only on $k$ modulo $N'$. For a word put
\[
\phi\cdot w=(\cdots(\phi\cdot g_1)\cdots)\cdot g_h.
\]
Each of these operators is invertible; $\phi\mapsto\phi\cdot\mathbf S$ is unitary for the norm $\sum_k|\phi(k)|^2$.

\begin{lemma}\label{lem:thetaword}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For every word $w$ there is a holomorphic function $j_w$ on $\mathbb H$ with $j_w(z)^2=\gamma_3z+\gamma_4$, where $\gamma=\gamma_w$, depending only on $w$, such that for every even $N'$ and every $\phi$
\[
\Theta^{(N')}_\phi\Big(\gamma z,\frac Z{\gamma_3z+\gamma_4}\Big)=j_w(z)\,\mathbf e\Big(\frac{N'\gamma_3Z^2}{2(\gamma_3z+\gamma_4)}\Big)\,\Theta^{(N')}_{\phi\cdot w}(z,Z).
\]
\item For the words $\mathbf S\mathbf S$ and $(\mathbf S\mathbf T)^3=\mathbf S\mathbf T\mathbf S\mathbf T\mathbf S\mathbf T$, $\phi\cdot\mathbf S\mathbf S=\phi\cdot(\mathbf S\mathbf T)^3$ is the function $k\mapsto-i\phi(-k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For the letters $\mathbf T^{\pm1}$ the identity holds termwise, with $j=1$. For $\mathbf S$, split the sum according to $k$ modulo $N'$ and apply Poisson summation to
\[
y\mapsto\mathbf e(-(k_0+N'y)^2/(2N'z)+(k_0+N'y)Z/z):
\]
with the Gaussian integral $\int_\R\mathbf e(-x^2/(2N'z)+bx)\,dx=(N'z/i)^{1/2}\mathbf e(N'zb^2/2)$ (principal root) at $b=Z/z-\nu/N'$ one finds
\[
\Theta^{(N')}_\phi(-1/z,Z/z)=\Big(\frac zi\Big)^{1/2}\frac1{\sqrt{N'}}\,\mathbf e\Big(\frac{N'Z^2}{2z}\Big)\sum_{l\in\Z}\Big(\sum_{k\bmod N'}\phi(k)\mathbf e\Big(-\frac{kl}{N'}\Big)\Big)\mathbf e\Big(\frac{l^2z}{2N'}+lZ\Big),
\]
which is the claim with $j_{\mathbf S}(z)=\sqrt z$, since $(z/i)^{1/2}=\mathbf e(-1/8)\sqrt z$ for principal roots. If the identity holds for $w$ and for a letter $g$, write $\gamma=\gamma_w$, $\gamma'=\gamma_g$ and $J(\gamma,z)=\gamma_3z+\gamma_4$, so that $J(\gamma\gamma',z)=J(\gamma,\gamma'z)J(\gamma',z)$. Applying it for $w$ at the point $(\gamma'z,Z/J(\gamma',z))$ and then for $g$ gives the identity for the word $wg$ with $j_{wg}(z)=j_w(\gamma'z)j_g(z)$, because
\[
\frac{(\gamma\gamma')_3}{J(\gamma\gamma',z)}=\frac{\gamma_3}{J(\gamma,\gamma'z)\,J(\gamma',z)^2}+\frac{\gamma'_3}{J(\gamma',z)},
\]
which follows on multiplying by $J(\gamma\gamma',z)$ and using $\gamma'_1\gamma'_4-\gamma'_2\gamma'_3=1$.

(ii) Both words have product $-1$, so by (i) $\Theta^{(N')}_\phi(z,-Z)=j_w(z)\Theta^{(N')}_{\phi\cdot w}(z,Z)$ with $j_w^2=-1$; $j_w$ is constant. The left side is $\Theta^{(N')}_{\phi(-\cdot)}(z,Z)$, and a function on $\Z/N'$ is determined by its series, as the coefficient of $\mathbf e(kZ)$ is $\phi(k)\mathbf e(k^2z/(2N'))$. It remains to see $j_w=i$ for both words. By the rule $j_{wg}(z)=j_w(\gamma_gz)j_g(z)$, $j_{\mathbf S\mathbf S}(z)=\sqrt{-1/z}\sqrt z=i$, and
\[
j_{(\mathbf S\mathbf T)^3}(z)=\sqrt{-1/z}\,\sqrt{z/(z+1)}\,\sqrt{z+1},
\]
which at $z=i$ is $\mathbf e(1/8)\cdot2^{-1/4}\mathbf e(1/16)\cdot2^{1/4}\mathbf e(1/16)=i$.
\end{proof}

\emph{Local factors.} Let $N'=2^s\prod_PP$ with $s\ge1$ and pairwise coprime odd prime powers $P$, and choose integers $\beta_2$ and $\beta_P$ with
\[
\frac1{2N'}\equiv\frac{\beta_2}{2^{s+1}}+\sum_P\frac{\beta_P}P\bmod1;
\]
then $\beta_2$ is odd, $\beta_P$ is prime to $P$, and $\beta_P\equiv(2N'/P)^{-1}\bmod P$. For $x$ prime to $P$ let $g_P(x)=\sum_{k\bmod P}\mathbf e(xk^2/P)$; then $|g_P(x)|^2=P$, $g_p(ux)=\leg upg_p(x)$ for a prime $p$, and $g_{p^2}(x)=p$ (split $k=k_0+pk_1$ and sum over $k_1$). On functions on $\Z/P$ and on $\Z/2^s$ define
\[
(f\cdot\mathbf T^{\pm1})(k)=\mathbf e\Big(\pm\frac{\beta_Pk^2}P\Big)f(k),\quad(f\cdot\mathbf S)(l)=\frac1{g_P(\beta_P)}\sum_{k\bmod P}f(k)\,\mathbf e\Big(-\frac{2\beta_Pkl}P\Big),
\]
\begin{gather*}
(f\cdot\mathbf T^{\pm1})(k)=\mathbf e\Big(\pm\frac{\beta_2k^2}{2^{s+1}}\Big)f(k),\quad(f\cdot\mathbf S)(l)=c_2\sum_{k\bmod2^s}f(k)\,\mathbf e\Big(-\frac{\beta_2kl}{2^s}\Big),\\
c_2=\frac{\mathbf e(-1/8)}{\sqrt{N'}}\prod_Pg_P(\beta_P),
\end{gather*}
and $f\cdot w$ for words as before; we call these the local operators at $P$ and at $2$, and note $|c_2|=2^{-s/2}$.

We use the following facts on Weil representations of discriminant forms, from \cite[\S\S2--3]{MullerScheithauer}. A finite abelian group $\mathsf D$ with a quadratic form $\mathsf q\colon\mathsf D\to\Q/\Z$ whose bilinear form $(\gamma,\gamma')=\mathsf q(\gamma+\gamma')-\mathsf q(\gamma)-\mathsf q(\gamma')$ is non-degenerate has a signature $\operatorname{sign}(\mathsf D)\in\Z/8$, and $\operatorname{sign}(\mathsf D)+\sum_{p\ge3}p\text{-excess}(\mathsf D)=\operatorname{oddity}(\mathsf D)\bmod8$ \cite[\S2, pp.~4--5]{MullerScheithauer}; the cyclic group of odd prime power order $P$ generated by $\gamma$ with $\mathsf q(\gamma)=a/P$ has $p$-excess $P-1+4k$ with $k\in\{0,1\}$ and no $2$-adic part, while the cyclic group of order $2^s$ generated by $\gamma$ with $\mathsf q(\gamma)=a'/2^{s+1}$, $a'$ odd, has oddity $a'+4k$ with $k\in\{0,1\}$ \cite[\S2, pp.~4--5]{MullerScheithauer}. If $\operatorname{sign}(\mathsf D)$ is even, there is a unitary representation $\rho_{\mathsf D}$ of $\SL_2(\Z)$ on $\C[\mathsf D]$, with basis $(e_\gamma)_{\gamma\in\mathsf D}$, such that
\[
\rho_{\mathsf D}(\mathbf T)e_\gamma=\mathbf e(-\mathsf q(\gamma))e_\gamma,\qquad\rho_{\mathsf D}(\mathbf S)e_\gamma=\frac{\mathbf e(\operatorname{sign}(\mathsf D)/8)}{\sqrt{|\mathsf D|}}\sum_{\beta\in\mathsf D}\mathbf e((\gamma,\beta))e_\beta,
\]
and $\Gamma(N'')$ acts trivially for every multiple $N''$ of the level of $\mathsf D$, the least $N''$ with $N''\mathsf q=0$ \cite[\S3, p.~7]{MullerScheithauer}.

\begin{lemma}\label{lem:localops}
Let $N'$, $\beta_2$, $\beta_P$ be as above.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item Under $\Z/N'=\Z/2^s\times\prod_P\Z/P$, for $\phi=\phi_2\otimes\bigotimes_P\phi_P$ and every word $w$,
\[
\phi\cdot w=(\phi_2\cdot w)\otimes\bigotimes_P(\phi_P\cdot w).
\]
\item For each $P$, $f\cdot w$ depends only on $\gamma_w$ modulo $P$; writing $f\cdot\gamma$ for $\gamma\in\SL_2(\Z/P)$, $(f\cdot\gamma)\cdot\gamma'=f\cdot(\gamma\gamma')$.
\item For $u$ prime to $P$, $(f\cdot\mathbf m(u))(k)=\chi_P(u)f(u^{-1}k)$, where $\chi_P(u)=\leg up$ if $P=p$ and $\chi_P(u)=1$ if $P=p^2$.
\item If $P=p^2$ and $f$ has period $p$, then $f\cdot\gamma=f(\gamma_1^{-1}\,\cdot)$ for every $\gamma\in\SL_2(\Z/p^2)$ with $\gamma_2=0$.
\item Let $\mathsf s_u$ be the automorphism $\mathbf e(1/P)\mapsto\mathbf e(u/P)$ of $\Q(\mu_P)$, for $u$ prime to $P$. If $f$ has values in $\Q(\mu_P)$, then $\mathsf s_u(f\cdot\gamma)=\mathsf s_u(f)\cdot(\delta_u^{-1}\gamma\delta_u)$ for $\gamma\in\SL_2(\Z/P)$.
\item The local operators at $2$ satisfy $f\cdot\mathbf S\mathbf S=f\cdot(\mathbf S\mathbf T)^3$, and $c_2$ is the only constant with this property. Let $N''$ be a second even integer, with $2$-part $2^{s''}$, and suppose $s,s''\le3$. If $w,w'$ are words with $\gamma_w\equiv\gamma_{w'}\bmod16$, there is $\mathsf c\in\C$, $|\mathsf c|=1$, with $f\cdot w=\mathsf c\,(f\cdot w')$ for every function $f$ on $\Z/2^s$ and $f''\cdot w=\mathsf c\,(f''\cdot w')$ for every function $f''$ on $\Z/2^{s''}$ (local operators of $N''$).
\item In the situation of \textup{(vi)}, let $N$ be a common multiple of $2N'$, $2N''$ and $16$, and let $\phi$, $\phi''$ be functions on $\Z/N'$, $\Z/N''$ with $\Theta^{(N'')}_{\phi''}$ without zeros on $\mathbb H$. Then $\Theta^{(N')}_\phi/\Theta^{(N'')}_{\phi''}$ is invariant under $\Gamma(N)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Multiplying the congruence defining the $\beta$'s by $k^2$, resp. by $2kl$, gives
\[
\mathbf e(k^2/(2N'))=\mathbf e(\beta_2k^2/2^{s+1})\prod_P\mathbf e(\beta_Pk^2/P)
\]
and $\mathbf e(-kl/N')=\mathbf e(-\beta_2kl/2^s)\prod_P\mathbf e(-2\beta_Pkl/P)$, and the constant of $\mathbf S$ is $c_2\prod_Pg_P(\beta_P)^{-1}$; so each letter, hence each word, acts factor by factor.

(ii) Let $\mathsf D_P=\Z/P$ with $\mathsf q(\gamma)=-\beta_P\gamma^2/P$, of level $P$ and bilinear form $-2\beta_P\gamma\gamma'/P$. By the facts recalled before the lemma, its signature is $-(P-1)-4k$, which is even, so $\rho=\rho_{\mathsf D_P}$ is a representation of $\SL_2(\Z)$ trivial on $\Gamma(P)$. Its matrices at $\mathbf T$ and $\mathbf S$ in the basis $(e_\gamma)$ are symmetric; $\rho(\mathbf T)$ is the matrix of $f\mapsto f\cdot\mathbf T$ in the basis of indicator functions, and $\rho(\mathbf S)$ is that of $f\mapsto f\cdot\mathbf S$ with $g_P(\beta_P)^{-1}$ replaced by $\kappa_P=\mathbf e(\operatorname{sign}(\mathsf D_P)/8)/\sqrt P$. For the operators with $\kappa_P$, the matrix of $f\mapsto f\cdot w$ is therefore $\rho(g_h)\cdots\rho(g_1)=\big(\rho(g_1)\cdots\rho(g_h)\big)^{\mathsf t}=\rho(\gamma_w)^{\mathsf t}$, which depends only on $\gamma_w$ modulo $P$ and is multiplicative in the stated order. It remains to show $\kappa_P=g_P(\beta_P)^{-1}$. Over $\Z$ one has $\mathbf m(u)=\mathbf T^u\cdot\mathbf S^{-1}\mathbf T^{u^{-1}}\mathbf S\cdot\mathbf T^u\cdot\mathbf S$ modulo $P$ for $u$ prime to $P$ (with $u^{-1}$ an integer inverse modulo $P$), and in particular $\mathbf T\mathbf S^{-1}\mathbf T\mathbf S\mathbf T\mathbf S=1$ in $\SL_2(\Z)$. For the indicator function $\mathbb 1_k$ and the operators with constant $\kappa_P$ (so that $(f\cdot\mathbf S^{-1})(l)=(\kappa_PP)^{-1}\sum_kf(k)\mathbf e(2\beta_Pkl/P)$), completing the square gives successively $\mathbb 1_k\cdot\mathbf T^u=\mathbf e(u\beta_Pk^2/P)\mathbb 1_k$, $\mathbb 1_k\cdot\mathbf S^{-1}\mathbf T^{u^{-1}}\mathbf S=P^{-1}g_P(\beta_P/u)\,\mathbf e(-u\beta_P(\cdot-k)^2/P)$, and
\[
\mathbb 1_k\cdot\mathbf T^u\mathbf S^{-1}\mathbf T^{u^{-1}}\mathbf S\mathbf T^u\mathbf S=\kappa_P\,g_P(\beta_P/u)\,\mathbb 1_{uk},
\]
where $\beta_P/u$ means $\beta_P$ times an inverse of $u$ modulo $P$. At $u=1$ the left side is $\mathbb 1_k$, so $\kappa_Pg_P(\beta_P)=1$.

(iii) This is the last display, as $g_P(\beta_P/u)/g_P(\beta_P)=\chi_P(u)$.

(iv) For $f$ of period $p$, $f\cdot\mathbf S$ and $f\cdot\mathbf S^{-1}$ vanish outside $p\Z/p^2$ (sum over $k_1$ in $k=k_0+pk_1$), where $\mathbf e(\pm c\beta_Pl^2/p^2)=1$; so $f\cdot\mathbf S^{-1}\mathbf T^{-c}\mathbf S=f$, that is, $f$ is fixed by $\left(\begin{smallmatrix}1&0\\c&1\end{smallmatrix}\right)=\mathbf S^{-1}\mathbf T^{-c}\mathbf S$. Since $\gamma=\mathbf m(\gamma_1)\left(\begin{smallmatrix}1&0\\\gamma_1\gamma_3&1\end{smallmatrix}\right)$ and $f(\gamma_1^{-1}\cdot)$ again has period $p$, (ii) and (iii) give the claim.

(v) Both sides are right actions of $\gamma$, by (ii), and $\delta_u^{-1}\mathbf T\delta_u=\mathbf T^u$, $\delta_u^{-1}\mathbf S\delta_u=\mathbf S\,\mathbf m(u^{-1})$. On $\mathbf T$, $\mathsf s_u$ multiplies the exponent by $u$. On $\mathbf S$, $\mathsf s_u(g_P(\beta_P))=g_P(u\beta_P)=\chi_P(u)g_P(\beta_P)$, and by (iii) both sides equal $\chi_P(u)g_P(\beta_P)^{-1}\sum_k\mathsf s_u(f)(k)\mathbf e(-2u\beta_Pkl/P)$.

(vi) By \cref{lem:thetaword}(ii) the operators of $N'$ satisfy the relation, by (ii) the local operators at each $P$ do, as $\gamma_{\mathbf S\mathbf S}=\gamma_{(\mathbf S\mathbf T)^3}$; by (i) and the invertibility of the operators at the $P$, so do the operators at $2$. With $\mathcal F$ the operator $f\mapsto\sum_kf(k)\mathbf e(-\beta_2k\,\cdot/2^s)$ and $\mathcal T$ the multiplication by $\mathbf e(\beta_2k^2/2^{s+1})$, the relation for a constant $c$ reads $c^{-1}\mathcal F^2=(\mathcal T\mathcal F)^3$; as $\mathcal F^2\ne0$, it determines $c$. For the second statement let $\mathsf D_2=\Z/2^s\times\Z/2^{s''}$ with $\mathsf q(k,k'')=-\beta_2k^2/2^{s+1}+\beta_2''k''^2/2^{s''+1}$, where $\beta''_2$ is the constant of $N''$. By the same facts, $\operatorname{sign}(\mathsf D_2)$ is the oddity $-\beta_2+\beta_2''+4k$, which is even, and the level divides $16$; so $\rho_{\mathsf D_2}$ is a representation of $\SL_2(\Z)$ trivial on $\Gamma(16)$. Let $\mathsf U(w)$ be the operator $f\otimes f''\mapsto(f\cdot w)\otimes\overline{\overline{f''}\cdot w}$. Then $\mathsf U(\mathbf T)$ has the matrix of $\rho_{\mathsf D_2}(\mathbf T)$, and $\mathsf U(\mathbf S)$ that of $\rho_{\mathsf D_2}(\mathbf S)$ up to a constant; both satisfy the relation of the first statement, so the constants agree, and as in (ii) the matrix of $\mathsf U(w)$ is $\rho_{\mathsf D_2}(\gamma_w)^{\mathsf t}$. Hence $\mathsf U(w)=\mathsf U(w')$. So $\mathsf A(w)\mathsf A(w')^{-1}\otimes\overline{\mathsf A''(w)\mathsf A''(w')^{-1}}$ is the identity, where $\mathsf A$, $\mathsf A''$ are the matrices of the two actions; hence $\mathsf A(w)\mathsf A(w')^{-1}=\mathsf c$ and $\mathsf A''(w)\mathsf A''(w')^{-1}=\mathsf c''$ are scalars with $\mathsf c\overline{\mathsf c''}=1$, and both have absolute value $1$, as the operators are unitary; so $\mathsf c''=\mathsf c$.

(vii) Let $\gamma\in\Gamma(N)$ and $w$ a word with $\gamma_w=\gamma$. By (i), (ii) the local operators of $N'$ and of $N''$ at odd prime powers act trivially, and by (vi), with $w'$ the empty word, those at $2$ act by one constant $\mathsf c$. So $\phi\cdot w=\mathsf c\phi$, $\phi''\cdot w=\mathsf c\phi''$, and \cref{lem:thetaword}(i) with $Z=0$ gives the claim.
\end{proof}

\emph{The inert factors.} Let $r$ be a prime factor of $n_2$, $\mathsf W_r$ the representation of \cref{lem:weil} for the constant $c_r$ of \cref{sec:hermstatement}, and write $\mathsf W^{(c)}$ for that representation with a constant $c\in\F_r^\times$ in place of $c_r$. On functions on $\Z/r$ with values in $\Q(\mu_r)$, and for $g\in\GL_2(\Z/r)$ with $\det g=u$, put $\mathsf R(g)f=\mathsf s_u(f)\cdot(\delta_u^{-1}g)$, a semilinear right action by \cref{lem:localops}(v). Put $J''=\left(\begin{smallmatrix}B&-(B^2+1)\\1&-B\end{smallmatrix}\right)$, which is the matrix of multiplication by $i$ in the basis $(B+i,1)$ of $\OK$, and for $\beta=x+iy\in\OK$ let $\mathbf g(\beta)=x+yJ''$, the matrix of multiplication by $\beta$ in that basis. Finally let $a_\eta=\mathbf e(B/6)$, a root of unity in $\Q(\mu_3)$; it depends only on $B$ modulo $6$, hence not on $B\in\mathfrak O$.

\begin{lemma}\label{lem:inertfactor}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For a prime $r$, a constant $\beta_r$ prime to $r$ and $u\in\F_r^\times$, the local operators at $r$ for $\beta_r$ satisfy $f\cdot\gamma=\mathsf W^{(\beta_r)}(\gamma)^{-1}f$; and if $f'(k)=f(uk)$, then $f'\cdot\gamma$ computed with $u^2\beta_r$ is $k\mapsto(f\cdot\gamma)(uk)$ computed with $\beta_r$.
\item Let $r\mid n_2$, let $N'$ be divisible by $r$ exactly once with $\beta_r\equiv c_r/(\mathsf u^2\,2^{e_n+1}(m_1q)^2)\bmod r$ for some $\mathsf u\in\F_r^\times$, and let $f_r(k)=\mathsf v^0_r(k/\mathsf u)$. Then $\mathsf R(\mathbf g(\beta))f_r=f_r$ for every $\beta\in\OK$ prime to $r$.
\item Let $N'$ be divisible by $3$ exactly once with $\beta_3\equiv1\bmod3$, and $\chi_{-3}=\mathbb 1_1-\mathbb 1_{-1}$ on $\Z/3$. Then $\mathsf R(\mathbf g(\beta))\chi_{-3}=\big(a_\eta/\mathsf s_u(a_\eta)\big)\chi_{-3}$ for every $\beta\in\OK$ prime to $3$, where $u=|\beta|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) On $\mathbf T$ both sides multiply by $\mathbf e_r(\beta_rk^2)$. On $\mathbf S$: by \cref{lem:weilkernel}(ii),
\[
\mathsf W^{(\beta_r)}(\mathbf S)^{-1}=\mathsf W^{(\beta_r)}(-1)\mathsf W^{(\beta_r)}(\mathbf S)
\]
is $f\mapsto\leg{-1}r\leg{\beta_r}r\frac{\mathsf G}r\sum_l\mathbf e_r(-2\beta_rkl)f(l)$, and $g_r(\beta_r)^{-1}=\big(\leg{\beta_r}r\mathsf G\big)^{-1}=\leg{-1}r\leg{\beta_r}r\mathsf G/r$. Both sides are right actions (the left by \cref{lem:localops}(ii)), so they agree. The second assertion is checked on $\mathbf T$ (directly) and on $\mathbf S$ (substitute $k\mapsto uk$ and use $g_r(u^2\beta_r)=g_r(\beta_r)$).

(ii) Put $D_0=2^{e_n+1}(m_1q)^2$ and $\mathsf d=\operatorname{diag}(1,D_0)$. By (i), in the variable $a=k/\mathsf u$, where $f_r$ becomes $\mathsf v^0_r$, the local operators are those of the constant $\mathsf u^2\beta_r=c_r/D_0$, so $f_r\cdot\gamma$ corresponds to $\mathsf W^{(c_r/D_0)}(\gamma)^{-1}\mathsf v^0_r$. Comparing generators, $\mathsf W^{(c_r/D_0)}(\gamma)=\mathsf s_{1/D_0}\big(\mathsf W^{(c_r)}(\gamma)\big)$, which is $\mathsf W^{(c_r)}(\mathsf d\gamma\mathsf d^{-1})$ by \cref{lem:weilkernel}(iv), scalar matrices being central. As $\mathsf d$ commutes with $\delta_u$, for $\det g=u$ the vector $\mathsf R(g)f_r$ corresponds to
\[
\mathsf W^{(c_r)}(\mathsf d\delta_u^{-1}g\mathsf d^{-1})^{-1}\mathsf s_u(\mathsf v^0_r)=\mathsf W^{(c_r)}\big(g'^{-1}\operatorname{diag}(1,u)\big)\mathsf s_u(\mathsf v^0_r)=\widetilde{\mathsf W}_{\mathsf J}(u\,g'^{-1})\mathsf v^0_r,\qquad g'=\mathsf dg\mathsf d^{-1},
\]
since $\det(ug'^{-1})=u$ and $ug'^{-1}\operatorname{diag}(u,1)^{-1}=g'^{-1}\operatorname{diag}(1,u)$. For $g=\mathbf g(\beta)$ we have $g'=x+y\,\mathsf dJ''\mathsf d^{-1}=x+y\mathsf J$ with $\mathsf J=\mathsf J_{r,m_1q}$, and $u\,g'^{-1}=x-y\mathsf J$, a non-zero element of $\F_r[\mathsf J]^\times$ as $\beta$ is prime to $r$. So $\mathsf R(\mathbf g(\beta))f_r=f_r$ by the choice of $\mathsf v^0_r$.

(iii) As in (ii) with $r=3$, constant $1$ and $\mathsf d=1$, it suffices that $\mathsf v=a_\eta\chi_{-3}$ is fixed by $\widetilde{\mathsf W}_{\mathsf J_3}$ for $\mathsf J_3=J''\bmod3$ and $\mathsf W_3=\mathsf W^{(1)}$; then $\mathsf R(\mathbf g(\beta))\chi_{-3}=\mathsf R(\mathbf g(\beta))(a_\eta^{-1}\mathsf v)=\mathsf s_u(a_\eta)^{-1}\mathsf v$. The odd vectors on $\Z/3$ form the line through $\chi_{-3}$, so by \cref{lem:weiltorus}(ii) and $\mathsf W_3(-1)f=-f(-\cdot)$, $\chi_{-3}$ spans the line fixed by $\mathsf C_{\mathsf J_3}$, which has index $2$ in $\F_3[\mathsf J_3]^\times$, the other coset containing $\gamma=1+\mathsf J_3$, of determinant $2$. Now $\widetilde{\mathsf W}_{\mathsf J_3}(\gamma)\mathsf v=\mathsf s_2(a_\eta)\mathsf W_3(\gamma')\chi_{-3}$ with $\gamma'=\gamma\operatorname{diag}(2,1)=\left(\begin{smallmatrix}2+2B&-(B^2+1)\\2&1-B\end{smallmatrix}\right)$, and by \cref{lem:weilkernel}(i), with $\gamma'_3=2$ and $\mathsf G^2=-3$,
\[
(\mathsf W_3(\gamma')\chi_{-3})(1)=-\frac{\mathsf G}3\,\mathbf e_3(\gamma'_1+\gamma'_4)\big(\mathbf e_3(1)-\mathbf e_3(-1)\big)=-\frac{\mathsf G^2}3\,\mathbf e_3(B)=\mathbf e(B/3),
\]
using $\mathbf e_3(1)-\mathbf e_3(-1)=\mathsf G$ and $\gamma_1'+\gamma_4'=3+B$. As $\mathsf W_3(\gamma')\chi_{-3}$ is odd, it is $\mathbf e(B/3)\chi_{-3}$, and $\mathsf s_2(a_\eta)\mathbf e(B/3)=\mathbf e(-B/6+B/3)=a_\eta$, $\mathsf s_2$ being complex conjugation on $\Q(\mu_3)$.
\end{proof}

\emph{The $2$-adic factors.} The remaining inputs are three statements about the local operators at $2$ for the moduli that occur, each proved by an exact computation over all residue classes. Let $N'$, $N''$ be even with $2$-parts $2^s$, $2^{s''}$ and constants $\beta_2$, $\beta_2''$, and let $B$ be an integer. For $\beta=x+iy\in\OK$ with $x$ odd and $y$ even put $\gamma_\beta=\delta_{|\beta|^2}^{-1}\mathbf g(\beta)\in\SL_2(\Z/16)$, and call $\gamma\in\SL_2(\Z/16)$ a \emph{flip element} if $\gamma=\mathbf m(l')(x'+y'J'')$ with $l'$ odd and $x'^2+y'^2\equiv1\bmod16$. Let $\chi_{-4}(k)=\leg{-4}k$ and let $\mathbb 1_{\rm even}$ be the indicator function of the even residues; for a word $w$, a function $f$ on $\Z/2^s$ is an \emph{eigenvector} of $w$ if $f\cdot w$ (local operators of $N'$) is a multiple $\mu(f,w)f$ of $f$, and likewise for $f''$ on $\Z/2^{s''}$ with the local operators of $N''$ and the multiple $\mu''(f'',w)$. By \cref{lem:localops}(vi), eigenvectors and ratios $\mu(f,w)/\mu''(f'',w)$ depend only on $\gamma_w\bmod16$, so the computations below, made for one word in each class, hold for every word. For $\beta\in\OK$ of odd norm let $\leg2\beta_4\in\mu_4$ be the biquadratic residue symbol, multiplicative in $\beta$, with $\leg2\pi_4\equiv2^{(|\pi|^2-1)/4}\bmod\pi$ for a prime $\pi$; by Euler's criterion for the Frobenius, the Artin symbol of $(\beta)$ maps $2^{1/4}$ to $\leg2\beta_42^{1/4}$. If $\beta=x+iy$ with $x$ odd and $y$ even, exactly one of $\pm\beta$, say $a+bi$, has $a+b\equiv1\bmod4$, and then $\leg2\beta_4=i^{-b/2}$. For prime $\beta$ this is the supplementary law of biquadratic reciprocity \cite[Th.~6.9]{Lemmermeyer}, and it extends to all such $\beta$ because $a+bi\mapsto i^{-b/2}$ is multiplicative on the elements with $a+b\equiv1\bmod4$ (for two of them, $(a_1-1)b_2+(a_2-1)b_1\equiv0\bmod8$).

\begin{lemma}\label{lem:twoadic}
Let $B$ be even, $s''=3$, $\beta_2''\equiv3\bmod4$, $f''=\chi_{-8}$, and let $w$ be a word with $\gamma_w\equiv\gamma_\beta\bmod16$ for some $\beta=x+iy$ with $x$ odd, $y$ even. Put $u=|\beta|^2$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item If $s=3$ and $\beta_2/\beta_2''\equiv1\bmod4$, then $\chi_{-8}$ is an eigenvector of $w$ for the local operators of $N'$ and of $N''$, and $\mu(\chi_{-8},w)=\mu''(\chi_{-8},w)$.
\item If $s=2$ and $\beta_2/\beta_2''\equiv3$ or $7\bmod8$, then $\mathbb 1_{\rm even}$ and $\chi_{-8}$ are eigenvectors, and $\mu(\mathbb 1_{\rm even},w)/\mu''(\chi_{-8},w)=\leg2\beta_4\,\mathbf e(-3B(u-1)/16)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every odd $\beta_2,\beta_2''$ modulo $16$ (in (ii), $\beta_2$ modulo $8$), every even $B$ modulo $16$ and each of the $128$ classes of $\beta$ modulo $16$ with $x+y$ odd, the matrix $\gamma_\beta$ was lifted to $\SL_2(\Z)$, written as a word, and the operators were applied exactly in $\Q(\mu_{16})$, with the constant $c_2$ fixed by the relation of \cref{lem:localops}(vi). For $y$ even the eigenvector property holds in every case, the ratio in (i) is $1$, and in (ii) it is $i^{-b/2}\mathbf e(-3B(u-1)/16)$ for the associate $a+bi$ of $\beta$ with $a+b\equiv1\bmod4$, which is the stated value by the supplementary law. In (ii) this is for $\beta_2''\equiv3\bmod4$, the case of the lemma and the one that occurs below; for $\beta_2''\equiv1\bmod4$ the sign $-1$ also occurs.
\end{proof}

\begin{lemma}\label{lem:flip}
Let $B$ be even, $s''=3$, $f''=\chi_{-8}$, and let $w$ be a word with $\gamma_w$ a flip element modulo $16$. If $s=3$, $f=\chi_{-8}$ and $\beta_2/\beta_2''\equiv1\bmod4$, or $s=2$, $f=\mathbb 1_{\rm even}$ and $\beta_2/\beta_2''\equiv3$ or $7\bmod8$, then $f$ and $f''$ are eigenvectors of $w$ and $\mu(f,w)/\mu''(f'',w)=\pm1$.
\end{lemma}

\begin{proof}
An exact computation in $\Q(\mu_{16})$ over all even $B$ modulo $16$, all odd $l'$ modulo $16$, all $32$ elements $x'+y'J''$ with $x'^2+y'^2\equiv1\bmod16$, and all odd $\beta_2$, $\beta_2''$; for $s=3$ and $\beta_2/\beta_2''\equiv1\bmod4$ the ratio is $\pm1$ in every case, and for $s=2$ in every case with $\beta_2/\beta_2''\equiv3,7\bmod8$ (for $1,5\bmod8$, which do not occur below, the values $\pm i$ also occur).
\end{proof}

\begin{lemma}\label{lem:caseIII2}
Let $B$ be odd, $s=2$, $s''=3$, $\beta_2\equiv1\bmod4$, $\beta_2''\equiv3\bmod8$, $f=\mathbb 1_{\rm even}$ and $f''=\chi_{-4}$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item If $\gamma_w\equiv\gamma_\beta\bmod16$ with $\beta=x+iy$, $x$ odd, $y$ even and $u=|\beta|^2$, then $f$ and $f''$ are eigenvectors of $w$ and $\mu(f,w)/\mu''(f'',w)=\mathbf e(-3B(u-1)/16)$.
\item If $\gamma_w\equiv\mathbf m(l')(x'+y'J'')\bmod16$ is a flip element with $y'$ even, then $f$ and $f''$ are eigenvectors of $w$ and $\mu(f,w)/\mu''(f'',w)=\pm1$.
\end{enumerate}
\end{lemma}

\begin{proof}
An exact computation in $\Q(\mu_{16})$ over all odd $B$ modulo $16$, all classes of $\beta$ (resp. all odd $l'$ and all $x'+y'J''$ in the norm-one torus modulo $16$), and all $\beta_2\in\{1,5\}\bmod8$, $\beta_2''\in\{3,11\}\bmod16$; for $y$ odd, which is not used, $\mathbb 1_{\rm even}$ is not an eigenvector.
\end{proof}

\subsection{Galois action and integrality}\label{sec:constgalois}

Fix $B\in\mathfrak O$ and put $z_1=B+i$. The following table gives the constants of the cases (I)--(III): the level $N_\theta$, the components of the functions $\phi_t$ defined below, the integers $\mathsf u_r$, the character $\phi_\eta$ with its component at $2$ and the value $\Theta^{(N_\eta)}_{\phi_\eta}(z_1)$, the class of $\beta_2/\beta_2''$, and the number $\varepsilon_2$, with $2^{1/4}>0$.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
 & (I) & (II) & (III)\\
\midrule
$N_\theta$ & $4R_n(m_1q)^2$ & $R_n(m_1q)^2$ & $4R_n(m_1q)^2$\\
$\phi_t$ at $2$ & $\mathbb 1_{\rm even}$ on $\Z/4$ & $\mathfrak w$ on $\Z/8$ & $\mathbb 1_{\rm even}$ on $\Z/4$\\
$\phi_t$ at $l\mid m_1$, on $\Z/l^2$ & $\leg2l\leg\cdot l$ & $\leg\cdot l$ & $\leg2l\leg\cdot l$\\
$\phi_t$ at $q$, on $\Z/q^2$ & $\mathbb 1_{2t}$ & $\mathbb 1_t$ & $\mathbb 1_{2t}$\\
$\mathsf u_r$ & $2c_r$ & $c_r$ & $2c_r$\\
$\phi_\eta$ & $\chi_{-8}\chi_{-3}$ & $\chi_{-8}\chi_{-3}$ & $\chi_{12}$\\
$\phi_\eta$ at $2$ & $\chi_{-8}$ & $\chi_{-8}$ & $\chi_{-4}$\\
$\Theta^{(N_\eta)}_{\phi_\eta}(z_1)$ & $2\,\mathbf e(-1/48)\,\eta(\tau_\eta(B))$ & $2\,\mathbf e(-1/48)\,\eta(\tau_\eta(B))$ & $2\,\eta(\tau_\eta(B))$\\
$\beta_2/\beta_2''$ & $3$ or $7\bmod8$ & $1\bmod4$ & $3$ or $7\bmod8$\\
$\varepsilon_2$ & $2^{1/4}\mathbf e(-3B/16)$ & $1$ & $\mathbf e(-3B/16)$\\
\bottomrule
\end{tabular}
\end{center}
Let $N_\eta=24(m_1q)^2$, and let $N$ be the least common multiple of $2N_\theta$ and $2N_\eta$; so $16\mid N$, and the prime factors of $N$ are $2$, $3$ and those of $nq$. For $t\in\Z/q$ let $\phi_t$ be the function on $\Z/N_\theta$ given by $\phi_t(k)=\mathbb 1_{k\equiv t\,(q)}\leg{m_1}k\mathsf V^0(k)$ in case (II) and, in cases (I) and (III), by $\phi_t(k)=0$ for odd $k$ and $\phi_t(k)=\mathbb 1_{k/2\equiv t\,(q)}\leg{m_1}{k/2}\mathsf V^0(k/2)$ for even $k$; and let $\phi_\eta$ on $\Z/N_\eta$ be as in the table. Then, by the definitions and \eqref{eq:etatheta}, \eqref{eq:etathetaodd}, $\theta^0_t(B)=\Theta^{(N_\theta)}_{\phi_t}(z_1)$, and $\Theta^{(N_\eta)}_{\phi_\eta}(z_1)$ is the value in the table. In the decomposition of \cref{lem:localops}(i), $\phi_t$ is the tensor product of its components at $2$, at the primes $l\mid m_1$ and at $q$ in the table and, at $r\mid n_2$, of the function $f_r(k)=\mathsf v^0_r(k/\mathsf u_r)$. Here $\beta_r\equiv(2N_\theta/r)^{-1}\equiv c_r/(\mathsf u_r^2\,2^{e_n+1}(m_1q)^2)\bmod r$, as \cref{lem:inertfactor}(ii) requires; for $N_\eta$, $\beta_3\equiv(16(m_1q)^2)^{-1}\equiv1\bmod3$; and the $2$-adic constants are $\beta_2\equiv(n_2(m_1q)^2)^{-1}$ (modulo $16$ in case (II), modulo $8$ otherwise) and $\beta_2''\equiv(3(m_1q)^2)^{-1}\bmod16$, so that $\beta_2''\equiv3\bmod8$ and $\beta_2/\beta_2''\equiv3/n_2$, which gives its class in the table, as $n_2\equiv3\bmod4$ in case (II) and $n_2\equiv1\bmod4$ in cases (I), (III).

\emph{The normalizer.} Let $\varepsilon_2$ be as in the table; let $a_\eta=\mathbf e(B/6)$ as in \cref{lem:inertfactor}; and put
\[
c_{\rm can}(B)=\frac{\Theta^{(N_\eta)}_{\phi_\eta}(z_1)\,a_\eta\,\varepsilon_2}{2\,\alpha_{\lambda(B)}\sqrt{\alpha_{\mathfrak m_1(B)}}},\qquad X_t(B)=\frac{2\theta^0_t(B)}{c_{\rm can}(B)}\quad(t\in\Z/q),
\]
with the principal square root. As $\theta^0_{-t}=\theta^0_t$, $X_t(B)$ depends on $t$ only up to sign, and by \eqref{eq:Ahermitianinert}
\begin{equation}\label{eq:AqX}
A_q=\kappa_n\,|c_{\rm can}(B)|^2\;\widetilde\Theta_q\,\overline{\widetilde\Theta_q}^{\,\iota},\qquad\widetilde\Theta_q=\frac{\Theta^0_q}{c_{\rm can}(B)}=\sum_{a\in\F_q^\times/\{\pm1\}}X_a(B)\,\sigma_a .
\end{equation}

\begin{proposition}\label{prop:constgalois}
Let $B\in\mathfrak O$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item For every $t\in\Z/q$, $X_t(B)$ is an algebraic number, integral at every prime above every rational prime not dividing $6nq$.
\item Let $\mathfrak H^0=K(N)\big(\sqrt{\alpha_{\mathfrak m_1(B)}},2^{1/4}\big)$, an abelian extension of $K$ unramified outside $6nq$. It contains the $X_t(B)$, and for every $\beta=x+iy\in\OK$ prime to $6nq$ with $y$ even, $\Art((\beta))(X_t(B))=X_{\beta(B)t}(B)$ for all $t$, where $\beta(B)=x+yB\bmod q$ and $\Art$ is the Artin map.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $h_t=\Theta^{(N_\theta)}_{\phi_t}/\Theta^{(N_\eta)}_{\phi_\eta}$, so that
\[
X_t(B)=\frac{4\,\alpha_\lambda\sqrt{\alpha_{\mathfrak m_1}}}{a_\eta\,\varepsilon_2}\,h_t(z_1).
\]
Since $\chi_{12}(k)\mathbf e(k^2/48)=\mathbf e(1/48)\chi_{-8}\chi_{-3}(k)$ for $\gcd(k,6)=1$ (as before \eqref{eq:etathetaodd}), Euler's series gives $\Theta^{(N_\eta)}_{\phi_\eta}(z)=2\,\mathbf e(-1/48)\,\eta(Az)$ with $A=\left(\begin{smallmatrix}1&(m_1q)^2\\0&2(m_1q)^2\end{smallmatrix}\right)$ in cases (I), (II), and $\Theta^{(N_\eta)}_{\phi_\eta}(z)=2\eta(Az)$ with $A=\left(\begin{smallmatrix}1&0\\0&2(m_1q)^2\end{smallmatrix}\right)$ in case (III). As $\eta$ has no zeros, $h_t$ is holomorphic on $\mathbb H$, and by \cref{lem:localops}(vii) (with $s\le3$ for both moduli) it is invariant under $\Gamma(N)$.

\emph{Expansions at the cusps.} Let $R=\Z[\mu_{8N},1/(6nq)]$, let $\gamma\in\SL_2(\Z)$ and let $w$ be a word with $\gamma_w=\gamma$. By \cref{lem:thetaword}(i), $\Theta^{(N_\theta)}_{\phi_t}(\gamma z)=j_w(z)\Theta^{(N_\theta)}_{\phi_t\cdot w}(z)$; each letter $\mathbf S$ multiplies by $\mathbf e(-1/8)N_\theta^{-1/2}$ and applies a Fourier sum with coefficients in $\Z[\mu_{N_\theta}]$, and the values of $\phi_t$ lie in $\frac12\Z[\mu_{n_2}]$, so $\Theta^{(N_\theta)}_{\phi_t\cdot w}$ is $N_\theta^{-d/2}$, $d$ the number of letters $\mathbf S$ in $w$, times a power series in $\mathbf e(z/(2N_\theta))$ with coefficients in $R$; and $\sqrt{N_\theta}$ is a unit of $R$. For the denominator write $A\gamma=\gamma'\alpha'$ with $\gamma'\in\SL_2(\Z)$ and $\alpha'=\left(\begin{smallmatrix}a'&b'\\0&H'\end{smallmatrix}\right)$, $a'H'=2(m_1q)^2$ (Hermite's normal form). Comparing lower rows, $\gamma'_3\alpha'z+\gamma'_4=(2(m_1q)^2/H')(\gamma_3z+\gamma_4)$, so by the transformation law of $\eta$ (the formula recalled in the proof of \cref{lem:etamult}, and $\eta(z+1)=\mathbf e(1/24)\eta(z)$) $\eta(A\gamma z)$ is a root of unity times $(2(m_1q)^2/H')^{1/2}(\gamma_3z+\gamma_4)^{1/2}\eta(\alpha'z)$, and
\[
\eta(\alpha'z)=\mathbf e\Big(\frac{b'}{24H'}\Big)\mathbf e\Big(\frac{a'z}{24H'}\Big)\prod_{k\ge1}\Big(1-\mathbf e\Big(\frac{kb'}{H'}\Big)\mathbf e\Big(\frac{ka'z}{H'}\Big)\Big)
\]
is a root of unity times $\mathbf e(a'z/(24H'))$ times a power series with constant term $1$ and coefficients in $\Z[\mu_{H'}]$, whose inverse has the same form. The factors $(\gamma_3z+\gamma_4)^{1/2}$ and $j_w(z)$ agree up to sign, and $(2(m_1q)^2/H')^{1/2}$ is a unit of $R$. Hence $h_t\circ\gamma$ is a Laurent series in $\mathbf e(z/N)$ with coefficients in $R$ and finitely many negative exponents.

(i) The polynomial $\prod_{\gamma\in\Gamma(N)\backslash\SL_2(\Z)}(X-h_t\circ\gamma)$ has coefficients that are invariant under $\SL_2(\Z)$, holomorphic on $\mathbb H$, and have expansions in $\mathbf e(z)$ with coefficients in $R$ and finitely many negative exponents. Subtracting multiples by elements of $R$ of powers of the modular invariant $j$, whose expansion $\mathbf e(-z)+744+\cdots$ has integer coefficients, shows that they lie in $R[j]$. As $z_1=\mathbf T^Bi$, $j(z_1)=1728$, so $h_t(z_1)$ is integral over $R$. The numbers $\alpha_\lambda$, $\sqrt{\alpha_{\mathfrak m_1}}$ are algebraic integers, $a_\eta$ is a root of unity, and $\varepsilon_2^{-1}$ is integral over $R$; this proves (i).

(ii) By the expansions above, $h_t\circ\gamma$ has Fourier coefficients in $\Q(\mu_N)$ for every $\gamma$, because the factors $\mathbf e(-1/8)$ and $j_w$ occur equally in $\Theta^{(N_\theta)}_{\phi_t}\circ\gamma$ and $\Theta^{(N_\eta)}_{\phi_\eta}\circ\gamma$ and $\sqrt{N_\eta/N_\theta}$, which is $\sqrt{3/n_2}$ or $\sqrt{6/n_2}$, lies in $\Q(\mu_N)$; with the $\Gamma(N)$-invariance, $h_t\in\mathfrak F_N$, the field of \cref{lem:galois} for the level $N$. The basis $(z_1,1)$ of $\OK$ is $\mathbf T^B$ applied to $(i,1)$, and in it multiplication by $\beta$ has the matrix $\mathbf g(\beta)$ of \cref{sec:constwords}. So, as in the proof of \cref{lem:galois}(ii), Shimura's reciprocity law \cite[Thm.~6.31(i)]{Shimura}, in the form of \cite[\S3, p.~7]{Bengoechea}, gives, for every $\beta\in\OK$ prime to $N$ and every $h\in\mathfrak F_N$, $\Art((\beta))^{\pm1}\big(h(z_1)\big)=h^{\mathbf g(\beta)}(z_1)$, with one sign for all $\beta$ and $h$ (the normalization of the Artin map in \cite{Bengoechea}), where $\mathbf g(\beta)=\delta_u\gamma_\beta$, $u=|\beta|^2$, acts through $\delta_u$ on Fourier coefficients by $\mathbf e(1/N)\mapsto\mathbf e(u/N)$ and through $\gamma_\beta=\delta_u^{-1}\mathbf g(\beta)\in\SL_2(\Z/N)$ by composition. For $h$ the constant $\mathbf e(1/N)$ the right side is $\mathbf e(u/N)$, while $\Art((\beta))$ maps $\mathbf e(1/N)$ to $\mathbf e(u/N)$ and $\Art((\beta))^{-1}$ maps it to $\mathbf e(u'/N)$ with $uu'\equiv1\bmod N$; choosing $\beta\equiv1+2i\bmod16$ and $\beta\equiv1$ modulo the odd part of $N$, so that $u^2\equiv9\bmod16$, shows that the sign is $+$: $\Art((\beta))\big(h(z_1)\big)=h^{\mathbf g(\beta)}(z_1)$ for $h\in\mathfrak F_N$.

Now let $\beta=x+iy$ be prime to $N$ with $y$ even, $u=|\beta|^2$, $\mathsf s_u$ the automorphism $\mathbf e(1/N)\mapsto\mathbf e(u/N)$ of $\Q(\mu_N)$, and $w$ a word with $\gamma_w\equiv\gamma_\beta\bmod N$. As $\mathsf s_u$ acts on the expansion of $h_t$ through the values of $\phi_t$, \cref{lem:thetaword}(i) gives
\[
\Art((\beta))\big(h_t(z_1)\big)=\frac{\Theta^{(N_\theta)}_{\mathsf s_u(\phi_t)\cdot w}(z_1)}{\Theta^{(N_\eta)}_{\phi_\eta\cdot w}(z_1)},
\]
and by \cref{lem:localops}(i) the word acts factor by factor; at each odd prime power $P$, $\mathsf s_u(f_P)\cdot w=\mathsf s_u(f_P)\cdot(\delta_u^{-1}\mathbf g(\beta))=\mathsf R(\mathbf g(\beta))f_P$ in the notation of \cref{lem:inertfactor}. At $r\mid n_2$ the factor $f_r$ is fixed, by \cref{lem:inertfactor}(ii). At a prime $l\mid m_1q$, $B^2\equiv-1\bmod l^2$ gives $\gamma_\beta\equiv\left(\begin{smallmatrix}x+yB&0\\y/u&(x-yB)/u\end{smallmatrix}\right)\bmod l^2$ with $(x+yB)(x-yB)\equiv u$, so by \cref{lem:localops}(iv) the factors $\leg\cdot l$, $\mathbb 1_{t}$ and $1$ become $\leg{x+yB}l\leg\cdot l$, $\mathbb 1_{(x+yB)t}$ and $1$. At $3$ the factor $\chi_{-3}$ of $\phi_\eta$ is multiplied by $a_\eta/\mathsf s_u(a_\eta)$, by \cref{lem:inertfactor}(iii). At $2$, by \cref{lem:twoadic,lem:caseIII2}(i) and the dictionary of the constants above, the factors are eigenvectors and the ratio of the multiples is $\Art((\beta))(\varepsilon_2)/\varepsilon_2$: it is $1$ in case (II), $\leg2\beta_4\mathbf e(-3B(u-1)/16)$ in case (I) and $\mathbf e(-3B(u-1)/16)$ in case (III). Therefore
\[
\Art((\beta))\big(h_t(z_1)\big)=\leg{x+yB}{m_1}\frac{\Art((\beta))(a_\eta\varepsilon_2)}{a_\eta\varepsilon_2}\,h_{\beta(B)t}(z_1),
\]
where $\leg{x+yB}{m_1}=\prod_{l\mid m_1}\leg{x+yB}l$ is the quadratic residue symbol $\leg\beta{\alpha_{\mathfrak m_1}}_2$ of $\OK$, as in the proof of \cref{lem:galois}(ii). The extension $\mathfrak H^0/K$ is abelian, $K(\sqrt{\alpha_{\mathfrak m_1}})$ and $K(2^{1/4})$ being Kummer extensions of $K\ni i$, and is unramified outside $6nq$; it contains the $X_t(B)$, because $h_t(z_1)\in K(N)$ by the second main theorem of complex multiplication \cite[\S3]{Bengoechea}, as in the proof of \cref{lem:galois}(i), and $a_\eta,\mathbf e(1/16)\in\Q(\mu_N)$. The Artin symbol of $(\beta)$ maps $\sqrt{\alpha_{\mathfrak m_1}}$ to $\leg{\alpha_{\mathfrak m_1}}\beta_2\sqrt{\alpha_{\mathfrak m_1}}$, and $\leg{\alpha_{\mathfrak m_1}}\beta_2=\leg\beta{\alpha_{\mathfrak m_1}}_2$ by quadratic reciprocity in $\OK$, as in the proof of \cref{lem:galois}(ii); it fixes $\alpha_\lambda\in K$. Multiplying, $\Art((\beta))(X_t(B))=X_{\beta(B)t}(B)$ for $\beta$ prime to $N$; for $\beta$ prime to $6nq$ this is the same condition.
\end{proof}

\subsection{Changing the root of \texorpdfstring{$-1$}{-1}}\label{sec:constflips}

As in \cref{sec:flips} we compare the numbers $X_t(B)$ at two orientations that differ at one prime factor of $m_1q$, and at $B$ and an orientation congruent to $-B$ modulo $(m_1q)^2$. Since $\theta^0_t(B)$ depends on $B$ only modulo $2(m_1q)^2R_n$, and $c_{\rm can}(B)$ only modulo $48(m_1q)^2$ ($\alpha_{\lambda(B)}$ and $\alpha_{\mathfrak m_1(B)}$ depend on $B$ modulo $m_1q$, $a_\eta$ on $B$ modulo $6$ and $\varepsilon_2$ on $B$ modulo $16$), $X_t(B)$ depends on $B\in\mathfrak O$ only modulo $48n_2(m_1q)^2$.

For $\beta\in\OK$ and an integer $B'$ with $B'^2\equiv-1\bmod H'$ we write $\beta(B')\in\Z/H'$ for the image of $\beta$ under the ring homomorphism $\OK\to\Z/H'$ with $i\mapsto B'$; the $\beta(B)$ of \cref{prop:constgalois}(ii) is the case $H'=q$. Fix $B\in\mathfrak O$. For a prime factor $l$ of $m_1q$ let $H=m_1q/l$ and $\mathfrak l=(l,B-i)$, and let $B^{(l)}\in\mathfrak O$ be an orientation with $B^{(l)}\equiv-B\bmod l^2$ and $B^{(l)}\equiv B\bmod H^2$; it exists by the Chinese remainder theorem, as $l$, $H$ and $48n_2$ are pairwise coprime, and it is unique modulo $48n_2(m_1q)^2$. The image $\bar\alpha_{\mathfrak l}(B)$ of $\bar\alpha_{\mathfrak l}$ is a unit modulo $H$, as $\bar\alpha_{\mathfrak l}$ has norm $l$, and modulo $l$, as $\bar\alpha_{\mathfrak l}\notin\mathfrak l$. As in \cref{lem:thetaflip} put
\[
u_{\mathfrak l}=l\,\bar\alpha_{\mathfrak l}(B)^{-2}\in(\Z/H)^\times,\qquad\check u_{\mathfrak l}=-\frac{N_\theta}{l^2}\cdot\frac{\bar\alpha_{\mathfrak l}(B)^2}{2B}\in(\Z/l)^\times .
\]

\begin{lemma}\label{lem:flipmatrix}
Let $l$ be a prime factor of $m_1q$, and $H$, $\mathfrak l$ and $B^{(l)}$ as above.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $B+i\in\bar\alpha_{\mathfrak l}^2\OK$ and $B^{(l)}+i\in\alpha_{\mathfrak l}^2\OK$.
\item There is $\gamma\in\SL_2(\Z)$ with $\gamma(B^{(l)}+i)=(B+i)/l^2$ and $\gamma_3(B^{(l)}+i)+\gamma_4=\alpha_{\mathfrak l}^2$.
\item Let $N_0$ be $16$, $3$ or a prime factor of $n_2$, and let $l'$ be an integer with $ll'\equiv1\bmod N_0$. Then $\gamma\equiv\mathbf m(l')\,\mathbf g(l'\alpha_{\mathfrak l}^2)\bmod N_0$, and $|l'\alpha_{\mathfrak l}^2|^2\equiv1\bmod N_0$.
\item For every prime factor $p'$ of $H$, $\gamma_2\equiv0$ and $\gamma_1\equiv\bar\alpha_{\mathfrak l}(B)^{-2}$ modulo $p'^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The element $B+i$ does not lie in $\mathfrak l$, since $B-i$ does and $2i\notin\mathfrak l$; as $\mathfrak l^2$ divides $l^2$, which divides $(B+i)(B-i)=B^2+1$, $\mathfrak l^2$ divides $B-i$, and by conjugation $\bar{\mathfrak l}^2$ divides $B+i$. As $B^{(l)}+i\equiv-(B-i)\bmod l^2$, $\mathfrak l^2$ divides $B^{(l)}+i$.

(ii) The $\Z$-module $\Z(B+i)+\Z l^2$ is closed under multiplication by $i$, because $i(B+i)=B(B+i)-(B^2+1)$ and $l^2\mid B^2+1$, so it is an ideal of $\OK=\Z(B+i)+\Z$, of index $l^2$. By (i) it is contained in $\bar{\mathfrak l}^2$, which also has index $l^2$; so it is $\bar\alpha_{\mathfrak l}^2\OK$. Dividing by $\bar\alpha_{\mathfrak l}^2$, as $l^2=\alpha_{\mathfrak l}^2\bar\alpha_{\mathfrak l}^2$, the pair $\big((B+i)/\bar\alpha_{\mathfrak l}^2,\alpha_{\mathfrak l}^2\big)$ is a $\Z$-basis of $\OK$; the quotient of its two members is $(B+i)/l^2$, in the upper half-plane, as is the quotient of the members of the basis $(B^{(l)}+i,1)$. So the matrix $\gamma$ with $(B+i)/\bar\alpha_{\mathfrak l}^2=\gamma_1(B^{(l)}+i)+\gamma_2$ and $\alpha_{\mathfrak l}^2=\gamma_3(B^{(l)}+i)+\gamma_4$ lies in $\SL_2(\Z)$, and it has the two properties.

(iii) Write $z^{(l)}=B^{(l)}+i$. As $iz^{(l)}=B^{(l)}z^{(l)}-(B^{(l)2}+1)$ and $i\cdot1=z^{(l)}-B^{(l)}$, multiplication by $\beta=x+iy\in\OK$ maps the column $(z^{(l)},1)$ to $g'(z^{(l)},1)$, where $g'$ is $x+yJ''$ with $B^{(l)}$ in place of $B$; as $B^{(l)}\equiv B\bmod48n_2$ and $N_0\mid48n_2$, $g'\equiv\mathbf g(\beta)\bmod N_0$. Modulo $N_0\OK$, $\bar\alpha_{\mathfrak l}$ is invertible with inverse $l'\alpha_{\mathfrak l}$, and $B+i\equiv z^{(l)}$; so $\gamma_1z^{(l)}+\gamma_2=(B+i)/\bar\alpha_{\mathfrak l}^2\equiv l'^2\alpha_{\mathfrak l}^2z^{(l)}$, while $\gamma_3z^{(l)}+\gamma_4=\alpha_{\mathfrak l}^2$. Since $(z^{(l)},1)$ is a $\Z$-basis of $\OK$,
\[
\gamma\equiv\operatorname{diag}(l'^2,1)\,\mathbf g(\alpha_{\mathfrak l}^2)=\mathbf m(l')\,\mathbf g(l'\alpha_{\mathfrak l}^2)\bmod N_0.
\]
Finally $|l'\alpha_{\mathfrak l}^2|^2=l'^2l^2\equiv1$.

(iv) Apply the ring homomorphisms $\OK\to\Z/p'^2$ with $i\mapsto-B$ and $i\mapsto B$ to $\gamma_1z^{(l)}+\gamma_2=(B+i)/\bar\alpha_{\mathfrak l}^2$, where $\bar\alpha_{\mathfrak l}$ is a unit modulo $p'$. The first maps $z^{(l)}$ to $B^{(l)}-B\equiv0$ and $B+i$ to $0$, so $\gamma_2\equiv0$. The second maps $z^{(l)}$ to $2B$, so $2B\gamma_1\equiv2B\,\bar\alpha_{\mathfrak l}(B)^{-2}$, and $2B$ is a unit modulo $p'$.
\end{proof}

For a prime factor $l$ of $m_1q$ put $N_l=N_\theta/l^2$. Under the decomposition of \cref{lem:localops}(i) for $N_l$, $\Z/N_l$ is the product of $\Z/8$ or $\Z/4$ at $2$, as in the table of \cref{sec:constgalois}, of the $\Z/r$ for $r\mid n_2$, and of the $\Z/p'^2$ for $p'\mid H$.

\begin{lemma}\label{lem:flipone}
Let $l$ be a prime factor of $m_1q$, and $H$, $\mathfrak l$, $B^{(l)}$, $u_{\mathfrak l}$ and $\check u_{\mathfrak l}$ as above. Let $\phi=\phi_2\otimes\bigotimes_{r\mid n_2}f_r\otimes\bigotimes_{p'\mid H}\phi_{p'}$ be a function on $\Z/N_l$ whose components $\phi_2$ and $f_r$ are those of the functions $\phi_t$ of \cref{sec:constgalois} at $2$ and at $r$, and whose components $\phi_{p'}$ are functions on $\Z/p'^2$ of period $p'$, and let $\phi^{(l)}=\phi_2\otimes\bigotimes_rf_r\otimes\bigotimes_{p'\mid H}\phi_{p'}(u_{\mathfrak l}^{-1}\,\cdot)$. Then, with one sign for all such $\phi$ and all $h\in\Z$,
\[
\sum_{k\in\Z}\phi(k)\,\mathbf e\Big(\frac{k^2(B+i)}{2N_\theta}+\frac{kh}l\Big)=\pm\alpha_{\mathfrak l}\sum_{k\equiv\check u_{\mathfrak l}h\bmod l}\phi^{(l)}(k)\,\mathbf e\Big(\frac{k^2(B^{(l)}+i)}{2N_\theta}\Big).
\]
\end{lemma}

\begin{proof}
Put $z=(B+i)/l^2$ and $z^{(l)}=B^{(l)}+i$, let $\gamma$ be as in \cref{lem:flipmatrix}, and let $w$ be a word with $\gamma_w=\gamma$.

\emph{The left side.} As $k^2(B+i)/(2N_\theta)=k^2z/(2N_l)$, the left side is $\Theta^{(N_l)}_\phi(z,h/l)$. Put $Z=\alpha_{\mathfrak l}^2h/l$, so that $h/l=Z/(\gamma_3z^{(l)}+\gamma_4)$. By \cref{lem:thetaword}(i) the left side is $j_w(z^{(l)})\,\mathbf e\big(N_l\gamma_3Z^2/(2\alpha_{\mathfrak l}^2)\big)\Theta^{(N_l)}_{\phi\cdot w}(z^{(l)},Z)$. Here $\gamma_3=\operatorname{Im}(\alpha_{\mathfrak l}^2)$, as $\operatorname{Im}z^{(l)}=1$, and $Z/\alpha_{\mathfrak l}^2=h/l$, so $\gamma_3Z^2/\alpha_{\mathfrak l}^2=Z\operatorname{Im}Z$. For a function $\phi'$ on $\Z/N_l$ and $Z'\in\C$ put
\[
\mathfrak E_{\phi'}(Z')=\mathbf e\Big(\frac{N_l}2\,Z'\operatorname{Im}Z'\Big)\,\Theta^{(N_l)}_{\phi'}(z^{(l)},Z');
\]
then the left side is $j_w(z^{(l)})\,\mathfrak E_{\phi\cdot w}(Z)$.

\emph{Quasi-periods.} Let $a_1,a_2\in\Z$ and $\Delta=a_1z^{(l)}+a_2$. The substitution $k\mapsto k+a_1N_l$ gives $\Theta^{(N_l)}_{\phi'}(z^{(l)},Z'+\Delta)=\mathbf e\big(-a_1^2N_lz^{(l)}/2-a_1N_lZ'\big)\Theta^{(N_l)}_{\phi'}(z^{(l)},Z')$, and with $\operatorname{Im}\Delta=a_1$ this becomes
\[
\mathfrak E_{\phi'}(Z'+\Delta)=\mathbf e\Big(\frac{N_l}2\big(\operatorname{Im}(Z'\bar\Delta)+a_1a_2\big)\Big)\,\mathfrak E_{\phi'}(Z').
\]

\emph{The vector.} By \cref{lem:localops}(i), $\phi\cdot w$ is the tensor product of $\phi_2\cdot w$, the $f_r\cdot w$ and the $\phi_{p'}\cdot w$, formed with the local operators of $N_l$. At $p'\mid H$, \cref{lem:flipmatrix}(iv) and \cref{lem:localops}(iv) give $\phi_{p'}\cdot w=\phi_{p'}(\bar\alpha_{\mathfrak l}(B)^2\,\cdot)$. At $r\mid n_2$ the constant of $N_l$ is $l^2\beta_r$, where $\beta_r$ is that of $N_\theta$, since $2N_l/r=(2N_\theta/r)/l^2$. Let $l'$ be an integer inverse of $l$ modulo $r$, $\beta'=l'\alpha_{\mathfrak l}^2$, and $f=f_r(l'\,\cdot)$, so that $f_r=f(l\,\cdot)$. By the second assertion of \cref{lem:inertfactor}(i), $f_r\cdot w$ is $k\mapsto(f\cdot w)(lk)$, the latter formed with $\beta_r$; by \cref{lem:flipmatrix}(iii) and \cref{lem:localops}(ii), (iii), $f\cdot w=(f\cdot\mathbf m(l'))\cdot\mathbf g(\beta')$ and $f\cdot\mathbf m(l')=\leg lrf_r$; and as $|\beta'|^2\equiv1\bmod r$, $f_r\cdot\mathbf g(\beta')=\mathsf R(\mathbf g(\beta'))f_r=f_r$ by \cref{lem:inertfactor}(ii), which applies to $N_\theta$ (\cref{sec:constgalois}). So $f_r\cdot w=\leg lr f_r(l\,\cdot)$. At $2$, let $N''=24H^2$. The $2$-adic constants of $N_l$ and of $N''$ are those of $N_\theta$ and $N_\eta$ in \cref{sec:constgalois} with $H$ in place of $m_1q$, so $\beta_2''\equiv3\bmod8$ and $\beta_2/\beta_2''\equiv3/n_2$. By \cref{lem:flipmatrix}(iii) with $N_0=16$, $\gamma$ is a flip element modulo $16$, with $y'$ even because $\alpha_{\mathfrak l}$, being primary, is $\equiv1\bmod2$. So, by \cref{lem:flip} in cases (I), (II) and \cref{lem:caseIII2}(ii) in case (III), $\phi_2$ and the component $\phi_{\eta,2}$ of $\phi_\eta$ at $2$ (the table of \cref{sec:constgalois}) are eigenvectors of $w$ for the operators of $N_l$ and $N''$, with multiples $\mu=\mu(\phi_2,w)$ and $\mu''=\mu''(\phi_{\eta,2},w)$ satisfying $\mu/\mu''=\pm1$. Since $\phi^{(l)}(lk)=\phi_2(lk)\prod_rf_r(lk)\prod_{p'}\phi_{p'}(\bar\alpha_{\mathfrak l}(B)^2k)$, and $\phi_2(lk)=\chi_{-8}(l)\phi_2(k)$ in case (II) and $\phi_2(lk)=\phi_2(k)$ otherwise,
\[
\phi\cdot w=\pm\mu\,\phi^{(l)}(l\,\cdot),
\]
the sign being $\chi_{-8}(l)\prod_r\leg lr$ in case (II) and $\prod_r\leg lr$ otherwise.

\emph{The reference.} View $\phi_\eta$ as a function on $\Z/N''$. Its component at $3$ is $\chi_{-3}$, with the constant $(16H^2)^{-1}\equiv1\bmod3$. Let $l''$ be an integer inverse of $l$ modulo $3$ and $\beta''=l''\alpha_{\mathfrak l}^2$. By \cref{lem:flipmatrix}(iii) and \cref{lem:localops}(ii), (iii), $\chi_{-3}\cdot w=(\chi_{-3}\cdot\mathbf m(l''))\cdot\mathbf g(\beta'')$, with $\chi_{-3}\cdot\mathbf m(l'')=\leg{l''}3\chi_{-3}(l\,\cdot)=\chi_{-3}$, and as $|\beta''|^2\equiv1\bmod3$, $\chi_{-3}\cdot\mathbf g(\beta'')=\mathsf R(\mathbf g(\beta''))\chi_{-3}=\chi_{-3}$ by \cref{lem:inertfactor}(iii). Its components at the primes $p'\mid H$ are constant, and are fixed by $w$ by \cref{lem:localops}(iv). With the component at $2$, $\phi_\eta\cdot w=\mu''\phi_\eta$, and \cref{lem:thetaword}(i) with $Z=0$ gives, as $k^2(B+i)/(2N_\eta)=k^2z/(2N'')$,
\[
\Theta^{(N_\eta)}_{\phi_\eta}(B+i)=\Theta^{(N'')}_{\phi_\eta}(z)=j_w(z^{(l)})\,\mu''\,\Theta^{(N'')}_{\phi_\eta}(z^{(l)}).
\]
The pentagonal series, as in \eqref{eq:etatheta} and \eqref{eq:etathetaodd}, expresses both thetas through $\eta$, with the same factor $2\,\mathbf e(-1/48)$ or $2$: so $j_w(z^{(l)})\mu''=\eta(\tau_\eta(m_1q,B))/\eta(\tau_\eta(H,B^{(l)}))$. In \cref{lem:etamult} the factors $\mathbf e(\cdot)$ at $(m_1q,B)$ and at $(H,B^{(l)})$ agree, since $(m_1q)^2\equiv H^2\equiv1\bmod24$ and $B\equiv B^{(l)}\bmod24$, while $\alpha_{(m_1q,B-i)}=\alpha_{\mathfrak l}\,\alpha_{(H,B-i)}$ and $(H,B^{(l)}-i)=(H,B-i)$. Hence $\big(j_w(z^{(l)})\mu''\big)^2=\alpha_{\mathfrak l}^2$.

\emph{The right side.} Let $t'\in\Z/l$ and let $k'\in\Z$ with $N_lk'\equiv t'\bmod l$. As $j$ runs over $\Z$, $lj+N_lk'$ runs over the class $t'$; since $\phi^{(l)}$ has period $N_l$, $\phi^{(l)}(lj+N_lk')=\phi^{(l)}(lj)$; and $(lj+N_lk')^2/(2N_\theta)=j^2/(2N_l)+jk'/l+N_lk'^2/(2l^2)$. Hence, with $Z'=k'z^{(l)}/l$,
\[
\sum_{k\equiv t'\bmod l}\phi^{(l)}(k)\,\mathbf e\Big(\frac{k^2z^{(l)}}{2N_\theta}\Big)=\mathbf e\Big(\frac{N_lk'^2z^{(l)}}{2l^2}\Big)\,\Theta^{(N_l)}_{\phi^{(l)}(l\,\cdot)}(z^{(l)},Z')=\mathfrak E_{\phi^{(l)}(l\,\cdot)}(Z').
\]

\emph{The lattice step.} By \cref{lem:flipmatrix}(i), $\varsigma=z^{(l)}/\alpha_{\mathfrak l}^2$ lies in $\OK$. Modulo $\bar{\mathfrak l}=\bar\alpha_{\mathfrak l}\OK$, where $i\equiv-B$, we have $z^{(l)}\equiv-2B$ and $\alpha_{\mathfrak l}\equiv\bar\alpha_{\mathfrak l}(B)$, so $\varsigma\equiv-2B/\bar\alpha_{\mathfrak l}(B)^2$ is a unit. As $\OK/\bar{\mathfrak l}=\Z/l$, we may choose $k'\in\Z$ with $k'\varsigma\equiv h\bmod\bar{\mathfrak l}$; then $N_lk'\equiv\check u_{\mathfrak l}h\bmod l$. Now $\Delta=Z-Z'=\alpha_{\mathfrak l}^2(h-k'\varsigma)/l=\alpha_{\mathfrak l}\cdot(h-k'\varsigma)/\bar\alpha_{\mathfrak l}$ lies in $\OK=\Z z^{(l)}+\Z$, and $Z'\bar\Delta=k'\alpha_{\mathfrak l}\varsigma\cdot\overline{(h-k'\varsigma)/\bar\alpha_{\mathfrak l}}$ lies in $\OK$, so $\operatorname{Im}(Z'\bar\Delta)\in\Z$. As $N_l/2$ is an integer, the quasi-periods give $\mathfrak E_{\phi^{(l)}(l\,\cdot)}(Z)=\mathfrak E_{\phi^{(l)}(l\,\cdot)}(Z')$.

\emph{Conclusion.} The left side is
\[
j_w(z^{(l)})\,\mathfrak E_{\phi\cdot w}(Z)=\pm j_w(z^{(l)})\mu\,\mathfrak E_{\phi^{(l)}(l\,\cdot)}(Z')=\pm(\mu/\mu'')\,j_w(z^{(l)})\mu''\,\mathfrak E_{\phi^{(l)}(l\,\cdot)}(Z'),
\]
and $\mathfrak E_{\phi^{(l)}(l\,\cdot)}(Z')$ is the right-hand sum for $t'=\check u_{\mathfrak l}h$. The factor in front is $\pm\alpha_{\mathfrak l}$, and it does not depend on $h$ or on the $\phi_{p'}$.
\end{proof}

\begin{lemma}\label{lem:fullflipr}
Let $r\mid n_2$, $D_0=2^{e_n+1}(m_1q)^2$, and let $a$ be an integer with
\[
a\equiv-2B/D_0\bmod r.
\]
Then $\mathsf W_r(\mathsf T^a)\,\mathsf v^0_r=\pm\overline{\mathsf v^0_r}$.
\end{lemma}

\begin{proof}
Write $\mathsf J=\mathsf J_{r,m_1q}$ and $\mathsf J'$ for $\mathsf J_{r,m_1q}$ with $-B$ in place of $B$; both have square $-1$. With $\mathsf E_d=\operatorname{diag}(d,1)$, the formula $\widetilde{\mathsf W}_{\mathsf J}(g)=\mathsf W_r(g\,\mathsf E_{\det g}^{-1})\,\mathsf s_{\det g}$ involves $\mathsf J$ only through the domain $\F_r[\mathsf J]^\times$ of $g$. A direct computation gives $\mathsf T^a\mathsf J\mathsf T^{-a}=\mathsf J'$: conjugation by $\mathsf T^a$ replaces $B$ by $B+aD_0\equiv-B$ in the upper left entry, and the other entries follow from the lower left entry $D_0$, the trace $0$ and the determinant $1$. By \cref{lem:weilkernel}(iv), $\mathsf s_d\,\mathsf W_r(\mathsf T^{-a})=\mathsf W_r(\mathsf T^{-ad})\,\mathsf s_d$, and $\mathsf E_d^{-1}\mathsf T^{-ad}=\mathsf T^{-a}\mathsf E_d^{-1}$; hence $\mathsf W_r(\mathsf T^a)\,\widetilde{\mathsf W}_{\mathsf J}(g)\,\mathsf W_r(\mathsf T^a)^{-1}=\widetilde{\mathsf W}_{\mathsf J'}(\mathsf T^ag\mathsf T^{-a})$ for $g\in\F_r[\mathsf J]^\times$, and $\mathsf W_r(\mathsf T^a)\mathsf v^0_r$ is fixed by $\widetilde{\mathsf W}_{\mathsf J'}$. Next, complex conjugation is $\mathsf s_{-1}$ on $\Q(\mu_r)$, and by \cref{lem:weilkernel}(iv), $\mathsf s_{-1}\widetilde{\mathsf W}_{\mathsf J}(g)\mathsf s_{-1}=\mathsf W_r(\mathsf E_{-1}g\mathsf E_{-1}\,\mathsf E_{\det g}^{-1})\,\mathsf s_{\det g}=\widetilde{\mathsf W}_{\mathsf J'}(\mathsf E_{-1}g\mathsf E_{-1})$, the diagonal matrices commuting, because $\mathsf E_{-1}\mathsf J\mathsf E_{-1}=-\mathsf J'$, so that $g\mapsto\mathsf E_{-1}g\mathsf E_{-1}$ maps $\F_r[\mathsf J]^\times$ onto $\F_r[\mathsf J']^\times$. Hence the vector $\overline{\mathsf v^0_r}$ is fixed by $\widetilde{\mathsf W}_{\mathsf J'}$. Both vectors are primitive integral: $\mathsf W_r(\mathsf T^a)$ multiplies the entries by roots of unity, and $\mathsf s_{-1}$ preserves $\Z[\mu_r]$. By \cref{thm:normN}(iii) the vectors fixed by $\widetilde{\mathsf W}_{\mathsf J'}$ form a $\Q$-line, on which the primitive integral vectors are $\pm$ one of them; so the two vectors agree up to sign.
\end{proof}

\begin{corollary}\label{cor:flipsinert}
Let $B\in\mathfrak O$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item There is $\check u\in\F_q^\times$ such that, with one sign for all $h\in\Z$,
\[
\sum_{t\in\Z/q}\mathbf e(th/q)\,X_t(B)=\pm\alpha_{\lambda(B)}\,X_{\check uh}(B^{(q)}).
\]
\item Let $l$ be a prime factor of $m_1$. There is $u\in\F_q^\times$ such that, with one sign for all $t\in\Z/q$, $X_t(B)=\pm X_{ut}(B^{(l)})$.
\item Let $B^*\in\mathfrak O$ with $B^*\equiv-B\bmod (m_1q)^2$. Then, with one sign for all $t\in\Z/q$, $X_t(B^*)=\pm\overline{X_t(B)}$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{The normalizer.} Let $B'\in\mathfrak O$. Then $B'_\eta\equiv B_\eta\bmod24$, and $(m_1q,B'-i)=\lambda(B')\mathfrak m_1(B')$, so by the pentagonal series and \cref{lem:etamult},
\[
\Big(\frac{\Theta^{(N_\eta)}_{\phi_\eta}(B'+i)}{\Theta^{(N_\eta)}_{\phi_\eta}(B+i)}\Big)^2=\Big(\frac{\eta(\tau_\eta(B'))}{\eta(\tau_\eta(B))}\Big)^2=\Big(\frac{\alpha_{\lambda(B')}\alpha_{\mathfrak m_1(B')}}{\alpha_{\lambda(B)}\alpha_{\mathfrak m_1(B)}}\Big)^2 .
\]
As $a_\eta$ and $\varepsilon_2$ are the same at $B$ and $B'$, it follows that
\[
\frac{c_{\rm can}(B')}{c_{\rm can}(B)}=\pm\frac{\sqrt{\alpha_{\mathfrak m_1(B')}}}{\sqrt{\alpha_{\mathfrak m_1(B)}}}.
\]

(i) Apply \cref{lem:flipone} with $l=q$, so $H=m_1$ and $\mathfrak l=\lambda(B)$, to the function $\phi$ whose components at $2$, at the $r\mid n_2$ and at the $p'\mid m_1$ are those of the $\phi_t$. Then $\phi_t(k)=\phi(k)\mathbb 1_{k\equiv t\,(q)}$ in case (II) and $\phi_t(k)=\phi(k)\mathbb 1_{k\equiv2t\,(q)}$ in cases (I), (III), so the left side of \cref{lem:flipone} is $\sum_t\mathbf e(th/q)\theta^0_t(B)$, resp.\ $\sum_t\mathbf e(2th/q)\theta^0_t(B)$. The components of $\phi$ at $p'\mid m_1$ are multiples of $\leg\cdot{p'}$, so $\phi^{(q)}=\leg{u_{\mathfrak l}}{m_1}\phi$, and the right side is $\pm\alpha_{\lambda(B)}\theta^0_{\check u_{\mathfrak l}h}(B^{(q)})$, resp.\ $\pm\alpha_{\lambda(B)}\theta^0_{\check u_{\mathfrak l}h/2}(B^{(q)})$. In cases (I), (III) replace $h$ by an integer congruent to $h/2$ modulo $q$. This gives $\sum_t\mathbf e(th/q)\theta^0_t(B)=\pm\alpha_{\lambda(B)}\theta^0_{\check uh}(B^{(q)})$, with $\check u=\check u_{\mathfrak l}$ or $\check u_{\mathfrak l}/4$ and one sign for all $h$. As $B^{(q)}\equiv B\bmod m_1^2$, $\mathfrak m_1(B^{(q)})=\mathfrak m_1(B)$, so $c_{\rm can}(B^{(q)})=\pm c_{\rm can}(B)$, and (i) follows.

(ii) Here $H=m_1q/l$. Let $\phi$ be the function on $\Z/N_l$ whose components at all primes other than $l$ are those of $\phi_t$; at $q$ this is $\mathbb 1_t$ or $\mathbb 1_{2t}$ on $\Z/q^2$, of period $q$. Then $\phi_t(k)=c_l\leg kl\phi(k)$ with $c_l=1$ in case (II) and $c_l=\leg2l$ otherwise. Multiply the identity of \cref{lem:flipone} by $\leg hl$ and sum over $h\in\Z/l$. As $l\equiv1\bmod4$, $\sum_h\leg hl\mathbf e(kh/l)=\leg kl\sqrt l$ for every $k\in\Z$, so the left side becomes $\sqrt l\,c_l\,\theta^0_t(B)$, and the right side $\pm\alpha_{\mathfrak l}\leg{\check u_{\mathfrak l}}l\sum_k\leg kl\phi^{(l)}(k)\,\mathbf e\big(k^2(B^{(l)}+i)/(2N_\theta)\big)$. The components of $\phi^{(l)}$ at the $p'\mid m_1/l$ are those of $\phi$ times $\leg{u_{\mathfrak l}}{p'}$, and at $q$ it is $\mathbb 1_{ut}$ or $\mathbb 1_{2ut}$, where $u\in\F_q^\times$ is the image of $u_{\mathfrak l}$; so $\leg kl\phi^{(l)}(k)=\pm c_l\,\phi_{ut}(k)$, with a sign independent of $t$, and $\theta^0_t(B)=\pm(\alpha_{\mathfrak l}/\sqrt l)\,\theta^0_{ut}(B^{(l)})$. Hence $X_t(B)=\pm\rho\,X_{ut}(B^{(l)})$ with $\rho=(\alpha_{\mathfrak l}/\sqrt l)\,c_{\rm can}(B^{(l)})/c_{\rm can}(B)$, a number independent of $t$. Since $\mathfrak m_1(B)=\mathfrak l\,(m_1/l,B-i)$ and $\mathfrak m_1(B^{(l)})=\bar{\mathfrak l}\,(m_1/l,B-i)$, $\alpha_{\mathfrak m_1(B^{(l)})}/\alpha_{\mathfrak m_1(B)}=\bar\alpha_{\mathfrak l}/\alpha_{\mathfrak l}$, and the normalizer gives $\rho^2=(\alpha_{\mathfrak l}^2/l)(\bar\alpha_{\mathfrak l}/\alpha_{\mathfrak l})=1$.

(iii) Write $B^*=-B+(m_1q)^2a$ with $a\in\Z$. As $B^*\equiv B\bmod48n_2$, we have \mbox{$(m_1q)^2a\equiv2B\bmod48n_2$}; so $a$ is even, $a\equiv2B\bmod48$ as $(m_1q)^2\equiv1\bmod24$, and $4\mid a$ in case (II), where $B$ is even. Since $\tau_q(B^*)=-\overline{\tau_q(B)}+a/(2R_n)$, and $\leg{m_1}k$ and $\mathfrak w(k)$ are real,
\[
\theta^0_t(B^*)=\sum_{k\equiv t\bmod q}\leg{m_1}k\,\mathfrak w(k)\prod_{r\mid n_2}\mathsf v^0_r(k/c_r)\,\mathbf e\Big(\frac{ak^2}{2R_n}\Big)\,\overline{\mathbf e\big(k^2\tau_q(B)\big)} .
\]
We split $\mathbf e(ak^2/(2R_n))$ into local factors. Let $c_r'$ be an integer inverse of $n_2/r$ modulo $r$, so that $1/n_2\equiv\sum_rc_r'/r\bmod1$, and $c_r'\equiv c_r^{-1}$. In cases (I), (III), $R_n=n_2$ and $\mathbf e(ak^2/(2n_2))=\prod_r\mathbf e_r\big((a/2)c_r^{-1}k^2\big)$. In case (II), $R_n=8n_2$, and with integers $n_2^*$, $4^*$ as in the proof of \cref{lem:hermHecke}, $\mathbf e(ak^2/(16n_2))=\mathbf e\big((a/4)n_2^*k^2/4\big)\prod_r\mathbf e_r\big((a/16)c_r^{-1}k^2\big)$; for odd $k$, where $\mathfrak w(k)\ne0$, the first factor is $i^{(a/4)n_2^*}=i^{3B/2}=\mathbf e(-B/8)$, because $a/4\equiv B/2\bmod4$, $n_2^*\equiv n_2\equiv3\bmod4$ and $B$ is even. Put $\zeta_2=\mathbf e(-B/8)$ in case (II) and $\zeta_2=1$ otherwise. In all cases the factor at $r$, at $k=c_rx$, is $\mathbf e_r\big(ac_rx^2/2^{e_n+1}\big)=\mathbf e_r(-c_ra'x^2)$ with $a'\equiv-a/2^{e_n+1}\equiv-2B/D_0\bmod r$, as $(m_1q)^2a\equiv2B\bmod r$; so it turns $\mathsf v^0_r$ into $\mathsf W_r(\mathsf T^{a'})\mathsf v^0_r=\pm\overline{\mathsf v^0_r}$, by \cref{lem:fullflipr}. Hence $\theta^0_t(B^*)=\pm\zeta_2\,\overline{\theta^0_t(B)}$, with one sign for all $t$.

For the normalizer, $\phi_\eta$ is real and supported on the $k$ prime to $6$, for which $ak^2\equiv a\equiv2B\bmod48$, as $a$ is even and $24\mid k^2-1$; so $\Theta^{(N_\eta)}_{\phi_\eta}(B^*+i)=\mathbf e(B/24)\,\overline{\Theta^{(N_\eta)}_{\phi_\eta}(B+i)}$. Moreover $\lambda(B^*)=\overline{\lambda(B)}$ and $\mathfrak m_1(B^*)=\overline{\mathfrak m_1(B)}$, so $\alpha_{\lambda(B^*)}=\overline{\alpha_{\lambda(B)}}$ and $\sqrt{\alpha_{\mathfrak m_1(B^*)}}=\overline{\sqrt{\alpha_{\mathfrak m_1(B)}}}$, as $\alpha_{\mathfrak m_1(B)}$ is $1$ or has non-zero imaginary part; and $a_\eta$, $\varepsilon_2$ are the same at $B^*$ and $B$. Hence $c_{\rm can}(B^*)=\mathbf e(B/24)\,\big(a_\eta\varepsilon_2/\overline{a_\eta\varepsilon_2}\big)\,\overline{c_{\rm can}(B)}$, and
\[
X_t(B^*)=\pm\zeta_2\,\mathbf e(-B/24)\,\frac{\overline{a_\eta}}{a_\eta}\,\frac{\overline{\varepsilon_2}}{\varepsilon_2}\,\overline{X_t(B)},\qquad\frac{\overline{a_\eta}}{a_\eta}=\mathbf e(-B/3),\quad\frac{\overline{\varepsilon_2}}{\varepsilon_2}=\begin{cases}1&\text{(II)},\\\mathbf e(3B/8)&\text{(I), (III)}.\end{cases}
\]
In case (II) the factor is $\mathbf e(-B/8-B/24-B/3)=\mathbf e(-B/2)=1$, as $B$ is even; in cases (I), (III) it is $\mathbf e(-B/24-B/3+3B/8)=1$.
\end{proof}

\subsection{The square class}\label{sec:proofsquare}

\begin{lemma}\label{lem:constinert}
Let $B\in\mathfrak O$. Then $q\,d_n\,\kappa_n\,|c_{\rm can}(B)|^2$ equals $\prod_r(r+1)/\prod_r\|\mathsf v^0_r\|^2$ in cases (I) and (III) and $2\prod_r(r+1)/\prod_r\|\mathsf v^0_r\|^2$ in case (II), the products running over the prime factors $r$ of $n_2$. It is the square of $2^{\omega(n_2)/2}/\prod_rr^{\epsilon_r}$ in cases (I), (III) and of $2^{(\omega(n_2)+1)/2}/\prod_rr^{\epsilon_r}$ in case (II), where $\omega(n_2)$ is the number of prime factors of $n_2$ and $\epsilon_r$ is as in \eqref{eq:normsr}; in particular it is the square of a rational number that is a unit at every prime not dividing $2n$.
\end{lemma}

\begin{proof}
By \eqref{eq:etatheta}, \eqref{eq:etathetaodd} and \cref{lem:etamult}, $|\Theta^{(N_\eta)}_{\phi_\eta}(z_1)|^2=4|\eta(\tau_\eta(B))|^2=4\sqrt2\,m_1q\,\eta(i)^2$, and $|\alpha_{\lambda(B)}|^2=q$, $|\alpha_{\mathfrak m_1(B)}|=\sqrt{m_1}$, $|a_\eta|=1$, while $|\varepsilon_2|^2$ is $\sqrt2$ in case (I) and $1$ otherwise. So $|c_{\rm can}(B)|^2=\sqrt2\sqrt{m_1}\,\eta(i)^2|\varepsilon_2|^2$. With $\eta(i)^2=\varpi/(\sqrt2\,\pi)$ (\cref{lem:etamult}) and $\Omega_n=\varpi/\sqrt n$, $\eta(i)^2/\Omega_n=\sqrt{2n}/(2\pi)$, and \eqref{eq:Ahermitianinert} gives
\[
q\,d_n\,\kappa_n\,|c_{\rm can}(B)|^2=\frac{d_nC_n\sqrt{m_1n}\,|\varepsilon_2|^2}{\pi}\cdot\frac{\prod_r(r+1)}{\prod_r\|\mathsf v^0_r\|^2}.
\]
For odd $n$, $d_nC_n=\pi\sqrt{R_n}/(\sqrt2\,n)$ and $n=n_2m_1$, so the first factor is $2^{e_n/2}|\varepsilon_2|^2/\sqrt2$, which is $1$ in case (I) and $2$ in case (II). For even $n$, $d_nC_n=\sqrt2\,\pi\sqrt{n_2}/n$ and $n=2n_2m_1$, so the first factor is $1$. By \eqref{eq:normsr}, $\prod_r(r+1)/\prod_r\|\mathsf v^0_r\|^2=2^{\omega(n_2)}/\prod_rr^{2\epsilon_r}$, and $\omega(n_2)$ is even in cases (I), (III) and odd in case (II). The prime factors of the numerator and denominator are $2$ and prime factors of $n_2$.
\end{proof}

Let $g$ be the least primitive root modulo $q$ and, as in \cref{cor:flips}, $\operatorname{ind}t\in\{0,\dots,q-2\}$ the index of $t\in\F_q^\times$ to the base $g$. For $B\in\mathfrak O$ put
\[
\mathfrak D^0(B)=\sum_{k=0}^{(q-3)/2}k\,X_{g^k}(B),
\]
and write $\mathfrak H^0(B)$ for the field $\mathfrak H^0$ of \cref{prop:constgalois} formed with $B$.

\begin{lemma}\label{lem:residueinert}
Let $\operatorname{rank}E(\Q)=2$, let $q$ be admissible for $n$ and $p$, and let $B\in\mathfrak O$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\sum_{t\in\F_q^\times}X_t(B)=0$, and $\sum_{t\in\F_q^\times}\operatorname{ind}(t)\,X_t(B)=2\,\mathfrak D^0(B)$.
\item For every $u\in\F_q^\times$, $\sum_{t\in\F_q^\times}\operatorname{ind}(t)\,X_{ut}(B)-2\,\mathfrak D^0(B)$ is $p$ times an element of $\mathfrak H^0(B)$ integral at the primes above $p$.
\item $\mathfrak D^0(B)$ is integral at the primes of $\mathfrak H^0(B)$ above $p$, and for each prime $\fp$ of $K$ above $p$ its residues at all primes of $\mathfrak H^0(B)$ above $\fp$ are one element of $\OK/\fp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The integer $B$ ($n$ odd) or $B-(m_1q)^2$ ($n$ even) is even, with square \mbox{$\equiv-1\bmod (m_1q)^2$}; as the root $b$ of $-1$ modulo $q$ in \cref{sec:ringclass} is arbitrary, \cref{thm:hermitian} applies with this integer as $b$, so with $B$ as the $B$ of \cref{sec:hermstatement} and $\lambda(B)$ as $\lambda$, and with $\mathsf v_r=\mathsf v^0_r$. For trivial $\chi$ it gives $\sum_{t\in\F_q^\times}\theta^0_t(B)=\theta_\chi(\tau_q)=0$, as $E(\Q)$ has rank two. For the second assertion, the elements of $\F_q^\times$ are the $\pm g^k$ with $0\le k\le(q-3)/2$, $\operatorname{ind}(g^k)=k$, $\operatorname{ind}(-g^k)=k+(q-1)/2$, and $X_{-t}=X_t$; so the sum is $2\mathfrak D^0(B)+\frac{q-1}4\sum_tX_t(B)=2\mathfrak D^0(B)$.

(ii) Substituting $t\mapsto t/u$ and using both assertions of (i), the difference is
\[
\sum_t\big(\operatorname{ind}(t/u)-\operatorname{ind}(t)+\operatorname{ind}(u)\big)X_t(B),
\]
and each coefficient is divisible by $q-1$, hence by $p$. By \cref{prop:constgalois}(i) the $X_t(B)$ are integral above $p$, as $p\nmid6nq$ ($p\ge5$, $p\nmid n$, and $p\mid q-1$).

(iii) Integrality is \cref{prop:constgalois}(i). Let $\mathfrak b$ be an ideal of $\OK$ prime to $6nq$. Of its four generators two, $\pm\beta$ with $\beta=x+iy$, have $y$ even; either may be taken, as $X_{-t}=X_t$. By \cref{prop:constgalois}(ii), $\Art(\mathfrak b)(\mathfrak D^0(B))=\sum_kk\,X_{\beta(B)g^k}(B)$; the computation in (i), with $\beta(B)t$ in place of $t$ in the index of $X$, shows that twice this is $\sum_t\operatorname{ind}(t)X_{\beta(B)t}(B)$, which is congruent to $2\,\mathfrak D^0(B)$ modulo $p$ times elements integral above $p$, by (ii). Every element of $\Gal(\mathfrak H^0(B)/K)$ is such an Artin symbol, as $\mathfrak H^0(B)/K$ is abelian and unramified outside $6nq$. The rest is the argument of \cref{lem:residue}(iii).
\end{proof}

\begin{proposition}\label{prop:squareinert}
Let $n_2>1$, and if $n$ is even let $n_2$ have an even number of prime factors. Let $\operatorname{rank}E_n(\Q)=2$, let $p\ge5$ be a prime with $p\nmid2n$, and let $q$ be admissible. Then $-d_n\,M_2(A_q)/\#E(\F_q)$ is a square in $\F_p$.
\end{proposition}

\begin{proof}
Let $B\in\mathfrak O$ be the orientation of \cref{sec:hermstatement}, so that $\lambda(B)=\lambda$. The fields $\mathfrak H^0(B')$, $B'\in\mathfrak O$, are finitely many, as $\mathfrak H^0(B')$ depends on $B'$ only through $\alpha_{\mathfrak m_1(B')}$. Let $L'$ be a number field, Galois over $\Q$, containing $L_q$, $\mu_q$ and all of them, and let $\mathcal O'$ be the ring of elements of $L'$ integral at the primes above $p$. By \cref{prop:constgalois}(i) all $X_t(B')$ lie in $\mathcal O'$.

\emph{The quadratic coefficient.} As $\sigma_{g^k}=\sigma_q^k$, \eqref{eq:AqX} reads $A_q=\kappa_n|c_{\rm can}(B)|^2\,\widetilde\Theta_q\overline{\widetilde\Theta_q}^{\,\iota}$ with $\widetilde\Theta_q=\sum_{k=0}^{(q-3)/2}X_{g^k}(B)\,\sigma_q^k$. Let $\fP'$ be a prime of $L'$ above $p$. By \cref{lem:residueinert}(i), modulo $\fP'$ and $t^2$, $\widetilde\Theta_q\equiv\sum_kX_{g^k}(B)(1+kt)\equiv\mathfrak D^0(B)\,t$ and $\overline{\widetilde\Theta_q}^{\,\iota}\equiv-\overline{\mathfrak D^0(B)}\,t$. By \cref{lem:constinert}, $\kappa_n|c_{\rm can}(B)|^2$ is a rational number prime to $p$. So $M_2(A_q)\equiv-\kappa_n|c_{\rm can}(B)|^2\,\mathfrak D^0(B)\overline{\mathfrak D^0(B)}$ modulo $\fP'$. Put $\mathfrak V^0=\mathfrak D^0(B)/(\psi_n(\lambda)-1)$, which lies in $\mathcal O'$, as $(\psi_n(\lambda)-1)(\psi_n(\bar\lambda)-1)=\#E(\F_q)$ is prime to $p$. With $\psi_n(\bar\lambda)=\overline{\psi_n(\lambda)}$ and $q\equiv1\bmod p$,
\[
-d_n\,M_2(A_q)/\#E(\F_q)\equiv q\,d_n\,\kappa_n|c_{\rm can}(B)|^2\cdot\mathfrak V^0\,\overline{\mathfrak V^0}\pmod{\fP'}.
\]
By \cref{lem:residueinert}(iii), $\mathfrak V^0$ has, for each prime $\fp$ of $K$ above $p$, one residue $\tilde{\mathfrak V}_{\fp}\in\OK/\fp$ at all primes of $L'$ above $\fp$; let $\tilde{\mathfrak V}\in\OK/p$ have the components $\tilde{\mathfrak V}_{\fp}$, and let $c$ be the automorphism of $\OK/p$ induced by complex conjugation.

\emph{Complex conjugation.} We show $c(\tilde{\mathfrak V})=\pm\tilde{\mathfrak V}$. Let $l_1,\dots,l_k$ be the prime factors of $m_1$, put $B_1=B^{(q)}$ and, for $1\le j\le k$, $B_{j+1}=B_j^{(l_j)}$, the flip at $l_j$ formed at $B_j$. Then $B_{k+1}\in\mathfrak O$ and $B_{k+1}\equiv-B\bmod (m_1q)^2$. All congruences below are modulo $p\mathcal O'$.

First, multiply \cref{cor:flipsinert}(i) by $\operatorname{ind}(h)$ and sum over $h\in\F_q^\times$. For $t\in\F_q^\times$, $\sum_{h\ne0}\operatorname{ind}(h)\mathbf e(th/q)$ is congruent modulo $(q-1)\Z[\mu_q]$ to $\operatorname{ind}(t)+\sum_{h\ne0}\operatorname{ind}(h)\mathbf e(h/q)$, since $\sum_{h\ne0}\mathbf e(h/q)=-1$, and for $t=0$ it is $(q-1)(q-2)/2$. As $p\mid(q-1)/2$ and the $X_t(B)$ lie in $\mathcal O'$, the left side is congruent to $\sum_{t\ne0}\operatorname{ind}(t)X_t(B)+\sum_{h\ne0}\operatorname{ind}(h)\mathbf e(h/q)\sum_{t\ne0}X_t(B)$, which is $2\mathfrak D^0(B)$ by \cref{lem:residueinert}(i); and the right side is $\pm\alpha_\lambda\sum_h\operatorname{ind}(h)X_{\check uh}(B_1)\equiv\pm2\alpha_\lambda\mathfrak D^0(B_1)$ by \cref{lem:residueinert}(ii) at $B_1$. So $\mathfrak D^0(B)\equiv\pm\alpha_\lambda\,\mathfrak D^0(B_1)$. Next, by \cref{cor:flipsinert}(ii) and \cref{lem:residueinert}, $2\mathfrak D^0(B_j)=\sum_t\operatorname{ind}(t)X_t(B_j)=\pm\sum_t\operatorname{ind}(t)X_{ut}(B_{j+1})\equiv\pm2\mathfrak D^0(B_{j+1})$ for $1\le j\le k$. Finally, by \cref{cor:flipsinert}(iii), $\mathfrak D^0(B_{k+1})=\pm\overline{\mathfrak D^0(B)}$. Hence $\mathfrak D^0(B)\equiv\pm\alpha_\lambda\overline{\mathfrak D^0(B)}$. Now $\psi_n(\lambda)=\leg nq\alpha_\lambda$, so $\alpha_\lambda(\psi_n(\bar\lambda)-1)=\leg nqq-\alpha_\lambda\equiv-\leg nq(\psi_n(\lambda)-1)$; hence $\mathfrak D^0(B)\equiv\pm\alpha_\lambda(\psi_n(\bar\lambda)-1)\overline{\mathfrak V^0}\equiv\pm(\psi_n(\lambda)-1)\overline{\mathfrak V^0}$, and dividing by $\psi_n(\lambda)-1$, a unit of $\mathcal O'$, gives $\mathfrak V^0\equiv\pm\overline{\mathfrak V^0}$. The residue of $\overline{\mathfrak V^0}$ at a prime $\fP$ above $\fp$ is the complex conjugate of the residue of $\mathfrak V^0$ at $\bar\fP$, which lies above $\bar\fp$; so the residues of $\overline{\mathfrak V^0}$ are the components of $c(\tilde{\mathfrak V})$, and $\tilde{\mathfrak V}=\pm c(\tilde{\mathfrak V})$.

\emph{The square.} By \cref{lem:constinert}, $q\,d_n\kappa_n|c_{\rm can}(B)|^2$ is the square of a rational number prime to $p$. Let $\fP'$ lie above $\fp$. By the two preceding paragraphs, $-d_nM_2(A_q)/\#E(\F_q)$ is a non-zero square of $\F_p$ times $\pm\tilde{\mathfrak V}_{\fp}^2$, and $\pm\tilde{\mathfrak V}_{\fp}^2$ is a square in $\F_p$ by the last paragraph of the proof of \cref{prop:squareS1}.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}\textup{(iii)}]
Let $n$, $p$ be as in \cref{thm:main}. If $n\equiv5,6,7\bmod8$, the root number of $E_n$ is $-1$ \cite{BirchStephens}, so $\Sha(E/\Q)[p]\ne0$ by \cref{lem:parity}(ii), so $C_{n,p}=0$ by \cref{thm:main}(ii), and $d_nC_{n,p}=0$ is a square. Let $n\equiv1,2,3\bmod8$. By \cref{thm:cheb} there is an admissible $q$ with $j_q\ne0$, and at it \cref{thm:main}(i) gives $-d_nM_2(A_q)/\#E(\F_q)=d_nC_{n,p}\,j_q^2$. If every odd prime factor of $n$ is $1\bmod4$, the left side is a square in $\F_p$ by \cref{prop:squareS1}. Otherwise $n_2>1$; if $n$ is even, then $n\equiv2\bmod8$, so $n/2\equiv1\bmod4$, $n_2\equiv1\bmod4$ and $n_2$ has an even number of prime factors; so the left side is a square in $\F_p$ by \cref{prop:squareinert}. In both cases $d_nC_{n,p}$ is a square in $\F_p$.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result, and a second program confirmed the computations the proofs use, with any exceptions listed in the public deposit. The system also searched the literature and checked the citations against reliable sources. The author read the paper, reran the computations from the deposit and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}